\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{quoted}[theorem]{Quoted result}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{leftmargin=2.4em,topsep=3pt,itemsep=2pt}
\setlist[itemize]{leftmargin=2em,topsep=3pt,itemsep=2pt}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cM}{\mathcal{M}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\fz}{\mathfrak{f}_0}
\newcommand{\finf}{\mathfrak{f}_\infty}
\newcommand{\ct}{\operatorname{ct}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\dlog}{\tfrac{dt}{t}}
\newcommand{\leg}[2]{\bigl(\tfrac{#1}{#2}\bigr)}
\newcommand{\cond}[1]{\textup{(G\ensuremath{_{#1}})}}
\newcommand{\frob}[1]{\textup{(F\ensuremath{_{#1}})}}
\newcommand{\vp}{v_p}
\newcommand{\wt}{\operatorname{wt}}

\title[Lucas rules from differential equations]{Two-state Lucas rules modulo every power of $p$\\
  for Ap\'ery-like sequences: differential equations and Frobenius}
\author{Joshua Crisafi}
\thanks{The statements, proofs and computations in this paper were produced with Claude, an AI
  system made by Anthropic, and the proofs were checked only by Claude. No human expert has verified
  them.}
\date{December 2026}

\hypersetup{pdftitle={Two-state Lucas rules modulo every power of p for Apery-like sequences:
  differential equations and Frobenius}, pdfauthor={Joshua Crisafi}}

\begin{document}

\begin{abstract}
Let $S(n)$ be one of the fifteen sporadic Ap\'ery-like sequences and $p$ a prime. We show, from the
differential equation of the generating function alone, that for every digit $d$ there are
$p$-adic analytic functions $P_d$, $Q_d$ on the disc $|n|<p^{(p-2)/(p-1)}$ with
\[
  S(pn+d)=P_d(n)\,S(n)+Q_d(n)\,S(n-1)\qquad\text{for all } n\ge0 .
\]
This holds for all fifteen sequences at every odd prime at which the four singular points of the
equation stay distinct modulo $p$; at $p=2$ it holds on each class of $n$ modulo $2$ for four of them, on a disc of
radius $2$ or $\sqrt2$ for three more (with a sign $(-1)^n$ for one), and for Cooper's three sequences on the disc
$|n|<2^{1/3}$, with a sign $(-1)^n$ for the sequence of level $7$.
For the twelve sequences whose recurrence is symmetric we prove in addition that the determinant
of the rule is $\kappa\,c_0^{(p-1)n}$, that the rule is unchanged under $n\mapsto-n$ up to an explicit
matrix (a reflection formula, with the quadratic relation $P_0(n)P_0(-n)+Q_0(n)Q_0(-n)/c_0=1$), and
that $\kappa=\pm1$; for the six of order three, $\kappa$ is the Legendre symbol $(-c_0/p)$. For
Cooper's three sequences of levels $7$, $10$, $18$ the coefficients $Q_d$ vanish at $n=1/3$ or
$n=1/4$, and the determinant is $c_0^{(p-1)n}$ times a quotient of values of Morita's $p$-adic gamma
function.

The argument is Dwork's Boyarsky principle in the frame of Loeser: a Frobenius structure on the
Picard--Fuchs module, twisted by $t^n$, gives an analytic family of maps on a module of rank two
whose two coordinates are $S(n)$ and $S(n-1)$. The needed Frobenius structures are produced from
explicit families of elliptic curves: for the six sequences of order two from Weierstrass models
with good reduction away from the cusps, for the others by descent of a symmetric square along a
cover of degree two or four. Two-state rules obtained independently, for instance from residue
formulas, give a second route to the Frobenius structures.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

% ======================================================================
\section{Introduction}\label{sec:intro}
% ======================================================================

\subsection{The rule}

The fifteen sporadic Ap\'ery-like sequences of Zagier, Almkvist--Zudilin and Cooper
\cite{Zagier,AlmkvistZudilin,Cooper} are integer sequences $S(n)$ defined by a three-term recurrence
(Table~\ref{tab:rows}). Each satisfies the Lucas congruence $S(pn+d)\equiv S(n)S(d)$ modulo $p$
\cite{Gessel,MalikStraub}. This paper proves an exact $p$-adic statement behind
it: for every digit $d$ the value $S(pn+d)$ is a combination of the two values $S(n)$ and $S(n-1)$ with
coefficients that are analytic functions of $n$. The rule comes from the differential equation of
the generating function. A different method, by constant-term and residue formulas, which reaches thirteen of the rows
(all but $\zeta$ and $\eta$) at odd primes, will appear in a companion paper \cite{Paper1}.

Put $\rho_p=(p-2)/(p-1)$. The disc $|n|<p^{\rho_p}$ contains $\Zp$ when $p$ is odd. Condition \cond{p} of
Definition~\ref{def:G} says that $p$ is odd and that the four singular points $0,\infty,t_1,t_2$ of the
differential equation lie in different residue discs modulo $p$, together with $p\equiv\pm1\pmod N$ for
Cooper's rows; the primes are listed in Table~\ref{tab:rows}.

\begin{maintheorem}\label{thm:A}
Let $S$ be one of the fifteen sequences of Table~\ref{tab:rows} and $p$ a prime with \cond{p}. For each digit
$-1\le d\le p-1$ there are functions $P_d,Q_d$ with coefficients in $\Qp$, analytic on $|n|<p^{\rho_p}$, such
that
\begin{equation}\label{eq:main-rule}
  S(pn+d)=P_d(n)\,S(n)+Q_d(n)\,S(n-1)\qquad\text{for all integers }n\ge0 .
\end{equation}
At $p=2$ the same holds for $B$, $D$, $\zeta$ and $\eta$ on each class of $n$ modulo $2$, for $C$ on $|n|<2$, for $\gamma$ and $\delta$
on $|n|<\sqrt2$, with a sign $(-1)^n$ for $\delta$, and for Cooper's rows on the disc $|n|<2^{1/3}$, with a sign $(-1)^n$ for $s_7$
(Theorem~\ref{thm:E}).
\end{maintheorem}

For the twelve symmetric rows this is Theorem~\ref{thm:R}, for Cooper's rows Theorem~\ref{thm:Rprime}; both
assume a Frobenius structure \frob{p}, which Theorem~\ref{thm:D} supplies. The cells that the residue method does not
reach are $\zeta$ and $\eta$ at every prime with \cond{p} (so $\zeta$ at $p\ge5$ and $\eta$ at every odd
$p\ne5$, including $3$), and the ten rows at $p=2$. For the twelve symmetric rows the coefficients
moreover lie in the lattice $\Lambda_p$ of Definition~\ref{def:lattice} (the size law, Theorem~\ref{thm:B}(7)). Whether the bound
is attained is discussed in Remark~\ref{rem:sharp}(1). This paper does not prove a size law for Cooper's rows
(Remark~\ref{rem:sharp}(2)).

\subsection{The structure of the rule}

For the symmetric rows write $V(n)=\bigl(\begin{smallmatrix}P_0&Q_0\\P_{-1}&Q_{-1}\end{smallmatrix}\bigr)$, so that
$(S(pn),S(pn-1))^T=V(n)(S(n),S(n-1))^T$, and let $c_0$ be the last coefficient of the recurrence
\eqref{eq:sym-rec}, $m\in\{2,3\}$ the exponent in \eqref{eq:sym-rec}, which is the order of the differential equation, and $c_0^{(p-1)n}=\exp(n\log c_0^{p-1})$.

\begin{maintheorem}\label{thm:B}
Let $S$ be one of the twelve symmetric rows and $p$ a prime with \cond{p}. The functions of
Theorem~\ref{thm:A} can be chosen with the following properties.
\begin{enumerate}
\item $\det V(n)=\kappa\,c_0^{(p-1)n}$ and $V(0)=\diag(1,\kappa)$ for a constant $\kappa$.
\item \textup{(Reflection formula.)} $Q_{-1}(n)=\kappa c_0^{(p-1)n}P_0(-n)$ and
$P_{-1}(n)=-\kappa c_0^{(p-1)n-1}Q_0(-n)$; hence $P_0(n)P_0(-n)+c_0^{-1}Q_0(n)Q_0(-n)=1$.
\item $\kappa=\pm1$. For the six rows with $m=3$, $\kappa=\leg{-c_0}p$. For $m=2$, $\kappa=1$ for $A$ and $D$,
$\kappa=\leg{-3}p$ for $B$, $C$ and $F$, and $\kappa=\leg{-1}p$ for $E$.
\item $\kappa\equiv S(p-1)\pmod p$.
\item If $S^\sharp$ is the solution of the recurrence on $n\ge1$ with $S^\sharp(0)=0$, $S^\sharp(1)=1$, there is $\lambda\in\Qp$ with
$\mu S^\sharp(pn+d)+\lambda S(pn+d)=P_d(n)S^\sharp(n)+Q_d(n)S^\sharp(n-1)$ for $n\ge1$, where $\mu=\kappa p^m$.
\item The functions $P_d,Q_d$ are unique.
\item \textup{(Size law.)} For every digit $-1\le d\le p-1$, $P_d$ and $Q_d$ lie in the lattice $\Lambda_p$ of
Definition~\ref{def:lattice}, and $Q_0$ and $P_{-1}$ are divisible by $n^m$.
\end{enumerate}
\end{maintheorem}

Parts (1) and (5) are Theorem~\ref{thm:R} and Corollary~\ref{cor:second}, (2) is
Theorem~\ref{thm:reflection}, which is deduced from (1) and (6), (3) and (4) are Proposition~\ref{prop:kappa}, (6) is
Corollary~\ref{cor:unique}, with Corollary~\ref{cor:unique-all} for $\varepsilon$ at $p=3$, and (7) is Theorem~\ref{thm:Rplus}, whose input is the integrality of Frobenius at
$t=0$ (Theorem~\ref{thm:R4}). The constant $\kappa$ is the ratio of the Frobenius constants at $t=0$ and
$t=\infty$.

\begin{maintheorem}[Theorem~\ref{thm:Rprime}]\label{thm:C}
Let $S$ be $s_7$, $s_{10}$ or $s_{18}$, with $\nu=\frac13,\frac14,\frac14$, and $p$ a prime with \cond{p}. Then the
functions of Theorem~\ref{thm:A} can be chosen with $Q_d(\nu)=0$ for every digit, $V(0)=\diag(1,\epsilon p)$ and
\[
  \det V(n)=\epsilon p\,c_0^{(p-1)n}\,\frac{(n-\nu)\,G(0)}{(pn-\nu)\,G(n)},\qquad
  G(n)=\frac{\Gamma_p(pn)^2}{\Gamma_p(pn+\nu)\,\Gamma_p(pn+1-\nu)},
\]
where $\epsilon=\leg{-c_0}p\chi_N(p)$, $\chi_N(p)=\pm1$ for $p\equiv\pm1\pmod N$; so $\epsilon=1$ for $s_7,s_{10}$ and
$\epsilon=\leg{-3}p$ for $s_{18}$. The second solution has $\mu=\epsilon p^2$. The functions $P_d,Q_d$ are unique, even as
germs at any point of $\Zp$ \textup{(}Corollary~\ref{cor:unique-all}\textup{)}.
\end{maintheorem}

For Cooper's rows and for $\varepsilon$ at $3$ the argument by residues modulo $p$ (Lemma~\ref{lem:U}) does not apply
(there $p\mid S(p-1)$, resp.\ $\varepsilon(n)\equiv1\pmod3$). Uniqueness there comes from the fact that the generating
function satisfies no differential equation of order less than three with coefficients meromorphic on a neighbourhood of
the closed unit disc minus the residue discs of $t_1,t_2$ (Proposition~\ref{prop:nosmaller}), an analogue of the theorem
that $E_2$ is not overconvergent.

\emph{Towers.} Blanco G\'omez conjectured \cite[Conjecture~4]{BG8} that along each tower $kp^r$ every one of the fifteen
sequences is a sum of two $p$-adic analytic functions of $p^r$, the second twisted by a character. At the primes with
\cond{p} this follows from the rules: $S(kp^r)=\Phi_k(p^r)+\kappa^r\Psi_k(p^r)$ for the symmetric rows, with coefficients of
$z^a$ of valuation at least $\wt(a)$ (Corollary~\ref{cor:towers}), and $S(kp^r)=\Phi_k(p^r)+\epsilon^r\Psi_k(p^r)$ for Cooper's
rows (Proposition~\ref{prop:towers-cooper}). The integrality also gives Conjecture~8.2 of \cite{BGint} for
$\gamma,\alpha,\delta,\varepsilon$. On the way, with a published congruence of Straub as input, we show $P_0\equiv1\pmod{n^3}$, and
that for the six rows with $m=3$ the congruences $S(p^rn)\equiv S(p^{r-1}n)\pmod{p^{3r}}$ follow from those modulo $p^{2r}$
(Lemma~\ref{lem:P0}, Corollary~\ref{cor:super}).

\subsection{Frobenius structures}

\begin{maintheorem}[Theorem~\ref{thm:frob}, Lemma~\ref{lem:A-S1}]\label{thm:D}
Hypothesis \frob{p} holds for the six Zagier rows at every prime, for the other nine rows at every
prime with \cond{p}, and for $\gamma$ and $\delta$ at $p=2$.
\end{maintheorem}

For the Zagier rows the structure comes from Weierstrass families over $\Z[t,1/t,1/\Delta]$ with good
reduction away from the cusps, through the theorem of Berthelot and Tsuzuki in the liftable case
(Quoted result~\ref{q:tsuzuki}). For the six partners and for Cooper's rows it comes from a symmetric
square on a cover of degree two or four, and an averaging argument descends it
(Proposition~\ref{prop:descent}); at $p=2$, for $\gamma$ and $\delta$, the cover is split and no descent is needed
(Lemma~\ref{lem:A-S1}). There is a second route for the twelve symmetric rows that avoids
Quoted result~\ref{q:tsuzuki}: a two-state rule obtained independently, for instance by the residue method, gives the
Frobenius structure back (Lemma~\ref{lem:F1}), and it passes from a Zagier row to its partner (Proposition~\ref{prop:transfer}).

\subsection{The prime two}

\begin{maintheorem}\label{thm:E}
Let $p=2$.
\begin{enumerate}
\item For $B$ and $D$ there are functions $P_0,Q_0,P_{-1},Q_{-1}$, each a power series in $n-n_0$ convergent on
$|n-n_0|<1$ on the class of $n_0\in\{0,1\}$, such that the rule holds for all $n\ge0$, $\det V(n)=\kappa(-c_0)^n$
\textup{(}read class by class\textup{)}, $V(0)=\diag(1,\kappa)$ with $\kappa=-1$ for $B$ and $\kappa=1$ for $D$, and the reflection formula and the
quadratic relation of Theorem~\ref{thm:B} hold with $(-c_0)^n$ in place of $c_0^{(p-1)n}$.
\item For $\zeta$ and $\eta$ the same holds except the reflection formula, and $\kappa=-1$.
\item For $C$, $\gamma$, $\delta$ there are $P_0,Q_0,P_{-1},Q_{-1}$, power series convergent on $|n|<2$ for $C$ and on $|n|<\sqrt2$ for $\gamma$, and
$(-1)^n$ times power series convergent on $|n|<\sqrt2$ for $\delta$, such that the rule holds for all $n\ge0$, $\det V(n)=-9^n$, $1$, $81^n$ respectively,
and $V(0)=\diag(1,\kappa)$ with $\kappa=-1$ for $C$ and $\kappa=1$ for $\gamma$, $\delta$. For $\delta$ no pair of functions meromorphic on a disc that
contains integers of both parities satisfies the rule.
\item For $s_7$, $s_{10}$, $s_{18}$ there are power series $p_d,q_d$ over $\Q_2$, convergent on $|n|<2^{1/3}$, with
$S(2n+d)=\chi(n)\bigl(p_d(n)S(n)+q_d(n)S(n-1)\bigr)$ for $d\in\{0,-1\}$ and all $n\ge0$, where $\chi(n)=(-1)^n$ for $s_7$
and $\chi=1$ for $s_{10},s_{18}$; the values at $0$ are $1,0,0,\kappa$ with $\kappa=2,2,-2$, and the determinant is an explicit
product. These four series are unique, even as germs at any point of $\Z_2$; for $s_7$ no pair of functions analytic on
the closed unit disc satisfies the rule, so the sign cannot be removed.
\end{enumerate}
In \textup{(1)}--\textup{(3)} the functions are unique, even as germs at any point of $\Z_2$; for $\zeta$, $\eta$, $\gamma$ and $\delta$ this uses
constant-term formulas quoted from Gorodetsky.
\end{maintheorem}

Parts (1), (2) are Theorems~\ref{thm:R2}, \ref{thm:zeta-eta-2} and~\ref{thm:uniq2-sym} and Proposition~\ref{prop:kappa-sym}. Part (3) is
Theorems~\ref{thm:cgd2} and~\ref{thm:uniq2-sym}; there both singular points lie in one residue disc, on whose collar the module is a sum of
Kummer modules of exponents $\frac13,\frac23$ and a trivial part, and the disc is cut out whole (Appendix~\ref{app:cgd2}). Part (4) is
Theorem~\ref{thm:cooper2}, where the bad residue disc is treated on a modular cover on which the module is trivial,
by a map that is not a Frobenius structure, glued to Frobenius by an explicit homotopy. Uniqueness in (1)--(3), the signs of
$\kappa$ for $B$, $D$, $C$, and through uniqueness the reflection formula in (1), come from a finite computation of $S(2^kj)$ and $S(2^kj-1)$ modulo $8$, $16$, $32$ or $64$ for every $k$. For $\zeta$ and $\eta$ the
reflection formula at $2$ holds numerically, and Remark~\ref{rem:reflection-2} proves it from uniqueness at $2$; it is not included in (2).

\subsection{What is proved, what is quoted, what is computed}

\emph{Proved here}, given the quoted results: Theorems~\ref{thm:A}--\ref{thm:E} as stated.

\emph{Quoted} (Section~\ref{ssec:quoted}): the existence of Frobenius structures on the de Rham cohomology
of a proper smooth family in the liftable case (Tsuzuki \cite{Tsuzuki}); the transfer theorem at a
regular singular point (Christol--Mebkhout, in Kedlaya's form \cite{Kedlaya15}); Clark's theorem and the
$p$-adic Fuchs theorem, solvability at the rim of a module with Frobenius structure, and convexity of the
generic radius; the Lucas congruence of Malik and Straub, used for
Theorem~\ref{thm:B}(4), for the uniqueness (6), and through uniqueness for the reflection formula (2) and for $\kappa=\pm1$ (which for $m=3$ also has a proof without it), on which the
rest of (3) and the size law (7) rest, and in \S\ref{ssec:constants}; Straub's congruence $S(p^rn)\equiv S(p^{r-1}n)\pmod{p^{2r}}$
(Quoted result~\ref{q:straub}), used only in \S\ref{ssec:constants} and for the clause on $\Phi_k$ in
Corollary~\ref{cor:towers}; the comparison of crystalline with de Rham cohomology for a smooth lift, with the description of
the crystalline Frobenius by a local lift of Frobenius (Berthelot and Ogus; Quoted result~\ref{q:cris-lift}), and the expansions of a
Weierstrass curve at infinity \cite[\S IV.1]{Silverman}, used only for Proposition~\ref{q:crys} (proved in Appendix~\ref{app:crys}) and so
for Theorem~\ref{thm:B}(7); Gorodetsky's constant-term formulas for $\zeta$ and $\eta$ (Quoted result~\ref{q:gorodetsky}), and two formulas for $\gamma$ and $\delta$
quoted in his paper, used only for uniqueness at $2$; rigid GAGA over a field and Tate acyclicity; and Kiehl's theorem on
quasi-Stein spaces and the open mapping theorem, used only in Appendix~\ref{app:cgd2}. GAGA for sums of line bundles over a Tate
algebra and the commutation of weak completion with finite flat extensions are proved in
\S\ref{ssec:quoted}. We use these results as their authors state them and have not checked their proofs. Kedlaya's lemmas on uniqueness and on the frame at a regular singular
point \cite{Kedlaya19} are not used: we prove the cases we need (Lemmas~\ref{lem:frame}
and~\ref{lem:unique}), from the transfer theorem.

\emph{Computed, not proved}: a size law and the exact radius $2^{1/3}$ for Cooper's rows at $2$; and all
the tests of Section~\ref{sec:numerics}. The reflection formula for $\zeta$, $\eta$ at $2$ is proved in Remark~\ref{rem:reflection-2} from
uniqueness at $2$, hence from the quoted constant-term formulas and the certificate; it is not included in Theorem~\ref{thm:E}.

\subsection{Relation to the literature}\label{ssec:literature}

The following account rests on a limited search of the literature. The mechanism is Dwork's Boyarsky principle
\cite{Boyarsky,Dwork83}: Frobenius acts on the Mellin transform of a module with Frobenius structure, and
its matrix depends analytically on the exponent. Loeser \cite{Loeser96} gave the frame we use (the
Mellin transform as a difference module, with a Frobenius between the module and its pullback). His
general theorem is conditional, inverts the integer exponents, and gives no radius and no determinant in
rank greater than one; the passage from a Frobenius structure of the differential module to the Mellin
transform, the integer exponents and the determinant are what Sections~\ref{sec:symmetric}
and~\ref{sec:cooper} add for these equations. Baldassarri and Cailotto \cite{BaldassarriCailotto} describe
the principle as meromorphy of the Frobenius matrix in the parameters; Kedlaya \cite{Kedlaya19} notes
$p$-adic continuity in the parameters for hypergeometric equations. Over $\C$, the determinant of
Theorem~\ref{thm:C} has an analogue in the $\Gamma$-product determinants of Loeser and Sabbah
\cite{LoeserSabbah}, and the reflection formula is close in spirit to the twisted period relations of
Cho and Matsumoto \cite[Theorem~2]{ChoMatsumoto} and to the symmetry $n\mapsto-n-1$ of the interpolated
Ap\'ery numbers of Golyshev and Zagier \cite{GolyshevZagier}; its rank-one analogue is Morita's
$\Gamma_p(x)\Gamma_p(1-x)=\pm1$ \cite{Robert}.

The nearest results on the rule itself are those of Blanco G\'omez \cite{BG7,BG8,BGint,BG9}. For a single
binomial sum he builds, at every $p\ge5$, a Frobenius matrix $\Theta(y)$ in the summation variable, analytic
in $y$, with $V(py)=\Theta(y)V(y)$ on the vector $V$ of the first three moments of the summand
\cite{BG7}, \cite[Theorem~4.2]{BG8}. This covers the digit $0$ for $A$ (Franel), $\gamma$, $\alpha$ \cite{BG7}, and $\delta$,
$\varepsilon$ and $C$ \cite[Theorem~2]{BG8}, in a three-state form; in \cite{BG9} he extends the method to $E$. He also proves the
commutation of $\Theta$ with the recurrence and its determinant \cite[Theorem~5.6, Corollary~5.7]{BG8}, by the
argument of our Lemma~\ref{lem:det}, and derives analytic interpolations $u(mp^r)=\Phi_m(p^r)+\chi^r\Psi_m(p^r)$, with
integral coefficients for seven rows \cite[Theorem~A]{BGint}. He shows that his method, in the form of \cite{BG8}, fails for every
known form of $B$, $D$, $E$, $F$, $\zeta$, $\eta$, $s_7$, $s_{10}$ and $s_{18}$ \cite[Theorem~3]{BG8}; the extension in \cite{BG9}
removes the obstruction for $E$. His Conjecture~4 \cite{BG8} and Conjecture~8.2 \cite{BGint}, stated there as open,
follow from our rules at the primes with \cond{p} (Remark~\ref{rem:BG}); for $E$ at $p\ge5$ the former is also proved in \cite{BG9}.
For $\zeta$ and $\eta$ the character is $\kappa$, not the one his numerics suggested. For $\gamma$ his matrix $\Theta(0)$ has the entry
$p^3I_2$, with $I_2=2\zeta_p(3)$ a $p$-adic zeta value \cite[Theorem~4.4, Remark~2.4]{BG7}; translated into our normalisation
(with \cite[Proposition~6.4, Corollary~6.9]{BG7} and the uniqueness of Corollary~\ref{cor:unique}), this determines the constant
$\lambda$ of Theorem~\ref{thm:B}(5) for $\gamma$ at $p\ge5$ as a rational multiple of $p^3\zeta_p(3)$. For the Ap\'ery numbers he also
proves the next $p$-adic digit of $S(mp^r)-S(mp^{r-1})$, conjectured by Z.-H. Sun \cite{BG10}, and for four Calabi--Yau operators
of order four he computes the Frobenius constants as rational multiples of $\zeta_p(3)$ \cite{BGN7}. What we did not find in print: the two-state form
of the rule, the rule for $B$, $D$, $F$, $\zeta$, $\eta$ and the Cooper rows, the reflection formula, the
$\Gamma_p$ determinant of Theorem~\ref{thm:C}, Theorem~\ref{thm:E}, and the size law for $\zeta$ and $\eta$ with the divisibility of
$Q_0$ and $P_{-1}$ by $n^m$ (Theorem~\ref{thm:B}(7)).

Frobenius structures for these equations are known in substance: the general existence theorem is due to
Berthelot \cite{Berthelot}, Tsuzuki \cite{Tsuzuki} (liftable case, which suffices here) and Ertl--Vezzani
\cite{ErtlVezzani} (general case). Elliptic families for the order-two rows go back to Stienstra and Beukers
\cite{StienstraBeukers}. Beukers \cite{Beukers26} uses the Frobenius lift $t(q^p)$ on the disc of the cusp,
and Beukers--Vlasenko \cite{BV1,BV2,BV4} construct Frobenius matrices on the ordinary locus; what is new in
Section~\ref{sec:elliptic} is only the explicit form and the range of primes. The identity behind the
transfer from a Zagier row to its partner is due to Almkvist, van Straten and Zudilin \cite{AvSZ}.

The closest work on the congruences is the preprint of Pineda Montoya \cite{PinedaMontoya}. It reduces every
digit exactly to the values at $pn$ and $pn-1$, proves congruences modulo $p^{2r}$ for all fifteen rows and
$p^{3r}$ for ten of them at level $r$, and congruences modulo $2^{2r}$ at $p=2$ for all fifteen rows; the sign twist
there is not our $\kappa$. It does not state a two-state rule, but its Lemma~14.1b, Theorem~1.5 and Lemma~14.2, with
the Lucas congruences, give one modulo $p^3$ at the first level; the deduction will be given in \cite{Paper1}. Classical
supercongruences of two-term type, at every power of $p$, are in \cite{OsburnSahuStraub,AlinquantOsburn};
our rule at the digit $0$ does not imply them on its own. With the size law and the congruences modulo
$p^{2r}$ of Straub as input, it gives those modulo $p^{3r}$ for the six rows with $m=3$ (Lemma~\ref{lem:P0},
Corollary~\ref{cor:super}); this is not a new proof of them. The values of $S(p-1)$ modulo $p$ are known for
several rows: for $\gamma$ \cite[Lemma~6.2]{MalikStraub}, and for $B,C,E,F$ at $p\ge5$ \cite[Lemma~8.2]{PinedaMontoya}
(for $B$ and $F$ also \cite[Corollary~3.1]{SunZH}, as cited in \cite{PinedaMontoya}). By Theorem~\ref{thm:B}(4) these
congruences determine $\kappa$. For $C$, Blanco G\'omez proves that the eigenvalue $\leg{-3}p p^2$ of his $\Theta(0)$ is
exact \cite[Theorem~9.5]{BG8}; for $\alpha,\delta,\varepsilon$ his sign sits on an eigen-section that the sequence does not
see, which matches $\kappa=1$. What is new here about $\kappa$: that it is exactly $\pm1$ and is the ratio of the
Frobenius constants at $0$ and $\infty$, its value for $B$, $D$, $F$, $\zeta$, $\eta$ and the Cooper rows, the uniform
value $\leg{-c_0}p$ for the six rows with $m=3$, and the values at $p=2$.

\subsection{Organization and a note on authorship}

Section~\ref{sec:setting} sets up the rows, the operator, the Frobenius hypothesis and the quoted results.
Section~\ref{sec:symmetric} proves the rule for the symmetric rows, Section~\ref{sec:reflection} the
reflection formula and the value of $\kappa$, Section~\ref{sec:cooper} Cooper's rows, Section~\ref{sec:elliptic}
the Frobenius structures, Section~\ref{sec:sharp} the size law, Section~\ref{sec:prime2} the prime $2$, Section~\ref{sec:converse} uniqueness and
the second route, and Section~\ref{sec:numerics} the computations. Appendix~\ref{app:cgd2} proves the rule at $2$ for $C$, $\gamma$, $\delta$.

As stated on the first page, the statements, proofs and computations of this paper were produced with Claude, an AI system
made by Anthropic, and the proofs were checked only by Claude; no human expert has verified them. The results quoted from the
literature (Section~\ref{ssec:quoted}) are used as their authors state them. Computations are marked as such where they occur and
are collected in Section~\ref{sec:numerics}; they are evidence, not proofs.

% ======================================================================
\section{The setting, and the results we quote}\label{sec:setting}
% ======================================================================

\subsection{The fifteen rows}\label{ssec:rows}

Every sequence in this paper is defined by $S(-1)=0$, $S(0)=1$ and a recurrence of one of the two
forms
\begin{align}
  (n+1)^mS(n+1)&=\beta(n)\,S(n)+c_0\,n^m\,S(n-1), &&m\in\{2,3\},
  \label{eq:sym-rec}\\
  (n+1)^3S(n+1)&=\beta(n)\,S(n)+c_0\,n\,(n^2-\nu^2)\,S(n-1), &&0<\nu<\tfrac12,
  \label{eq:cooper-rec}
\end{align}
where $\beta\in\Z[n]$ has degree $m$ (degree $3$ in \eqref{eq:cooper-rec}), $\beta(-1-n)=(-1)^m\beta(n)$ (with $m=3$ in
\eqref{eq:cooper-rec}), and $c_0\in\Z\smallsetminus\{0\}$.
We call \eqref{eq:sym-rec} the \emph{symmetric} case and \eqref{eq:cooper-rec} the \emph{Cooper}
case. Write $\ell$ for the leading coefficient of $\beta$, $N$ for the denominator of $\nu$, and
\[
  \Delta(t)=1-\ell t-c_0t^2=(1-t/t_1)(1-t/t_2).
\]
Table~\ref{tab:rows} lists the rows. The six symmetric rows with $m=2$ are Zagier's sporadic
sequences \cite{Zagier}; they satisfy
$(n+1)^2S(n+1)=(an(n+1)+b)S(n)-cn^2S(n-1)$, so $\beta(n)=an(n+1)+b$ and $c_0=-c$. Each of them has
a \emph{partner} of order three,
\begin{equation}\label{eq:partner}
  (n+1)^3v(n+1)=(2n+1)\bigl(an(n+1)+a-2b\bigr)v(n)-(a^2-4c)\,n^3\,v(n-1),
\end{equation}
which is again symmetric, with $\ell=2a$ and $c_0=4c-a^2$. The six partners are the sporadic
sequences of Almkvist and Zudilin \cite{AlmkvistZudilin}; the pairing is the identity of Almkvist,
van Straten and Zudilin recalled in Proposition~\ref{prop:clausen}. The last three rows are
Cooper's sequences $s_7,s_{10},s_{18}$ \cite{Cooper,CooperSurvey}.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\small\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}lllllll@{}}
\toprule
Row & $m$ & $\beta(n)$ & $c_0$ & $\Delta(t)$ & partner & primes\\
\midrule
$A$ (Franel) & 2 & $7n^2+7n+2$ & $8$ & $(1+t)(1-8t)$ & $\delta$ & $p\ge5$\\
$B$ & 2 & $9n^2+9n+3$ & $-27$ & $1-9t+27t^2$ & $\zeta$ & $p=2$, $p\ge5$\\
$C$ & 2 & $10n^2+10n+3$ & $-9$ & $(1-t)(1-9t)$ & $\alpha$ & $p=2$, $p\ge5$\\
$D$ ($\zeta(2)$) & 2 & $11n^2+11n+3$ & $1$ & $1-11t-t^2$ & $\eta$ & $p\ne5$\\
$E$ & 2 & $12n^2+12n+4$ & $-32$ & $(1-4t)(1-8t)$ & $\varepsilon$ & $p\ge3$\\
$F$ & 2 & $17n^2+17n+6$ & $-72$ & $(1-8t)(1-9t)$ & $\gamma$ & $p\ge5$\\
$\delta$ & 3 & $(2n+1)(7n^2+7n+3)$ & $-81$ & $1-14t+81t^2$ & & $p=2$, $p\ge5$\\
$\zeta$ & 3 & $(2n+1)(9n^2+9n+3)$ & $27$ & $1-18t-27t^2$ & & $p=2$, $p\ge5$\\
$\alpha$ (Domb) & 3 & $(2n+1)(10n^2+10n+4)$ & $-64$ & $(1-4t)(1-16t)$ & & $p\ge5$\\
$\eta$ & 3 & $(2n+1)(11n^2+11n+5)$ & $-125$ & $1-22t+125t^2$ & & $p\ne5$\\
$\varepsilon$ & 3 & $(2n+1)(12n^2+12n+4)$ & $-16$ & $1-24t+16t^2$ & & $p\ge3$\\
$\gamma$ ($\zeta(3)$) & 3 & $(2n+1)(17n^2+17n+5)$ & $-1$ & $1-34t+t^2$ & & $p=2$, $p\ge5$\\
\midrule
$s_7$ & $3$, $\nu=\frac13$ & $(2n+1)(13n^2+13n+4)$ & $27$ & $(1+t)(1-27t)$ & & $p=2$, $p\ge5$, $p\ne7$\\
$s_{10}$ & $3$, $\nu=\frac14$ & $(2n+1)(6n^2+6n+2)$ & $64$ & $(1+4t)(1-16t)$ & & $p=2,3$, $p\ge7$\\
$s_{18}$ & $3$, $\nu=\frac14$ & $(2n+1)(14n^2+14n+6)$ & $-192$ & $(1-12t)(1-16t)$ & & $p=2$, $p\ge5$\\
\bottomrule
\end{tabular}
\caption{The fifteen rows: recurrence \eqref{eq:sym-rec} for the first twelve and
\eqref{eq:cooper-rec} for the last three. The Zagier rows are $(a,b,c)=(7,2,-8)$, $(9,3,27)$,
$(10,3,9)$, $(11,3,-1)$, $(12,4,32)$, $(17,6,72)$ for $A,\dots,F$. Ap\'ery's sequences for $\zeta(2)$ and $\zeta(3)$ are $D$
and $\gamma$. The last column is the set of primes
at which Theorem~\ref{thm:A} gives the rule; at $p=2$ the rule holds on each parity class for $B$, $D$, $\zeta$, $\eta$, and on a disc
of radius larger than $1$, with a sign $(-1)^n$ for $\delta$ and $s_7$, for the other six rows listed (Theorem~\ref{thm:E}).}\label{tab:rows}
\end{table}

All fifteen sequences are integral: Malik and Straub list a binomial sum for each of them
\cite[Tables~1 and~2, and (7)]{MalikStraub}, for instance $A(n)=\sum_k\binom nk^3$, $D(n)=\sum_k\binom nk^2\binom{n+k}k$,
$s_{10}(n)=\sum_k\binom nk^4$; the sums for $A,\dots,E$ are also in \cite[\S4]{Zagier}, and $F$ there as a double sum. Their
normalisation is ours: their recurrences are $(n+1)^2u(n+1)=(an^2+an+b)u(n)-cn^2u(n-1)$ and
$(n+1)^3u(n+1)=(2n+1)(an^2+an+b)u(n)-n(cn^2+d)u(n-1)$ with $u(0)=1$, so $c_0=-c$ and $c_0\nu^2=d$, and their parameters for the
fifteen rows give the $\beta$ and $c_0$ of Table~\ref{tab:rows}. For the six partners integrality also follows from the
series identity of Proposition~\ref{prop:clausen}: $t=-x/\Delta_u(x)$ has integer coefficients and linear term $-x$, so
$\Z[[x]]=\Z[[t]]$, and the right-hand side of that identity lies in $\Z[[x]]$. The primes of the last column are those of the following
condition, with $p=2$ added for ten rows.

\begin{definition}\label{def:G}
Let $p$ be a prime. A symmetric row satisfies \cond{p} if $p$ is odd and $p\nmid c_0(\ell^2+4c_0)$.
A Cooper row satisfies \cond{p} if moreover $p\equiv\pm1\pmod N$.
\end{definition}

The number $\ell^2+4c_0$ is the discriminant of $t^2\Delta(1/t)=t^2-\ell t-c_0$, whose roots are the $1/t_i$; they are
integral, so $t_i$ never lies in the residue disc of $0$. Hence, for every prime $p$, the condition $p\nmid c_0(\ell^2+4c_0)$
says exactly that the four points $0,\infty,t_1,t_2$ lie in four different residue discs of $\PP^1$ over $\overline{\Q}_p$:
$p\mid c_0$ puts some $t_i$ in the disc of $\infty$, and $p\mid\ell^2+4c_0$ puts $t_1,t_2$ in one disc. The condition
\cond{p} asks in addition that $p$ be odd; at $p=2$ the four discs are distinct for $B$ and $D$, which is used in
Lemma~\ref{lem:unique}. For
the Cooper rows the congruence $p\equiv\pm1\pmod N$ adds nothing: $N=3$ for $s_7$, where $3\mid c_0$,
and $N=4$ for $s_{10}$ and $s_{18}$. For a Zagier row $c_0(\ell^2+4c_0)=-c(a^2-4c)$, and for its
partner $c_0(\ell^2+4c_0)=16c(4c-a^2)$; so a Zagier row and its partner satisfy \cond{p} at the same
primes.

\subsection{The differential operator}\label{ssec:operator}

Put $\theta=t\,d/dt$. For a symmetric row let
\begin{equation}\label{eq:L}
  L=\theta^m-t\,\beta(\theta)-c_0\,t^2(\theta+1)^m ,
\end{equation}
and for a Cooper row replace the last term by $c_0t^2(\theta+1)\bigl((\theta+1)^2-\nu^2\bigr)$.
Comparing coefficients of $t^n$ shows that $L$ kills $y_0(t)=\sum_{n\ge0}S(n)t^n$: the coefficient of
$t^{n}$ in $Ly_0$ is $n^mS(n)-\beta(n-1)S(n-1)-c_0(n-1)^mS(n-2)$, which is the recurrence at $n-1$.

\begin{lemma}\label{lem:operator}
\begin{enumerate}
\item In the symmetric case $L=\Delta\,\theta^m+\frac m2\,\theta(\Delta)\,\theta^{m-1}+(\text{terms of order}\le m-2)$,
and the same holds in the Cooper case.
\item The adjoint of $L$ for the measure $dt/t$ \textup{(}$\theta^*=-\theta$, $t^*=t$\textup{)} is $L^*=(-1)^mL$.
\item At $t=0$ the solutions have the exponents $0,\dots,0$ with one Jordan block: $y_0$ is, up to a
constant, the only solution holomorphic at $0$. At $s=1/t=0$ the solutions have exponents $1,\dots,1$
in the symmetric case and $1-\nu,1,1+\nu$ in the Cooper case.
\item At $t=t_i$ the exponents are $0,0$ with a logarithm if $m=2$, and $0,\tfrac12,1$ without a
logarithm if $m=3$ \textup{(}symmetric and Cooper case alike\textup{)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\beta(n)=\ell n^m+\beta_{m-1}n^{m-1}+\cdots$. Comparing the coefficients of $n^{m-1}$ in
$\beta(-1-n)=(-1)^m\beta(n)$ gives $\ell m-\beta_{m-1}=\beta_{m-1}$, so $\beta_{m-1}=\ell m/2$. With the
functions of $\theta$ written to the right of the powers of $t$, the coefficient of $\theta^m$ in $L$ is
$1-\ell t-c_0t^2=\Delta$ and that of $\theta^{m-1}$ is $-\tfrac{\ell m}2t-mc_0t^2=\tfrac m2\theta(\Delta)$.
The last term of the Cooper operator has the same two top coefficients.

(2) $(t^j\,g(\theta))^*=g(-\theta)\,t^j=t^j\,g(-\theta-j)$. So $L^*=(-\theta)^m-t\,\beta(-\theta-1)-c_0t^2(-\theta-1)^m$,
which is $(-1)^mL$ by the symmetry of $\beta$; the Cooper term is odd in $\theta+1$ as well.

(3) At $t=0$ the indicial polynomial is $\rho^m$, and the coefficients of $y_0$ are determined by $S(0)$,
because $(n+1)^m\neq0$ for $n\ge0$. For the Jordan block, write a formal fundamental solution as $G(t)\,t^N$
with $G$ invertible over $K[[t]]$ and $N$ the residue on the canonical lattice, nilpotent since all exponents
are $0$ and no two differ by a non-zero integer. The solutions without logarithm are $G\cdot\ker N$, and they
are the power-series solutions; there is only one up to a constant, so $\dim\ker N=1$ and $N$ is a single
Jordan block. At infinity put $f=te$ in the notation of \S\ref{ssec:module}
below. Since $\theta(t^{-1}g)=t^{-1}(\theta-1)g$, the relation $Le=0$ becomes
\begin{equation}\label{eq:at-infinity}
  c_0\,\theta^mf=s^2(\theta-1)^mf-s\,\beta(\theta-1)f,\qquad s=1/t,
\end{equation}
with $\theta^m$ replaced by $\theta(\theta^2-\nu^2)$ in the Cooper case. As $s\,d/ds=-\theta$, the
indicial polynomial of $f$ at $s=0$ is $\rho^m$, resp.\ $\rho(\rho^2-\nu^2)$, and solutions of $L$ are
$s$ times solutions for $f$.

(4) Let $u=t-t_i$ and $\delta=u\,d/du$. Write $L=\sum_kb_k(u)(d/du)^k$. Since $\theta^k=t^k(d/dt)^k+\binom k2t^{k-1}(d/dt)^{k-1}+\cdots$,
part (1) gives $b_m=t^m\Delta$, which vanishes to first order at $u=0$, and
$b_{m-1}(0)=\tfrac m2\,t_i\Delta'(t_i)\,t_i^{m-1}$. Hence $\tilde L=u^{m-1}L$ is a polynomial in $u$
and $\delta$, say $\tilde L=\sum_{k\ge0}u^kR_k(\delta)$, with
\[
\begin{split}
  R_0(\rho)&=t_i^m\Delta'(t_i)\Bigl[\rho(\rho-1)\cdots(\rho-m+1)+\tfrac m2\rho(\rho-1)\cdots(\rho-m+2)\Bigr]\\
  &=t_i^m\Delta'(t_i)\,\rho(\rho-1)\cdots(\rho-m+2)\bigl(\rho-\tfrac m2+1\bigr).
  \end{split}
\]
For $m=2$ this is a constant times $\rho^2$: the exponents are $0,0$, and a double root of the indicial
polynomial forces a logarithm. For $m=3$ it is a constant times $\rho(\rho-1)(\rho-\frac12)$. A power
series $\sum_kc_ku^k$ solves $\tilde Ly=0$ if and only if $\sum_{j\le k}R_{k-j}(j)c_j=0$ for all $k$.
For $k=0$ and $k=1$ these read $R_0(0)c_0=0$ and $R_0(1)c_1+R_1(0)c_0=0$. Here $R_0(0)=R_0(1)=0$, and
$R_1(0)=0$ because $\sum_ku^kR_k(0)=\tilde L(1)=u^{2}\,L(1)$ vanishes to order two. So $c_0$ and $c_1$
are free, and the $c_k$ with $k\ge2$ are determined, since $R_0(k)\neq0$. Two independent power series
solutions with exponents $0$ and $1$ exclude a logarithm. The same computation applies to the Cooper
operator, which has the same two top coefficients.

The lemma is formal: its proof uses only formal solutions, so it holds over any field of characteristic $0$
containing $t_1,t_2$, in particular over finite extensions of $\Qp$. Convergence of the solutions is a separate
matter, settled by Lemma~\ref{lem:frame}.
\end{proof}

\subsection{The module and the Frobenius hypothesis}\label{ssec:module}

Let $K$ be a field of characteristic $0$ and $R_K=K[t,1/t,1/\Delta]$. The module of the row is
$P=\cD/\cD L$, where $\cD=R_K\langle\theta\rangle$; we write $e$ for the class of $1$. It is free over
$R_K$ on $e,\theta e,\dots,\theta^{m-1}e$, and $\theta$ acts on it as a connection. Horizontal maps
$P\to\cO$ correspond to solutions of $L$: a solution $y$ gives the map $u(\theta)e\mapsto u(\theta)y$.

Now let $p$ be a prime, $K=\Qp$, and $A=\Zp[t,1/t,1/\Delta(t)]$. Its weak completion $A^\dagger$ is the
ring of series in $t$, $1/t$ and $1/\Delta$ with coefficients in $\Zp$ whose valuations grow at least
linearly in the degree, and $A^\dagger_\Q=A^\dagger\otimes\Q$ is the ring of functions that are analytic
on some region $\lambda\le|t|\le1/\lambda$, $|\Delta(t)|\ge\lambda$ with $\lambda<1$ \cite{MW}. Under
\cond{p}, or more generally when $0,\infty,t_1,t_2$ lie in distinct residue discs, this is the dagger
algebra of the complement $U_p$ of the four open residue discs of $0,\infty,t_1,t_2$. Since
$\Delta(t^p)\equiv\Delta(t)^p\pmod p$, the substitution $\sigma_0(t)=t^p$ defines an endomorphism of
$A^\dagger$.

\begin{hypothesis}\label{hyp:F}
A row satisfies \frob{p} if there is an isomorphism of $A^\dagger_\Q$-modules
$\varphi\colon\sigma_0^*(P\otimes A^\dagger_\Q)\to P\otimes A^\dagger_\Q$ with
$\theta\circ\varphi=p\,\varphi\circ\sigma_0^*(\theta)$.
\end{hypothesis}

In words: $P$ has a Frobenius structure on $U_p$ for the lift $t\mapsto t^p$. The factor $p$ comes from
$\theta(t^p)=p\,t^p$. Theorem~\ref{thm:D} proves \frob{p} for all fifteen rows at the primes of
Table~\ref{tab:rows}, and for the six Zagier rows at every prime. Until Section~\ref{sec:elliptic},
\frob{p} is a hypothesis.

\emph{Change of lift.} If $\sigma'$ is a second lift of Frobenius on a region where $\sigma$ is defined, the
\emph{Taylor isomorphism} $\tau\colon\sigma'^*P\to\sigma^*P$ is
\[
  \tau(\sigma'^*m)=\sum_{k\ge0}\frac{(\sigma'^*t-\sigma^*t)^k}{k!}\,\sigma^*\bigl(\nabla_{d/dt}^{\,k}m\bigr),
\]
and $\varphi\circ\tau$ is a Frobenius structure for $\sigma'$ (Quoted result~\ref{q:robba}(4)). The series converges
wherever $|\sigma'^*t-\sigma^*t|$ is smaller than the radius of convergence of the horizontal sections at
$\sigma^*t$. In our uses $|\sigma'^*t-\sigma^*t|\le|p|$, and the horizontal sections converge on the whole
residue disc of a point that is not singular (Corollary~\ref{cor:dwork}), and on the punctured residue disc of a
singular point in the frames of Lemma~\ref{lem:frame}. ``Transporting $\varphi$ to $\sigma'$'' means passing to $\varphi\circ\tau$.

\subsection{Quoted results}\label{ssec:quoted}

We use the following results from the literature, as their authors state them, except that Quoted results~\ref{q:transfer}
and~\ref{q:cris-lift} are assembled from several statements, as we say there; we have not checked their proofs.

\begin{quoted}[overconvergence in the liftable case]\label{q:tsuzuki}
Let $B_0$ be a smooth $\Zp$-algebra whose spectrum is an open subscheme of $\mathbb{A}^1_{\Zp}$, let
$f\colon X\to\operatorname{Spec}B_0$ be proper and smooth, and let $\sigma$ be an endomorphism of the
weak completion $B_0^\dagger$ that lifts the absolute Frobenius of $B_0/p$. Then for each $q$ the rigid direct image
$R^qf_{\mathrm{rig}*}$ of the reduction is an overconvergent $F$-isocrystal, and its Frobenius, read through the identification below,
is a horizontal isomorphism $\sigma^*\bigl(H^q_\dR(X/B_0)\otimes B^\dagger_{0,\Q}\bigr)\to H^q_\dR(X/B_0)\otimes B^\dagger_{0,\Q}$.
\end{quoted}

We call this map \emph{the Frobenius structure of Quoted result~\ref{q:tsuzuki}}; only its existence as a horizontal isomorphism
is used before \S\ref{ssec:R4}.

This is Tsuzuki \cite[Theorems~4.1.1 and~4.1.4]{Tsuzuki}, for a proper smooth morphism of triples
with cartesian squares; Berthelot announced it without proof \cite[Th\'eor\`eme~5]{Berthelot}. The
identification of the rigid cohomology with $H^q_\dR(X/B_0)\otimes B^\dagger_{0,\Q}$ uses a compactification of
$X$ that is proper over the projective line and smooth around $X$, which is what Tsuzuki's theorems ask for (a lift that is proper and
smooth over the whole line does not exist when the family has bad fibres), and relative GAGA. For the nine families of
Section~\ref{sec:elliptic} the frame is explicit: $B_0$ is the ring of a line (in the parameter $t$, $x$, $w$, $m$ or $q$) with finitely
many points removed, $X$ is a Weierstrass curve over $B_0$ with unit discriminant, and $\bar X$ is the closure of $X$ in
$\PP^2\times\PP^1$ over the projective line of the parameter. It is proper over $\PP^1$, the square $X=\bar X\times_{\PP^1}\operatorname{Spec}B_0$ is
cartesian because $X$ is closed in $\PP^2_{B_0}$, and the formal completion of $\bar X$ is smooth over $\Zp$ around $X$, since $X$ is
smooth over $B_0$ and $B_0$ over $\Zp$. The Frobenius is defined in \cite[Proposition~3.3.3]{Tsuzuki}. Kedlaya and Tuitman use the
statement for a family of elliptic curves without further reference \cite{KedlayaTuitman}.

\begin{quoted}[transfer to a regular singular point]\label{q:transfer}
Let $M$ be a free module of finite rank over the ring of analytic functions on the open unit disc
$|s|<1$ over a finite extension of $\Qp$, with a connection that is regular singular at $s=0$ and has
no other singular point. Assume that the exponents at $0$ are rational numbers in $\Zp$, and that $M$
has intrinsic generic radius $1$ on every circle $|s|=r$, $0<r<1$ \textup{(}the Robba
condition\textup{)}. Then over every closed subannulus $r_1\le|s|\le r_2$ \textup{(}$0<r_1\le r_2<1$\textup{)} $M$ is a
direct sum of submodules, one for each class of exponents modulo $\Z$, and the submodule of the class of
$\lambda$ has a basis on which $s\,d/ds$ acts by a constant matrix with the single eigenvalue $\lambda$.
\end{quoted}

This combines Christol's transfer theorem for a regular singular disc \cite{Christol84} with the $p$-adic Fuchs
theorem for annuli of Christol and Mebkhout \cite{ChristolMebkhout2}, so it is assembled from their statements rather than quoted
from one of them. We cite it in the book form
\cite[\S\S13.5--13.7]{KedlayaBook} (exponents for annuli, the $p$-adic Fuchs theorem for annuli, transfer to a regular
singularity), where the exponents of $M$ on the annuli near $0$ are identified with the eigenvalues of the residue at
$0$, which is how we use them. Rational exponents in $\Zp$ have non-Liouville differences, and the hypotheses ask only
that the residue field have characteristic $p>0$, so the statement covers $p=2$. Kedlaya also states it in
\cite[Theorem~3.4.20, Corollary~3.4.24, Remark~3.4.15]{Kedlaya15}. We do not rely on that version: its corrigendum,
with Shiho, repairs proofs in that paper, and we have not checked how Corollary~3.4.24 uses the repaired steps.

\begin{quoted}[the Robba condition; change of lift]\label{q:robba}
\begin{enumerate}
\item \textup{(Clark; the $p$-adic Fuchs theorem)} At a regular singular point whose exponents are
rational and in $\Zp$, the formal solutions of the form $s^\rho\cdot(\text{power series})$ of a scalar
equation converge on some disc $|s|<r_0$ \cite{Clark}, and so does the formal gauge transformation of
a system to a constant connection on the canonical lattice \cite[\S13.2]{KedlayaBook}.
\item \textup{(Solvability at the rim)} Let $q$ be a power of $p$, and let $\sigma$ be an endomorphism of the ring
of analytic functions on the annuli $\varrho<|s|<1$ near the rim with $\sigma^*s=s^q+p\,g$, where $g$ has sup norm at most $1$,
lifting the $q$-power Frobenius of the residue field. A module with a Frobenius structure for $\sigma$ on such an annulus
is solvable at the rim: its intrinsic generic radius on the circle $|s|=\varrho$ tends to $1$ as $\varrho\to1$
\cite[\S17.2]{KedlayaBook}. Likewise a module over $A^\dagger_\Q$ with a Frobenius structure for $\sigma_0$ has intrinsic generic
radius $1$ at the Gauss point of $|t|=1$ (Dwork's trick at the generic point; \cite[\S17.2]{KedlayaBook}).
\item \textup{(Convexity)} Minus the logarithm of the intrinsic generic radius is a continuous convex
function of $-\log|s|$ on the punctured disc \cite[\S\S11.3--11.4]{KedlayaBook}, \cite[\S3.6]{Kedlaya15}. (Convexity is stated there for
the generic radius; the intrinsic one is the generic radius divided by $|s|$, so minus their logarithms differ by an affine function of
$-\log|s|$.)
\item \textup{(Change of lift)} If $\sigma,\sigma'$ are two lifts of Frobenius on a region and the Taylor series $\tau$ of
\S\ref{ssec:module} converges there, then $\tau\colon\sigma'^*M\to\sigma^*M$ is a horizontal isomorphism, and for a
Frobenius structure $\varphi$ for $\sigma$, $\varphi\circ\tau$ is one for $\sigma'$ \cite[\S17.3]{KedlayaBook}.
\end{enumerate}
\end{quoted}

In (1), Clark's hypothesis that the exponents be non-Liouville has to be put on their negatives, as Setoyanagi
showed \cite{Setoyanagi}; for rational exponents this changes nothing. Item (2) is weaker than ``intrinsic radius $1$ on every circle of the annulus'', which fails in
general: in rank one, $\exp(\pi(s^{-p}-s^{-1}))$ with $\pi^{p-1}=-p$ gives a Frobenius structure near the rim
of the module with solution $\exp(\pi/s)$, whose intrinsic radius on $|s|=\varrho$ is $\varrho$. On a whole disc,
radius $1$ everywhere is Dwork's trick; Corollary~\ref{cor:dwork} below derives the form we use from (1)--(3). We
use (1)--(3) only through Lemma~\ref{lem:frame}.

\begin{quoted}[Lucas congruences]\label{q:lucas}
For the fifteen rows and every prime $p$, $S(pn+d)\equiv S(n)S(d)\pmod p$ for $n\ge0$ and
$0\le d<p$ \cite[Theorem~3.1]{MalikStraub}.
\end{quoted}

Malik and Straub state the congruence in digit form, $S(n)\equiv\prod_iS(n_i)$ for the $p$-adic digits $n_i$ of $n$; the
form above is equivalent, by induction on the number of digits. The theorem number is that of the arXiv version of
\cite{MalikStraub}. Quoted~\ref{q:lucas} is used for the congruence $\kappa\equiv S(p-1)$ of Theorem~\ref{thm:B}(4), in Lemma~\ref{lem:P0}, and for
uniqueness (Lemma~\ref{lem:U}, Proposition~\ref{prop:nosmaller}); through uniqueness it enters the reflection formula
(Theorem~\ref{thm:reflection}) and $\kappa=\pm1$ (Proposition~\ref{prop:kappa}(1)), hence the rest of Proposition~\ref{prop:kappa} and the
size law. For $m=3$, $\kappa=\pm1$, and with it Proposition~\ref{prop:kappa}(2), also has a proof without Quoted result~\ref{q:lucas}
(\S\ref{ssec:unique}, paragraph ``Sign of $\kappa$ when $m=3$''). The three Cooper rows are in Table~2 of \cite{MalikStraub}; for these three rows we have also checked the congruence
numerically for $p<100$.

\begin{remark}\label{q:pm}
Pineda Montoya proves $S(p-1)\equiv\leg{-3}p\pmod p$ for $B,C,F$ and $\equiv\leg{-1}p$ for $E$, for $p\ge5$
\cite[Lemma~8.2]{PinedaMontoya}. Proposition~\ref{prop:kappa}(4) gives an elementary proof for all six rows of order two,
so it is not used.
\end{remark}
We also use rigid GAGA for coherent sheaves on the projective line over a field, together with Tate's acyclicity
theorem for finite affinoid covers \cite{FresnelvdPut}. Over an affinoid algebra $T$ (in this paper, the algebra of a disc in
the variable $n$) we need it only for sums of the line bundles $\cO(j)\otimes T$, since the terms of our complexes are base changes of vector bundles
on $\PP^1_K$, which are sums of line bundles; and there it is a computation: on the cover of
$\PP^1_T$ by $|t|\le1$ and $|t|\ge1$ the sections of $\cO(j)$ are the series $\sum_{k\ge0}a_kt^k$, resp.\ $\sum_{k\le j}a_kt^k$, resp.\
$\sum_{k\in\Z}a_kt^k$ on $|t|=1$, with $a_k\in T$ tending to $0$, so $H^0$ is free on the $t^k$ with $0\le k\le j$ and $H^1$ is free on
the $t^k$ with $j<k<0$, as for the algebraic cohomology over $T$. By Tate's theorem the same holds for a finite affinoid cover each of whose pieces
misses a $K$-rational point, since $\cO(j)$ is trivial on such a piece; those of \S\ref{ssec:gluing} do ($W_r$ misses $t_1$, and $D_i$
misses $\infty$). The computation also applies word for word to a cover by two open discs $\{|v|<\varrho'\}$ and $\{|v|>\varrho\}$,
$\varrho<\varrho'$, for a coordinate $v$: convergence on the first concerns only the terms $k\ge0$, and on the second only the others.
So the \v Cech complex of such a cover computes the algebraic cohomology tensored with $T$, with no acyclicity theorem. The covers of
\S\ref{ssec:cooper2} and of Appendix~\ref{app:cgd2} are of this kind (Appendix~\ref{app:cgd2} also cites Kiehl's theorem, which gives the
same).
Finally, weak completion commutes with finite flat extensions: if $A$ is a finitely generated $\Zp$-algebra and $B$ is a finite flat
$A$-algebra, then $B^\dagger=A^\dagger\otimes_AB$ (compare \cite{MW}). Indeed, choose $A$-module generators $e_1=1,e_2,\dots,e_r$ of $B$ and
generators $x_1,\dots,x_l$ of $A$, and write $e_ie_j=\sum_ka_{ijk}e_k$ with $a_{ijk}$ the images of polynomials of degree at most $C$ in the
$x$'s. Then $x^\alpha e^\beta=\sum_kP_{\alpha\beta k}(x)e_k$ with $P_{\alpha\beta k}\in\Zp[x]$ of degree at most $|\alpha|+C|\beta|$, so a series
$\sum c_{\alpha\beta}x^\alpha e^\beta$ with $v_p(c_{\alpha\beta})\ge\epsilon(|\alpha|+|\beta|)-c$ is $\sum_kf_ke_k$ with $f_k\in A^\dagger$ (use $\epsilon/\max(1,C)$);
hence $A^\dagger\otimes_AB\to B^\dagger$ is onto. It is injective, since its composite with $B^\dagger\subset\hat B=\hat A\otimes_AB$ is
injective, $B$ being flat and $A^\dagger\subset\hat A$. Two further results, Kedlaya's uniqueness lemma for Frobenius structures \cite[Lemma~2.3.6]{Kedlaya19}
(after Dwork \cite{Dwork89}) and his description of a Frobenius structure at a regular singular point
\cite[Lemma~2.3.8]{Kedlaya19}, are not used in the proofs: we prove the special cases we need
(Lemmas~\ref{lem:frame} and~\ref{lem:unique}). They are mentioned where they would give a shortcut.

\subsection{Frames on a disc}\label{ssec:frames}

The next lemma is the one place where Quoted results~\ref{q:transfer} and~\ref{q:robba} enter. It is
used at the discs of $0$, $\infty$, $t_1$ and $t_2$, and in Section~\ref{sec:elliptic} at cusps.

\begin{lemma}\label{lem:frame}
Let $D=\{|s|<1\}$ be a residue disc over a finite extension of $\Qp$, and let $M$ be a module with connection on $D\smallsetminus\{0\}$
that is free of finite rank over the analytic functions on $D$, regular singular at $0$, with no other singular
point in $D$ and with exponents in $\Q\cap\Zp$. Suppose $M$ has a Frobenius structure on some annulus
$r<|s|<1$ for a lift $\sigma$ as in Quoted result~\ref{q:robba}\textup{(2)}, where $q$ is a power of $p$. Let $E^{\mathrm{can}}$ be the canonical
lattice of $M$ at $0$, on which $s\,d/ds$ has residue with eigenvalues in $[0,1)$. Then $E^{\mathrm{can}}$
has a basis $v$ on all of $D$ with $s\frac{d}{ds}v=v\,R$ for a constant matrix $R$.
\end{lemma}

\begin{proof}
For $u>0$ let $f(u)\ge0$ be minus the logarithm of the intrinsic generic radius on the circle $|s|=e^{-u}$.
By Quoted result~\ref{q:robba}(1), $f(u)=0$ for $u$ large: on a circle $|s|=r'<r_0$ the solutions are
$s^\rho h(s)$ with $h$ convergent on $|s|<r_0$, and $(\eta+u)^\rho=\eta^\rho(1+u/\eta)^\rho$ converges for
$|u|<|\eta|$ because $\rho\in\Zp$. By \ref{q:robba}(2), $f(u)\to0$ as $u\to0$. By \ref{q:robba}(3), $f$ is
continuous and convex. If $f(U)=0$ and $0<u_0<u<U$, convexity gives $f(u)\le f(u_0)(U-u)/(U-u_0)$; letting
$u_0\to0$ gives $f(u)=0$. So the Robba condition holds on the whole punctured disc, and Quoted
result~\ref{q:transfer} gives, on each closed subannulus $r_1\le|s|\le r_2$, a basis $w$ with $s\frac d{ds}w=wR'$,
$R'$ constant, each class with a single eigenvalue; multiplying the part of each class by a power of $s$
we may take the eigenvalues of $R'$ in $[0,1)$. Near $0$ let $v$ be the basis of $E^{\mathrm{can}}$ with
$s\frac d{ds}v=vR$, convergent on $|s|<r_0$, given by \ref{q:robba}(1). Take $r_1<r_0$. On the annulus
$r_1\le|s|<r_0$, where both are defined, $w=vU$ with a matrix $U=\sum_kU_ks^k$ of Laurent series, and
horizontality gives $s\frac{d}{ds}U=UR'-RU$, that is $kU_k=U_kR'-RU_k$. The map $X\mapsto XR'-RX$ has the
eigenvalues $\rho'_j-\rho_i\in(-1,1)$, so $U_k=0$ for $k\neq0$. Hence $U$ is a constant invertible matrix,
and $v=wU^{-1}$ continues $v$ to $|s|\le r_2$. As $r_2<1$ is arbitrary, $v$ continues to all of
$D\smallsetminus\{0\}$, and it is a basis of $E^{\mathrm{can}}$ on $D$.
\end{proof}

\begin{corollary}[Dwork's trick]\label{cor:dwork}
Let $D=\{|s|<1\}$ be a residue disc over a finite extension of $\Qp$ and $M$ a free module of finite rank with connection on $D$ without
singular point, with a
Frobenius structure on an annulus $r<|s|<1$ for a lift $\sigma$ as in Quoted result~\ref{q:robba}\textup{(2)}, $q$ a power
of $p$. Then the horizontal sections of $M$ converge on all of $D$.
\end{corollary}

\begin{proof}
A point without singularity is regular singular with all exponents $0$, and the canonical lattice there is $M$ itself,
on which $s\frac d{ds}$ has residue $0$. Lemma~\ref{lem:frame} gives a basis $v$ of $M$ on $D$ with $s\frac d{ds}v=vR$, $R$
constant. Evaluating at $s=0$, $R$ is the matrix of the residue in the basis $v(0)$, so $R=0$ and $v$ is horizontal.
\end{proof}

For the module $P$ of a row this applies to every residue disc $D$ of a point $\bar x\in\PP^1(\overline{\mathbb F}_p)$ other
than $0,\infty,\bar t_1,\bar t_2$. If $\bar x\in\mathbb F_{p^f}$, then over the unramified extension of degree $f$ the
substitution $\sigma_0^f$ maps $D$ to itself, $s=t-[\bar x]$ satisfies $\sigma_0^{f*}s=t^{p^f}-[\bar x]=s^{p^f}+p\,g$ with $g$
integral, and $\varphi\circ\sigma_0^*\varphi\circ\dots\circ\sigma_0^{(f-1)*}\varphi$ is a Frobenius structure on all of $D$ for
$\sigma_0^f$, since $D$ and its images lie in $U_p$. So the horizontal sections of $P$ converge on $D$.

\emph{Discs that Frobenius exchanges.} If the lift maps $D$ onto a different residue disc $D_1$, and a
second lift maps $D_1$ back onto $D$ (as for the discs of $t_1,t_2$ when they are conjugate over $\Qp$,
\S\ref{ssec:charts}), the composite $\varphi\circ\sigma^*(\varphi)$ is a Frobenius structure on $M|_D$ near the rim
for the composite lift, which satisfies $\sigma^*s\equiv s^{p^2}$. Lemma~\ref{lem:frame} with $q=p^2$ applies to
it. This is how the lemma is used at $t_1,t_2$ in Sections~\ref{sec:symmetric}, \ref{sec:reflection}
and~\ref{sec:prime2}.

In such a frame a Frobenius structure is explicit. Let the lift map the disc $D$, with coordinate $s$,
onto the disc $D_1$, with coordinate $s_1$, and suppose $\sigma^*s_1=s^p$ exactly. Let $v$ be a frame as in
the lemma on the image disc $D_1$, with matrix $R$, and $v'$ one on $D$, with matrix $R'$; then
$\sigma^*v$ is a basis of $\sigma^*M$ over $D$, and we write $\varphi(\sigma^*v)=v'C(s)$ on the annulus of $D$. Horizontality, with $s\frac d{ds}\circ\sigma^*=p\,\sigma^*\circ s\frac d{ds}$, reads
\begin{equation}\label{eq:frob-in-frame}
  s\tfrac{d}{ds}C=p\,C\,R-R'\,C,\qquad\text{so}\qquad kC_k=pC_kR-R'C_k\quad(k\in\Z).
\end{equation}
So $C_k$ can be non-zero only if $k=p\rho_j-\rho'_i$ for eigenvalues $\rho_j$ of $R$ and $\rho'_i$ of $R'$.
If all eigenvalues are $0$, $C$ is constant; with eigenvalues $0,0,\frac12$ on both sides, $C$ is a
polynomial with exponents $0$ and $\frac{p-1}2$. In both cases $\varphi$ extends over the disc and maps
$\sigma^*E^{\mathrm{can}}$ into $E^{\mathrm{can}}$.

% ======================================================================
\section{The rule for the symmetric rows}\label{sec:symmetric}
% ======================================================================

In this section $S$ is a symmetric row \eqref{eq:sym-rec} and $p$ a prime with \cond{p}. We prove
Theorem~\ref{thm:R}, the rule conditional on \frob{p}. Put $\rho_p=(p-2)/(p-1)$; the disc
$|n|<p^{\rho_p}$ contains $\Zp$.

\subsection{The module of states}\label{ssec:states}

Let $\cE$ be the vector bundle on $\PP^1_K$ that is spanned by $e,\theta e,\dots,\theta^{m-1}e$ over
$\PP^1\smallsetminus\{\infty\}$ and by $f,\theta f,\dots,\theta^{m-1}f$, $f=te$, over
$\PP^1\smallsetminus\{0\}$. Since $\theta^if=t(\theta+1)^ie$, the transition matrix is $t$ times a
constant unipotent matrix, so $\cE\cong\cO(1)^m$ and $H^0(\cE)$ has the basis $\theta^ie$, $t\theta^ie$
$(i<m)$. By Lemma~\ref{lem:operator} and \eqref{eq:at-infinity}, $\theta$ acts on $\cE$ near $0$ and
near $\infty$ with nilpotent residue. Near $t_i$ we have $\theta^me\in\Delta^{-1}\cE$. Let
\[
  \cE'=(\cE+\theta\cE)\,\tfrac{dt}{t}\ \subset\ P\otimes\Omega^1 ,
\]
a vector bundle that contains $\cE\,dt/t\cong\cE$ with a quotient of length one at $t_1$ and at $t_2$
(generated by $\theta^me$, whose class is not zero there because its coefficient
$-\tfrac m2\theta(\Delta)/\Delta$ on $\theta^{m-1}e$ has a pole). For $n$ in $K$, or in any $K$-algebra,
let $C(n)$ be the complex $\cE\to\cE'$, $u\mapsto(\theta u-nu)\,dt/t$, and put
\[
  \Lambda(n)=\mathbb{H}^1\bigl(\PP^1,C(n)\bigr).
\]

\begin{lemma}\label{lem:states}
$H^1(\cE)=H^1(\cE')=0$, and $H^0(\cE')$ has the basis $\theta^je\,\frac{dt}t$, $t\theta^je\,\frac{dt}t$ for
$0\le j\le m$. For every $n$ the differential is injective on $H^0(\cE)$, and $\Lambda(n)=H^0(\cE')/(\theta-n)H^0(\cE)$ is
free on
\[
  \varepsilon_0=\bigl[e\,\tfrac{dt}{t}\bigr],\qquad \varepsilon_1=\bigl[t\,e\,\tfrac{dt}{t}\bigr],\qquad\text{with}\quad
  \bigl[\theta^je\,\tfrac{dt}t\bigr]=n^j\varepsilon_0,\quad\bigl[t\theta^je\,\tfrac{dt}t\bigr]=(n-1)^j\varepsilon_1 .
\]
\end{lemma}

\begin{proof}
$\cE'$ contains $\cO(1)^m$ with torsion quotient, so it is a sum of line bundles of degree $\ge1$ and
$H^1(\cE')=0$; its degree is $m+2$, so $h^0(\cE')=2m+2$. The $2m+2$ listed forms are sections: near
$t_i$ because $\theta^me\in\cE+\theta\cE$, near $\infty$ because $\theta^je=s(\theta-1)^jf$ and
$\theta^mf\in\cE$ there by \eqref{eq:at-infinity}. They are independent: in a relation
$\sum_{j\le m}(\alpha_j+\gamma_jt)\theta^je=0$, eliminate $\theta^me$ with
$\theta^me=-\Delta^{-1}\bigl(\frac m2\theta(\Delta)\theta^{m-1}e+\cdots\bigr)$ (Lemma~\ref{lem:operator}); the
coefficient of $\theta^{m-1}e$ shows that $\Delta$ divides $(\alpha_m+\gamma_mt)\,\theta(\Delta)$. As $\Delta$
has simple roots, none at $0$, it is prime to $\theta(\Delta)=t\Delta'$; so it divides
$\alpha_m+\gamma_mt$, which therefore vanishes, and then all coefficients vanish. Finally
$(\theta-n)(t^k\theta^je)=t^k(\theta+k-n)\theta^je$ gives the $2m$ relations
$[t^k\theta^{j+1}e\,\frac{dt}t]=(n-k)[t^k\theta^je\,\frac{dt}t]$ for $k\in\{0,1\}$, $j<m$. They are
independent, each containing a different basis element $t^k\theta^{j+1}e\,\frac{dt}t$, so the
differential is injective and the quotient is free on $\varepsilon_0,\varepsilon_1$. The
hypercohomology spectral sequence gives $\Lambda(n)=H^0(\cE')/(\theta-n)H^0(\cE)$.
\end{proof}

The statement holds over $K[n]$: $\Lambda=H^0(\cE')\otimes K[n]/(\theta-n)$ is free on
$\varepsilon_0,\varepsilon_1$, and its formation commutes with every base change $K[n]\to B$.

\emph{Constant terms.} A solution $y$ of $L$ on a disc gives the horizontal map $u\mapsto\langle u,y\rangle=u(\theta)y$
from $P$ to functions. For an integer $J$ and $\omega=u\,\frac{dt}t\in H^0(\cE')$ put
$\ct_J(\omega)=[t^J]\langle u,y_0\rangle$. It vanishes on $(\theta-J)H^0(\cE)$, because
$[t^J](\theta-J)g=0$ for every power series $g$, so it is a functional on $\Lambda(J)$, with
\begin{equation}\label{eq:ct}
  \ct_J(\varepsilon_0)=S(J),\qquad \ct_J(\varepsilon_1)=S(J-1).
\end{equation}
At infinity the function $y_\infty(t)=t^{-1}y_0\bigl(-1/(c_0t)\bigr)$ is a solution: its coefficient of
$t^{-k}$ is $a_{-k}=S(k-1)(-c_0)^{1-k}$, and the recurrence of $L$ at the index $-k$ is, after
multiplication by $(-1)^m(-c_0)^{k}$ and use of $\beta(-1-k)=(-1)^m\beta(k)$, the recurrence of $S$
at $k-1$. The same construction gives functionals $\ct^\infty_J$ on $\Lambda(J)$ with
\begin{equation}\label{eq:ct-infinity}
  \ct^\infty_{-k}(\varepsilon_0)=S(k-1)\,(-c_0)^{1-k},\qquad \ct^\infty_{-k}(\varepsilon_1)=S(k)\,(-c_0)^{-k}.
\end{equation}
The series $y_0$ converges on $|t|<1$ and $y_\infty$ on $|t|>1$, because $S(n)\in\Z$ and $|c_0|=1$.

\subsection{Frobenius chart by chart}\label{ssec:charts}

Assume \frob{p}. Let $K$ be $\Qp$ if $t_1,t_2\in\Qp$, and the unramified quadratic extension otherwise.
Write $t_{i'}$ for the root of $\Delta$ that is congruent to $t_i^p$; so $i'=i$ in the first case and
$i'\ne i$ in the second. All maps below are $K$-linear (we extend $\varphi$ $K$-linearly), and in the
second case the Galois group of $K/\Qp$ permutes the discs and the lifts, so that the constructions
descend to $\Qp$. The structure $\varphi$ is defined on a strict
neighbourhood of $U_p$.

\emph{The discs of $0$ and $\infty$.} By Lemma~\ref{lem:operator}(3) the exponents there are integers
and the residue of $\cE$ is nilpotent, so $\cE$ is the canonical lattice. Lemma~\ref{lem:frame} and
\eqref{eq:frob-in-frame} show that $\varphi$ extends over both discs, with a constant matrix in the
frame, and is invertible there.

\emph{The discs of $t_1,t_2$.} Let $\cE^\sharp\subset\cE$ be the canonical lattice at $t_i$. When $i'\ne i$ the lift
$t\mapsto t^p$ exchanges the two discs, and Lemma~\ref{lem:frame} is applied with $q=p^2$, as explained after
it. For $m=3$, in the frame of Lemma~\ref{lem:frame} with $u=t-t_i$, there are horizontal $v_1,v_2$ and $w$ with
$u\frac{d}{du}w=\frac12w$, and $\cE=\cO v_1+\cO v_2+\cO u^{-2}w$, $\cE^\sharp=\cO v_1+\cO v_2+\cO w$; this
follows from Lemma~\ref{lem:operator}(4), since $e$ pairs with the three solutions $u^0,u^{1/2},u^1$
times units. For $m=2$ the residue at $t_i$ on the frame is a single nilpotent block, $\nabla v_1=0$,
$u\nabla_{d/du}v_2=v_1$, and $\cE=\cO v_2+\cO u^{-1}v_1$, $\cE^\sharp=\cO v_1+\cO v_2$. Put
$\cE^{\sharp\prime}=\cE^\sharp\,du+\nabla\cE^\sharp$ near $t_i$ and $\cE^{\sharp\prime}=\cE'$ elsewhere, and
let $C^\sharp(n)$ be the complex $\cE^\sharp\to\cE^{\sharp\prime}$.

\begin{lemma}\label{lem:sharp}
The inclusion $C^\sharp(n)\to C(n)$ is a quasi-isomorphism for every $n$.
\end{lemma}

\begin{proof}
The quotient complex is supported at $t_1,t_2$, where the twist $n\,dt/t$ is regular. For $m=3$ it is
the map $\cE/\cE^\sharp\to\cE'/\cE^{\sharp\prime}$ from the span of $u^{-2}w,u^{-1}w$ to the span of
$u^{-2}w\,\frac{du}u,u^{-1}w\,\frac{du}u$, where $\nabla(u^{-k}w)=(\tfrac12-k)u^{-k}w\,\frac{du}u$. It is triangular with
diagonal entries $-\frac32,-\frac12$: the twist, $-n\,u^{-k}w\,\frac{dt}t$ with $\frac{dt}t=\frac{du}{t_i}(1-\frac u{t_i}+\dots)$, adds only the
entry $-n/t_i$ from $u^{-2}w$ to $u^{-1}w\,\frac{du}u$. For $m=2$ it is the map on the line spanned by $u^{-1}v_1$,
with entry $-1$. Both are invertible for every $n$, also after any base change of the parameter $n$.
\end{proof}

On the disc of $t_i$ use the lift $\sigma_i(t)=t_{i'}+(t-t_i)^p$, which maps it to the disc of $t_{i'}$, and
let $\varphi_i$ be $\varphi$ transported to $\sigma_i$ by the Taylor isomorphism (\S\ref{ssec:module}). In the frames of
Lemma~\ref{lem:frame} the lift is $u\mapsto u^p$, and \eqref{eq:frob-in-frame} with eigenvalues
$0,0,\frac12$ (resp.\ $0,0$) shows that $\varphi_i$ maps $\sigma_i^*\cE^\sharp$ into $\cE^\sharp$ over the
whole disc. On $\cE$ it would have a pole of order $\frac{3(p-1)}2$ in the direction of $u^{-2}w$; this is
why $\cE^\sharp$ is used.

\emph{The twist.} Put $\lambda_i=\sigma_i(t)/t^p$. On the disc of $t_i$ one has $|\lambda_i-1|\le1/p$,
since $t^p\equiv t_i^p+(t-t_i)^p$ and $t_i^p\equiv t_{i'}$ modulo $p$. So $\lambda_i^{-n}=\exp(-n\log\lambda_i)$
converges for $|n|<p^{\rho_p}$. Define chart maps
\[
  F_0(n)=\varphi\circ\sigma_0^*,\qquad F_i(n)=\lambda_i^{-n}\,\varphi_i\circ\sigma_i^*,
\]
on sections of $\cE$ and on forms, with $\sigma^*(dt/t)=\frac{d\sigma(t)}{\sigma(t)}$. Since
$\theta\circ\varphi\sigma_0^*=p\,\varphi\sigma_0^*\circ\theta$, both are maps of complexes $C(n)\to C(pn)$
(on the appropriate charts): for instance
$(\theta-pn)\bigl(\lambda_i^{-n}\varphi_i\sigma_i^*u\bigr)=\lambda_i^{-n}\bigl(p+\theta\log\lambda_i\bigr)\varphi_i\sigma_i^*\bigl((\theta-n)u\bigr)$.

\subsection{Gluing}\label{ssec:gluing}

For $r\in p^{\Q}$ with $p^{-1/p}<r<1$ let $W_r=\{|t-t_1|\ge r,\ |t-t_2|\ge r\}\subset\PP^1$, an affinoid that contains the
discs of $0$ and $\infty$, and let $D_i=\{|t-t_i|\le r'\}$ with $r'\in p^{\Q}$, $r<r'<1$. The cover
$\mathfrak U_r=\{W_r,D_1,D_2\}$ has no triple intersections, and its double intersections are the annuli
$W_r\cap D_i$. By Tate's acyclicity theorem and rigid GAGA (\cite{FresnelvdPut} over $K$, and over $T_s$ the computation for sums of line
bundles in \S\ref{ssec:quoted}), the \v{C}ech complex
of $C(n)$ (or of $C^\sharp(n)$) on $\mathfrak U_r$ computes $\Lambda(n)$, also with $n$ ranging over the
affinoid algebra $T_s$ of a disc $|n|\le p^{s}$, $s\in\Q$: the terms are coherent and, by
Lemma~\ref{lem:states} and the remark after it, the algebraic complex has free cohomology compatible with base change.
In detail: $\cE,\cE',\cE^\sharp,\cE^{\sharp\prime}$ are vector bundles on $\PP^1_K$ ($\cE^\sharp$ and $\cE^{\sharp\prime}$ differ from $\cE$ and
$\cE'$ by finite-length modifications at $t_1,t_2$), hence sums of line bundles $\cO(j)$, and the terms of the complex over
$T_s$ are their base changes; only the differential depends on $n$. Each piece of $\mathfrak U_r$ misses a $K$-rational point
($W_r$ misses $t_1$, or a point of its disc, and $D_i$ misses $\infty$), so $\cO(j)$ is trivial on it, and by Tate's theorem
the \v Cech complex of each term on $\mathfrak U_r$, and on the common refinement of $\mathfrak U_r$ with the cover by $|t|\le1$ and
$|t|\ge1$, computes the same groups as on that two-disc cover, namely the algebraic cohomology tensored with $T_s$
(\S\ref{ssec:quoted}). Comparing the two hypercohomology spectral sequences term by term, the \v Cech complex of $C(n)$ on
$\mathfrak U_r$ computes $\Lambda(n)\otimes T_s$; the same refinement argument shows independence of $r$ and $r'$.

On $W_r\cap D_i$ the two chart maps differ by an explicit homotopy. Write $\delta_i=\sigma_i(t)-t^p$,
so $|\delta_i|\le1/p$, and $\nabla_{n,\partial}=\nabla_{d/dt}-n/t$ for the derivative of the twisted
connection. Then
\begin{equation}\label{eq:homotopy}
  h_i(m\,dt)=\sum_{k\ge1}\frac{\delta_i^k}{k!}\,\varphi\,\sigma_0^*\bigl(\nabla_{n,\partial}^{\,k-1}m\bigr),\qquad
  F_i(n)-F_0(n)=d\,h_i+h_i\,d ,
\end{equation}
which is the Taylor formula for the twisted module, integrated from $t^p$ to $\sigma_i(t)$. The homotopy is used on
the annuli $W_{r^{1/p}}\cap D_i$ of the source cover (below), where $|t-t_i|\ge r^{1/p}$. There the point $t^p$ lies
at distance $|t-t_i|^p\ge r>1/p\ge|\delta_i|$ from $t_{i'}$, the only singular point of its disc, because
$t^p\equiv t_{i'}+(t-t_i)^p$ modulo $p$; by Lemma~\ref{lem:frame} the horizontal sections near $t^p$ converge on the
disc of radius $r$ around it, so the untwisted Taylor series converges, and the twist contributes the factor
$\sum_j\binom{-n}{j}(\delta_i/t^p)^j=\lambda_i^{-n}$, which converges for $|n|<p^{\rho_p}$. The homotopy
preserves $\cE^\sharp$ and $\cE^{\sharp\prime}$, because these are stable under $\nabla$.

The map on \v{C}ech cochains
\[
  \bigl((\omega_W,\omega_1,\omega_2),(s_1,s_2)\bigr)\longmapsto
  \bigl((F_0\omega_W,\,F_1\omega_{1'},\,F_2\omega_{2'}),\,(F_is_{i'}+h_i\omega_W)_i\bigr)
\]
from $\mathfrak U_r$ to $\mathfrak U_{r^{1/p}}$ (Frobenius pulls the cover with radii $r,r'$ back to the cover with radii
$r^{1/p},r'^{1/p}$: $\sigma_0$ maps $W_{r^{1/p}}$ into $W_r$ and $\sigma_i$ maps the disc of radius $r'^{1/p}$ about $t_i$ onto that of
radius $r'$ about $t_{i'}$) is a map of complexes, by \eqref{eq:homotopy} and because there are no triple intersections.
Here $F_0=\varphi\sigma_0^*$ is needed on $W_{r^{1/p}}$, which reaches $|t-t_i|=r^{1/p}$, possibly outside the strict neighbourhood
of $U_p$ on which $\varphi$ was given. It is defined there: near $t_i$, $\varphi=\varphi_i\circ\tau^{-1}$ with $\varphi_i$ defined on
the whole disc, and the Taylor isomorphism $\tau$ between $\sigma_0$ and $\sigma_i$ converges where $|t-t_i|>p^{-1/p}$, by the
estimate just given; so $\varphi$ extends to $p^{-1/p}<|t-t_i|<1$.
It is compatible with shrinking $r$ and with the Galois action when $t_1,t_2$ are conjugate. We obtain:

\begin{proposition}\label{prop:F}
There is a map $F(n)\colon\Lambda(n)\to\Lambda(pn)$, defined over $\Qp$, whose matrix $\Phi(n)$ in the bases
$\varepsilon_0,\varepsilon_1$ has entries analytic on $|n|<p^{\rho_p}$.
\end{proposition}

\subsection{Constant terms and the determinant}\label{ssec:det}

\begin{lemma}\label{lem:frob-ct}
There are constants $\fz,\finf\in\Qp^\times$ such that for every integer $J$
\[
  \ct_{pJ}\circ F(J)=p\,\fz\,\ct_J,\qquad \ct^\infty_{pJ}\circ F(J)=p\,\finf\,\ct^\infty_J .
\]
Consequently $\Phi(0)=\diag(p\fz,p\finf)$.
\end{lemma}

\begin{proof}
On \v Cech classes $\ct_J$ is evaluated on the $W_r$-component $\omega_W$. This is well defined: a coboundary changes $\omega_W$
by $(\theta-J)u_W$ (and by nothing on the other pieces that $\ct_J$ sees) with $u_W$ analytic on $W_r$, which contains
the disc of $0$, and $[t^J](\theta-J)\langle u_W,y_0\rangle=0$; likewise $\ct^\infty_J$ at $\infty$. The functional $\ct_J$ is read
on $W_r$, and there $F(J)=\varphi\sigma_0^*$ with no twist. Since $\varphi$ extends over the disc of $0$ and is invertible there,
$y\mapsto y\circ\varphi$ maps solutions holomorphic at $0$ of $\sigma_0^*P$ to solutions holomorphic at $0$
of $P$; by Lemma~\ref{lem:operator}(3) both spaces are lines, spanned by $y_0$ and $y_0\circ\sigma_0$. So
$\langle\varphi\sigma_0^*u,y_0\rangle=\fz\,\sigma_0^*\langle u,y_0\rangle$ with $\fz\neq0$. As
$\sigma_0^*(dt/t)=p\,dt/t$ and $[t^{pJ}]g(t^p)=[t^J]g(t)$, this gives the first identity. The second is the
same argument on the disc of $\infty$, where $y_\infty$ spans the solutions of the form $s\cdot(\text{power series})$.
At $J=0$, \eqref{eq:ct} and \eqref{eq:ct-infinity} say that $\ct_0$ and $\ct^\infty_0$ are the dual basis of
$\varepsilon_0,\varepsilon_1$, so they are eigenvectors of $\Phi(0)^T$ with eigenvalues $p\fz$ and $p\finf$.
\end{proof}

\emph{Multiplication by $t$.} Let $\tilde\Lambda(n)$ be defined as $\Lambda(n)$ but with poles of any
order allowed at $0$ and $\infty$. Since $(\theta-n)(tu)=t(\theta-(n-1))u$, multiplication by $t$ is an
isomorphism $\tilde\Lambda(n-1)\to\tilde\Lambda(n)$. Writing $x_k=[t^ke\,\frac{dt}t]$, the relation $t^kLe=0$
gives in $\tilde\Lambda(n)$
\begin{equation}\label{eq:shift-relation}
  (n-k)^m\,x_k=\beta(n-k-1)\,x_{k+1}+c_0(n-k-1)^m\,x_{k+2}\qquad(k\in\Z).
\end{equation}
This uses the presentation of the sections with poles at $0$ and $\infty$: by the argument of Lemma~\ref{lem:states}
with Laurent polynomials as coefficients ($\Delta$ is prime to $t\Delta'$ in $K[t,1/t]$), they are
$\bigoplus_{j\le m}K[t,1/t]\,\theta^je\,\frac{dt}t$ modulo $K[t,1/t]\cdot Le\,\frac{dt}t$, and dividing by the image of $\theta-n$,
which identifies $[t^k\theta^{j+1}e\,\frac{dt}t]$ with $(n-k)[t^k\theta^je\,\frac{dt}t]$, leaves the $x_k$ with the relations
\eqref{eq:shift-relation}. For $n\notin\Z$ all these coefficients are non-zero, so $\tilde\Lambda(n)$ is free on $x_0=\varepsilon_0$ and
$x_1=\varepsilon_1$ (the relations express every $x_k$ through $x_0,x_1$, and the two-sided solutions of
\eqref{eq:shift-relation} form a plane), and the natural map $\Lambda(n)\to\tilde\Lambda(n)$ is an isomorphism. For $|n|<p^{\rho_p}$
and $n\notin\Z$ also $pn-i\notin\Z$ for every integer $i$, since $pn\in\Z\smallsetminus p\Z$ would give $|n|=p$. By
\eqref{eq:shift-relation} at $k=0$, the matrix of $t\colon\Lambda(n-1)\to\Lambda(n)$ (columns: images of
$\varepsilon_0,\varepsilon_1$) is
\begin{equation}\label{eq:T}
  T(n)=\begin{pmatrix}0&\dfrac{n^m}{c_0(n-1)^m}\\[2mm]1&\dfrac{-\beta(n-1)}{c_0(n-1)^m}\end{pmatrix},\qquad
  \det T(n)=\frac{-n^m}{c_0(n-1)^m}.
\end{equation}
The chart maps extend to forms with poles at $0$ and $\infty$, and $F(n)(t\omega)=t^p\,F(n-1)(\omega)$
because $\sigma^*(t)=\lambda\,t^p$ and the twist changes by $\lambda$. So
\begin{equation}\label{eq:Phi-T}
  \Phi(n)\,T(n)=T(pn)\,T(pn-1)\cdots T(pn-p+1)\,\Phi(n-1)
\end{equation}
for $n\notin\Z$, hence as an identity of meromorphic functions on $|n|<p^{\rho_p}$.

\begin{lemma}\label{lem:det}
$\det\Phi(n)=p^2\fz\finf\,c_0^{-(p-1)n}$. In particular $\Phi(n)$ is invertible on the whole disc.
\end{lemma}

\begin{proof}
Put $g=\det\Phi$. Taking determinants in \eqref{eq:Phi-T},
$\prod_{i=0}^{p-1}\det T(pn-i)=(-c_0)^{-p}\,n^m/(n-1)^m$, so $g(n)=(-c_0)^{1-p}g(n-1)$, and
$(-c_0)^{1-p}=c_0^{1-p}$ as $p$ is odd. The function $c_0^{(p-1)n}=\exp\bigl(n\log c_0^{p-1}\bigr)$ is
analytic for $|n|<p^{\rho_p}$, because $|\log c_0^{p-1}|\le1/p$. So $g(n)c_0^{(p-1)n}$ is analytic on a
disc of radius greater than $1$ and has period $1$; it is therefore constant (it takes the same value
at all integers, which accumulate in $\Zp$). Its value at $0$ is $p^2\fz\finf$ by
Lemma~\ref{lem:frob-ct}.
\end{proof}

\subsection{The theorem}\label{ssec:thmR}

\begin{theorem}\label{thm:R}
Let $S$ be a symmetric row and $p$ a prime with \cond{p} and \frob{p}. Put
$\kappa=\fz/\finf$. There are functions $P_0,Q_0,P_{-1},Q_{-1}$, analytic on $|n|<p^{\rho_p}$ with
coefficients in $\Qp$, such that for every integer $n\ge0$
\begin{equation}\label{eq:rule}
  \begin{pmatrix}S(pn)\\ S(pn-1)\end{pmatrix}=V(n)\begin{pmatrix}S(n)\\ S(n-1)\end{pmatrix},\qquad
  V=\begin{pmatrix}P_0&Q_0\\ P_{-1}&Q_{-1}\end{pmatrix},
\end{equation}
with $\det V(n)=\kappa\,c_0^{(p-1)n}$ and $V(0)=\diag(1,\kappa)$. For each digit $1\le d\le p-1$ there are
$P_d,Q_d$, analytic on the same disc, with $S(pn+d)=P_d(n)S(n)+Q_d(n)S(n-1)$ for all $n\ge0$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:frob-ct} and \eqref{eq:ct}, for every integer $J\ge0$,
\[p\fz\,\bigl(S(J),S(J-1)\bigr)^T=\Phi(J)^T\bigl(S(pJ),S(pJ-1)\bigr)^T.\] By Lemma~\ref{lem:det}, $V=p\fz\,\Phi^{-T}$ is
analytic on the disc, and it has $\det V=p^2\fz^2/\det\Phi=\kappa c_0^{(p-1)n}$ and
$V(0)=\diag(1,\fz/\finf)$. For $d\ge1$ the recurrence gives $S(pn+d)$ from $S(pn+d-1)$ and $S(pn+d-2)$
after division by $(pn+d)^m$, which is a unit for $|n|<p^{\rho_p}$ because $|pn|<1$.
\end{proof}

At the integers $n\ge1$ the pair $(S(n),S(n-1))$ is not zero, so \eqref{eq:rule} at a single $n$ does not
determine $V(n)$; uniqueness of $V$ as an analytic function is discussed in \S\ref{ssec:uniqueness}.

\begin{corollary}[the second solution]\label{cor:second}
Let $S^\sharp$ be the solution of the recurrence on $n\ge1$ with $S^\sharp(0)=0$, $S^\sharp(1)=1$. In the
setting of Theorem~\ref{thm:R} there is $\lambda\in\Qp$ such that for all $n\ge1$ and all digits
$-1\le d\le p-1$
\[
  \mu\,S^\sharp(pn+d)+\lambda\,S(pn+d)=P_d(n)\,S^\sharp(n)+Q_d(n)\,S^\sharp(n-1),\qquad \mu=\kappa\,p^m .
\]
\end{corollary}

\begin{proof}
For a sequence $u$ write $x_u(n)=(u(n),u(n-1))^T$, and let $M_J=T(J)^{-T}$, so that the recurrence at
$J-1$ reads $x_u(J)=M_Jx_u(J-1)$. Transposing and inverting \eqref{eq:Phi-T} gives
$V(n)M_n=M_{pn}M_{pn-1}\cdots M_{pn-p+1}V(n-1)$ as meromorphic functions, with no poles at the integers
$n\ge1$. Let $u$ be a solution on $n\ge1$ and let $\tilde u$ be the solution with
$x_{\tilde u}(p)=V(1)x_u(1)$. By induction $x_{\tilde u}(pn)=V(n)x_u(n)$ for all $n\ge1$. So $u\mapsto\tilde u$
is a linear map $\mathfrak F$ of the plane of solutions, with $\mathfrak F(S)=S$ by Theorem~\ref{thm:R}.
Write $\mathfrak F(S^\sharp)=\mu S^\sharp+\lambda S$. Then $\mu=\det\mathfrak F$, and comparing the Casoratians
$W(n)=\det\bigl(x_S(n),x_{S^\sharp}(n)\bigr)$ gives $\mu\,W(pn)=\det V(n)\,W(n)$. The recurrence gives
$W(n+1)=-c_0\frac{n^m}{(n+1)^m}W(n)$ and $W(1)=-1$, so $W(n)=-(-c_0)^{n-1}/n^m$, and
$\mu=\kappa c_0^{(p-1)n}(-c_0)^{(1-p)n}p^m=\kappa p^m$. The other digits follow from the recurrence.
\end{proof}

In Corollary~\ref{cor:second}, $V$ is the matrix constructed in the proof of Theorem~\ref{thm:R} and, for $d\ge1$, $P_d,Q_d$ are
the functions obtained from it by the recurrence, as in that proof; the identity behind \eqref{eq:Phi-T} is used for them.
That no other analytic functions give the rule is Corollary~\ref{cor:unique}, and for $\varepsilon$ at $3$
Corollary~\ref{cor:unique-all}.

\begin{remark}[$p\nmid c_0$ is necessary]\label{rem:necessary}
The determinant argument of Lemma~\ref{lem:det} needs only the identity $V(n)M_n=M_{pn}\cdots M_{pn-p+1}V(n-1)$.
Any family of matrices $V(n)$, meromorphic on a disc of radius $>1$, with $\det V\not\equiv0$, that
satisfies it (for instance one that gives a rule valid for all solutions of the recurrence) has
$\det V(n)=(-c_0)^{p-1}\det V(n-1)$. If $p\mid c_0$, then $|\det V(-p^k)|=|c_0|^{-(p-1)p^k}|\det V(0)|$
tends to infinity while $-p^k\to0$, which is impossible near a point where $\det V$ is finite and non-zero (shift by an integer
if $0$ is a zero or pole). This is Loeser's determinant argument \cite{Loeser96}. It explains why the
cells with $p\mid c_0$ fail in the data.
\end{remark}

% ======================================================================
\section{The reflection formula and the constant \texorpdfstring{$\kappa$}{kappa}}\label{sec:reflection}
% ======================================================================

In this section $S$ is a symmetric row and $p$ an odd prime with \cond{p} and \frob{p}, and
$P_0,Q_0,P_{-1},Q_{-1}$ are the functions constructed in the proof of Theorem~\ref{thm:R}, so that
$V=p\fz\,\Phi^{-T}$. We prove that $\kappa=\pm1$, a reflection formula that expresses the second row of $V$
through the first, and the value of $\kappa$. Lemmas~\ref{lem:irred} and~\ref{lem:unique} give the uniqueness of Frobenius structures, and Lemma~\ref{lem:lifts} reflects a rule through
the symmetry $n\mapsto-1-n$ of the recurrence. The reflection formula then follows from the uniqueness of the rule
(\S\ref{ssec:uniqueness}, and \S\ref{ssec:uniq2} for $\varepsilon$ at $3$). Lemma~\ref{lem:lifts} is also used at $p=2$ in
Section~\ref{sec:prime2}.

\subsection{Uniqueness of the Frobenius structure}\label{ssec:unique}

\begin{lemma}\label{lem:irred}
For each of the twelve symmetric rows the module $P\otimes\C(t)$ is irreducible. Consequently every
horizontal endomorphism of $P\otimes F(t)$, for a field $F\supset\Q$, is multiplication by a constant
in $F$.
\end{lemma}

\begin{proof}
Work with the local system of solutions of $L$ on $X=\PP^1(\C)\smallsetminus\{0,\infty,t_1,t_2\}$. By
Lemma~\ref{lem:operator}(3) the local monodromy at $0$ is a single unipotent Jordan block, and its only
invariant line is that of $y_0$. The substitution $y\mapsto t^{-1}y(-1/(c_0t))$ of \S\ref{ssec:states}
maps solutions to solutions and exchanges $0$ and $\infty$, so the same holds at $\infty$, with $y_\infty$. Suppose that a line spanned by a
multivalued solution $y$ is invariant under monodromy, with character $\chi$. Then $\chi$ is trivial at
$0$ and $\infty$, and $y$ is proportional to $y_0$ near $0$ and to $y_\infty=O(1/t)$ near $\infty$.

If $m=2$, the local monodromy at $t_i$ is unipotent (Lemma~\ref{lem:operator}(4)), so $\chi$ is trivial
there as well. As the local loops generate $\pi_1(X)$, the solution $y$ is single-valued; it has moderate
growth at the four points, so it is a rational function. It is holomorphic at $t_i$ (the invariant
line there is that of the holomorphic solution) and at $0$, so it is a polynomial, and it vanishes at
$\infty$. So $y=0$, a contradiction.

If $m=3$, the local monodromy at $t_i$ is $\diag(1,-1,1)$ by Lemma~\ref{lem:operator}(4), so
$\chi(\gamma_{t_i})=\pm1$, and the relation $\gamma_0\gamma_{t_1}\gamma_{t_2}\gamma_\infty=1$ forces
$\chi(\gamma_{t_1})=\chi(\gamma_{t_2})$. If both are $1$, the argument for $m=2$ applies. If both are
$-1$, then $y=u^{1/2}h(u)$ near $t_i$, and $z=y\,\Delta^{-1/2}$ is single-valued (the function $\Delta^{1/2}$ is single-valued near $\infty$, as $\deg\Delta=2$), holomorphic at
$t_1,t_2,0$ and $O(t^{-2})$ at $\infty$; so $z=0$, a contradiction. Hence there is no invariant line. An
invariant hyperplane would give an invariant line for the adjoint $L^*$, which is $\pm L$ by
Lemma~\ref{lem:operator}(2); so there is none either. For $m=2$ and $m=3$ this proves irreducibility.

By the Riemann--Hilbert correspondence and Schur's lemma the horizontal endomorphisms of $P\otimes\C(t)$
are the constants. Horizontal endomorphisms of $P\otimes F(t)$ are the solutions in $F(t)$ of a linear
system with coefficients in $\Q(t)$; they form $F\otimes_\Q E$, where $E$ is the space of solutions in
$\Q(t)$. Comparing with $F=\C$ gives $E=\Q$.
\end{proof}

\begin{lemma}\label{lem:unique}
Let $S$ be a symmetric row and $p$ a prime such that $0,\infty,t_1,t_2$ lie in four distinct residue
discs (that is, \cond{p}, or $p=2$ for the rows $B$ and $D$). If $\varphi$ and $\varphi'$ are Frobenius
structures on $P\otimes A^\dagger_\Q$ for the same lift, then $\varphi'=\gamma\varphi$ with $\gamma\in\Qp^\times$.
\end{lemma}

\begin{proof}
$\psi=\varphi'\circ\varphi^{-1}$ is a horizontal automorphism of $P\otimes A^\dagger_\Q$. On each of the four
residue discs let $v$ be the frame of the canonical lattice given by Lemma~\ref{lem:frame} (for $\varphi$, and
for $\varphi\circ\sigma_0^*(\varphi)$ with $q=p^2$ at discs that $t\mapsto t^p$ exchanges),
with constant matrix $R$. On an annulus near the rim write $\psi(v)=vX$, $X=\sum_{k\in\Z}X_ks^k$.
Horizontality gives $kX_k=X_kR-RX_k$. The eigenvalues of $X\mapsto XR-RX$ are differences of eigenvalues of
$R$, which lie in $(-1,1)$; so $X_k=0$ for $k\ne0$, and $\psi$ extends over the disc, preserving the
canonical lattice. At $0$ and $\infty$ the canonical lattice is $\cE$, at $t_i$ it is $\cE^\sharp$. So $\psi$ is
a horizontal endomorphism of the analytic vector bundle $\cE^\sharp$ on $\PP^{1,\mathrm{an}}_K$; by rigid GAGA
\cite{FresnelvdPut} it is algebraic, and by Lemma~\ref{lem:irred} it is a constant $\gamma\in K^\times$.
Since $\varphi,\varphi'$ are defined over $\Qp$, so is $\gamma$.
\end{proof}

This is a special case of Kedlaya's uniqueness lemma \cite[Lemma~2.3.6]{Kedlaya19}, after Dwork
\cite{Dwork89}. Absolute irreducibility is needed there: an irreducible module over $\Qp(t)$ that splits
over a finite extension can carry Frobenius structures that differ by a non-scalar endomorphism.

\emph{Graded constants.} Let $p$ be odd with \cond{p}, let $\varphi$ be a Frobenius structure on $P\otimes A^\dagger_\Q$ for $\sigma_0$,
and let $\fz,\finf$ be its constants (Lemma~\ref{lem:frob-ct}). Let $D=\partial/\partial\log t$ on $K[[t]][\log t]$. It commutes with $\theta$,
which acts as $t\,\partial/\partial t+D$ there, and with the coefficients of $L$, so it maps solutions to solutions. Its kernel on the solutions
at $0$ is $Ky_0$ (Lemma~\ref{lem:operator}(3)), so it acts on them as a single nilpotent block, and they can be graded by powers of $\log t$:
$y_0,\dots,y_{m-1}$ with $y_k=y_0(\log t)^k/k!+\dots$, $Dy_k=y_{k-1}$ and $Dy_0=0$. Write
$y_j\circ\varphi=\sum_ka_{jk}\,y_k\circ\sigma_0$ with $a_{jk}\in K$. Since $\varphi$ extends over the disc of $0$ (\S\ref{ssec:charts}), $D(y\circ\varphi)=(Dy)\circ\varphi$,
while $\sigma_0^*\log t=p\log t$ gives $D(y\circ\sigma_0)=p\,(Dy)\circ\sigma_0$. Applying $D$ to the expansion of $y_j\circ\varphi$ gives
$a_{j-1,k-1}=p\,a_{jk}$ for $j,k\ge1$, and for $j=0$ it gives $a_{0k}=0$ for $k\ge1$. So $a_{jk}=a_{0,k-j}/p^j$ for $k\ge j$, and $a$ is lower
triangular with diagonal $\fz,\fz/p,\dots,\fz/p^{m-1}$; the first entry is the identity $y_0\circ\varphi=\fz\,y_0\circ\sigma_0$ of the proof of
Lemma~\ref{lem:frob-ct}. The same holds at $\infty$, with $s=1/t$ and the constant $\finf$: the substitution $y\mapsto t^{-1}y(-1/(c_0t))$ (proof of
Lemma~\ref{lem:irred}) shows that the solutions there lie in $s\,K[[s]][\log s]$ and that $\partial/\partial\log s$ acts on them as a single
nilpotent block with kernel $Ky_\infty$; $\varphi$ extends over the disc of $\infty$, where $\cE$ has the basis $\theta^if$ (\S\ref{ssec:charts});
$\sigma_0^*\log s=p\log s$; and $y_\infty\circ\varphi=\finf\,y_\infty\circ\sigma_0$ by the proof of Lemma~\ref{lem:frob-ct}.

\emph{Sign of $\kappa$ when $m=3$.} If $m=3$, then $\fz^2=\finf^2$, so $\kappa=\fz/\finf=\pm1$. Indeed, by Lagrange's identity, for functions
$u$ and $v$,
\[
  v\,Lu-u\,L^*v=\theta B(u,v),\qquad B(u,v)=\sum_{i+j\le m-1}c_{ij}\,\theta^iu\,\theta^jv,
\]
where $L^*$ is the adjoint of Lemma~\ref{lem:operator}(2), $c_{ij}\in\Qp[t]$ and $c_{m-1-j,j}=(-1)^j\Delta$: the term $\Delta\theta^m$ of $L$
contributes $\sum_j(-1)^j\theta^{m-1-j}u\,\theta^j(\Delta v)$, and the terms of lower order contribute only to $i+j\le m-2$. So $C=(c_{ij})$ has
determinant $\pm\Delta^m$. As $L^*=-L$ (Lemma~\ref{lem:operator}(2)), $B$ is constant on any two solutions of $L$. Let $b$ be the pairing on $P$
whose Gram matrix in the basis $\theta^ie$ is $G=C^{-1}$. It is defined and non-degenerate over $\Qp[t,1/\Delta]$, so $G$ and $\sigma_0(G)$ lie in
$\mathrm{GL}_m(A^\dagger_\Q)$. A solution $y$ is the horizontal functional $\theta^ie\mapsto\theta^iy$ on $P$; with $Y=(\theta^iy)_{i<m}$, put
$b^\vee(y,y')=Y\,C\,Y'^T=B(y,y')$, the dual pairing of $b$ on solutions. It is constant on solutions, and $P$ has a basis of power series solutions
with invertible Wronskian matrix at every point where $t\Delta\ne0$; so $b$ is horizontal.

The pairing $(w,w')\mapsto b(\varphi w,\varphi w')$ on $\sigma_0^*P\otimes A^\dagger_\Q$ is horizontal and non-degenerate, so it equals
$\sigma_0^*b(w,\psi w')$ for a horizontal automorphism $\psi$ of $\sigma_0^*P\otimes A^\dagger_\Q$. Then $\varphi\psi$ is again a Frobenius structure
for $\sigma_0$, so $\varphi\psi=\gamma\varphi$ with $\gamma\in\Qp^\times$ by Lemma~\ref{lem:unique}, that is, $\psi=\gamma$. With $A$ the matrix
of $\varphi$, $\varphi(\sigma_0^*\theta^ie)=\sum_jA_{ji}\,\theta^je$, this reads $A^TGA=\gamma\,\sigma_0(G)$. It holds over $A^\dagger_\Q$, hence
for the expansions on the punctured discs of $0$ and $\infty$, where $A$ is meromorphic ($\varphi$ extends over both discs) and $G$ is rational.
For a solution $y$, the solutions $y\circ\varphi$ and $y\circ\sigma_0$ of $\sigma_0^*P$ have the vectors $YA$ and $\sigma_0(Y)$, and the dual
pairing of $\sigma_0^*b$ has the matrix $\sigma_0(C)$. So
\begin{equation*}
  (\sigma_0^*b)^\vee(y\circ\varphi,y'\circ\varphi)=YA\,\sigma_0(C)\,A^TY'^T=\gamma\,b^\vee(y,y'),\qquad
  (\sigma_0^*b)^\vee(y\circ\sigma_0,y'\circ\sigma_0)=b^\vee(y,y'),
\end{equation*}
the first because $A\,\sigma_0(G)^{-1}A^T=\gamma G^{-1}$, the second because $b^\vee(y,y')\in K$ and $\sigma_0$ is $K$-linear. Next, $D$ is skew
for $b^\vee$: it is a derivation that commutes with $\theta$ and kills the coefficients $c_{ij}$, and the values of $b^\vee$ on solutions are
constants. With $Dy_k=y_{k-1}$ this gives $b^\vee(y_0,y_0)=-b^\vee(y_1,Dy_0)=0$ and $b^\vee(y_0,y_1)=-b^\vee(Dy_0,y_2)=0$. The pairing $b^\vee$
is non-degenerate on the solutions: with $W$ the matrix whose rows are the vectors $(\theta^iy_j)_{i<m}$ of $y_0,\dots,y_{m-1}$, the matrix $(b^\vee(y_j,y_k))=WCW^T$ has determinant $(\det W)^2\det C\ne0$, the
Wronskian $\det W$ being non-zero because the $y_j$ are linearly independent over $K$. Hence $b^\vee(y_0,y_2)\ne0$. Pairing
$y_0\circ\varphi=\fz\,y_0\circ\sigma_0$ with $y_2\circ\varphi=a_{20}\,y_0\circ\sigma_0+a_{21}\,y_1\circ\sigma_0+(\fz/p^2)\,y_2\circ\sigma_0$ gives
$\gamma\,b^\vee(y_0,y_2)=(\fz^2/p^2)\,b^\vee(y_0,y_2)$, so $\gamma=\fz^2/p^2$. The same reading at $\infty$, with $\partial/\partial\log s$, which
kills $c_{ij}\in\Qp[1/s]$, gives $\gamma=\finf^2/p^2$ for the same $\gamma$. This paragraph and the previous one use neither the reflection
formula nor the Lucas congruence.

\subsection{The reflected rule}\label{ssec:lifts}

The recurrence is symmetric under $n\mapsto-1-n$, because $\beta(-1-n)=(-1)^m\beta(n)$. This symmetry turns a rule into a
second rule. Write $x(n)=(S(n),S(n-1))^T$, and for an integer or an indeterminate $k$ put
\[
  M_k=\begin{pmatrix}\beta(k-1)/k^m&c_0(k-1)^m/k^m\\ 1&0\end{pmatrix},\qquad
  J=\begin{pmatrix}0&-c_0\\ 1&0\end{pmatrix},
\]
and $N_p(n)=M_{pn}M_{pn-1}\cdots M_{pn-p+1}$.
So $M_k=T(k)^{-T}$ with $T$ as in \eqref{eq:T}, the recurrence at $k-1$ reads $x(k)=M_kx(k-1)$ for every integer $k\ge1$, and hence $x(pn)=N_p(n)\,x(pn-p)$ for every integer $n\ge1$. The entries of $M_k$ and $N_p(n)$ are rational
functions; their only poles are at $k=0$, resp.\ at the points $n=i/p$, $0\le i\le p-1$. In particular they have no pole at the integers
$n\ge1$.

\begin{lemma}\label{lem:lifts}
Let $S$ be a symmetric row and $p$ a prime. Let $\mathbb D\subset\C_p$ be a finite union of open discs that contains the integers $n\ge0$ and is
stable under $n\mapsto-n$ and $n\mapsto n-1$; a function on $\mathbb D$ is analytic if it is a convergent power series on each of these discs. Let
$V$ be a $2\times2$ matrix of analytic functions on $\mathbb D$ such that
\begin{enumerate}
\item $V(n)M_n=N_p(n)V(n-1)$ for every $n\in\mathbb D$ at which $M_n$ and $N_p(n)$ have no pole;
\item $\det V$ has no zero on $\mathbb D$;
\item $V(0)=\diag(1,\kappa)$ for some $\kappa\in\C_p$.
\end{enumerate}
Then $\tilde V(n)=\det V(-n)^{-1}\,J^{-1}V(-n)J$ is analytic on $\mathbb D$, it satisfies \textup{(1)}, $\tilde V(0)=\diag(1,\kappa^{-1})$, and
$x(pn)=\tilde V(n)\,x(n)$ for every integer $n\ge0$.
\end{lemma}

\begin{proof}
By (2), $\kappa=\det V(0)\ne0$. Since $-n\in\mathbb D$ for $n\in\mathbb D$ and $\det V$ has no zero, $\tilde V$ is analytic on $\mathbb D$. The
identities below hold off a finite set of points (poles of the rational matrices and zeros of their determinants); where both sides are
analytic they extend by continuity, since the excluded points are isolated.

\emph{The recurrence reflected.} As rational functions of $k$,
\begin{equation*}
  M_{1-k}=-c_0\,J\,M_k^{-1}J^{-1}.
\end{equation*}
Indeed $\beta(-k)=(-1)^m\beta(k-1)$ gives $M_{1-k}=\bigl(\begin{smallmatrix}\beta(k-1)/(k-1)^m&c_0k^m/(k-1)^m\\1&0\end{smallmatrix}\bigr)$, while
$M_k^{-1}=\bigl(\begin{smallmatrix}0&1\\ k^m/(c_0(k-1)^m)&-\beta(k-1)/(c_0(k-1)^m)\end{smallmatrix}\bigr)$, and for an antidiagonal matrix
$A=\bigl(\begin{smallmatrix}0&a\\b&0\end{smallmatrix}\bigr)$ one has
\[
  A\begin{pmatrix}x_{11}&x_{12}\\x_{21}&x_{22}\end{pmatrix}A^{-1}=\begin{pmatrix}x_{22}&(a/b)\,x_{21}\\(b/a)\,x_{12}&x_{11}\end{pmatrix};
\]
with $A=J$, $a/b=-c_0$, this gives $-c_0JM_k^{-1}J^{-1}=M_{1-k}$ entry by entry. Now $N_p(1-n)=M_{1-k_1}M_{1-k_2}\cdots M_{1-k_p}$ with
$k_j=pn-p+j$, so
\[
  N_p(1-n)=(-c_0)^p\,J\,M_{pn-p+1}^{-1}M_{pn-p+2}^{-1}\cdots M_{pn}^{-1}J^{-1}=(-c_0)^p\,J\,N_p(n)^{-1}J^{-1}.
\]

\emph{The determinant.} $\det M_k=-c_0(k-1)^m/k^m$, and the product over $k=pn-p+1,\dots,pn$ telescopes:
$\det N_p(n)=(-c_0)^p(n-1)^m/n^m$. So (1) gives $\det V(n)=(-c_0)^{p-1}\det V(n-1)$ off finitely many points, hence on all of $\mathbb D$, and
with $1-n$ in place of $n$, $\det V(1-n)=(-c_0)^{p-1}\det V(-n)$.

\emph{$\tilde V$ satisfies \textup{(1)}.} The point $1-n=-(n-1)$ lies in $\mathbb D$, and (1) at $1-n$ reads $V(1-n)M_{1-n}=N_p(1-n)V(-n)$. Inserting
the two reflected identities,
\[
  -c_0\,V(1-n)\,JM_n^{-1}J^{-1}=(-c_0)^p\,JN_p(n)^{-1}J^{-1}\,V(-n).
\]
Multiply on the left by $N_p(n)J^{-1}$ and on the right by $JM_n$:
\[
  -c_0\,N_p(n)\,J^{-1}V(1-n)J=(-c_0)^p\,J^{-1}V(-n)J\,M_n .
\]
Divide by $(-c_0)^p\det V(-n)=-c_0\det V(1-n)$; the result is $N_p(n)\tilde V(n-1)=\tilde V(n)M_n$.

\emph{The value at $0$ and the rule.} $J^{-1}\diag(a,b)J=\diag(b,a)$, so $\tilde V(0)=\kappa^{-1}\diag(\kappa,1)=\diag(1,\kappa^{-1})$. For integers
$n\ge0$ put $y(n)=\tilde V(n)x(n)$. Then $y(0)=\tilde V(0)(1,0)^T=(1,0)^T=x(0)$. At an integer $n\ge1$ every factor in (1) for $\tilde V$ is analytic
($M_n$ and $N_p(n)$ have no pole there), so the identity holds for the values, and
\[
  y(n)=\tilde V(n)M_nx(n-1)=N_p(n)\tilde V(n-1)x(n-1)=N_p(n)\,y(n-1).
\]
As $x(pn)=N_p(n)x(pn-p)$, induction on $n$ gives $y(n)=x(pn)$.
\end{proof}

The lemma is used with $\mathbb D=\{|n|<p^{\rho_p}\}$ for odd $p$ (a disc of radius greater than $1$, so $|n-1|\le\max(|n|,1)$ keeps it stable) and
with the union $\{|n|<1\}\cup\{|n-1|<1\}$ of the two class discs at $p=2$ (stable under $n\mapsto-n$ because $|2|<1$). No analysis enters: the
lemma uses only the symmetry of $\beta$, the shift relation (1), $\det V\ne0$ and the value $V(0)$, which the rules of Theorems~\ref{thm:R}
and~\ref{thm:R2} satisfy.

\subsection{The reflection}\label{ssec:reflection}

Let $\rho(t)=-1/(c_0t)$. It exchanges $0$ and $\infty$, and $t_1$ and $t_2$, because
$\Delta(\rho(t))=-\Delta(t)/(c_0t^2)$ and $t_1t_2=-1/c_0$. As $c_0$ is a unit, $\rho\in\mathrm{PGL}_2(\Zp)$ is an
isometry for the chordal metric; it preserves $W_r$ and exchanges $D_1$ and $D_2$. Let
$\rho^*L=(-\theta)^m-\rho(t)\,\beta(-\theta)-c_0\rho(t)^2(1-\theta)^m$ be $L$ written in the coordinate $\rho(t)$ (note $\rho^*\theta=-\theta$).
From $\theta^m\circ t=t(\theta+1)^m$ and $\beta(-\theta-1)=(-1)^m\beta(\theta)$ one gets the operator identity
\[
  \rho^*L\circ t=(-1)^{m+1}(c_0t)^{-1}L .
\]
So $y\mapsto t^{-1}y\circ\rho$ maps solutions of $L$ to solutions, and dually $\rho^*e\mapsto te$ is a well defined horizontal
isomorphism $j\colon\rho^*P\to P$, since $\rho^*L\cdot(te)=(-1)^{m+1}(c_0t)^{-1}Le=0$; and $j\circ\rho^*j=-1/c_0$, because
$\rho^*j$ sends $e$ to $\rho(t)\,\rho^*e$. For a
section or form $\omega$ put $R\omega=j(\rho^*\omega)$. Since $\rho^*(dt/t)=-dt/t$ and
$\rho^*\theta=-\theta$, $R$ maps the complex $C(n)$ to $C(-n)$, and it preserves $\cE$, $\cE'$ and $\cE^\sharp$. On
$\Lambda$ it acts by a constant matrix:
\begin{equation}\label{eq:R}
  R\varepsilon_0=-\varepsilon_1,\qquad R\varepsilon_1=\varepsilon_0/c_0,\qquad
  R=\begin{pmatrix}0&1/c_0\\-1&0\end{pmatrix}.
\end{equation}
Indeed $\rho^*(e\,dt/t)=-\rho^*e\,dt/t\mapsto-te\,dt/t$, and $\rho^*(te\,dt/t)=(c_0t)^{-1}\rho^*e\,dt/t\mapsto c_0^{-1}e\,dt/t$.

\begin{theorem}[reflection formula]\label{thm:reflection}
In the setting of Theorem~\ref{thm:R}, for $p$ odd with \cond{p} and \frob{p}, one has $\kappa^2=1$ and,
on $|n|<p^{\rho_p}$,
\begin{equation}\label{eq:reflection}
  Q_{-1}(n)=\kappa\,c_0^{(p-1)n}\,P_0(-n),\qquad P_{-1}(n)=-\kappa\,c_0^{(p-1)n-1}\,Q_0(-n),
\end{equation}
\begin{equation}\label{eq:quadratic}
  P_0(n)\,P_0(-n)+c_0^{-1}\,Q_0(n)\,Q_0(-n)=1 .
\end{equation}
\end{theorem}

Here $c_0^{(p-1)n}=\exp\bigl(n\log c_0^{p-1}\bigr)$, as in Lemma~\ref{lem:det}, and $c_0^{(p-1)n-1}=c_0^{-1}c_0^{(p-1)n}$.

\begin{proof}
Let $\mathbb D=\{|n|<p^{\rho_p}\}$. As $p^{\rho_p}>1$, it contains $\Zp$ and is stable under $n\mapsto-n$ and $n\mapsto n-1$. The matrix $V$ of
Theorem~\ref{thm:R} is analytic on $\mathbb D$ and satisfies the three hypotheses of Lemma~\ref{lem:lifts}: (1) is the identity
$V(n)M_n=M_{pn}\cdots M_{pn-p+1}V(n-1)$, obtained by transposing and inverting \eqref{eq:Phi-T} (proof of Corollary~\ref{cor:second});
$\det V(n)=\kappa\,c_0^{(p-1)n}=\kappa\exp\bigl(n\log c_0^{p-1}\bigr)$ has no zero on $\mathbb D$; and $V(0)=\diag(1,\kappa)$. By the lemma,
$\tilde V(n)=\det V(-n)^{-1}\,J^{-1}V(-n)J$ is analytic on $\mathbb D$ and gives the rule \eqref{eq:rule} at every integer $n\ge0$.

So each row $(a,b)$ of $\tilde V-V$ consists of functions analytic on $\mathbb D\supset\{|n|\le1\}$ with $a(n)S(n)+b(n)S(n-1)=0$ for all integers
$n\ge0$. For the twelve rows at the primes with \cond{p}, except $\varepsilon$ at $3$, Lemma~\ref{lem:U} gives $a=b=0$
(Corollary~\ref{cor:unique}); its hypothesis on the residues of $S(0),\dots,S(p-1)$ is verified after it, by an argument from the
recurrence for $p>m+2$ and, for $p\le m+2$, from the residues listed in the table there. For $\varepsilon$ at $3$, Theorem~\ref{thm:norel} gives $a=b=0$ (Corollary~\ref{cor:unique-all}). Neither uses the
present theorem. Lemma~\ref{lem:U} uses only residues modulo $p$ and Quoted result~\ref{q:lucas}. Theorem~\ref{thm:norel} uses $\kappa=\pm1$,
which for the rows of order three is the paragraph ``Sign of $\kappa$ when $m=3$'' in \S\ref{ssec:unique}; it reads the constant of the
horizontal pairing on $P$ at $0$ and at $\infty$.

Hence $\tilde V=V$, that is, $V(-n)=\det V(-n)\,JV(n)J^{-1}$ on $\mathbb D$. Replacing $n$ by $-n$ and multiplying out with the rule for
antidiagonal matrices in the proof of Lemma~\ref{lem:lifts},
\[
  V(n)=\kappa\,c_0^{(p-1)n}\,JV(-n)J^{-1}=\kappa\,c_0^{(p-1)n}\begin{pmatrix}Q_{-1}(-n)&-c_0P_{-1}(-n)\\-c_0^{-1}Q_0(-n)&P_0(-n)\end{pmatrix}.
\]
The second row is \eqref{eq:reflection}. Also $\tilde V(0)=V(0)$ reads $\diag(1,\kappa^{-1})=\diag(1,\kappa)$, so $\kappa^2=1$. Inserting
\eqref{eq:reflection} in $\det V(n)=P_0(n)Q_{-1}(n)-Q_0(n)P_{-1}(n)=\kappa c_0^{(p-1)n}$ gives \eqref{eq:quadratic}.
\end{proof}

The first row of the identity, $P_0(n)=\kappa c_0^{(p-1)n}Q_{-1}(-n)$, is \eqref{eq:reflection} at $-n$, since $\kappa^2=1$; and its determinant
gives $\det V(n)\det V(-n)=1$, which is $\kappa^2=1$ again.

\begin{remark}[the geometric form]\label{rem:first-reflection}
(1) With $\Phi=p\fz V^{-T}$ as in Theorem~\ref{thm:R} and $R$ the matrix \eqref{eq:R} of the reflection on $\Lambda$, one has $J=-R^{-T}$, and the
identity in the proof becomes
\begin{equation}\label{eq:R-Phi}
  R\,\Phi(n)\,R^{-1}=\kappa\,c_0^{-(p-1)n}\,\Phi(-n).
\end{equation}
So the reflection $\rho$, acting on cohomology, intertwines $F(n)$ and $F(-n)$ up to the factor $\kappa c_0^{-(p-1)n}$. A direct proof of
\eqref{eq:R-Phi}, by conjugating the Frobenius lifts with $\rho$, would need that the map $F(n)$ of \S\ref{ssec:gluing} does not depend on the
lifts, for every $n$ in the disc, and that the conjugated structure agrees with $\kappa\varphi$ after transport on every chart. The proof
above needs neither.

(2) The proof uses only the symmetry of the recurrence, the shift relation, $\det V\ne0$, the value $V(0)$ and the uniqueness of the rule. This is why the same
argument works at $p=2$, where the rule is known only class by class (Theorem~\ref{thm:R2}(3)).
\end{remark}

\subsection{The constant}\label{ssec:kappa}

\begin{proposition}\label{prop:kappa}
Let $S$ be a symmetric row and $p$ an odd prime with \cond{p}.
\begin{enumerate}
\item $\kappa=\pm1$.
\item If $m=3$, then $\kappa=\leg{-c_0}p$.
\item $\kappa\equiv S(p-1)\pmod p$.
\item If $m=2$, then $\kappa=1$ for $A$ and $D$, $\kappa=\leg{-3}p$ for $B$, $C$ and $F$, and $\kappa=\leg{-1}p$ for $E$.
\end{enumerate}
\end{proposition}

By Theorem~\ref{thm:frob}, \frob{p} holds at all these primes, so the proposition is unconditional. The constant
$\kappa=\fz/\finf$ of Theorem~\ref{thm:R} does not depend on the choice of $\varphi$: by Lemma~\ref{lem:unique} another choice is
$\gamma\varphi$ with $\gamma\in\Qp^\times$, which multiplies $\fz$ and $\finf$ by $\gamma$. The
congruences for $S(p-1)$ in the proof of (4) are known for $B,C,E,F$ at $p\ge5$ \cite[Lemma~8.2]{PinedaMontoya}
(Remark~\ref{q:pm}), for $B$ and $F$ also \cite[Corollary~3.1]{SunZH}.

\begin{proof}
(1) is Theorem~\ref{thm:reflection}. For $m=3$ it is also the paragraph ``Sign of $\kappa$ when $m=3$'' in \S\ref{ssec:unique}, which
does not use Quoted result~\ref{q:lucas}.

(2) Let $\omega_0=e\wedge\theta e\wedge\theta^2e$, a basis of $\det P$. By Lemma~\ref{lem:operator}(1) the trace of $\theta$ on
$P$ is $-\frac32\theta(\Delta)/\Delta$, so $\Delta^{3/2}\omega_0$ is horizontal wherever a branch is chosen. Write
$\det\varphi(\sigma_0^*\omega_0)=g\,\omega_0$ with $g\in A^\dagger_\Q$. With the graded solutions $y_0,y_1,y_2$ at $0$ and the matrix $a$ of
the paragraph ``Graded constants'' in \S\ref{ssec:unique}, $a$ is triangular with diagonal $\fz,\fz/p,\fz/p^2$. Taking the determinant of
the pairings $\langle\varphi\sigma_0^*\theta^ie,y_j\rangle=\sum_ka_{jk}\sigma_0^*\langle\theta^ie,y_k\rangle$ gives
$g\cdot W=\det(a)\cdot\sigma_0^*W$ for the Wronskian $W=\det(\theta^iy_j)$. Now $W=\Delta^{-3/2}$ with the branch that is $1$ at
$t=0$. Hence
\[
  g=\frac{\fz^3}{p^3}\,\chi^3,\qquad \chi=\Delta(t)^{-(p-1)/2}\,g_1^{-1/2},\qquad g_1=\frac{\Delta(t^p)}{\Delta(t)^p},
\]
where $\chi$ is the square root of $\Delta(t)/\Delta(t^p)$ that is $1$ at $t=0$. Here $g_1-1=p\,h/\Delta(t)^p$ with $h$ integral, so
$|g_1-1|\le|p|$ on $U_p$ and $|g_1-1|\le|p|\lambda^{-p}<1$ on the part $|t|\le1$ of the strict neighbourhood if $\lambda>p^{-1/p}$, which we may
assume. So the binomial series for $g_1^{-1/2}$ converges, and $\Delta^{-(p-1)/2}$ is a rational function because $p$ is odd. The identity
for $g$ is proved near $0$, where the $y_k$ converge. Both sides are analytic on the strict neighbourhood, which is connected, so it holds
there, in particular on $1<|t|\le1/\lambda$.
The same computation at $\infty$, with the solutions $y_\infty,\dots$ and the constant $\finf$, gives
$g=\finf^3p^{-3}\chi_\infty^3$ on the annulus $1<|t|\le1/\lambda$ of the strict neighbourhood, where $\chi_\infty=w(t)/w(t^p)$ and
$w(t)=t\,(1+\ell/(c_0t)-1/(c_0t^2))^{1/2}$, the binomial series converging on $|t|>1$ as $p$ is odd; $\chi_\infty^2=\Delta(t)/\Delta(t^p)$ and
$\chi_\infty\sim t^{-(p-1)}$ at $\infty$. The function $\chi$ is defined on $|t|>1$ as well, since there
$\Delta(t^p)=\Delta(t)^p+p\,h(t)$ with $\deg h\le2p$ and $|\Delta(t)|=|t|^2$, so $|g_1-1|\le|p|$. At $\infty$, $\Delta(t)\sim-c_0t^2$ and
$g_1\to(-c_0)^{1-p}$, so $g_1^{-1/2}\to$ the square root of $(-c_0)^{p-1}$ that is $\equiv1\pmod p$, which is
$\leg{-c_0}p(-c_0)^{(p-1)/2}$ by Euler's criterion. Hence $\chi\sim\leg{-c_0}p\,t^{-(p-1)}$. On the connected region $|t|>1$ the ratio
$\chi/\chi_\infty$ has square $1$, so it is the constant $\leg{-c_0}p$; comparing the two expressions for $g$ on the annulus gives
$\fz^3\leg{-c_0}p=\finf^3$. So
$\kappa^3=\leg{-c_0}p$, and with (1), $\kappa=\kappa^3=\leg{-c_0}p$.

(3) First, $p\nmid S(p-1)$. The recurrence at $n=p-1$ reads $p^mS(p)=\beta(p-1)S(p-1)+c_0(p-1)^mS(p-2)$, so
$\beta(p-1)S(p-1)+c_0(p-1)^mS(p-2)\equiv0\pmod p$. If $p\mid S(p-1)$, then $p\mid S(p-2)$, as $c_0(p-1)^m$ is a unit. For
$1\le n\le p-2$ the recurrence at $n$ reads $c_0n^mS(n-1)=(n+1)^mS(n+1)-\beta(n)S(n)$ with $c_0n^m$ a unit, so $p\mid S(n+1)$ and
$p\mid S(n)$ give $p\mid S(n-1)$; descending from $n=p-2$ we reach $p\mid S(0)=1$, a contradiction.
The rule at $n=p^k$ gives $S(p^{k+1}-1)=P_{-1}(p^k)S(p^k)+Q_{-1}(p^k)S(p^k-1)$. By Quoted result~\ref{q:lucas},
$S(p^k-1)\equiv S(p-1)^k$, a unit, and $S(p^k)$ is an integer (\S\ref{ssec:rows}). Since $V$ is continuous at $0$ with
$V(0)=\diag(1,\kappa)$, $P_{-1}(p^k)\to0$ and $Q_{-1}(p^k)\to\kappa$, so the ratio $S(p^{k+1}-1)/S(p^k-1)$ tends to $\kappa$. Since
$p^{k+1}-1=p(p^k-1)+(p-1)$, Quoted result~\ref{q:lucas} gives $S(p^{k+1}-1)\equiv S(p^k-1)S(p-1)$, so the ratio lies in
$S(p-1)+p\Zp$ for every $k$, and so does $\kappa$.

(4) By (3) it suffices to compute $S(p-1)$ modulo $p$. Put $h=(p-1)/2$ and use
$\binom{p-1}k\equiv(-1)^k$ and $\binom{2k}k\equiv(-4)^k\binom hk$ modulo $p$ for $k<p$ (the second because
$-\frac12\equiv h$ and $\binom{2k}k=(-4)^k\binom{-1/2}k$; both sides vanish for $h<k<p$). The binomial forms below are
those of \cite[Table~1]{MalikStraub} (\S\ref{ssec:rows}); for $F$ the table gives $\sum_{k,l}(-1)^k8^{n-k}\binom nk\binom kl^3$.
\begin{itemize}
\item $A(n)=\sum_k\binom nk^3$: $A(p-1)\equiv\sum_{k=0}^{p-1}(-1)^k=1$.
\item $D(n)=\sum_k\binom nk^2\binom{n+k}k$: for $1\le k\le p-1$, $\binom{p-1+k}k$ is divisible by $p$, so
$D(p-1)\equiv1$.
\item $C(n)=\sum_k\binom nk^2\binom{2k}k$: $C(p-1)\equiv\sum_{k\le h}(-4)^k\binom hk=(-3)^h\equiv\leg{-3}p$.
\item $E(n)=\sum_k\binom nk\binom{2k}k\binom{2n-2k}{n-k}$: at $n=p-1$ only $k=h$ survives, and
$E(p-1)\equiv(-1)^h\bigl((-4)^h\bigr)^2=(-1)^h4^{p-1}\equiv\leg{-1}p$.
\item $B(n)=\sum_k(-1)^k3^{n-3k}\binom n{3k}\binom{2k}k\binom{3k}k$: modulo $p$,
\[B(p-1)\equiv\sum_{3k\le p-1}27^{-k}\frac{(3k)!}{k!^3}=\sum_k\binom{-1/3}k\binom{-2/3}k.\]
Let $r_1,r_2\in[0,p-1]$ be the
residues of $-\frac13,-\frac23$; then $r_1+r_2=p-1$, the terms with $3k>p-1$ vanish modulo $p$, and Vandermonde gives
$\binom{p-1}{r_2}\equiv(-1)^{r_2}$. For $p\equiv1\pmod3$, $r_2=\frac{2(p-1)}3$ is even; for $p\equiv2\pmod 3$, $r_2=\frac{p-2}3$
is odd. So $B(p-1)\equiv\leg{-3}p$.
\item $F(n)=\sum_k(-1)^k8^{n-k}\binom nkA(k)$, so $F(n)$ is the constant term of $(8-L)^n$ with
$L=(1+x)(1+y)(x+y)/(xy)$, whose powers have the Franel numbers as constant terms: the constant term of $L^k$ is the
coefficient of $x^ky^k$ in $(1+x)^k(1+y)^k(x+y)^k$, which is $\sum_c\binom kc\binom k{k-c}\binom kc=A(k)$ (take $x^cy^{k-c}$ from the last factor,
$x^{k-c}$ from the first and $y^c$ from the second). Put
$G=(1+x)(1+y)(x+y)-8xy=xy(L-8)$, of degree $2$ in each variable and total degree $3$, and sum $G^{p-1}$ over
$\Fp^2$. On one hand the sum is $p^2-N\equiv-N$, where $N$ is the number of zeros of $G$ in $\Fp^2$. On the other
hand $\sum_{x,y}x^iy^j\equiv1$ if $i,j$ are positive multiples of $p-1$ and $\equiv0$ otherwise, and only three such
monomials occur in $G^{p-1}$: $(xy)^{p-1}$, with coefficient the constant term of $(L-8)^{p-1}$, which is $F(p-1)$, and
$x^{2p-2}y^{p-1}$, $x^{p-1}y^{2p-2}$, with coefficient $1$ (the coefficient of $x^2$ in $G$ is $1+y$). So $F(p-1)\equiv-N-2$.
To count $N$: $G_x-G_y=(x-y)(8-x-y)$; on $x+y=8$, $G=72$, and on $x=y$, $G=2x(x-1)^2$ and $G_x=(3x-1)(x-1)$. So for
$p\ge5$ the only singular point of the projective cubic $G=0$ is $(1,1)$, where
$G=2(u^2-uv+v^2)+uv(u+v)$ with $u=x-1$, $v=y-1$: an ordinary node, with tangents defined over $\Fp$ if and only if
$\leg{-3}p=1$. The three points at infinity, $xy(x+y)=0$, are smooth. A cubic whose only singular point is an
ordinary node is irreducible and has $p+1-\leg{-3}p$ points over $\Fp$. Hence $N=p-2-\leg{-3}p$ and
$F(p-1)\equiv\leg{-3}p$.\qedhere
\end{itemize}
\end{proof}

The identities used in the point count for $F$ were checked in exact arithmetic, and the count itself for
$5\le p<400$. A heuristic fits all six values: if the reflection $\rho$ lifts to an isogeny of degree $N$ of the elliptic family of
Table~\ref{tab:weierstrass}, one expects $\kappa=\leg{-cN}p$; with $N=2,3,6$ for $A,C,F$, a square for $B,D$, and $2$
or $8$ for $E$, this reproduces the six characters. The degrees were chosen to fit, so this is not
evidence.

For $m=3$, (2) and (3) give $S(p-1)\equiv\leg{-c_0}p\pmod p$ for the six partners: $\leg{-3}p$ for $\zeta$,
$\leg5p$ for $\eta$, and $1$ for $\gamma,\delta,\alpha,\varepsilon$. Congruences of this kind are in the literature on
supercongruences; we claim nothing new about them. A second proof of (2), without Theorem~\ref{thm:reflection} and
valid also at $p=2$, is Proposition~\ref{prop:kappa-sym}.

% ======================================================================
\section{Cooper's rows}\label{sec:cooper}
% ======================================================================

In this section $S$ is one of $s_7,s_{10},s_{18}$, with the recurrence \eqref{eq:cooper-rec}, and $p$ is a
prime with \cond{p}. The proof of Theorem~\ref{thm:R} goes through after one change, the lattice at
$\infty$, and it yields three facts with no analogue for the symmetric rows: a zero of $Q_d$ at
$n=\nu$, a determinant with Morita's $p$-adic gamma function $\Gamma_p$, and a constant $\kappa$ that is
$\pm p$.

\subsection{Why the lattice changes}

By \eqref{eq:at-infinity} the residue of $\theta$ on $\cE$ at $\infty$ has the eigenvalues $0,\nu,-\nu$. In a
frame of eigenvectors a horizontal Frobenius is, in each direction, a constant times
$s^{p\rho-\rho'}$ with $s\frac d{ds}$-eigenvalues $\rho,\rho'$; on $\cE$ one of these powers is
$s^{-(p-1)\nu}$ or $s^{-(p+1)\nu}$, a pole. The cure is the canonical lattice. Let $\cE_\nu\subset\cE$ be
the subsheaf of sections whose value at $\infty$ lies in the image of $\Res_\infty(\theta)-\nu$. Near
$\infty$ it is spanned by
\[
  e=sf,\qquad (\theta-\nu)f,\qquad \theta(\theta-\nu)f ,
\]
it contains $s\cE$ with $\cE/\cE_\nu$ of length one, and $s\frac d{ds}=-\theta$ has the residue eigenvalues
$0,\nu,1-\nu$ on it, all in $[0,1)$. Away from $\infty$ we keep $\cE$, and near $t_1,t_2$ we may pass to
$\cE^\sharp$ by Lemma~\ref{lem:sharp}. Let $\cE'_\nu=(\cE_\nu+\theta\cE_\nu)\frac{dt}t$, $C_\nu(n)$ the complex
$\cE_\nu\to\cE'_\nu$ with differential $\theta-n$, and $\Lambda_\nu(n)=\mathbb H^1(\PP^1,C_\nu(n))$.

\begin{lemma}\label{lem:states-cooper}
$H^1(\cE_\nu)=H^1(\cE'_\nu)=0$; $H^0(\cE_\nu)$ has the basis $\theta^je$ $(j\le2)$, $\theta^j(\theta-\nu)f$ $(j\le1)$,
and $H^0(\cE'_\nu)$ the basis $\theta^je\frac{dt}t$ $(j\le3)$, $\theta^j(\theta-\nu)f\frac{dt}t$ $(j\le2)$. For every $n$,
$\Lambda_\nu(n)$ is free on
\[
  \varepsilon_0=\bigl[e\,\tfrac{dt}t\bigr],\qquad \varepsilon_1^\nu=\bigl[(\theta-\nu)f\,\tfrac{dt}t\bigr],
\]
and $\ct_J(\varepsilon_0)=S(J)$, $\ct_J(\varepsilon_1^\nu)=(J-\nu)\,S(J-1)$.
\end{lemma}

\begin{proof}
$\cE_\nu\supset s\cE\cong\cO^3$, so $\cE_\nu$ is a sum of line bundles of degree $\ge0$, of total degree $2$;
$\cE'_\nu$ has degree $4$ and the same property. So the $H^1$ vanish and $h^0=5$, $7$. The listed sections
are independent by the argument of Lemma~\ref{lem:states}. The relations
$[\theta^{j+1}e\frac{dt}t]=n[\theta^je\frac{dt}t]$ and $[\theta^{j+1}(\theta-\nu)f\frac{dt}t]=n[\theta^j(\theta-\nu)f\frac{dt}t]$ are
five independent relations among seven elements. Finally $(\theta-\nu)(ty_0)=\sum(J-\nu)S(J-1)t^J$.
\end{proof}

In $\Lambda(n)$ of Section~\ref{sec:symmetric} (defined with the same formulas) one has
$\varepsilon_1^\nu=(n-\nu)\varepsilon_1$. The factor $J-\nu$ is the source of the zero of $Q_d$ below.

\subsection{The theorem}

\begin{theorem}\label{thm:Rprime}
Let $S$ be a Cooper row and $p$ a prime with \cond{p} and \frob{p}. There is a matrix $\Psi(n)$ of
functions analytic on $|n|<p^{\rho_p}$ with the following properties.
\begin{enumerate}
\item For all integers $n\ge0$,
\begin{align*}
  S(pn)&=\Psi_{00}(n)S(n)+(n-\nu)\Psi_{10}(n)S(n-1),\\
  (pn-\nu)S(pn-1)&=\Psi_{01}(n)S(n)+(n-\nu)\Psi_{11}(n)S(n-1).
\end{align*}
\item $\det\Psi(n)=\kappa\,c_0^{(p-1)n}\,G(0)/G(n)$ with
$G(n)=\Gamma_p(pn)^2/\bigl(\Gamma_p(pn+\nu)\Gamma_p(pn+1-\nu)\bigr)$, and $\Psi(0)=\diag(1,\kappa)$. Part of
the statement is that $G$, defined on $\Zp$, extends to an analytic function without zeros on the disc.
\item $\kappa=\epsilon\,p$, where $\epsilon=\leg{-c_0}p\chi_N(p)$ and $\chi_N(p)=\pm1$ for $p\equiv\pm1\pmod N$.
So $\epsilon=1$ for $s_7$ and $s_{10}$, and $\epsilon=\leg{-3}p$ for $s_{18}$.
\item For each digit $-1\le d\le p-1$ there are $P_d,Q_d$, analytic on the disc, with
$S(pn+d)=P_d(n)S(n)+Q_d(n)S(n-1)$ for all $n\ge0$, such that $Q_d(\nu)=0$, $Q_d(0)=0$ for $d\ge0$, and
$Q_{-1}(0)=\epsilon p$.
\end{enumerate}
\end{theorem}

Part (4) is an existence statement for the functions the proof constructs. They are unique
(Corollary~\ref{cor:unique-all}); the argument of \S\ref{ssec:uniqueness} does not give this, since it needs $p\nmid S(p-1)$, and
here $p\mid S(p-1)$ (checked for $p\le53$), so \S\ref{ssec:uniq2} uses a different one. In the notation of Theorem~\ref{thm:R}, $P_0=\Psi_{00}$, $Q_0=(n-\nu)\Psi_{10}$,
$P_{-1}=\Psi_{01}/(pn-\nu)$, $Q_{-1}=(n-\nu)\Psi_{11}/(pn-\nu)$.

\begin{corollary}\label{cor:second-cooper}
Let $S^\sharp$ be the solution on $n\ge1$ with $S^\sharp(0)=0$, $S^\sharp(1)=1$. There is $\lambda\in\Qp$ with
$\mu S^\sharp(pn+d)+\lambda S(pn+d)=P_d(n)S^\sharp(n)+Q_d(n)S^\sharp(n-1)$ for all $n\ge1$ and all $d$, where
$\mu=p\kappa=\epsilon p^2$.
\end{corollary}

\subsection{Proof}

The points $0,t_1,t_2$, the cover and the gluing are treated exactly as in \S\S\ref{ssec:charts}--\ref{ssec:gluing};
$t_1,t_2$ are rational for these rows.

\emph{Frobenius at $\infty$.} By Lemma~\ref{lem:operator} the only singular point in the disc $|s|<1$ is
$s=0$: the other two roots of $s^2-\ell s-c_0$ are units. The exponents $0,\nu,1-\nu$ of $\cE_\nu$ are in
$\Q\cap\Zp$ because $p\nmid N$. So Lemma~\ref{lem:frame} gives a frame $v_0,v_\nu,v_{1-\nu}$ of $\cE_\nu$ on the
disc with $s\frac d{ds}v_\rho=\rho v_\rho$, and \eqref{eq:frob-in-frame} gives
\begin{equation}\label{eq:frob-infinity-cooper}
  \varphi(\sigma_0^*v_\rho)=\kappa_\rho\,s^{\lfloor p\rho\rfloor}\,v_{\{p\rho\}},\qquad\rho\in\{0,\nu,1-\nu\},\quad\kappa_\rho\ne0 ,
\end{equation}
where $\{p\rho\}$, the fractional part, is again in $\{0,\nu,1-\nu\}$ because $p\equiv\pm1\pmod N$. So
$\varphi$ maps $\sigma_0^*\cE_\nu$ into $\cE_\nu$ on the disc of $\infty$. It need not be invertible at
$s=0$; this is harmless, because only the induced map on $\Lambda_\nu$ is used and Step~5 below proves it
invertible. (For $s_{10}$ at $p=3$, $\lfloor p\nu\rfloor=0$ and the value at $s=0$ has rank $2$; nothing
below depends on the rank.) As in Proposition~\ref{prop:F} we get $F(n)\colon\Lambda_\nu(n)\to\Lambda_\nu(pn)$
with an analytic matrix $\Phi_\nu(n)$ in the basis $\varepsilon_0,\varepsilon_1^\nu$.

\emph{Constant terms.} At $0$ the argument of Lemma~\ref{lem:frob-ct} gives
$p\fz\,(S(J),(J-\nu)S(J-1))=(S(pJ),(pJ-\nu)S(pJ-1))\,\Phi_\nu(J)$ for all integers $J$. At $\infty$ let
$y_\infty=a_1s+a_2s^2+\cdots$ be the solution of exponent $1$; up to a constant it is the only solution
that is single-valued near $\infty$, also after pull-back, since the other exponents $1\pm\nu$ are not
integers. So $y_\infty\circ\varphi=\finf\,\sigma_0^*y_\infty$ with $\finf=\kappa_0\ne0$. The functional
$\omega\mapsto[s^0]\langle\omega,y_\infty\rangle$ on $\Lambda_\nu(0)$ takes the values $0$ on $\varepsilon_0$ and
$-\nu a_1\ne0$ on $\varepsilon_1^\nu$, and $\ct_0$ takes the values $1$ and $0$. As in
Lemma~\ref{lem:frob-ct}, $\Phi_\nu(0)=\diag(p\fz,p\finf)$.

\emph{The determinant.} Multiplication by $t$ creates a simple pole at $\infty$ on $\cE_\nu$. For $k\ge0$
let $\Lambda_{\nu,k}(n)$ be defined like $\Lambda_\nu(n)$ with poles of order at most $k$ allowed at
$\infty$. On the part with a pole of order exactly $j$ the operator $\theta-n$ acts with the eigenvalues
$j-n$, $j-\nu-n$, $j-1+\nu-n$, so $\Lambda_\nu(n)\to\Lambda_{\nu,k}(n)$ is an isomorphism unless $n$ is
one of $j,\ j-\nu,\ j-1+\nu$ with $1\le j\le k$. For $k=1$ at $n$, and for $k=p$ at $pn$, the only such
points in the disc are $n=1,\nu,1-\nu$. Away from them $t\colon\Lambda_\nu(n-1)\to\Lambda_\nu(n)$ has the
matrix (columns: images of $\varepsilon_0,\varepsilon_1^\nu$; computed from $Le=0$ as in \eqref{eq:T})
\[
  T_\nu(n)=\begin{pmatrix}0&\dfrac{n^3}{c_0(n-1)(n-1+\nu)}\\[2mm]\dfrac1{n-\nu}&\dfrac{-\beta(n-1)}{c_0(n-1)(n-1+\nu)(n-\nu)}\end{pmatrix},
\]
\[
  \det T_\nu(n)=\frac{-n^3}{c_0(n-1)(n-\nu)(n-1+\nu)},
\]
and $\Phi_\nu(n)T_\nu(n)=T_\nu(pn)\cdots T_\nu(pn-p+1)\Phi_\nu(n-1)$ as meromorphic functions. Let
$g=\det\Phi_\nu$. In $\prod_{i=0}^{p-1}\det T_\nu(pn-i)$ each of the linear forms $n$, $n-1$, $n-\nu$, $n-1+\nu$
contributes exactly one factor divisible by $p$, namely $pn$, $p(n-1)$, $p(n-\nu')$, $p(n-(1-\nu)')$, where
$x'$ is Dwork's prime ($px'-x\in\{0,\dots,p-1\}$). As $p\equiv\pm1\pmod N$, $\{\nu',(1-\nu)'\}=\{\nu,1-\nu\}$, and these
four factors cancel against $\det T_\nu(n)$:
\[
  \frac{g(n)}{g(n-1)}=c_0^{1-p}\,\frac{U(n)^2}{W_\nu(n)W_{1-\nu}(n)}=c_0^{1-p}\,\frac{G(n)}{G(n-1)},
\]
where
\[
  U(n)=\prod_{i=1}^{p-1}(pn-i),\qquad W_x(n)=\!\!\prod_{\substack{0\le i\le p-1\\ p\nmid i+x}}\!\!(pn-i-x).
\]
The second equality is the functional equation $\Gamma_p(y+1)=-y\Gamma_p(y)$ for $p\nmid y$ and
$\Gamma_p(y+1)=-\Gamma_p(y)$ for $p\mid y$. Hence $g(n)c_0^{(p-1)n}G(0)=g(0)G(n)$ for all integers $n\ge0$, and
on $\Zp$ by continuity; this is the analytic continuation of $G$. The zeros of $U,W_\nu,W_{1-\nu}$ have
$|n|=p$, so the relation $g(n)/g(n-1)=c_0^{1-p}U^2/(W_\nu W_{1-\nu})$ holds at every point of the disc. A
zero $n_0$ of $g$ would give zeros at all $n_0+k$, $k\in\Z$, which lie in a closed subdisc; so $g\equiv0$,
contradicting $g(0)=p^2\fz\finf$. Therefore $\Phi_\nu$ is invertible, $\Psi=p\fz\,\Phi_\nu^{-1}$ is analytic,
and (1), (2) hold with $\kappa=\fz/\finf$: in row vectors, $(S(pn),(pn-\nu)S(pn-1))=(S(n),(n-\nu)S(n-1))\,\Psi(n)$.

\emph{The constant.} By Lemma~\ref{lem:operator}(2), $L^*=-L$, so $P$ is self-dual: there is a
non-degenerate horizontal pairing $b$ on $P$. Every horizontal endomorphism $h$ of $P$ over $A^\dagger_\Q$ is
a scalar: its characteristic polynomial has constant coefficients; in the frame at $0$ it commutes
with the single nilpotent block $N_0$ of the residue, so it has a single eigenvalue $q$; in the frame
at $\infty$, by \eqref{eq:frob-in-frame} with $p=1$, it is diagonal, hence equal to $q$ there, hence
everywhere. So $b$ is unique up to a scalar; it is symmetric, since its transpose is $\pm b$ and rank $3$
admits no non-degenerate alternating form. Hence $b(\varphi x,\varphi y)=\gamma\,\sigma_0^*b(x,y)$ for a
constant $\gamma$. At $0$, $N_0\varphi=p\varphi N_0$, so $\varphi$ acts by $\fz,\fz/p,\fz/p^2$ on the graded
pieces of the filtration by images of $N_0$; $b$ pairs the first with the last, so $\gamma=\fz^2/p^2$.
At $\infty$, $b(v_\rho,v_{\rho'})$ is a constant times a power of $s$, so the only non-zero values are
$b(v_0,v_0)$ (a constant) and $b(v_\nu,v_{1-\nu})$ (a constant times $s$). With
\eqref{eq:frob-infinity-cooper} this gives $\kappa_0^2=\gamma$ and $\kappa_\nu\kappa_{1-\nu}=\gamma$, using
$\lfloor p\nu\rfloor+\lfloor p(1-\nu)\rfloor=p-1$. So $\finf=\pm\fz/p$; the determinant fixes the sign.

The coefficient of $\theta^2$ in $L$ is $\frac32\theta(\Delta)$ relative to $\Delta\theta^3$, so on
$\omega=e\wedge\theta e\wedge\theta^2e$ one has $\theta\omega=-\frac32\frac{\theta\Delta}\Delta\omega$, and
horizontality of $\det\varphi$ gives
\[
  \det\varphi(\sigma_0^*\omega)=\frac{\fz^3}{p^3}\,\Delta(t)^{-3(p-1)/2}\Bigl(\frac{\Delta(t)^p}{\Delta(t^p)}\Bigr)^{3/2}\omega ,
\]
where the square root is given by the binomial series (it converges since $\Delta(t)^p\equiv\Delta(t^p)$
mod $p$ and $p$ is odd) and is one analytic function on a connected region containing $U_p$ and the
discs of $0$ and $\infty$; the constant is the value at $t=0$. As $s\to0$, $\Delta(t)=-c_0t^2(1+O(s))$, and
the square root tends to the square root of $(-c_0)^{p-1}$ that is $\equiv1$ modulo $p$, which is
$\leg{-c_0}p(-c_0)^{(p-1)/2}$ by Euler's criterion. So the right side is
$\frac{\fz^3}{p^3}\leg{-c_0}p s^{3(p-1)}(1+O(s))\omega$. On the other hand $\omega=s^2m(s)\,v_0\wedge v_\nu\wedge v_{1-\nu}$
with $m(0)\ne0$, and by \eqref{eq:frob-infinity-cooper} Frobenius multiplies $v_0\wedge v_\nu\wedge v_{1-\nu}$ by
$\chi_N(p)\kappa_0\kappa_\nu\kappa_{1-\nu}s^{p-1}$, the sign being that of the permutation $\rho\mapsto\{p\rho\}$.
So $\det\varphi(\sigma_0^*\omega)=\chi_N(p)\kappa_0\gamma\,s^{3(p-1)}\frac{m(s^p)}{m(s)}\omega$. Comparing at $s=0$:
\[
  \chi_N(p)\,\finf\,\frac{\fz^2}{p^2}=\frac{\fz^3}{p^3}\leg{-c_0}p,\qquad\text{so}\qquad \finf=\epsilon\,\frac{\fz}p,\quad \kappa=\frac{\fz}{\finf}=\epsilon p .
\]

\emph{Digits.} For $d\ge1$ the recurrence gives $S(pn+d)=u_d(pn)S(pn)+w_d(pn)S(pn-1)$ with rational
functions whose denominators are products of $(x+j)^3$, $1\le j\le d$, and with $w_d(x)$ divisible by
$x(x^2-\nu^2)$. On the disc $pn+j$ and $pn-\nu$ are units. So $P_d=u_d(pn)\Psi_{00}+w_d(pn)\Psi_{01}/(pn-\nu)$ and
$Q_d=(n-\nu)\bigl[u_d(pn)\Psi_{10}+w_d(pn)\Psi_{11}/(pn-\nu)\bigr]$ are analytic and $Q_d(\nu)=0$; the values at $0$
follow from $\Psi(0)$ and $w_d(0)=0$. This proves the theorem.

\emph{The corollary.} As in Corollary~\ref{cor:second}, with $x_u(n)=(u(n),(n-\nu)u(n-1))$, Frobenius acts on the
plane of solutions and $\mu=\det\Psi(n)\,(n-\nu)W(n)/\bigl((pn-\nu)W(pn)\bigr)$, where $W$ is the Casoratian,
$W(n+1)=-c_0n(n^2-\nu^2)(n+1)^{-3}W(n)$, $W(1)=-1$. At $n=1$, using $U(1)=(p-1)!$ and
$W_\nu(1)W_{1-\nu}(1)=(p-\nu)\prod_{k=1}^{p-1}(k-\nu)(k+\nu)\big/\bigl(p^2(1-\nu)\bigr)$, the products
collapse to $\mu=p\kappa$.
\qed

% ======================================================================
\section{Frobenius structures from elliptic curves}\label{sec:elliptic}
% ======================================================================

This section proves \frob{p} at the primes of Table~\ref{tab:rows}, so that Theorems~\ref{thm:R}
and~\ref{thm:Rprime} become unconditional. The input is Quoted result~\ref{q:tsuzuki}, applied to
explicit families of elliptic curves.

\begin{theorem}\label{thm:frob}
Hypothesis \frob{p} holds in the following cases.
\begin{enumerate}
\item The six Zagier rows $A,\dots,F$, at every prime $p$.
\item The six partners $\delta,\zeta,\alpha,\eta,\varepsilon,\gamma$, at every odd prime $p\nmid c(a^2-4c)$, that is,
at every prime with \cond{p}.
\item $s_7$ at $p\ge5$, $p\ne7$; $s_{10}$ at every odd $p\ne5$; $s_{18}$ at $p\ge5$. These are the primes with
\cond{p}.
\end{enumerate}
\end{theorem}

At a prime where \cond{p} fails, part (1) still gives a Frobenius structure on the complement of the
residue discs of the singular points, which are then fewer than four; but \cond{p} is a separate
hypothesis of Theorem~\ref{thm:R}, so no rule follows there.

\subsection{Order two}\label{ssec:order2}

For a Zagier row with parameters $(a,b,c)$ put $R=\Z[t,1/t,1/\Delta_u(t)]$, $\Delta_u=1-at+ct^2$, and let
$W\colon y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6$ be the Weierstrass curve of Table~\ref{tab:weierstrass}.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llll@{}}
\toprule
Row & $(a_1,a_2,a_3,a_4,a_6)$ & discriminant & $k$\\
\midrule
$A$ & $(1-2t,\,-3t^2,\,2t^3,\,3t^4,\,-t^6)$ & $-t^6(t+1)^2(8t-1)$ & 6\\
$B$ & $(1-3t,\,0,\,-t^3,\,0,\,0)$ & $-t^9(27t^2-9t+1)$ & 9\\
$C$ & $(1-3t,\,-3t^2,\,2t^3,\,3t^4,\,-t^6)$ & $t^6(t-1)^3(9t-1)$ & 6\\
$D$ & $(1-3t,\,-5t^2,\,5t^3,\,10t^4,\,-t^5-7t^6)$ & $-t^5(t^2+11t-1)$ & 5\\
$E$ & $(1-4t,\,-2t^2,\,0,\,t^4,\,0)$ & $-t^8(4t-1)^2(8t-1)$ & 8\\
$F$ & $(1-6t,\,-3t^2,\,-2t^3,\,3t^4,\,-t^6)$ & $-t^6(8t-1)^3(9t-1)^2$ & 6\\
\bottomrule
\end{tabular}
\caption{Weierstrass models for the Zagier rows. The discriminant is, up to sign, a power of $t$
times powers of the factors of $\Delta_u$.}\label{tab:weierstrass}
\end{table}

\begin{proposition}\label{prop:weierstrass}
$W$ is an elliptic curve over $R$. Let $\omega=dx/(2y+a_1x+a_3)$ and $\eta=x\omega$, a basis of
$H=H^1_\dR(W/R\otimes\Q)$. Then $L_u(\omega)=0$ and $\theta\omega=\alpha\,\omega+\frac{k}{\Delta_u}\,\eta$ with
$\alpha\in\Z[t,1/\Delta_u]\subset R$ and $k$ as in Table~\ref{tab:weierstrass}. Hence $e\mapsto\omega$ is an isomorphism
$P_u\to H$ of modules with connection over $\Q[t,1/t,1/\Delta_u]$.
\end{proposition}

\begin{proof}
The discriminant is a unit of $R$, so $W$ is proper and smooth over $R$. The identities are an exact
computation of the Gauss--Manin connection: complete the square, differentiate $g(x)\,dx/(2y)$ in
$t$ with $x$ fixed, and reduce $P(x)\,dx/y^3$ and $x^j\,dx/y$ modulo exact forms with the B\'ezout
identity for $f$ and $f'$ and with $d(x^jy)$ (done by computer, in exact arithmetic). The result: with
$\theta\binom\omega\eta=\frac1{\Delta_u}\,N_u\binom\omega\eta$,
\[
\begin{aligned}
  N_A&=\begin{pmatrix}2t(1+t)&6\\-6t^3(1+t)&-2t(1+t)\end{pmatrix},&
  N_B&=\begin{pmatrix}3t(1-6t)&9\\3t^3(1-3t)&-3t(1-6t)\end{pmatrix},&
  N_C&=\begin{pmatrix}3t(1-3t)&6\\-6t^3&-3t(1-3t)\end{pmatrix},\\
  N_D&=\begin{pmatrix}t(3-4t)&5\\-5t^3(3+t)&-t(3-4t)\end{pmatrix},&
  N_E&=\begin{pmatrix}4t(1-6t)&8\\-8t^4&-4t(1-6t)\end{pmatrix},&
  N_F&=\begin{pmatrix}6t(1-9t)&6\\6t^3(1-9t)&-6t(1-9t)\end{pmatrix}.
\end{aligned}
\]
So $\alpha=(N_u)_{11}/\Delta_u\in\Z[t,1/\Delta_u]$, and the trace of the matrix of $\theta$ is $0$. With
$L_u=\Delta_u\theta^2+(2ct^2-at)\theta+(ct^2-bt)$, the identity $L_u(\omega)=0$ follows from these matrices by a two-line
computation of $\theta^2\omega$. Since $k/\Delta_u$ is a
unit, $\omega,\theta\omega$ is a basis of $H$, and $e,\theta e$ is one of $P_u$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frob}(1)]
Fix $p$. The ring $A=\Zp[t,1/t,1/\Delta_u]$ is smooth over $\Zp$ with spectrum open in $\mathbb A^1$, and
$\sigma_0(t)=t^p$ lifts Frobenius. Quoted result~\ref{q:tsuzuki} applied to $W$ over $A$ gives a Frobenius
structure on $H\otimes A^\dagger_\Q$, and Proposition~\ref{prop:weierstrass} carries it to $P_u$.
\end{proof}

Each $W$ is the curve $xy=t\,g(x,y)$ for a cubic $g$ whose Laurent polynomial $g/(xy)$ has the row as
constant terms, and $k$ is the width of the cusp $t=0$; the proof does not use this.

\subsection{The partners}\label{ssec:partners}

\begin{proposition}[Almkvist, van Straten, Zudilin]\label{prop:clausen}
Let $u$ be a Zagier row and $v$ its partner \eqref{eq:partner}. With $t=-x/\Delta_u(x)$,
\[
  \sum_{n\ge0}v(n)\,t^n=\Delta_u(x)\Bigl(\sum_{n\ge0}u(n)\,x^n\Bigr)^2 .
\]
More precisely, let $P_u$ be the module of $u$ in the variable $x$ and $s=(1-cx^2)/\Delta_u(x)$. Then
$s^2=\Delta_v(t)$, $\theta_t=s^{-1}\theta_x$, the map $x\mapsto1/(cx)$ preserves $t$, and in $\Sym^2P_u$
\[
  L_v\bigl(\Delta_u(x)e^2\bigr)=0,\qquad \det\bigl(\epsilon,\theta_t\epsilon,\theta_t^2\epsilon\bigr)=\frac{-4\,\Delta_u(x)^6}{(cx^2-1)^3}
  \quad(\epsilon=\Delta_u(x)e^2),
\]
the determinant taken in the basis $e^2,e\,\theta e,(\theta e)^2$.
\end{proposition}

\begin{proof}
The series identity is due to Almkvist, van Straten and Zudilin \cite[Theorem~1]{AvSZ}, in the form
$f(z)^2=\Delta_u(z)^{-1}\hat f\bigl(-z/\Delta_u(z)\bigr)$ for the analytic solutions $f,\hat f$ normalised by $f(0)=\hat f(0)=1$; their
parameters $(\hat a,\hat b,\hat c)=(a,a-2b,a^2-4c)$ give \eqref{eq:partner}. The rest is ours. From $t=-x/\Delta_u(x)$,
$dt/t=(1-x\Delta_u'/\Delta_u)\,dx/x=s\,dx/x$, so $\theta_x=s\,\theta_t$; and $s^2=\Delta_v(t)$ and $t(1/(cx))=t(x)$ are direct substitutions,
using $\Delta_u(1/(cx))=\Delta_u(x)/(cx^2)$. The determinant: in the basis $e^2,e\,\theta e,(\theta e)^2$ the vector $\epsilon$ has the single
coordinate $\Delta_u$ on $e^2$; $\theta_t\epsilon=s^{-1}\bigl(\theta_x(\Delta_u)e^2+2\Delta_u\,e\,\theta e\bigr)$; and in $\theta_t^2\epsilon$ the coefficient of
$(\theta e)^2$ is $2\Delta_u/s^2$, because $\theta_x(e\,\theta e)=(\theta e)^2+e\,\theta^2e$ and $\theta^2e$ lies in the span of $e,\theta e$. So the matrix is
triangular and $\det=4\Delta_u^3/s^3=-4\Delta_u^6/(cx^2-1)^3$. Finally $L_v(\epsilon)=0$. This is an identity in $\Sym^2P_u$ over the ring
$\Q(a,b,c)[x,1/x,1/\Delta_u,1/(1-cx^2)]$, on which $s$ is invertible, so that $\theta_t=s^{-1}\theta_x$ is defined. For every solution $Y$ of $\Sym^2P_u$ (a horizontal map
to functions on a disc), $\langle L_v\epsilon,Y\rangle=L_v\bigl(\Delta_u\langle e^2,Y\rangle\bigr)$, and $\langle e^2,Y\rangle$ runs through the span of the
products $y_iy_j$ of solutions of $L_u$. The $Y$ with $L_v(\Delta_u\langle e^2,Y\rangle)=0$ form a subspace stable under monodromy, since
$L_v$ and $\Delta_u$ have coefficients in $\Q(x)$, and it contains $y_0^2$ by the series identity. The monodromy of $P_u$ is
irreducible (Lemma~\ref{lem:irred}) and contains a unipotent element other than $1$ (Lemma~\ref{lem:operator}(3)); so its Zariski
closure contains $\mathrm{SL}_2$ (the unipotent element lies in the identity component; if that component were solvable,
it would fix a line by the Lie--Kolchin theorem, necessarily the unique line fixed by the unipotent element, and the whole group, which normalises it, would
fix that line too), and
$\Sym^2$ of the standard representation is irreducible under it. Hence the subspace is everything and $L_v(\epsilon)=0$. We have
also checked $L_v(\epsilon)=0$ directly, as three identities in $\Q[a,b,c][x]$, by computer in exact arithmetic; with
Lemma~\ref{lem:operator}(3) for $L_v$ this gives back the series identity.
\end{proof}

So, for
$p\nmid 2c(a^2-4c)$,
\[
  A=\Zp\bigl[t,\tfrac1t,\tfrac1{\Delta_v(t)}\bigr]\ \subset\ B=\Zp\bigl[x,\tfrac1x,\tfrac1{\Delta_u(x)},\tfrac1{1-cx^2}\bigr]=A[s]/(s^2-\Delta_v(t)),
\]
because $x=(at-1+s)/(2ct)$, $1/x=(at-1-s)/(2t)$ and $1/\Delta_u(x)=(1+s-at)/2$ express the generators of
each ring in the other. Thus $B$ is finite \'etale of degree $2$ over $A$, with group generated by
$w\colon x\mapsto1/(cx)$, $s\mapsto-s$, and $j\colon P_v\otimes_AB_\Q\to\Sym^2P_u\otimes B_\Q$, $e_v\mapsto\Delta_u(x)e^2$, is
an isomorphism of modules with connection.

\subsection{Descent by averaging}\label{ssec:descent}

The following proposition covers the partners and Cooper's rows at once. Its proof averages over
the group of the cover and compares the sheets over the disc of $t=0$; it uses no uniqueness
statement for Frobenius structures.

\begin{proposition}\label{prop:descent}
Let $p$ be odd, $S$ a row of order $3$ with module $P$ over $A=\Zp[t,1/t,1/\Delta]$, and suppose:
\begin{enumerate}
\item $B\supset A$ is finite \'etale and Galois with group $\Gamma$, $\operatorname{Spec}B$ is an open subscheme of $\mathbb A^1_{\Zp}$, and
$\sigma_B$ is an endomorphism of $B^\dagger$ that lifts Frobenius, restricts to $\sigma_0$ on $A^\dagger$ and commutes with $\Gamma$;
\item $H$ is a module with connection of rank $2$ over $B_\Q$ with a horizontal generator of $\det H$ and a
Frobenius structure $F_H$ over $B^\dagger_\Q$ for $\sigma_B$, and $j\colon P\otimes_AB_\Q\to\Sym^2H$ is a horizontal
isomorphism;
\item over the disc $D_0=\{|t|<1\}$ the cover splits into $|\Gamma|$ discs, on each of which $t$ is a
coordinate and $\sigma_B$ acts as $t\mapsto t^p$; on each of them $H$ extends to a free module that is
regular singular at the point $x'$ above $t=0$ and has no other singular point, and $j$ is an
isomorphism over the punctured disc.
\end{enumerate}
Then $P$ satisfies \frob{p}: the average $\bar F$ of $\Sym^2F_H$ over $\Gamma$, transported by $j$, is a Frobenius structure on $P$ for $\sigma_0$.
Moreover, if $F_H$ multiplies the horizontal generator of $\det H$ by $\kappa_H$, then in a frame of the canonical lattice of $P$ at $t=0$ the
matrix of $\bar F$ is constant and triangular for the kernel flag of the residue, with diagonal $\kappa_H/p$, $\kappa_H$, $p\kappa_H$, the first
on the kernel.
\end{proposition}

\begin{proof}
Let $M=\Sym^2H\otimes B^\dagger_\Q$ and $F=\Sym^2F_H\colon\sigma_B^*M\to M$. Each $\gamma\in\Gamma$ acts on
$P\otimes_AB$ by $1\otimes\gamma$; let $\iota_\gamma$ be its transport by $j$, a $\gamma$-semilinear horizontal
automorphism of $M$. Since weak completion commutes with finite flat extensions (\S\ref{ssec:quoted}),
$B^\dagger=A^\dagger\otimes_AB$ and the part of $M$ fixed by $\Gamma$ is $j(P\otimes A^\dagger_\Q)$.

\emph{Step 1: average.} Put $\bar F=|\Gamma|^{-1}\sum_\gamma\iota_\gamma F\iota_\gamma^{-1}$. Each term is
$\sigma_B$-semilinear and horizontal because $\sigma_B$ commutes with $\Gamma$, so $\bar F$ is too, and it commutes
with every $\iota_\gamma$. Hence it maps the fixed part to itself, and it is a Frobenius structure on
$P$ as soon as its linearisation is an isomorphism: that linearisation becomes the linearisation of
$\bar F$ on $M$ after the faithfully flat base change $A^\dagger\to B^\dagger$.

\emph{Step 2: one constant decides.} $\det M$ has a horizontal generator $\mu$ (the cube of that of
$\det H$), so $\det\bar F(\sigma_B^*\mu)=\delta\mu$ with $\delta\in B^\dagger_\Q$ horizontal. By (1), $\operatorname{Spec}B$ is a line minus
finitely many points, so $B^\dagger_\Q$ is the ring of overconvergent functions on a connected affinoid, a domain whose horizontal
elements are the constants $\Qp$; so $\delta$ is a constant, and the linearisation is an
isomorphism if and only if $\delta\ne0$.

\emph{Step 3: the sheets.} By (3), $\sigma_B$ acts as $t\mapsto t^p$ on the disc of each point $x'$ over $t=0$, so it maps that disc to
itself. By (3), over the rim of $D_0$ the fixed part is identified, through $j$,
with $P$ on each sheet, and $F$ restricted to the sheet of $x'$ is a Frobenius structure $\varphi_{x'}$ of
$P$ for $t\mapsto t^p$ on the rim. The group permutes the sheets simply transitively, so on $P$ over the
rim $\bar F=|\Gamma|^{-1}\sum_{x'}\varphi_{x'}$.

\emph{Step 4: one sheet.} By Lemma~\ref{lem:operator}(3), $P$ has at $t=0$ the exponents $0,0,0$ with a
single nilpotent block. As $P\cong\Sym^2H$ on the sheet, $H$ has at $x'$ exponents congruent to one number
$e_0$ with $2e_0\in\Z$, and a residue that is not semisimple. Take $e_0\in\{0,\frac12\}$. Lemma~\ref{lem:frame}
(applied to $H$ on the sheet, with the coordinate $t$) gives a frame $h=(h_1,h_2)$ on the sheet with
$\theta_th=h\,(e_0+N)$, $N\ne0$ nilpotent, and $F_H(\sigma_B^*h)=h\,C(t)$ with, by \eqref{eq:frob-in-frame},
$(k-(p-1)e_0)C_k=pC_kN-NC_k$. The map $X\mapsto pXN-NX$ is nilpotent, so $C=C_0\,t^{(p-1)e_0}$, where
$(p-1)e_0\in\Z$ as $p$ is odd and $pC_0N=NC_0$: $C_0$ is triangular for the flag of $N$ with diagonal
$c_1,pc_1$. The form $h_1\wedge h_2$ is $t^{2e_0}$ times a constant times the global horizontal generator of
$\det H$, on which $F_H$ acts by a constant $\kappa_H$, the same for all sheets. Comparing,
$p\,c_1^2=\kappa_H$. So in the basis $t^{-2e_0}\Sym^2h$ the map $\Sym^2F_H$ has a constant matrix,
triangular for the flag of $\Sym^2N$, with diagonal $\kappa_H/p,\ \kappa_H,\ p\kappa_H$.

\emph{Step 5: all sheets together.} Through $j$ each sheet gives a frame $g_{x'}=j^{-1}(t^{-2e_0}\Sym^2h)$ of $P$ over the
punctured disc on which $\theta_t$ acts by a constant single nilpotent block. Let $g$ be the frame of the canonical lattice of $P$
at $0$ given by Lemma~\ref{lem:frame}, on which $\theta_t$ also acts by a constant nilpotent matrix. (The lemma needs a Frobenius structure
on $P$ near the rim of $D_0$; any $\varphi_{x'}$ of Step~3 serves, so this is not circular.) Writing $g_{x'}=gU$ with
$U=\sum_kU_kt^k$, horizontality gives $kU_k=U_kN'-NU_k$ with $N,N'$ nilpotent, so $U$ is constant: $g_{x'}$ extends over $t=0$ as
a frame of that lattice, and two such frames differ by a constant matrix, which carries one flag to the other. So in one frame $g$ every
$\varphi_{x'}$ is constant and triangular for the same flag, the kernel flag of $\theta_t$. Its diagonal is the same for every sheet and in
the same order: $\kappa_H/p$ on $\ker\theta_t$, then $\kappa_H$, then $p\kappa_H$, by Step~4. So the average is triangular with that diagonal. Its determinant is $\kappa_H^3$. The wedge of $g$ and $\mu$
are horizontal generators of $\det P$ on the punctured disc $D_0\smallsetminus\{0\}$ (where $j$ is an isomorphism), so they are
proportional, and $\delta=\kappa_H^3\ne0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frob}(2)]
Take $\Gamma=\{1,w\}$, $H=H^1_\dR(W/B)$ for the Weierstrass curve of $u$ in the variable $x$ (an elliptic
curve over $B$, by Proposition~\ref{prop:weierstrass}), and $j$ as in Proposition~\ref{prop:clausen}
composed with $P_u\cong H$. Extend $\sigma_0$ to $B^\dagger$ by
\[
  \sigma_B(s)=s^p\Bigl(\frac{\Delta_v(t^p)}{\Delta_v(t)^p}\Bigr)^{1/2};
\]
the ratio is $1+ph$ with $h\in A$ and $p$ is odd, so the binomial series converges in $A^\dagger$, and
$\sigma_B(s)^2=\Delta_v(t^p)$. It lifts Frobenius and commutes with $w$, as $p$ is odd. Quoted
result~\ref{q:tsuzuki} applied to $W$ over $B$ with $\sigma_B$ gives $F_H$. For (2) of
Proposition~\ref{prop:descent}: by the matrices of Proposition~\ref{prop:weierstrass} (in the variable $x$) the matrix of the
connection on $(\omega,\eta)$ has trace $0$, so $\omega\wedge\eta$ is a horizontal generator of $\det H$. (This is also the cup product
$H\times H\to H^2_\dR(W/B)=B$, which is horizontal.) For (3) of Proposition~\ref{prop:descent}: $s$ is a power series in $t$ with coefficients in $\Zp$ and constant term
$\pm1$, so over $D_0$ the cover splits into the residue discs of $x'=0$ and $x'=\infty$, on which $t=-x(1+O(x))$,
resp.\ $t=-\frac1{cx}(1+O(1/x))$, is a coordinate and $\sigma_B$ acts as $t\mapsto t^p$. At $x'=0$ and $x'=\infty$, $H\cong P_u$ is regular singular, $L_u$ being
Fuchsian (Lemma~\ref{lem:operator}), so it extends there to a free module that is regular singular. The other singular
points of $H$ are the roots of $\Delta_u$, whose residue discs are distinct from those of $0$ and $\infty$
since $p\nmid c(a^2-4c)$; and $j$ is an isomorphism away from $1-cx^2=0$, whose roots are in other discs
too, because a common root modulo $p$ of $\Delta_u$ and $1-cx^2$ would satisfy $2-ax\equiv0$, hence
$a^2\equiv4c$.
\end{proof}

\subsection{Cooper's rows}\label{ssec:cooper-families}

For $s_7$ let $u(w)=1+13w+49w^2$ and let $E_7$ be $y^2=x^3-27c_4x-54c_6$ with
\[
  c_4=(1+245w+2401w^2)\,u^3,\qquad c_6=(1-490w-21609w^2-235298w^3-823543w^4)\,u^4,
\]
of discriminant $6^{12}w\,u^8$ and $j$-invariant $(1+245w+2401w^2)^3u/w$ (Klein's level $7$). Put
$X=w/u(w)$ and $s=(1-49w^2)/u(w)$. Then $s^2=\Delta(X)=(1+X)(1-27X)$, and $w\mapsto1/(49w)$ preserves $X$ and
sends $s$ to $-s$. For $p\nmid14$ the ring $B=\Zp[w,1/w,1/u,1/(1-49w^2)]$ equals $A[s]/(s^2-\Delta(X))$, since
$w=(1-13X-s)/(98X)$, $1/w=(1-13X+s)/(2X)$, $1/u=(1-13X+s)/2$.

For $s_{10}$ and $s_{18}$ the covers have group $(\Z/2)^2$; the curves are $y^2=x^3+a_2x^2+a_4x+a_6$ in
the parameter $m$, with
\begin{align*}
  a_2&=-4(m^2+4)(m^2+2m+2),\\
  a_4&=(m^2+4)(5m^6+20m^5-16m^4-32m^3-288m^2-144m+80),\\
  a_6&=-2(m^2+4)^2(m^2+2m+2)(m^2+10m+4)(m^4-6m^3-2m^2-72m+4),
\end{align*}
and $y^2=x^3-27c_4x-54c_6$ in the parameter $q$, with
\begin{align*}
  c_4&=2(q^2-3)(q^3-3q^2+3q+15)(5q^3-3q^2-9q-9),\\
  c_6&=4(q^2-3)^2(q^2-6q-3)(q^2+3)(7q^4-12q^3-30q^2+36q+63).
\end{align*}
Table~\ref{tab:cooper-families} lists the data.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
 & $s_{10}$ & $s_{18}$\\
\midrule
$X$ & $m(1-m)(m+4)/(m^2+4)^2$ & $(q^2-1)(q^2-9)/(16(q^2-3)^2)$\\
square roots & $\sqrt{1-16X}=\frac{4-8m-m^2}{m^2+4}$ & $\sqrt{1-12X}=-\frac{q^2+3}{2(q^2-3)}$\\
 & $\sqrt{1+4X}=\frac{m^2-2m-4}{m^2+4}$ & $\sqrt{1-16X}=\frac{2q}{q^2-3}$\\
involutions & $m\mapsto\frac{4(1-m)}{m+4},\ \frac{m+4}{m-1},\ -\frac4m$ & $q\mapsto-\frac3q,\ -q,\ \frac3q$\\
discriminant & $2^{12}m(m-1)^{10}(m+4)^5(m^2+4)^3$ & $2^93^{12}(q-3)^3(q-1)^6(q+1)^3$\\
 & & \quad${}\cdot(q+3)^6(q^2-3)^3$\\
fibres over $X=0$ & $I_1,I_{10},I_5,I_2$ at $m=0,1,-4,\infty$ & $I_3,I_6,I_3,I_6$ at $q=3,1,-1,-3$\\
$\epsilon$ & $(m^2+4)^2\,\omega^2$ & $(q^2-3)^2\,\omega^2$\\
$\det(\epsilon,\theta\epsilon,\theta^2\epsilon)$ & $-\frac{(m^2+4)^6}{2(m^2-2m-4)^3(m^2+8m-4)^3}$ & $\frac{(q^2-3)^6}{27648\,q^3(q^2+3)^3}$\\
points meeting mod $p$ & only for $p=2,5$ & only for $p=2,3$\\
\bottomrule
\end{tabular}
\caption{The families for $s_{10}$ and $s_{18}$; $\omega=dx/2y$, $\theta=\theta_X$. The ten points are the
six bad fibres and the four branch points. The discriminants and the last two rows were computed.}\label{tab:cooper-families}
\end{table}

\begin{proposition}\label{prop:cooper-families}
In each case, with $\omega=dx/2y$ and $\epsilon=u^2\omega^2$, $(m^2+4)^2\omega^2$, $(q^2-3)^2\omega^2$ respectively,
$L(\epsilon)=0$ in $\Sym^2H^1_\dR$, and $\det(\epsilon,\theta_X\epsilon,\theta_X^2\epsilon)$ is
$u^3/\bigl(11664(7w-1)^3(7w+1)^3\bigr)$ for $s_7$ and as in Table~\ref{tab:cooper-families} for $s_{10},s_{18}$.
\end{proposition}

\begin{proof}
Exact computation by computer, with the Gauss--Manin routine of Proposition~\ref{prop:weierstrass}. Its output is the matrix of the
derivative in the parameter on $(\omega,\eta)$, $\omega=dx/2y$, $\eta=x\omega$, written $\frac{d}{d\varpi}\binom\omega\eta=\begin{pmatrix}-\alpha&\beta\\ \gamma&\alpha\end{pmatrix}\binom\omega\eta$:
\[
\begin{aligned}
s_7\ (\varpi=w):&\quad \alpha=\frac{833w^2+117w+1}{12w\,u},\quad \beta=\frac{-1}{36w\,u^2},\quad \gamma=\frac{u\,(2401w^2+245w+1)}{4w},\\
s_{10}\ (\varpi=m):&\quad \alpha=\frac{5m^4+12m^3+14m^2+36m+8}{2m(m-1)(m+4)(m^2+4)},\quad \beta=\frac1{2m(m-1)(m+4)(m^2+4)},\\
&\quad \gamma=-\frac{m^6+4m^5+96m^4+192m^3+448m^2+368m+16}{2m(m-1)(m+4)},\\
s_{18}\ (\varpi=q):&\quad \alpha=\frac{4q^5-q^4-34q^3+54q+9}{2(q^2-1)(q^2-9)(q^2-3)},\quad \beta=\frac1{6(q^2-1)(q^2-9)(q^2-3)},\\
&\quad \gamma=-\frac{3(q^3-3q^2+3q+15)(5q^3-3q^2-9q-9)}{(q^2-1)(q^2-9)},
\end{aligned}
\]
with $u=1+13w+49w^2$. The traces are $0$. The identity $L(\epsilon)=0$ and the determinants follow from these matrices by a
finite computation in $\Sym^2$ with $\theta_X=(X/X')\,d/d\varpi$, which we did by computer in exact arithmetic (twice, with separately
written code).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frob}(3)]
Apply Proposition~\ref{prop:descent} with $H=H^1_\dR$ of the curve over $B$, $B$ the ring of the parameter
with the bad fibres and the branch points removed, and $j\colon e\mapsto\epsilon$. Explicitly, $B=\Zp[w,1/w,1/u,1/(1-49w^2)]$ for $s_7$, and
$B=\Zp[m]$ with $m(m-1)(m+4)(m^2+4)(m^2-2m-4)(m^2+8m-4)$ inverted for $s_{10}$, and $B=\Zp[q]$ with $q(q^2-1)(q^2-9)(q^2-3)(q^2+3)$ inverted
for $s_{18}$; in each case $\operatorname{Spec}B$ is open in $\mathbb A^1_{\Zp}$. The matrices in the proof of
Proposition~\ref{prop:cooper-families} have trace $0$, so $\omega\wedge\eta$ is the horizontal generator of $\det H$ required in (2) of
Proposition~\ref{prop:descent}. For $s_{10}$ and $s_{18}$, $B=A[s_1,s_2]$ with $s_1,s_2$ the square roots of
Table~\ref{tab:cooper-families}. For $s_{10}$, with $s_1=\sqrt{1-16X}$, $s_2=\sqrt{1+4X}$: $m=(s_2+1)(s_1-1)/(4X)$ and
$5/(m^2+4)=(s_1+1)/8-(s_2-1)/2$, so for $p\ne2,5$ the elements $m$ and $1/(m^2+4)$ lie in $A[s_1,s_2]$; then $m(1-m)(m+4)=X(m^2+4)^2$
and $m^2-2m-4=s_2(m^2+4)$, $m^2+8m-4=-s_1(m^2+4)$ are units, so $B\subset A[s_1,s_2]$. For $s_{18}$, with $s_1=\sqrt{1-12X}$,
$s_2=\sqrt{1-16X}$: $1/(q^2-3)=-(2s_1+1)/6$, $q=-s_2(2s_1-1)/(1-16X)$ (using $(2s_1+1)(2s_1-1)=3(1-16X)$), $q^2+3=-2s_1(q^2-3)$,
$(q^2-1)(q^2-9)=16X(q^2-3)^2$ and $q=s_2(q^2-3)/2$, so for $p\ge5$ again $B\subset A[s_1,s_2]$. The reverse inclusion is clear, and
$A[S_1,S_2]/(S_1^2-g_1,S_2^2-g_2)\to B$ is injective because its source is free of rank $4$ over $A$ and its generic fibre is a
field (with $s_i^2=g_i$, none of $g_1,g_2,g_1g_2$ is a square in $\Qp(X)$). So $B$ is finite \'etale of degree $4$ over $A$, as $2g_1g_2$ is a unit. For the primes of the
theorem: the curve is elliptic over $B$ (for $s_7$ this needs $p\nmid6$; for $s_{10}$, $p$ odd; for $s_{18}$,
$p\ge5$); $B=A[s]$ resp.\ $A[s_1,s_2]$ is finite \'etale over $A$ with group of order $2$ resp.\ $4$; the
lift $\sigma_B$ is defined on each square root by the formula of the previous proof and commutes with the
group; and by Proposition~\ref{prop:cooper-families} $j$ is an isomorphism over $B_\Q$, its determinant
being a unit there. For (3): the square roots are power series in $X$ with constant term $\pm1$, so over
$D_0$ the cover splits into the discs of the points over $X=0$ ($w=0,\infty$; $m=0,1,-4,\infty$; $q=\pm1,\pm3$),
which lie in distinct residue discs at these primes, and on each $X$ is a coordinate (for instance
$dX/dm=1/4,\,-1/5,\,-1/20$ at $m=0,1,-4$). At each of these points $H$ is regular singular: the matrices of
Proposition~\ref{prop:cooper-families} have at most a simple pole at $w=0$, at $m=0,1,-4$ and at $q=\pm1,\pm3$, and at $w=\infty$ and
$m=\infty$ they do after the change of basis to $(\varpi^2\omega,\varpi^{-2}\eta)$; in all these cases the residue is nilpotent and not $0$
(computed). So $H$ extends to a free module that is regular singular there. The other bad fibres and the branch points lie in other residue
discs by the last row of Table~\ref{tab:cooper-families}, and for $s_7$ because $u(\pm1/7)\in\{27/7,1/7\}$ and the
discriminant of $u$ is $-27$.
\end{proof}

\begin{remark}\label{rem:modular}
The families were found by fitting Cooper's modular parametrisations; the proofs use only the exact
identities. Read off from the fibre types, the $t$-line of a Zagier row is a modular curve
($X_0(6)$ for $A,C,F$, $X_0(9)$ for $B$, $X_1(5)$ for $D$, $X_0(8)$ for $E$), the map $x\mapsto1/(cx)$ is an
Atkin--Lehner involution (a diamond operator for $D$), and the $m$-line of $s_{10}$ is $X_0(10)$ with its three
Atkin--Lehner involutions. This reading is not used.
\end{remark}

\begin{remark}\label{rem:first-descent}
A first proof of the descent uses uniqueness instead of averaging: every horizontal endomorphism of $M$
is a scalar (by Lemma~\ref{lem:frame} at the singular points, rigid GAGA and absolute irreducibility of
$\Sym^2H$, whose group is $\mathrm{SL}_2$), so $\iota_\gamma F\iota_\gamma^{-1}=\lambda_\gamma F$ with $\lambda_\gamma^2=1$,
and the determinant gives $\lambda_\gamma^3=1$; hence $\lambda_\gamma=1$. This is the route of Kedlaya's
uniqueness lemma \cite[Lemma~2.3.6]{Kedlaya19}, which requires absolute irreducibility. It needs a disc on
which the module is trivial, which fails for $\varepsilon$ and $s_{10}$ at $p=3$; the averaging argument does not.
\end{remark}

% ======================================================================
\section{The size law for the symmetric rows}\label{sec:sharp}
% ======================================================================

The coefficients of Theorem~\ref{thm:R} are analytic on $|n|<p^{\rho_p}$. This section shows that for
the twelve symmetric rows they lie in the lattice $\Lambda_p$ of Definition~\ref{def:lattice} (the size law) at every prime
with \cond{p}, including $\zeta$ and $\eta$, which the residue method of the companion paper \cite{Paper1} (in preparation)
does not reach. The input is one integrality property of the Frobenius structure at $t=0$
(Theorem~\ref{thm:R4}), which we prove from the elliptic families of Section~\ref{sec:elliptic} and the crystalline Frobenius of
their reductions (Appendix~\ref{app:crys}). The argument does
not cover Cooper's rows; what is known for them is in Remark~\ref{rem:sharp}(2). With a congruence of Straub as input,
\S\ref{ssec:constants} fixes the constants at the origin, and \S\ref{ssec:towers} derives the tower
expansions conjectured by Blanco G\'omez, for Cooper's rows as well.

\subsection{The lattice}\label{ssec:lattice}

\begin{definition}\label{def:lattice}
Let $p$ be odd, and let $\Lambda_p$ be the set of power series $f(n)=\sum_{M\ge0}\frac{p^M}{M!}\,c_M(n)$ in $\Qp[[n]]$ with $c_M\in\Zp[n]$ and
$\deg c_M\le M$; the sum converges coefficientwise, since $M-\vp(M!)\to\infty$. A function or matrix is \emph{of type $\Lambda_p$} if its entries lie in $\Lambda_p$. Put
\[
  \wt(j)=\min_{M\ge j}\bigl(M-\vp(M!)\bigr).
\]
\end{definition}

(The lattice $\Lambda_p$ is not to be confused with the modules $\Lambda(n)$ of \S\ref{ssec:states}.) Since
$\vp(M!)\le(M-1)/(p-1)$ for $M\ge1$, the term $\frac{p^M}{M!}c_M(n)$ with $M\ge1$ has absolute value at most $p^{-(M(p-2)+1)/(p-1)}\max(1,|n|)^M$, so the
sum converges on $|n|<p^{\rho_p}$, and $\wt(j)\ge(j(p-2)+1)/(p-1)$ for $j\ge1$.

\emph{The size lemma.} A power series $\sum_ja_jn^j$ lies in $\Lambda_p$ if and only if $\vp(a_j)\ge\wt(j)$ for all $j$.
Indeed, if $f=\sum_M\frac{p^M}{M!}c_M$, the coefficient of $n^j$ is $\sum_{M\ge j}\frac{p^M}{M!}[n^j]c_M$, a convergent sum of
terms of valuation at least $M-\vp(M!)\ge\wt(j)$. Conversely, choose for each $j$ an $M_j\ge j$ with $M_j-\vp(M_j!)=\wt(j)$, and
let $c_M$ be the sum of the terms $a_j\frac{M!}{p^M}n^j$ over the $j$ with $M_j=M$. These $j$ satisfy $j\le M$, so $c_M$ is a
polynomial of degree at most $M$, and its coefficients lie in $\Zp$ because $\vp(a_j)\ge M_j-\vp(M_j!)$; and
$\sum_M\frac{p^M}{M!}c_M=\sum_ja_jn^j$.

\emph{Closure.} The criterion is closed under coefficientwise limits and under $n\mapsto pn$. The set $\Lambda_p$ is a ring:
$\frac{p^M}{M!}\frac{p^{M'}}{M'!}=\binom{M+M'}{M}\frac{p^{M+M'}}{(M+M')!}$, so the product of the terms of indices $M$ and
$M'$ is a term of index $M+M'$, and each index arises from finitely many pairs. Since $\wt(j)\le j$, $\Lambda_p$ contains every series
$\sum_ja_j(pn)^j$ with $a_j\in\Zp$, in particular $1/(pn+d)=d^{-1}\sum_k(-pn/d)^k$ for $0<d<p$. For $p$ odd and $u\in\Zp^\times$,
$u^{p-1}\in1+p\Zp$, so $\log u^{p-1}=pL$ with $L\in\Zp$, and $u^{(p-1)n}=\exp(pLn)=\sum_M\frac{p^M}{M!}(Ln)^M$ lies in
$\Lambda_p$. Finally, an element whose constant term is a unit is a unit of $\Lambda_p$: write it as $a(1-g)$ with $a\in\Zp^\times$ and
$g\in\Lambda_p$ without constant term; the coefficient of $n^j$ in $g^k$ vanishes for $k>j$, so each coefficient of
$\sum_kg^k$ is a finite sum of coefficients of elements of $\Lambda_p$, and $\sum_kg^k$ lies in $\Lambda_p$ by the size lemma.

\subsection{Integrality of Frobenius at the origin}\label{ssec:R4}

Let $S$ be a symmetric row with \cond{p}, and normalise its Frobenius structure by $\fz=p^{m-1}$, that is
$\langle\varphi\sigma_0^*u,y_0\rangle=p^{m-1}\sigma_0^*\langle u,y_0\rangle$ in the notation of the proof of Lemma~\ref{lem:frob-ct}. Near $t=0$ write
\begin{equation}\label{eq:f-j}
  \varphi(\sigma_0^*e)=p^{\,m-1}\sum_{j<m}f_j(t)\,\theta^je,\qquad f_j\in\Qp[[t]] .
\end{equation}
Pairing with $y_0$ and evaluating at $t=0$ gives $f_0(0)=1$. Let $V_0(1)$ be $\PP^1$ minus the two open residue
discs of $t_1,t_2$; it lies in every $W_r$, so the $f_j$ are analytic on $V_0(1)$ (\S\ref{ssec:charts}; on $|t|<1$ the
matrix of $\varphi$ is $U(t^p)\Phi_0U(t)^{-1}$ with $U$ the regular part of the solution matrix).

The proof of integrality uses three properties of the crystalline Frobenius of the elliptic families
(Proposition~\ref{q:crys}), proved in Appendix~\ref{app:crys}.
Let $\hat A$ be the $p$-adic completion of $\Zp[t,1/t,1/\Delta]$; its points are the $t$ with $|t|=|\Delta(t)|=1$.
Let $W$ be a Weierstrass curve over $\hat A$ (or over a finite \'etale $\hat A$-algebra) with unit discriminant,
$\omega=dx/(2y+a_1x+a_3)$, and $H=H^1_\dR(W/\hat A)$, the de Rham cohomology of the projective curve.

\begin{lemma}\label{lem:free}
$H$ is free on $\omega$ and $\eta=x\omega$. The same holds over any ring, without inverting $2$ or $3$.
\end{lemma}

\begin{proof}
Let $\infty$ be the section at infinity and compare
the de Rham complex $\cO\to\Omega^1$ with $\cO(\infty)\to\Omega^1(2\infty)$. The quotient complex is supported at
$\infty$; in a local parameter $z$ it is $z^{-1}R\to(z^{-2}R\oplus z^{-1}R)\,dz$ with $d(z^{-1})=-z^{-2}dz$, so its
cohomology is $R$ in degree one, given by the residue, and $0$ in degree zero. The sheaves $\cO(\infty)$ and
$\Omega^1(2\infty)$ have no $H^1$, and their $H^0$ are $R$ and $R\omega\oplus Rx\omega$: on each fibre $H^1=0$ and $H^0$ has rank $1$, resp.\ $2$,
spanned by $1$, resp.\ $\omega,x\omega$, so this holds over $R$ by cohomology and base change. So the larger complex is computed by
global sections, $R\to R\omega\oplus Rx\omega$, with zero differential. The long exact sequence gives
$0\to H^1_\dR\to R\omega\oplus Rx\omega\to R$, the last map being the residue at $\infty$, which vanishes on
$\omega$ and on $x\omega$, by the expansion $x\omega=(z^{-2}+0\cdot z^{-1}+\cdots)\,dz$ of Lemma~\ref{lem:app-K}(1), which does not use this lemma.
\end{proof}

\begin{proposition}[crystalline integrality]\label{q:crys}
Let $p$ be odd. Let $(R,\sigma)$ be $(A,\sigma_0)$ with $W$ as in Table~\ref{tab:weierstrass}, or, if $p\nmid2c(a^2-4c)$, $(B,\sigma_B)$ with $W$ the
curve of the Zagier row $u$ in the variable $x$, as in the proof of Theorem~\ref{thm:frob}(2). Let $H_R=H^1_\dR(W/R)$, so that $H=H_R\otimes\hat R$, and let
$F\colon\sigma^*H\to H$ be the crystalline Frobenius of the reduction of $W$ for $\sigma$ \textup{(}Quoted result~\ref{q:cris-lift}\textup{)}.
\begin{enumerate}
\item[(C1)] The matrix of $F$ in the basis $(\omega,\eta)$ has entries in $R^\dagger$, and $F$ is horizontal. So $F$ maps
$\sigma^*(H_R\otimes R^\dagger)$ into $H_R\otimes R^\dagger$.
\item[(C2)] $F$ maps $\sigma^*\omega$ into $p\,(H_R\otimes R^\dagger)$.
\item[(C3)] $\det F=p$ in the basis $(\omega,\eta)$.
\end{enumerate}
By \textup{(C1)} and \textup{(C3)}, $F$ is a Frobenius structure on $H_R\otimes R^\dagger_\Q$ for $\sigma$.
\end{proposition}

\begin{proof}
This is Theorem~\ref{thm:app-crys}. Its hypotheses hold: $p$ is odd, $A$ and $B$ are localisations of $\Zp[t]$ and $\Zp[x]$, so their
modules of differentials are free of rank one, $\sigma_0$ and $\sigma_B$ are endomorphisms of the weak completions that lift Frobenius, and
$W$ is a Weierstrass curve with unit discriminant.
\end{proof}

The proof in Appendix~\ref{app:crys} is a computation on the affine curve $W\smallsetminus\infty$ in the manner of Monsky and
Washnitzer: a lift of Frobenius to the weak completion of its ring, and the reduction of forms to $\omega$ and $x\omega$ with
denominators $\operatorname{lcm}(1,\dots,n-1)$. That computation alone gives the matrix of $F$ only with entries in $R^\dagger_\Q$; integrality
comes from crystalline cohomology, through Quoted result~\ref{q:cris-lift}: the comparison with the de Rham cohomology of the lift
and the description of the Frobenius by a local lift. The determinant is computed from residues at $\infty$. Quoted
result~\ref{q:tsuzuki} is not used there: in the proof of Theorem~\ref{thm:R4} the Frobenius structure of Theorem~\ref{thm:frob}
is compared with $F$ by the uniqueness Lemma~\ref{lem:unique}, so only a constant is lost.

\begin{theorem}[integrality at the origin]\label{thm:R4}
Let $S$ be a symmetric row and $p$ a prime with \cond{p}. The Frobenius structure of
Theorem~\ref{thm:frob}, divided by a suitable constant $d\in\Qp^\times$, has $\fz=p^{m-1}$, and for it the functions $f_j$
of \eqref{eq:f-j} lie in $\Zp[[t]]$.
\end{theorem}

\begin{proof}
\emph{From $\hat A$ to $\Zp[[t]]$.} Let $Y=\{|t|\le1,\ |\Delta(t)|=1\}\subset V_0(1)$. Its reduction is the affine
line minus the roots of $\Delta$ modulo $p$, which is irreducible; so the sup norm on $Y$ is multiplicative,
a function of sup norm $1$ cannot reduce to $0$ on the open part $t\ne0$, and the sup norm on $Y$ equals the
sup on $|t|=|\Delta|=1$. On the open unit disc the sup norm of a bounded function is the largest absolute
value of its Taylor coefficients. Hence a function analytic on $Y$ that lies in $\hat A$ has Taylor
coefficients in $\Zp$ at $0$. It therefore suffices to show $f_j\in\hat A$.

\emph{Order two} (rows $A$ to $F$). By Proposition~\ref{prop:weierstrass}, $e\mapsto\omega$ and
$\theta\omega=\alpha\omega+\frac k{\Delta}\eta$, where all entries of the matrix of $\theta$ in the basis $(\omega,\eta)$ lie in
$\Z[t,1/\Delta]$ (computed exactly; integrality is also automatic, since the connection preserves $H$). The
primes dividing $k=6,9,6,5,8,6$ are excluded by \cond{p} for $A,\dots,F$. So $(e,\theta e)$ is a basis of $H$. Let $F$ be the
crystalline Frobenius for $\sigma_0$ (Proposition~\ref{q:crys}). By (C1) and (C3) it is a Frobenius structure on $H_A\otimes A^\dagger_\Q$,
which is $P\otimes A^\dagger_\Q$ through $e\mapsto\omega$ (Theorem~\ref{thm:frob}(1)); so, by Lemma~\ref{lem:unique}, the Frobenius structure
$\varphi$ of Theorem~\ref{thm:frob} is $\lambda F$ with $\lambda\in\Qp^\times$. By (C1) and (C2), $F(\sigma_0^*e)=p(g_0e+g_1\theta e)$ with $g_j\in\hat A$.
Let $\Phi_0$ be the matrix of
$\varphi$ at $t=0$ in the frame $(e,\theta e)$, with the coordinates of $\varphi\sigma_0^*e$ and $\varphi\sigma_0^*\theta e$ as columns, and $N$
the residue of $\theta$ there, so $Ne=\theta e$ and $N\theta e=0$. Since $\theta\circ\varphi\sigma_0^*=p\,\varphi\sigma_0^*\circ\theta$,
$N\Phi_0=p\,\Phi_0N$, so $\Phi_0$ is lower triangular with diagonal $(pd,d)$, and $d=\lambda g_0(0)$. The frame $(e,\theta e)$ is
$(\omega,\alpha\omega+\frac k\Delta\eta)$, so by (C3) $\det F=p\,\Delta(t)/\Delta(t^p)$ in it, and $\det\varphi=\lambda^2p\,\Delta(t)/\Delta(t^p)$, which is
$\lambda^2p$ at $t=0$. So $d^2=\lambda^2$, and $\varphi/d=\pm F$ has $\fz=p$ and $f_j=\pm g_j\in\hat A$; here $\fz=\Phi_{00}$, by pairing $\varphi\sigma_0^*e$ with $y_0$
at $t=0$, where $y_0(0)=1$ and $\theta y_0(0)=0$ (Lemma~\ref{lem:frob-ct}).

\emph{Order three.} Let $u$ be the Zagier row of which $S$ is the partner, $B$ the ring and $\sigma_B$ the lift of the proof of
Theorem~\ref{thm:frob}(2), and $\hat B=\hat A\otimes_AB=\hat A\oplus\hat As$, finite \'etale over $\hat A$, with
$\hat B^{w}=\hat A$. Let $W$ be the curve of $u$ in the variable $x$, $H=H^1_\dR(W/\hat B)$, and $L=\Sym^2H$, with basis
$\omega^2,\omega\eta,\eta^2$. With $\epsilon=\Delta_u(x)\omega^2$ and $\theta_t=\nu\theta_x$, $\nu=s^{-1}=\Delta_u/(1-cx^2)$, the frame
$(\epsilon,\theta_t\epsilon,\theta_t^2\epsilon)$ is lower triangular in that basis, with entries in $\Z[x,1/\Delta_u,1/(1-cx^2)]$ and diagonal
$(\Delta_u,\,2k\nu,\,2k^2\nu^2/\Delta_u)$ (computed exactly). These are units of $\hat B$, since \cond{p} excludes the
primes dividing $2k$. So the frame is a basis of $L$. Let $F_H$ be the crystalline Frobenius of $H$ for $\sigma_B$
(Proposition~\ref{q:crys}) and $F=\Sym^2F_H$. By (C1) and (C2), $F$ maps $\sigma_B^*L$ into $L$ and $\sigma_B^*\epsilon$ into $p^2L$. The map $\iota$ of the proof of
Proposition~\ref{prop:descent} fixes the frame vectors and acts on their coordinates by $w\colon x\mapsto1/(cx)$, which
preserves $\hat B$; so $\iota$ preserves $L$, its fixed part is the $\hat A$-span of the frame, and
$\bar F=\frac12(F+\iota F\iota^{-1})$ has the same two properties as $F$, since $p$ is odd. As $\bar F$ commutes with $\iota$
and $\epsilon$ is fixed, $\bar F(\sigma_B^*\epsilon)$ lies in $p^2L\cap L^\iota=p^2L^\iota$. By (C1) and (C3), $F_H$ is a Frobenius structure on
$H_B\otimes B^\dagger_\Q$ for $\sigma_B$. Hypotheses (1)--(3) of Proposition~\ref{prop:descent}, checked in the proof of Theorem~\ref{thm:frob}(2), do not
depend on which Frobenius structure $F_H$ is used, so the proposition applies to this one: $\bar F$ is its average, a Frobenius structure on $P$,
and by Lemma~\ref{lem:unique} the structure of Theorem~\ref{thm:frob}(2) is $d\bar F$ with $d\in\Qp^\times$. So $\varphi:=d^{-1}\cdot{}$(that structure)${}=\bar F$
satisfies
$\varphi(\sigma_0^*e)=p^2\sum_jf_j\theta^je$ with $f_j\in\hat A$. By (C3), $F_H$ multiplies the horizontal generator $\omega\wedge\eta$ of $\det H$ by $p$,
so the constant $\kappa_H$ of Proposition~\ref{prop:descent} is $p$, and by that proposition, in a frame $g$ of the canonical lattice at $t=0$,
$\bar F$ has a constant matrix $C$, triangular for the kernel flag of the residue, with diagonal $1,p,p^2$, the first on the kernel. Write
$g=(e,\theta e,\theta^2e)M$. Since $\sigma_0$ fixes $t=0$, the matrix of $\bar F$ at $t=0$ in the frame $(e,\theta e,\theta^2e)$ is $M(0)CM(0)^{-1}$, a
constant conjugation, and $M(0)$ carries the kernel flag to the flag of the residue $N$ ($Ne=\theta e$, $N\theta e=\theta^2e$, $N\theta^2e=0$). So the
entry on $e$, which is $\fz$ as in order two, is the one on the top of the flag: $\fz=p^2$.
\end{proof}

\begin{remark}\label{rem:mirror}
For $m=2$ and $\fz=p$ let $a_1$ be the Frobenius constant at $0$: $y_1\circ\varphi=\sigma_0^*y_1+a_1\sigma_0^*y_0$ for
$y_1=y_0\log t+g_1$ normalised by $g_1(0)=0$, in the sense of the pairing of Lemma~\ref{lem:frob-ct}, with $\sigma_0^*\log t=p\log t$. Then $f_1(0)=a_1/p$ (this uses the normalisation of $g_1$), and by the lemma of Dieudonn\'e and Dwork, integrality of the $f_j$ is
equivalent to $a_1\in p\Zp$ together with integrality of the mirror map $t\exp(g_1/y_0)$. This is not used below. By Lemma~\ref{lem:P0} below, $f_1(0)=0$, so $a_1=0$.
\end{remark}

\subsection{The size law}\label{ssec:Rplus}

Write $\tilde\Phi(n)=V(n)^{-T}$ for the matrix $V$ of Theorem~\ref{thm:R}. With the normalisation $\fz=p^{m-1}$,
$V=p\fz\Phi^{-T}=p^m\Phi^{-T}$, so $\tilde\Phi=p^{-m}\Phi$. Here $\Phi$, and the functions of Theorem~\ref{thm:R} in the next theorem, are
those of the Frobenius structure of Theorem~\ref{thm:R4}. By Corollary~\ref{cor:unique}, with Corollary~\ref{cor:unique-all} for $\varepsilon$
at $p=3$, the functions $P_d,Q_d$ do not depend on that choice; those corollaries do not use this section.

\begin{theorem}[size law]\label{thm:Rplus}
Let $S$ be a symmetric row and $p$ a prime with \cond{p}, and let $P_d,Q_d$ be the functions of
Theorem~\ref{thm:R}.
\begin{enumerate}
\item $P_d$ and $Q_d$ lie in $\Lambda_p$ for every digit $-1\le d\le p-1$.
\item $\tilde\Phi(n)=R(pn)+n^mG(n)$ with $R=\diag(r_0,r_\infty)$, where $r_0,r_\infty\in\Zp[x]$ have degree less than $m$,
$r_0(0)=1$, $r_\infty(0)=\kappa^{-1}$, and $n^mG$ is of type $\Lambda_p$. In particular $Q_0$ and $P_{-1}$ are divisible by
$n^m$.
\item $r_0(x)=\sum_{j<m}f_j(0)\,x^j$, $P_0(n)\equiv r_0(-pn)\pmod{n^m}$, and
$r_0(pn)\,r_\infty(pn)\equiv\kappa^{-1}c_0^{-(p-1)n}\pmod{n^m}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the Frobenius structure of Theorem~\ref{thm:R4}. Let $|\cdot|$ be the Gauss norm, the norm at the generic
point of $|t|=1$; sections are measured in the frame $\theta^je$ ($j<m$), and $|t|=|\Delta|=1$ for it. We compute
$F(n)[\omega]$ for $\omega=\mu\,dt$ with $\mu=e/t$ and $\mu=e$, that is for $\varepsilon_0$ and $\varepsilon_1$, from the \v{C}ech cocycle of
\S\ref{ssec:gluing}.

\emph{Step 1: the Gauss point.} By Theorem~\ref{thm:R4}, $f=\sum_jf_j\theta^je$ has $|f|\le1$. At $\infty$, $\varphi$ respects the
lattice spanned by the $\theta^j(te)$ (\S\ref{ssec:charts}) and $\sigma_0^*(te)=t^p\sigma_0^*e$, so each $f_j$ has a zero of order at
least $p-1$ at $\infty$; by the first paragraph of the proof of Theorem~\ref{thm:R4} (applied on
$\rho(Y)=\{|t|\ge1,\ |\Delta(t)|=|t|^2\}$, $\rho(t)=-1/(c_0t)$, which is $\PP^1$ minus the open unit disc and the residue discs
of $t_1,t_2$), $|(t^{p-1}f_j)(\infty)|\le1$. Since $\theta\circ\varphi\sigma_0^*=p\,\varphi\sigma_0^*\circ\theta$ and $\sigma_0^*(t^{-1})=t^{-p}$,
\begin{equation}\label{eq:frob-derivatives}
  \varphi\,\sigma_0^*(D^ae)=t^{-pa}\,p^{\,m-1-a}\,\theta(\theta-p)\cdots\bigl(\theta-(a-1)p\bigr)f\qquad(D=d/dt),
\end{equation}
and $\theta$ does not increase the Gauss norm in the frame, because it is a contraction on functions and the
coefficients of $L$ are integral with $|\Delta|=1$. So $|\varphi\sigma_0^*(D^ae)|\le p^{-(m-1-a)}$ for $a<m$, and
$|\varphi\sigma_0^*(D^ae)|\le1$ for $a\ge m$, as $D^ae$ is then an integral combination of the $\theta^je$ over
$\Zp[t,1/t,1/\Delta]$.

\emph{Step 2: the homotopy.} By \eqref{eq:homotopy}, the class $F(n)[\omega]$ is represented by $\omega_0=\varphi\sigma_0^*\omega$ on
$W_r$, $\omega_i=F_i(n)\omega$ on $D_i$, and $g_i=-h_i(\omega)$ on the annuli, with $\omega_0-\omega_i=\nabla_{pn}g_i$. Here $F_i(n)$
applies without a pole: near $t_i$, $e$ is a section of $\cE^\sharp$ (for $m=3$ its coordinates on $v_1,v_2,w$ are regular, the one
on $w$ being $u^{-1/2}$ times a solution $u^{1/2}\cdot(\text{unit})$; for $m=2$, $e=y_1v_2+gv_1$ with $y_1,g$ regular), so
$\frac et\,dt$ and $e\,dt$ are sections of $\cE^{\sharp\prime}$, and so is $\omega_i$, as $\varphi_i$ maps $\sigma_i^*\cE^\sharp$ into $\cE^\sharp$
(\S\ref{ssec:charts}). The functions $g_i$ are
\[
  g_i=-\sum_{k\ge1}\frac{\delta_i^k}{k!}\,\varphi\,\sigma_0^*\bigl(D_n^{\,k-1}\mu\bigr),\qquad D_n=D-\frac nt,\qquad
  \delta_i=\sigma_i(t)-t^p\in p\,\cO_K[t]\quad(\S\ref{ssec:gluing}).
\]
For $\mu=e/t$, with the rising factorial $(n+1)_j$,
\[
  D_n^{\,k-1}\Bigl(\frac et\Bigr)=\sum_{i=0}^{k-1}\binom{k-1}i(-1)^{k-1-i}(n+1)_{k-1-i}\,t^{-(k-i)}D^ie ,
\]
so the coefficient of $n^l$ in the $k$-th term involves $D^ie$ only for $i\le k-1-l$, with integral
coefficients. By Step~1 its Gauss norm is at most $p^{-e(k,l)}$, where
\[
  e(k,l)=k-\vp(k!)+\max(m-k+l,0)\ \ge\ \wt(l+m)\qquad(k\ge1,\ 0\le l\le k-1):
\]
for $k\ge l+m$ this is the definition of $\wt$, and for $k<l+m$ the left side is $l+m-\vp(k!)\ge l+m-\vp((l+m)!)$.
The case $\mu=e$ is the same. Each term is analytic on the annulus $r<|t-t_i|<1$ up to the rim (more precisely on the affinoid
$\{\varrho_0\le|t-t_i|\le1\}$ minus the open residue discs of $0$ and of the other root of $\Delta$, which contains a neighbourhood of the Gauss point,
for any $\varrho_0>p^{-1/p}$: for
$|t-t_i|>p^{-1/p}$ one has $|t^p-t_i^p|=|t-t_i|^p>|p|$, while $t_i^p$ is congruent modulo $p$ to a root of $\Delta$, its image under the
Frobenius automorphism, so $\Delta(t^p)\ne0$ there), so its
Laurent coefficients $a_\nu$ at $t_i$, which can be read on any one circle $|t-t_i|=\varrho$ near the rim (the series represents $g_i$ only there),
satisfy $|a_\nu|\varrho^\nu\le$ its sup on $|t-t_i|=\varrho$, which tends to its Gauss norm
as $\varrho\to1$; and the series converges on circles near the rim, so the Laurent coefficients of $g_i$ are
the sums of those of the terms. Hence the coefficient of $n^l$ in every Laurent coefficient of $g_i$ has
valuation at least $\wt(l+m)$. Here, and in Step~4, coefficients of $n^l$ are taken term by term, inside the sum over
$k$ and inside the functionals of Step~4, which are convergent sums of Laurent coefficients; this is allowed
because these series converge uniformly for $n$ in each disc $|n|\le p^s$ with $s<\rho_p$: on $|t-t_i|=\varrho$ the $k$-th term is at
most $C\,p^{-k\rho_p}\varrho^{-pk}p^{s(k-1)}$ for $|n|\le p^s$ with $s\ge0$. Indeed $|\delta_i^k/k!|\le p^{-k+\vp(k!)}\le p^{-k\rho_p}$; $|(n+1)_j|\le p^{sj}$;
and the coefficients of $D^ie$ on the $\theta^je$ have a pole of order at most $i-m+1$ at $t_i$ (each reduction by $L$ divides by $\Delta$ once),
so after $\sigma_0^*$ they are at most $C\varrho^{-p(i-m+1)}$ on the circle, as $|t^p-t_{i'}|=\varrho^p$ there. This bound which decreases geometrically in $k$ once $\varrho^{-p}<p^{\rho_p-s}$, that is for $\varrho$
close enough to $1$, depending on $s$.

\emph{Step 3: the class.} Split $g_i=g_i^++g_i^-$ in the frame $\theta^je$, where $g_i^-$ is the principal part at
$t_i$ (a section of $\cE$ outside $t_i$ that vanishes at $\infty$) and $g_i^+$ is regular on $D_i$. With $j$ the other
index, the forms
\[
  \Omega=\omega_0-\nabla_{pn}\bigl(g_1^-+g_2^-\bigr)\ \text{on }W_r,\qquad \Omega=\omega_i+\nabla_{pn}\bigl(g_i^+-g_j^-\bigr)\ \text{on }D_i,
\]
agree on the annuli and define a global section of $\cE'$ whose class is $F(n)[\omega]$. Write
$\Omega=\sum_{j\le m}a_j\theta^je\frac{dt}t+\sum_{j\le m}b_jt(\theta+1)^je\frac{dt}t$, in the basis of Lemma~\ref{lem:states} after the
unitriangular change $t\theta^je\mapsto t(\theta+1)^je=\theta^j(te)$; by that lemma, in $\Lambda(pn)$ these forms have the classes
$x^j\varepsilon_0$ and $x^j\varepsilon_1$, $x=pn$. Let $\rho_j$ be the coordinates of $\Res_0\,\omega_0$,
$\gamma_j$ those of $\sum_ig_i^-(0)$, and $N_0$ the residue of $\theta$ at $0$, so that $N_0\theta^je=\theta^{j+1}e$ for $j<m-1$ and
$N_0\theta^{m-1}e=0$. Then $\Res_0\Omega=\Res_0\omega_0-(N_0-x)\sum_ig_i^-(0)$, so $a_j=\rho_j-\gamma_{j-1}+x\gamma_j$ for $j<m$
($\gamma_{-1}=0$), and the sum telescopes:
\[
  \sum_{j<m}a_jx^j=\sum_{j<m}\rho_jx^j+\gamma_{m-1}x^m .
\]
At $\infty$ the $g_i^-$ vanish, so $b_j=\rho_j^\infty$ for $j<m$, the coordinates of the residue of $\omega_0$ at $\infty$ in the
frame $\theta^j(te)$. The residues at $t_1$ and $t_2$ give $a_m+t_ib_m$ as the top coordinate of $(g_i^+-g_j^-)(t_i)$;
this uses that $\omega_i$ has no part along $\theta^me\frac{dt}t$ at $t_i$, which holds because $\cE^{\sharp\prime}\subset\cE\,\frac{dt}t$ near
$t_i$ (it is $\cO v_1du+\cO v_2du+\cO u^{-1}w\,du$ for $m=3$, and $\cE\,du$ for $m=2$). And $t_1-t_2$ is a unit by \cond{p}. So
\[
  F(n)[\omega]=\Bigl(\sum_{j<m}\rho_jx^j+(\gamma_{m-1}+a_m)x^m\Bigr)\varepsilon_0+\Bigl(\sum_{j<m}\rho^\infty_jx^j+b_mx^m\Bigr)\varepsilon_1 .
\]

\emph{Step 4: sizes.} For $\omega=e\frac{dt}t$, $\omega_0=p\,\varphi\sigma_0^*(e)\frac{dt}t$, so $\rho_j=p^mf_j(0)$ and $\rho^\infty=0$. For
$\omega=te\frac{dt}t$, $\omega_0=p^m\sum_j(t^{p-1}f_j)\,t\theta^je\,\frac{dt}t$, so $\rho=0$ and $\rho^\infty\in p^m\Zp^m$ by Step~1. The numbers
$\gamma_{m-1}$, $a_m$, $b_m$ are linear functionals of norm at most $1$ of the Laurent coefficients of $g_1,g_2$ (for the
values of $g_j^-$ at $t_i$ and at $0$ because $|t_i-t_j|=|t_i|=1$). Dividing by $p^m$: $\tilde\Phi(n)=R(pn)+n^mG(n)$ with
$r_0(x)=\sum_jf_j(0)x^j$ and $r_\infty(x)=p^{-m}\sum_j\rho^\infty_jx^j$ in $\Zp[x]$, and by Step~2 the coefficient of $n^{l+m}$ in
$n^mG$ has valuation at least $\wt(l+m)$; so $n^mG$ is of type $\Lambda_p$, and so is $R(pn)$. At $n=0$,
$\tilde\Phi(0)=p^{-m}\Phi(0)=\diag(1,\finf/\fz)$ by Lemma~\ref{lem:frob-ct}, which gives $r_0(0)=1$ and $r_\infty(0)=\kappa^{-1}$.

\emph{Step 5: the rule.} By Lemma~\ref{lem:det}, $\det\tilde\Phi=\kappa^{-1}c_0^{-(p-1)n}$, so
$V=\kappa c_0^{(p-1)n}\operatorname{adj}(\tilde\Phi)^T$ is of type $\Lambda_p$, as $\kappa=\pm1$ (Proposition~\ref{prop:kappa}), and its off-diagonal entries are $-\kappa c_0^{(p-1)n}$
times those of $\tilde\Phi$, divisible by $n^m$. This gives (1) for $d\in\{0,-1\}$, and (2). For $1\le d\le p-1$, $P_d$ and $Q_d$ are the functions obtained from $V$ by the recurrence, as in the proof of Theorem~\ref{thm:R} (see the
paragraph after Corollary~\ref{cor:second}): the recurrence gives $S(pn+d)$ from the two previous values after division by $(pn+d)^m$, a unit of $\Lambda_p$,
the other coefficients being polynomials in $pn$ over $\Z$. For (3): the reflection formula
$Q_{-1}(n)=\kappa c_0^{(p-1)n}P_0(-n)$ (Theorem~\ref{thm:reflection}) and $Q_{-1}=V_{11}=\kappa c_0^{(p-1)n}\tilde\Phi_{00}$ give
$P_0(-n)=\tilde\Phi_{00}(n)\equiv r_0(pn)$; the last congruence is the determinant modulo $n^m$. Without the reflection formula,
$P_0=V_{00}=\kappa c_0^{(p-1)n}\tilde\Phi_{11}\equiv\kappa c_0^{(p-1)n}r_\infty(pn)$, so $P_0(n)\,r_0(pn)\equiv1\pmod{n^m}$ by the
determinant.
\end{proof}

\begin{corollary}\label{cor:sharp}
The size law $P_d,Q_d\in\Lambda_p$ holds for $\zeta$ at every $p\ge5$ and for $\eta$ at $p=3$ and every $p\ge7$.
\end{corollary}

The primes are those with \cond{p} (Table~\ref{tab:rows}). For the ten symmetric rows other than $\zeta$ and
$\eta$ the residue method of the companion paper \cite{Paper1} (in preparation) gives the size law by a different
route; Theorem~\ref{thm:Rplus} does not depend on it.

\begin{remark}\label{rem:sharp}
(1) Whether the bounds $\wt(j)$ are attained depends on the prime. We state two results on this for
$\zeta$ and $\eta$ at primes with \cond{p}, without proof; their proofs are in preparation \cite{SharpNote}, and nothing in
this paper uses them. Write $a_j,b_j$ for the
coefficients of $n^j$ in $P_d,Q_d$, and $\rho_i=1/t_i$ for the two rates of the recurrence.
(a) If $(-c_0)^{p-1}\not\equiv1\pmod{p^2}$ and $p\ge5$, then for
every $0\le d\le p-2$ one of $P_d,Q_d,P_{d+1},Q_{d+1}$ has a coefficient of valuation exactly $\wt(j)$ for infinitely many
$j$, so its radius of convergence is exactly $p^{\rho_p}$. Below $10^8$ this misses only $p=11$, $1006003$ for $\zeta$ and
$p=20771$, $40487$, $53471161$ for $\eta$.
(b) This one also uses Lemma~\ref{lem:frame} and
Theorem~\ref{thm:D}, for the convergence of the local solutions at $t_1,t_2$ on their residue discs. If $\rho_1$
and $\rho_2$ are both Teichm\"uller points modulo $p^2$, then every $P_d,Q_d$ converges on $|n|<p$, and
$\vp(a_j)-\wt(j)$ and $\vp(b_j)-\wt(j)$ tend to infinity. Otherwise, for every $0\le d\le p-1$, $P_d$ or $Q_d$ has radius of
convergence exactly $p^{\rho_p}$, and if $p\nmid S(d)$ then $\min(\vp(a_J),\vp(b_J))=\wt(J)$ at $J=p^k$ for all large
$k$. For $\zeta$ at $5\le p<10^8$ and $\eta$ at $7\le p<10^8$ the second case holds. For $\eta$ at $p=3$ the first
holds: the rates $11\pm2i=(-1\mp2i)^3$ are cubes, so $P_d,Q_d$ converge on $|n|<3$ and the law is not sharp there.
In the data of \S\ref{ssec:numerics-sharp} the extra losses that $\Lambda_p$ allows occur, at $j=24,49,74$ for
$\zeta$ at $p=5$.
(2) This paper does not prove a size law for Cooper's rows: Theorem~\ref{thm:Rprime} uses the lattice $\cE_\nu$ at
$\infty$, and the argument above has not been carried out there. For the digits $0\le d\le p-1$ the residue method of the
companion paper \cite{Paper1} (in preparation) gives, at every prime with \cond{p}, a rule for these digits with coefficients in
$\Lambda_p$, analytic on a disc of radius greater than $1$; by Corollary~\ref{cor:unique-all}
these coefficients would be the $P_d,Q_d$ of Theorem~\ref{thm:Rprime}. We do not rely on this here. At $s_{10}$ at $5$ and $s_7$ at $7$,
which are without \cond{p}, a computation finds that every digit,
$0$ included, loses exactly one factor $p$ against $\Lambda_p$ (see also \cite{General}, in preparation). For the digit $-1$, $\Lambda_p$ is not proved. It is supported by data: $P_{-1}$ and $Q_{-1}$ are in
$\Lambda_p$, with equality at many coefficients, for $s_7$ at $p=5,11,13,17,19,23,29,31,37,43$, $s_{10}$ at $p=3,7,11,13,17,19,23$ and
$s_{18}$ at $p=5,7,11,13,17,19,23$, for the Taylor coefficients up to order about $250$ at $p=3$ and $45$ to $55$ at the largest
primes (computed). The same data, confirmed by a second, separately written program, fit the criterion of (1)(b) for
Cooper's rows in the following form. In a scan of $s_7,s_{10},s_{18}$ at every prime $3\le p<200$ ($134$ cells; the digits $0$ and $-1$;
coefficients to order at least $p+15$), the Taylor coefficients $b_i$ of $P_d$ and $Q_d$ satisfy $v_p(b_i)\ge i$, so that these functions are
bounded by $1$ on $|n|<p$, in exactly one cell, $s_7$ at $11$ (there for every digit, to order $279$); in every other cell with \cond{p} the
bound of $\Lambda_p$ is attained at some $i\ge p$. The rates are $27,-1$ for $s_7$, $16,-4$ for $s_{10}$ and $16,12$ for $s_{18}$, so both are
Teichm\"uller points modulo $p^2$ exactly when $3^{p-1}\equiv1\pmod{p^2}$ for $s_7$, $2^{p-1}\equiv1\pmod{p^2}$ for $s_{10}$, and both for
$s_{18}$; below $200$ this is $s_7$ at $11$. The criterion then predicted $s_{10}$ at the Wieferich prime $1093$, where $v_p(b_i)\ge i$ was found
to order $1129$, while $s_7$ and $s_{18}$ at $1093$ and $s_{10}$ at $1097$ attain the bound of $\Lambda_p$ from $i=p$ on. This tests boundedness
by $1$, not the radius: a radius below $p$ shows only as losses that grow by one factor $p$ in each block of $p$ coefficients, which
the data show at $p=11,13$ up to the $17$th to $20$th block, but not at $1093$, where only the first block is in range. The
criterion itself has a proof for Cooper's rows, in preparation \cite{CooperCriterion}, which we do not give here; it states: at every odd prime with \cond{p} and for $0\le d\le p-1$, if both rates are Teichm\"uller points modulo $p^2$, every
$P_d,Q_d$ converges on $|n|<p$ and, for the coefficients $a_j$ of $P_d$ and $b_j$ of $Q_d$, $\vp(a_j)-\wt(j)$ and $\vp(b_j)-\wt(j)$ tend to infinity; otherwise $P_d$ or $Q_d$ has radius of convergence
exactly $p^{\rho_p}$. These two statements hold for the digit $-1$ as well. That proof uses the rule in $\Lambda_p$ of the companion paper
and, from this paper, Theorems~\ref{thm:Rprime}, \ref{thm:D}, \ref{thm:norel} and Lemma~\ref{lem:frame}.
At primes without \cond{p} nothing is claimed.
\end{remark}

\subsection{The constants at the origin}\label{ssec:constants}

Theorem~\ref{thm:Rplus} leaves the polynomial $r_0$ open. It is $1$, but the proof below uses a published
congruence; we know no proof from the Frobenius structure alone. (The Tate parameter of the families of
Table~\ref{tab:weierstrass} is $\pm t^k(1+O(t))$, which suggests a second route through Katz's formulas for the Tate
curve; we have not written it.)

\begin{quoted}[Straub]\label{q:straub}
For each of the fifteen sporadic sequences, every prime $p\ge3$ and all integers $n,r\ge1$,
$S(p^rn)\equiv S(p^{r-1}n)\pmod{p^{2r}}$ \cite[Theorem~1.1]{Straub}.
\end{quoted}

We quote the statement from the arXiv version of \cite{Straub}. For most rows Straub collects the congruence from earlier papers,
and for $p=3$ he notes that these do not always discuss that prime and that their arguments still apply; our uses at $p=3$ (the
rows $D$, $E$, $\varepsilon$, $\eta$) rest on that remark. So for these four rows at $p=3$, parts (2) and (3) of Lemma~\ref{lem:P0}, the equality
$r_0=1$, and the results below that use them rest on that remark, not on a published proof. The congruence holds for the sequences of Table~\ref{tab:rows} in all our tests
(\S\ref{ssec:numerics-towers}).

\begin{lemma}\label{lem:P0}
Let $S$ be a symmetric row and $p$ a prime with \cond{p}.
\begin{enumerate}
\item $P_0(n)P_0(-n)\equiv1\pmod{n^{2m}}$.
\item $P_0'(0)=0$.
\item $P_0\equiv1\pmod{n^3}$; for $m=3$, moreover $P_0\equiv1+l_3n^3+l_5n^5\pmod{n^6}$ for some $l_3,l_5$.
\end{enumerate}
Hence $r_0=1$ in Theorem~\ref{thm:Rplus}, that is $f_j(0)=0$ for $1\le j<m$, and
$V(n)\equiv\diag\bigl(1,\kappa c_0^{(p-1)n}\bigr)\pmod{n^m}$.
\end{lemma}

\begin{proof}
(1) By the reflection formula (Theorem~\ref{thm:reflection}, which is Theorem~\ref{thm:B}(2)),
\[
  P_0(n)P_0(-n)+c_0^{-1}Q_0(n)Q_0(-n)=1,
\]
and $n^m$ divides $Q_0$ by Theorem~\ref{thm:Rplus}(2).

(2) Put $c_1=P_0'(0)$, $k=p-1$ and $n=kp^r$ with $r\ge0$. By Theorem~\ref{thm:Rplus}, $P_0$ and $Q_0$ lie in
$\Lambda_p$ and $n^m\mid Q_0$. As $\wt(l)\ge2$ for $l\ge2$ (here $p\ge3$ is used), every term of $P_0(n)$ beyond $1+c_1n$, and
every term of $Q_0(n)$, has valuation at least $2r+2$. So the rule at the digit $0$ gives
$S(kp^{r+1})\equiv(1+c_1kp^r)\,S(kp^r)\pmod{p^{2r+2}}$. By Quoted result~\ref{q:straub} the left side is $\equiv S(kp^r)$
modulo $p^{2r+2}$, and $S(kp^r)\equiv S(p-1)$ modulo $p$ by Quoted result~\ref{q:lucas}, a unit by the proof of
Proposition~\ref{prop:kappa}(3) (see also \S\ref{ssec:uniqueness}). Hence $\vp(c_1)\ge r+2$ for every $r$, and $c_1=0$.

(3) By (1), $\log P_0$ is an odd power series modulo $n^{2m}$, and by (2) its coefficient of $n$ vanishes. So
$\log P_0\equiv l_3n^3$ modulo $n^4$, and $\equiv l_3n^3+l_5n^5$ modulo $n^6$ when $m=3$; exponentiate. Finally
$P_0(n)\,r_0(pn)\equiv1$ modulo $n^m$ (end of the proof of Theorem~\ref{thm:Rplus}) and $P_0\equiv1$ modulo $n^m$, as $m\le3$; so
$r_0(pn)\equiv1$, and $\deg r_0<m$ gives $r_0=1$ and $f_j(0)=0$. The statement on $V$ follows from Theorem~\ref{thm:Rplus}(2), with
$V_{11}=Q_{-1}=\kappa c_0^{(p-1)n}P_0(-n)$ by the reflection formula.
\end{proof}

Part (2) is arithmetic and does not follow from Theorem~\ref{thm:Rplus} alone: for $u\in1+p\Zp$ the sequence
$u^nS(n)$ has the rule $\tilde P_0=u^{(p-1)n}P_0$, $\tilde Q_0=u^{(p-1)n+1}Q_0$, which still has the properties (1) and (2) of
Theorem~\ref{thm:Rplus}, but $\tilde P_0'(0)=(p-1)\log u\ne0$ for $u\ne1$.

\begin{corollary}\label{cor:super}
Let $S$ be one of the six symmetric rows with $m=3$ and $p$ a prime with \cond{p}. Then for all $n,r\ge1$
\[
  S(p^rn)\equiv S(p^{r-1}n)\pmod{p^{3r}}\quad(p\ge5),\qquad S(3^rn)\equiv S(3^{r-1}n)\pmod{3^{3r-1}}\quad(p=3).
\]
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:P0} and Theorem~\ref{thm:Rplus}, $P_0-1=\sum_{j\ge3}a_jn^j$ and $Q_0=\sum_{j\ge3}b_jn^j$ with
$\vp(a_j),\vp(b_j)\ge\wt(j)$. Apply the rule at $p^{r-1}n$: the terms have valuation at least $\wt(j)+(r-1)j$, and $\wt$ is
non-decreasing with $\wt(3)=3$ for $p\ge5$ and $\wt(3)=2$ for $p=3$.
\end{proof}

For $p\ge5$ these congruences are known, row by row (see \cite[Table~2]{PinedaMontoya} and the papers cited
there, among them \cite{OsburnSahuStraub,AlinquantOsburn}). What is new is only that they follow, for all six
rows at once, from the congruences modulo $p^{2r}$ of Quoted result~\ref{q:straub}; since the proof uses those,
it is not a new proof of them. For $m=2$ the argument returns Quoted result~\ref{q:straub} and nothing more.
At $p=3$ (the rows $\eta$ and $\varepsilon$) we have not searched the literature; numerically the congruence
holds even modulo $3^{3r}$ (\S\ref{ssec:numerics-towers}).

\subsection{Towers}\label{ssec:towers}

\begin{corollary}[towers]\label{cor:towers}
Let $S$ be a symmetric row, $p$ a prime with \cond{p}, and $V$ the matrix of Theorem~\ref{thm:R}.
\begin{enumerate}
\item There is a unique matrix $H(n)$ of formal power series with $H(0)=I$ and $H(pn)V(n)=V(0)H(n)$. It is of type
$\Lambda_p$, and $\det H(n)=\exp\bigl(-n\log(c_0^{p-1})/(p-1)\bigr)$, so $H^{-1}$ is of type $\Lambda_p$ as well.
\item Put $W(k)=H(k)\,(S(k),S(k-1))^T\in\Zp^2$ and
$\Phi_k(z)=(H^{-1})_{00}(kz)\,W_0(k)$, $\Psi_k(z)=(H^{-1})_{01}(kz)\,W_1(k)$. Then for all integers $k\ge1$ and $r\ge0$
\[
  S(kp^r)=\Phi_k(p^r)+\kappa^r\,\Psi_k(p^r).
\]
\item The coefficients of $z^a$ in $\Phi_k$ and $\Psi_k$ have valuation at least $\wt(a)$, for every $k$; both series
converge on $|z|<p^{\rho_p}$. The series $\Psi_k(z)$ is divisible by $z^m$, and $\Phi_k(z)-\Phi_k(0)$ by $z^3$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Put $H_j=V(0)^{-j}V(p^{j-1}n)\cdots V(pn)V(n)$. Then $H_{j+1}=(I+D_j)H_j$ with
$D_j=V(0)^{-j-1}\bigl(V(p^jn)-V(0)\bigr)V(0)^j$. By Theorem~\ref{thm:Rplus}, $V$ is of type $\Lambda_p$, so the coefficient of $n^l$
in $V(p^jn)-V(0)$, $l\ge1$, has valuation at least $\wt(l)+jl$; as $V(0)=\diag(1,\kappa)$ with $\kappa=\pm1$, $D_j\in p^j\Lambda_p$.
Since $\Lambda_p$ is a ring closed under coefficientwise limits, the $H_j$ converge in $\Lambda_p$ to some $H$ with $H(0)=I$,
and $H_j(pn)V(n)=V(0)H_{j+1}(n)$ gives the functional equation. If $H'$ is another formal solution,
$K=H'H^{-1}$ satisfies $K(pn)=V(0)K(n)V(0)^{-1}$, so its coefficient $K_l$ of $n^l$ satisfies $p^lK_l=V(0)K_lV(0)^{-1}$;
the eigenvalues of conjugation by $V(0)$ are $\pm1$, so $K_l=0$ for $l\ge1$. Taking determinants, $\delta=\det H$
satisfies $\delta(n)=c_0^{(p-1)n}\delta(pn)$ (Theorem~\ref{thm:R}) and $\delta(0)=1$, whose only formal solution is the
exponential stated; with $x=-\log(c_0^{p-1})/(p-1)$ of valuation at least $1$, the coefficient $x^l/l!$ has
valuation at least $l-\vp(l!)\ge\wt(l)$, and the same holds for $\delta^{-1}$.

(2) Elements of $\Lambda_p$ map $\Zp$ to $\Zp$, so $W(k)\in\Zp^2$. At integers $n\ge1$,
\[
  W(pn)=H(pn)V(n)\,(S(n),S(n-1))^T=V(0)W(n),
\]
so $W(kp^r)=\diag(1,\kappa^r)W(k)$; apply $H^{-1}(kp^r)$.

(3) The coefficient of $z^a$ is $k^a$ times a coefficient of $H^{-1}$ times an entry of $W(k)$. By
Lemma~\ref{lem:P0}, $V\equiv\diag(1,*)$ modulo $n^m$, and the off-diagonal entries are $O(n^m)$; so every $H_j$, and $H$,
is diagonal modulo $n^m$, which gives $z^m\mid\Psi_k$. The entry $(0,0)$ of a product of the $V(p^in)$ is the
product of the entries $P_0(p^in)$ plus terms with at least two off-diagonal factors, which are $O(n^{2m})$; so
$H_{00}\equiv1$ modulo $n^3$ by Lemma~\ref{lem:P0}(3), and $(H^{-1})_{00}=\bigl(H_{00}-H_{01}H_{10}/H_{11}\bigr)^{-1}\equiv1$ modulo $n^3$
as well, which gives $z^3\mid\Phi_k-\Phi_k(0)$.
\end{proof}

\begin{proposition}[towers for Cooper's rows]\label{prop:towers-cooper}
Let $S$ be a Cooper row, $p$ a prime with \cond{p}, and $\epsilon$ as in Theorem~\ref{thm:Rprime}(3). Fix $1<R<p^{\rho_p}$. For
each $k\ge1$ there are power series $\Phi_k,\Psi_k$, converging on $|z|\le R$ and bounded there independently
of $k$, with $z^2\mid\Psi_k$ and
\[
  S(kp^r)=\Phi_k(p^r)+\epsilon^r\,\Psi_k(p^r)\qquad(r\ge0).
\]
\end{proposition}

\begin{proof}
Let $X(n)=(S(n),(n-\nu)S(n-1))^T$ and $V=\Psi^T$, so $X(pn)=V(n)X(n)$ at integers $n\ge0$ and $V(0)=\diag(1,\epsilon p)$
(Theorem~\ref{thm:Rprime}); $V$ and $V^{-1}$ are analytic on $|n|<p^{\rho_p}$, and $\det V=\epsilon p\,u$ with $u$ analytic,
without zeros, $u(0)=1$. When $\epsilon=1$ the eigenvalue $p$ of $V(0)$ is resonant, and the product of
Corollary~\ref{cor:towers} is not available.

\emph{Step 1: shape at $0$.} The recurrence reads $X(n)=n^{-3}\tilde S(n)X(n-1)$ with
\[
  \tilde S(n)=\begin{pmatrix}\beta(n-1)&c_0(n-1)(n-1+\nu)\\ n^3(n-\nu)&0\end{pmatrix},
\]
and $T_\nu(n)$ of \S\ref{sec:cooper} is $(n^{-3}\tilde S(n)^T)^{-1}$. Transposing and inverting the identity
$\Phi_\nu(n)T_\nu(n)=T_\nu(pn)\cdots T_\nu(pn-p+1)\Phi_\nu(n-1)$ of meromorphic functions gives
\[
  V(n)\,n^{-3}\tilde S(n)=(pn)^{-3}\tilde S(pn)M(n),\qquad M(n)=\prod_{i=1}^{p-1}\bigl((pn-i)^{-3}\tilde S(pn-i)\bigr)\,V(n-1),
\]
with $M$ analytic at $0$. The lower right entries of this identity read
$V_{10}(n)\,c_0(n-1)(n-1+\nu)=n^3(pn-\nu)M_{01}(n)$, and $c_0(1-\nu)\ne0$, so $V_{10}$ is divisible by $n^3$. (The identity holds as one of meromorphic functions by the construction of \S\ref{sec:cooper}; by
Corollary~\ref{cor:unique-all} it would also follow from its values at the integers.)

\emph{Step 2: a row for the eigenvalue $1$.} On $|n|\le R$, $\|V(p^in)-V(0)\|=O(p^{-i})$ and $\|V(0)\|\le1$, so the
products $h_j=(1,0)V(p^{j-1}n)\cdots V(n)$ are bounded and $h_{j+1}-h_j=(1,0)(V(p^jn)-V(0))\,V(p^{j-1}n)\cdots V(n)=O(p^{-j})$.
The limit $h$ is analytic, $h(0)=(1,0)$ and $h(pn)V(n)=h(n)$. It has no zero: $h(n_1)=0$ would give
$h(p^jn_1)=0$ for all $j$, hence $h(0)=0$.

\emph{Step 3: a column for $\epsilon p$.} Let $J=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$ and $D(n)=\prod_{j\ge0}u(p^jn)$, so
$D(n)=u(n)D(pn)$. Since $VJV^T=\det V\cdot J$, the column $g_1=Jh^T/D$ satisfies $V(n)g_1(n)=\epsilon p\,g_1(pn)$, and $g_1(0)=(0,1)^T$.

\emph{Step 4: a column for $1$.} Enlarging $R$ we may take $R\in p^{\Q}$. The analytic functions on $|n|\le R$ then form a
principal ideal domain, and $h_0,h_1$
have no common zero, so there is an analytic column $x$ with $hx=1$. Then $h(pn)\bigl(V(n)x(n)-x(pn)\bigr)=0$, so
$V(n)x(n)-x(pn)=w(n)g_1(pn)$, with $w$ analytic (apply an analytic row $y$ with $y\,g_1(pn)=1$), and $g_0=x+\tau g_1$ satisfies $V(n)g_0(n)=g_0(pn)$ if and only if
$\tau(pn)-\epsilon p\,\tau(n)=w(n)$, that is $(p^j-\epsilon p)\tau_j=w_j$ for all $j$. Since $\vp(p^j-\epsilon p)\le1$ unless $\epsilon=1$, $j=1$, this
has a solution converging on $|n|\le R$ as soon as $w_1=0$ when $\epsilon=1$. In that case a formal solution
$g_0=(1,0)^T+\sum_{j\ge1}a_jn^j$ of $V(n)g_0(n)=g_0(pn)$ exists: at order $j$ the equation is $(p^j-V(0))a_j=(\text{known})$, and
$p^j-V(0)=\diag(p^j-1,p^j-p)$ is invertible except for $j=1$, where the second row asks for the coefficient of $n$
in $V_{10}$, which vanishes by Step~1. For a formal solution, $hg_0$ is a constant ($h(n)g_0(n)=h(pn)g_0(pn)$), equal
to $1$, so $g_0-x=\tau g_1$ with $\tau$ formal satisfying the equation above; its coefficient at $j=1$ forces $w_1=0$.

\emph{Step 5.} With $G=(g_0,g_1)$, $V(n)G(n)=G(pn)\diag(1,\epsilon p)$ and $\det G=hg_0/D=1/D$. So $Y=G^{-1}X$ satisfies
$Y(pn)=\diag(1,\epsilon p)Y(n)$, and $X(kp^r)=G(kp^r)\diag(1,(\epsilon p)^r)Y(k)$. Put $\Phi_k(z)=G_{00}(kz)Y_0(k)$ and
$\Psi_k(z)=z\,G_{01}(kz)Y_1(k)$. As $G_{01}(0)=0$, $z^2\mid\Psi_k$; and $Y(k)=G(k)^{-1}X(k)$ is bounded independently of $k$, since
$X(k)\in\Zp^2$ and $G^{-1}$ is bounded on $\Zp$.
\end{proof}

No integrality is claimed in Proposition~\ref{prop:towers-cooper}. Step~1 also gives a short proof that $P_{-1}$ is
divisible by $n^m$ for the symmetric rows, which is part of Theorem~\ref{thm:Rplus}(2).

\begin{remark}[Blanco G\'omez's conjectures]\label{rem:BG}
Conjecture~4 of \cite{BG8} (his Conjecture~11.5) asks, for each of the fifteen sequences and all but finitely
many $p$, for a character $\chi$ and series $\Phi_k,\Psi_k$, convergent on a disc of radius greater than $1$ with
bounds uniform in $k$, such that $S(kp^r)=\Phi_k(p^r)+\chi(p)^r\Psi_k(p^r)$. Corollary~\ref{cor:towers} and
Proposition~\ref{prop:towers-cooper} prove it at every prime with \cond{p}, with $\chi(p)=\kappa$, one quadratic character
for each symmetric row (Theorem~\ref{thm:B}(3)), and $\chi(p)=\epsilon$ for Cooper's rows. The conjecture does not name $\chi$. At $p\ge5$ he proves it for six sequences, $A$, $\gamma$, $\alpha$, $\delta$, $\varepsilon$ and $C$ \cite[Theorem~2]{BG8} (the first three,
with one series, already in \cite[Theorem~1.1]{BG7}), and for $E$, with $\chi(p)=\leg{-1}p$, in \cite{BG9}. Our $\chi$ agrees with his proved cases $C$
\cite[Theorem~9.5]{BG8} and $E$, and with his numerical readings for $B,D,F,s_7,s_{10},s_{18}$, but not for $\zeta$ and $\eta$: his
Table~2 records one function for $\zeta$ ($p\ge7$), and he reports irregular behaviour for $\zeta$ at $5$ and $\eta$ at $5$ and $7$, while $\kappa=\leg{-3}p$ and $\leg5p$; the
test of \S\ref{ssec:numerics-towers} supports $\kappa$. By his Remark~6.5 and Proposition~6.6, his pair of series is ours
when $\kappa=-1$; when $\kappa=1$ his single series is $\Phi_k+\Psi_k$.

For $\gamma,\alpha,\delta,\varepsilon$ ($\kappa=1$; \cond{p} holds for all $p\ge5$), Conjecture~8.2 of \cite{BGint}, stated there as open,
asks that the coefficients of $z^a$ in his series lie in $p^4\Zp$ for $a\ge4$; this is Corollary~\ref{cor:towers}(3), as
$\wt(a)\ge4$ for $a\ge4$ and $p\ge5$. Its consequence $\Delta_r/p^{3r}\equiv\Delta_s/p^{3s}\pmod{p^{\min(r,s)}}$, with
$\Delta_r=S(kp^r)-S(kp^{r-1})$, also uses the vanishing of the coefficients of $z$ and $z^2$, which
Corollary~\ref{cor:towers}(3) gives. For all twelve symmetric rows Corollary~\ref{cor:towers}(3) extends the shape of his
Theorems~A and~D \cite{BGint} (seven rows) with the bound $p^{\wt(a)}$, which is $p^a$ for $a\le p-1$; his $c_2(m)=0$ for Franel's
sequence \cite[Proposition~7.2]{BGint}, which in our notation says that $\Psi_k$ is divisible by $z^3$, is not covered.
In the other direction, for $m=2$ and $\kappa=-1$, where his pair is ours, Corollary~\ref{cor:towers}(3) says that his
first series has no term in $z^2$; for $C$ and $E$ at such primes this is more than the absence of the term in $z$
in \cite[Theorem~A]{BGint} and \cite[Theorem~2(ii)]{BG8}. We have not checked the proofs of
\cite{BG7,BG8,BGint,BG9}, except the elementary Remark~6.5 and Proposition~6.6 of \cite{BG8}.
\end{remark}

% ======================================================================
\section{The prime \texorpdfstring{$2$}{2}}\label{sec:prime2}
% ======================================================================

At $p=2$ the radius $p^{\rho_p}$ of Theorem~\ref{thm:R} equals $1$ and the disc $|n|<1$ is open: it contains
the even integers and no odd one. The construction still works on each parity class of $n$, for the four
rows whose singular points stay apart modulo $2$ (on the $t$-line for $B$, $D$, on the $x$-line of
Proposition~\ref{prop:clausen} for $\zeta$, $\eta$). This section proves Theorem~\ref{thm:E}; Cooper's rows, which need a
different argument and give a better result, are in \S\ref{ssec:cooper2}; the rows $C$, $\gamma$, $\delta$, whose singular points share one
residue disc, are in \S\ref{ssec:cgd2}, with the proof in Appendix~\ref{app:cgd2}; and uniqueness for the seven symmetric rows with $c_0$ odd
is in \S\ref{ssec:uniq2-sym}. The Frobenius
structures at $2$ for $B$ and $D$ are Theorem~\ref{thm:frob}(1).

We apply Quoted results~\ref{q:transfer} and~\ref{q:robba} at $p=2$. We know of no restriction to odd $p$ in
them, but we have not compared the printed statements with this case.

\emph{Notation on a class.} For $n_0\in\{0,1\}$ and $x=n-n_0$, a function \emph{on the class of $n_0$} is a power
series in $x$ with coefficients in $\Q_2$ that converges on $|x|<1$; it is defined on $n_0+2\Z_2$. For an odd
integer $b$ we put $b^n=b^{n_0}(b^2)^{x/2}$ on the class of $n_0$, where $(b^2)^{x/2}=\exp(\frac x2\log b^2)$
converges for $|x|<2$ because $b^2\equiv1\pmod8$ (so $|\frac x2\log b^2|\le|x|/4$); only $|x|<1$ is used. It agrees with the integer powers on the class. It is not
one analytic function on $\Z_2$ when $b\equiv3\pmod4$, which is the case for $-c_0$ for $B$ and for $D$.

\subsection{The rows \texorpdfstring{$B$}{B} and \texorpdfstring{$D$}{D}}\label{ssec:R2}

\begin{theorem}\label{thm:R2}
Let $S$ be $B$ or $D$ and $p=2$. There are functions $P_0,Q_0,P_{-1},Q_{-1}$ on each class, such that
\begin{enumerate}
\item for every integer $n\ge0$, with $V$ as in \eqref{eq:rule},
\[\bigl(S(2n),S(2n-1)\bigr)^T=V(n)\bigl(S(n),S(n-1)\bigr)^T;\]
\item $\det V(n)=\kappa\,(-c_0)^n$ and $V(0)=\diag(1,\kappa)$ with $\kappa=\pm1$;
\item $Q_{-1}(n)=\kappa(-c_0)^nP_0(-n)$ and $P_{-1}(n)=-\kappa(-c_0)^nc_0^{-1}Q_0(-n)$; hence
\[P_0(n)P_0(-n)+c_0^{-1}Q_0(n)Q_0(-n)=1.\]
\end{enumerate}
The digit $1$ follows from the recurrence, because $(2n+1)^2$ is a unit.
\end{theorem}

The sign is $\kappa=1$ for $D$ and $\kappa=-1$ for $B$ (Theorem~\ref{thm:uniq2-sym}(2)).
Lemma~\ref{lem:U} gives no uniqueness at $2$, because every $S(n)$ is odd for these rows; uniqueness is proved in
\S\ref{ssec:uniq2-sym} by another argument.

\begin{proof}
We go through \S\S\ref{ssec:states}--\ref{ssec:thmR} and~\ref{ssec:unique}--\ref{ssec:reflection} and list what changes.

\emph{Singular points.} $\ell$ and $c_0$ are odd ($\ell=9,c_0=-27$ for $B$, $\ell=11,c_0=1$ for $D$), so
$\Delta\equiv1+t+t^2\pmod2$. The roots $t_1,t_2$ are units, conjugate over $\Q_2$, distinct modulo $2$, and lie in
$K=\Q_2(\omega)$, $\omega^2+\omega+1=0$. All exponents are integers. The module of states, its basis and the
functionals $\ct_J,\ct^\infty_J$ (\S\ref{ssec:states}) do not involve $p$.

\emph{Charts.} Lemma~\ref{lem:frame} gives frames on the four discs, with nilpotent residues; squaring
exchanges the two discs of $t_1,t_2$, so there it is applied with $q=4$, as explained after the lemma. The lift on the disc of $t_i$ is $\sigma_i(t)=t_{i'}+(t-t_i)^2$ with
$i'\ne i$. With $u=t-t_i$ one has $\sigma_i(t)-t^2=(t_{i'}-t_i^2)-2t_iu$, so $|\lambda_i-1|\le\frac12$ on the whole disc.
On the class of $n_0$ we use $\lambda_i^{-n}=\lambda_i^{-n_0}\sum_k\binom{-x}k(\lambda_i-1)^k$, which converges for $|x|<1$ and
gives the integer powers at the integers of the class.

\emph{Gluing.} Take $r^2>\frac12$. On the annulus $|t-t_i|=s\in(r,1)$ the image point $t^2$ lies at distance
$s^2>\frac12$ from $t_{i'}$, while $|\delta_i|=|\sigma_i(t)-t^2|\le\frac12$; so the untwisted Taylor series of
\eqref{eq:homotopy} converges, and the twist contributes $(1+\delta_i/t^2)^{-n}$, a binomial series in $x$ that
converges for $|x|<1$. Proposition~\ref{prop:F} holds with entries analytic on each class.

\emph{Constant terms.} Lemma~\ref{lem:frob-ct} holds as stated, so $\Phi(0)=\diag(2\fz,2\finf)$.

\emph{Determinant.} \eqref{eq:Phi-T} holds, and $\det T(2n)\det T(2n-1)=n^2/(c_0^2(n-1)^2)$ gives
$g(n)=(-c_0)^{-1}g(n-1)$ for $g=\det\Phi$. This relates the two classes: writing $g_{n_0}$ for $g$ on the class
of $n_0$, $g_1(x)=(-c_0)^{-1}g_0(x)$ and $g_0(x)=(-c_0)^{-1}g_1(x-2)$. So $h(x)=g_0(x)(c_0^2)^{x/2}$ is analytic on
$|x|<1$ with $h(x)=h(x-2)$; it takes one value on $2\Z$, which accumulates in $|x|\le\frac12$, so $h$ is
constant. Hence $\det\Phi(n)=4\fz\finf(-c_0)^{-n}$ on both classes, and $V=2\fz\Phi^{-T}$ has the
determinant and the value at $0$ in (2), with $\kappa=\fz/\finf$. Part (1) follows as in Theorem~\ref{thm:R}.

\emph{$\kappa=\pm1$.} The argument of Proposition~\ref{prop:kappa}(2) with $m=2$ does not involve $p$: the Wronskian
is a constant times $\Delta^{-1}$, a rational function, so $g=\fz^2p^{-1}\Delta(t)/\Delta(t^p)=\finf^2p^{-1}\Delta(t)/\Delta(t^p)$ and
$\fz^2=\finf^2$.

\emph{Reflection.} Let $\mathbb D=\{|n|<1\}\cup\{|n-1|<1\}$, the union of the two class discs. It contains the integers and is stable under
$n\mapsto-n$ and $n\mapsto n-1$, because $|2|<1$; and $-n$ lies in the class of $n$. Transposing and inverting \eqref{eq:Phi-T} gives
$V(n)M_n=M_{2n}M_{2n-1}V(n-1)$ on $\mathbb D$, as in the proof of Corollary~\ref{cor:second}; $\det V(n)=\kappa(-c_0)^n$ has no zero; and
$V(0)=\diag(1,\kappa)$. So Lemma~\ref{lem:lifts} applies with $p=2$: $\tilde V(n)=\kappa^{-1}(-c_0)^nJ^{-1}V(-n)J$ is analytic on each class disc (with $b=-c_0$, the
class-wise functions satisfy $b^{-n}b^n=1$, because on the class of $1$, $-n=1+(-2-x)$ for $n=1+x$ and $(b^2)^{(-2-x)/2}=b^{-2}(b^2)^{-x/2}$)
and gives the rule at every integer $n\ge0$. By Theorem~\ref{thm:uniq2-sym}(1), applied on each class disc to the rows of $\tilde V-V$, we get
$\tilde V=V$; that theorem uses parts (1) and (2) of the present theorem, not part (3). As in the proof of Theorem~\ref{thm:reflection},
$\tilde V=V$ says $V(n)=\kappa(-c_0)^nJV(-n)J^{-1}$, whose second row is (3), and the quadratic relation follows from
$\det V(n)=\kappa(-c_0)^n$. Through Theorem~\ref{thm:uniq2-sym}, part (3) rests on the finite computation of \S\ref{ssec:uniq2-sym}.
\end{proof}

\subsection{The rows \texorpdfstring{$\zeta$}{zeta} and \texorpdfstring{$\eta$}{eta}}\label{ssec:zeta-eta-2}

On the $t$-line of a partner the method breaks at $2$: $\Delta_v=1-2at-(4c-a^2)t^2\equiv(1+t)^2\pmod2$, so
$t_1,t_2$ share a residue disc, and the exponent $\frac12$ at $t_i$ is not in $\Z_2$. We work on the $x$-line of
Proposition~\ref{prop:clausen}. Let $u\in\{B,D\}$ with $(a,b,c)=(9,3,27)$ or $(11,3,-1)$, and $v$ its partner, $\zeta$
or $\eta$, with $c_0=4c-a^2$, which is odd. Let $\pi\colon\PP^1_x\to\PP^1_t$, $t=-x/\Delta_u(x)$, and $\iota(x)=1/(cx)$.

\emph{Setting.} Let $\Sigma=\pi^{-1}\{0,\infty\}=\{0,\infty,r_1,r_2\}$, with $r_1,r_2$ the roots of $\Delta_u$. As $a$ and $c$
are odd, $\Delta_u\equiv1+x+x^2\pmod2$, so the four points lie in distinct residue discs and $r_1,r_2\in K\smallsetminus\Q_2$.
The module $M=\Sym^2P_u$ is singular exactly at $\Sigma$, with unipotent local monodromy, and it is smooth at the
branch points $x=\pm c^{-1/2}$ of $\pi$, which lie over $t_1,t_2$. The form $\pi^*(dt/t)=\frac{1-cx^2}{x\Delta_u}\,dx$ has
simple poles exactly at $\Sigma$. Let $E$ be the canonical extension of $M$ (nilpotent residues at $\Sigma$), and $C_x(n)$
the complex $E\to E\otimes\Omega^1(\log\Sigma)$, $w\mapsto\nabla w-n\,w\,\pi^*(dt/t)$. The group $\{1,\iota\}$ acts on $M$
through the isomorphism $j$ of \S\ref{ssec:partners}, and on $E$ and $C_x(n)$.

\begin{lemma}\label{lem:invariant}
As complexes of coherent sheaves on $\PP^1_t$, $\bigl(\pi_*C_x(n)\bigr)^\iota=C^\sharp_v(n)$. Hence
the $\iota$-invariant part of $\mathbb H^1(\PP^1_x,C_x(n))$ is $\Lambda_v(n)$, compatibly with base change
in $n$.
\end{lemma}

\begin{proof}
The statement is algebraic, and two coherent subsheaves of a vector bundle that agree after completion
at every point agree; so it suffices to compare formal completions. Away from the branch points $\pi$ is
\'etale and $\iota$ exchanges the two sheets, so the invariant part of $\pi_*$ of $E$ is the lattice of $P_v$ with
the same local type: free where $P_v$ is smooth, and the canonical extension at $t=0$ and $t=\infty$, which is
$\cE$ there (Lemma~\ref{lem:operator}(3)). The same holds for the forms. At a branch point let $w'$ be a
local coordinate upstairs with $w'^2=w$, $w=t-t_i$. By Lemma~\ref{lem:operator}(4) the exponents of $P_v$ at
$t_i$ are $0,\frac12,1$ without logarithm, so the residue on the canonical lattice $\cE^\sharp$ is semisimple
with eigenvalues $0,0,\frac12$; as no two of them differ by a non-zero integer, $\cE^\sharp\otimes K[[w]]$ has a
formal frame $v_1,v_2,z$ with $v_1,v_2$ horizontal and $w\frac d{dw}z=\frac12z$. (Lemma~\ref{lem:frame} is not
available here: at $p=2$ the exponent $\frac12$ is not in $\Z_2$; but only the formal frame is needed.) The
horizontal formal sections of $M$ at the branch point are $v_1,v_2,z/w'$, since $w'\frac d{dw'}(z/w')=0$, and
$E=M$ is spanned by them there. The element $\iota$ fixes $v_1,v_2,z$ and
changes the sign of $w'$. So the invariant sections are $\cO v_1+\cO v_2+w'\cO\,(z/w')=\cO v_1+\cO v_2+\cO z=\cE^\sharp$. For
forms, $dw'$ is anti-invariant and $dw=2w'dw'$, so the invariant part of $E\,dw'$ is
$\cO v_1\,dw+\cO v_2\,dw+\cO z\,\frac{dw}{w}$, which is $\cE^\sharp\,dw+\nabla\cE^\sharp=\cE^{\sharp\prime}$. The twist is regular there. As
$\pi$ is finite, $\pi_*$ is exact on coherent sheaves; taking invariants is exact in characteristic $0$; and
Lemma~\ref{lem:sharp} identifies $\mathbb H^1(C^\sharp_v(n))$ with $\Lambda_v(n)$.
\end{proof}

So $\mathbb H^1(\PP^1_x,C_x(n))$ need not be described beyond its invariant part. (It is free of rank $6$; as
$E\cong\cO(2)\oplus\cO\oplus\cO(-2)$, it is not a quotient of global forms, which is why we pass through the lemma.)

\begin{theorem}\label{thm:zeta-eta-2}
Let $v$ be $\zeta$ or $\eta$ and $p=2$. There are functions $P_0,Q_0,P_{-1},Q_{-1}$ on each class such that
$\bigl(v(2n),v(2n-1)\bigr)^T=V(n)\bigl(v(n),v(n-1)\bigr)^T$ for all integers $n\ge0$, with $\det V(n)=\kappa(-c_0)^n$,
$V(0)=\diag(1,\kappa)$ and $\kappa=-1$. The digit $1$ follows from the recurrence.
\end{theorem}

\begin{proof}
\emph{Frobenius.} Theorem~\ref{thm:frob}(1) gives a Frobenius structure $\varphi_u$ on $P_u$ for $x\mapsto x^2$ on the
complement of the residue discs of $\Sigma$, and $\Sym^2\varphi_u$ is one on $M$. Take the cover $\{W_x,D_{r_1},D_{r_2}\}$
with $W_x=\{|x-r_i|\ge r\}$ and $r^2>\frac12$, the lift $x\mapsto x^2$ on $W_x$ and $x\mapsto r_{i'}+(x-r_i)^2$, $i'\ne i$, on
$D_{r_i}$. The cover is $\iota$-stable, because $\iota\in\mathrm{PGL}_2(\Z_2)$, $\iota(0)=\infty$ and $r_1r_2=1/c$. The proof of
Theorem~\ref{thm:R2} gives maps $F(n)$ of the \v{C}ech complexes of $C_x(n)$, with one change.

\emph{The twist on the outer piece.} The twist factor is $\lambda=t(\sigma x)/t(x)^2$. On the discs $D_{r_i}$ it
satisfies $|\lambda-1|\le\frac12$. On $W_x$ it is $\lambda=-\Delta_u(x)^2/\Delta_u(x^2)=-1-2q(x)/\Delta_u(x^2)$ with
$2q=\Delta_u(x)^2-\Delta_u(x^2)\in2\Z[x]$, so $|\lambda-1|\le1/(2s^2)$ on $|x-r_i|=s$, and $\lambda^{-n}=\lambda^{-n_0}(\lambda^2)^{-x/2}$
converges only for $|x|<s^4$. So the construction with inner radius $r$ gives $F(n)$ analytic for
$|n-n_0|<r^4$ on each class. Since $F(n)$ is compatible with changing $r$, it does not depend on $r$, and
letting $r\to1$ gives $F(n)$ on $|n-n_0|<1$.

\emph{Irreducibility.} The automorphism $\iota$ is the reflection $\rho_u(x)=-1/(c_0^{(u)}x)=1/(cx)$
of the row $u$. The module $\Sym^2P_u\otimes\C(x)$ is irreducible. Indeed, the monodromy group $\Gamma$ of $P_u$
lies in $\mathrm{SL}_2$ (the Wronskian is rational), is irreducible by Lemma~\ref{lem:irred}, and contains a non-trivial
unipotent element. Its Zariski closure $G$ is therefore $\mathrm{SL}_2$: the identity component $G^\circ$ contains the
unipotent group generated by that element, and if $G^\circ$ were solvable it would fix exactly one line,
which the group $G$, normalising $G^\circ$, would preserve. Since $\Sym^2$ of the standard representation of
$\mathrm{SL}_2$ is irreducible, $\Gamma$ preserves no proper subspace of the solutions of $\Sym^2P_u$, and since the
equation is regular singular, a $\nabla$-stable submodule over $\C(x)$ would give one (Schlesinger's
density theorem \cite[Theorem~5.8]{vdPutSinger}). This is used in Proposition~\ref{prop:kappa-sym}.

\emph{Averaging over the deck group.} The cover is $\iota$-stable, $\iota$ acts on $C_x(n)$ for every $n$, and the twist form $\pi^*(dt/t)$ is
$\iota$-invariant because $t\circ\iota=t$. So $\iota$ acts on the \v Cech complexes of $C_x(n)$, for the covers of every inner radius, compatibly
with their differentials, and $\iota F(n)\iota^{-1}$ is again a map of complexes from that of $C_x(n)$ to that of $C_x(2n)$, analytic in $n$ on
each class and compatible with changing $r$, as $F(n)$ is. Put
\[
  \bar F(n)=\tfrac12\bigl(F(n)+\iota F(n)\iota^{-1}\bigr)\qquad\text{on }\mathbb H^1(C_x(n)).
\]
It commutes with $\iota$, so by Lemma~\ref{lem:invariant} it maps $\Lambda_v(n)$ to $\Lambda_v(2n)$. Below, $\bar F$ is used in place of $F$; we do
not need to know whether $F$ itself commutes with $\iota$.

\emph{Constant terms.} On the sheet of $x=0$ over the disc of $t=0$ the lift is $t\mapsto\lambda t^2$ with $\lambda(0)=-1$,
not $t\mapsto t^2$. Lemma~\ref{lem:frob-ct} still holds: $\ct_J(u\,\frac{dt}t)$ is the residue at $0$ of
$t^{-J}\langle u,y_0\rangle\frac{dt}t$, the twist at an integer $J$ is the honest power $\lambda^{-J}$, so that
$\ct_{2J}(F(J)\omega)=\fz\operatorname{res}\sigma^*\bigl(t^{-J}\langle u,y_0\rangle\frac{dt}t\bigr)$, and the residue of a pullback by a map of
degree $2$ of a disc onto a disc is twice the residue. At $t=\infty$ the two sheets are the discs of
$r_1,r_2$, which Frobenius exchanges; reading $\ct^\infty_J$ on either sheet gives the same value on invariant
classes, and the same computation gives the constant $\finf$, defined by
$y_\infty^{(1)}\circ\varphi=\finf\,\sigma^*y_\infty^{(2)}$ on $D_{r_1}$, where $y^{(i)}_\infty$ is $y_\infty$ on the sheet of $r_i$.

For $\bar F$ these identities are needed on invariant classes $\omega$, where $\ct_J(\omega)$ may be read on either sheet over $t=0$, and
$\ct^\infty_J(\omega)$ on either sheet over $t=\infty$. The pull-backs of solutions of $P_v$ are $\iota$-invariant, and $\iota$ exchanges the
sheets, so for any class $\eta$, $\ct_{2J}(\iota\eta)$ is $\ct_{2J}(\eta)$ read on the sheet of $x=\infty$, and likewise at $t=\infty$ with the
sheets of $r_1$ and $r_2$. On the sheet of $x=\infty$, which $x\mapsto x^2$ maps to itself (there $\lambda\to-c$ and $|\lambda-1|\le\frac12$), the
computation above gives $\ct_{2J}(F(J)\omega)=2\fz'\ct_J(\omega)$ with $y_0\circ\varphi=\fz'\sigma^*y_0$ on the disc of $x=\infty$; on $D_{r_2}$ it
gives $\ct^\infty_{2J}(F(J)\omega)=2\finf'\ct^\infty_J(\omega)$ with $y^{(2)}_\infty\circ\varphi=\finf'\sigma^*y^{(1)}_\infty$ on $D_{r_2}$. By the last
sentence of Proposition~\ref{prop:kappa-sym} below, whose proof does not use the present theorem, $\fz'=\fz$ and $\finf'=\finf$. (Without
this, $\bar F$ would have the constants $(\fz+\fz')/2$ and $(\finf+\finf')/2$.) Hence
$\ct_{2J}(\bar F(J)\omega)=2\fz\ct_J(\omega)$ and $\ct^\infty_{2J}(\bar F(J)\omega)=2\finf\ct^\infty_J(\omega)$ for $\omega\in\Lambda_v(J)$, which are the
identities of Lemma~\ref{lem:frob-ct} for $\bar F$, with the constants $\fz,\finf$ of $\varphi$.

\emph{Determinant.} $F(n)(t\omega)=t^2F(n-1)(\omega)$, because $\sigma^*t=\lambda t^2$ and the twist changes by $\lambda$. As $t\circ\iota=t$, the
same holds for $\iota F(n)\iota^{-1}$, hence for $\bar F(n)$. So \eqref{eq:Phi-T}, for the matrix $\Phi$ of $\bar F$ on $\Lambda_v$, and the proof of
the determinant in Theorem~\ref{thm:R2} apply. With $V=2\fz\Phi^{-T}$
this gives the rule, $\det V(n)=\kappa(-c_0)^n$ and $V(0)=\diag(1,\kappa)$, $\kappa=\fz/\finf$. Proposition~\ref{prop:kappa-sym}
gives $\kappa=-1$.
\end{proof}

\begin{proposition}\label{prop:kappa-sym}
Let $u$ be a Zagier row, $v$ its partner and $p$ a prime with $p\nmid c(a^2-4c)$, and let $\kappa_v=\fz/\finf$ be the
constant of $v$ computed from the structure $\Sym^2\varphi_u$ on the $x$-line (at $p=2$ as above; at odd $p$ it
is the constant of Theorem~\ref{thm:R}, because the proof of Lemma~\ref{lem:unique}, run on the $x$-line, shows that
the two Frobenius structures on $M$ differ by a scalar). Then $\kappa_v=1$ if $r_1,r_2\in\Qp$ and
$\kappa_v=-1$ otherwise. In particular $\kappa_v=\leg{a^2-4c}p=\leg{-c_0}p$ for odd $p$, and $\kappa_v=-1$ at $p=2$.
Moreover the constants read on the other sheets agree: if $y_0\circ\varphi=\fz'\,\sigma^*y_0$ on the disc of $x=\infty$ and
$y^{(2)}_\infty\circ\varphi=\finf'\,\sigma^*y^{(2')}_\infty$ on $D_{r_2}$, where $y_0$ and $y^{(i)}_\infty$ are the pull-backs to these sheets of the
solutions of $P_v$ without logarithm at $t=0$ and $t=\infty$, then $\fz'=\fz$ and $\finf'=\finf$.
\end{proposition}

\begin{proof}
\emph{The constants $\gamma$ and $\gamma_\Omega$.} Write $\Phi=\Sym^2\varphi_u$ and $\sigma$ for the lift. By Lemma~\ref{lem:operator}(2) and
Lemma~\ref{lem:irred}, $P_v$ carries a non-degenerate horizontal pairing, unique up to a scalar; through $j$ it gives a pairing $b$ on $M$,
whose dual $b^\vee$ on solutions is the pull-back of that of $P_v$. As $M$ is irreducible (proof of Theorem~\ref{thm:zeta-eta-2},
``Irreducibility''), the argument of the paragraph ``Sign of $\kappa$ when $m=3$'' in \S\ref{ssec:unique}, with the proof of Lemma~\ref{lem:unique} run on
the $x$-line at the four points of $\Sigma$ (where $M$ has nilpotent residues), gives $b(\Phi\sigma^*w,\Phi\sigma^*w')=\gamma\,\sigma^*b(w,w')$ with a
constant $\gamma$. Let $\Omega_0=\Delta_u(x)^3\,e^2\wedge e\theta e\wedge(\theta e)^2$, a horizontal generator of $\det M$
(because $\Delta_ue\wedge\theta e$ generates $\det P_u$ horizontally). Proposition~\ref{prop:clausen} gives
$\pi^*(e_v\wedge\theta e_v\wedge\theta^2e_v)=4s^{-3}\Omega_0$ with $s=(1-cx^2)/\Delta_u(x)$, and $s\circ\iota=-s$; so $\iota$ maps $\Omega_0$ to
$-\Omega_0$. Write $\det\Phi(\sigma^*\Omega_0)=\gamma_\Omega\Omega_0$; $\gamma_\Omega$ is a horizontal function, hence a constant.

\emph{Readings at the four points.} For $z\in\Sigma=\{0,\infty,r_1,r_2\}$ the lift maps the residue disc of $z$ onto that of a point $z'$, with
$z'=z$ for $z=0,\infty$. On the disc of $z$ take the log-graded solutions of $M$ that are pull-backs of the graded solutions of $P_v$ at $t=0$
(for $z=0,\infty$) or at $t=\infty$ (for $z=r_i$), and let $g_z$ be the constant with $y\circ\Phi=g_z\,\sigma^*y'$, where $y$ is the solution
without logarithm at $z$ and $y'$ its counterpart at $z'$. So $g_0=\fz$, $g_\infty=\fz'$, $g_{r_1}=\finf$, $g_{r_2}=\finf'$. As in
``Graded constants'' (with the logarithm of the local parameter, which the lift multiplies by $p$), the matrix of $\Phi$ in these graded bases
is triangular with diagonal $g_z,g_z/p,g_z/p^2$. The values of $b^\vee$ on the graded solutions at $z$ and at $z'$ agree, being pull-backs from
$P_v$, and $b^\vee$ pairs the graded piece $j$ with $2-j$; so reading $\gamma$ at $z$ gives $\gamma=g_z^2/p^2$. Pairing $\Omega_0$ with the wedge
of the graded solutions at $z$ gives a constant $w_z$, and $\gamma_\Omega=g_z^3p^{-3}\,w_{z'}/w_z$ (all maps are $K$-linear, so constants are
not moved). Here $w_\infty=-w_0$ and $w_{r_2}=-w_{r_1}$, because $\iota$ exchanges the two sheets over each point of the $t$-line and changes
the sign of $\Omega_0$. So $w_{z'}/w_z=1$ for $z=0,\infty$, and for $z=r_1,r_2$ it is one sign $\epsilon$: $1$ if Frobenius fixes the two discs,
$-1$ if it exchanges them, that is, according as $r_1\in\Qp$ or not.

\emph{Conclusion.} Hence $\fz^2=\fz'^2=\finf^2=\finf'^2$ and $\fz^3=\fz'^3=\epsilon\finf^3=\epsilon\finf'^3$. As $\fz\ne0$, the ratios
$\fz'/\fz$ and $\finf'/\finf$ have square $1$ and cube $1$, so $\fz'=\fz$ and $\finf'=\finf$. And $\kappa_v^2=1$, $\kappa_v^3=\epsilon$, so
$\kappa_v=\kappa_v^3=\epsilon$.
\end{proof}

At odd $p$ this is a second proof of Proposition~\ref{prop:kappa}(2) for the six partners, without the
reflection formula and without Quoted result~\ref{q:lucas}. The formula $4s^{-3}\Omega_0$ and $s\circ\iota=-s$ were
checked by computer in exact arithmetic.

\begin{remark}[reflection at $2$ for $\zeta,\eta$]\label{rem:reflection-2}
Theorem~\ref{thm:E}(2) does not include the reflection formula for $\zeta$ and $\eta$ at $2$. The argument for $B$ and $D$ in the
proof of Theorem~\ref{thm:R2}(3) needs three things: the shift relation, which the determinant step of the proof of
Theorem~\ref{thm:zeta-eta-2} provides; Lemma~\ref{lem:lifts} on the two class discs; and Theorem~\ref{thm:uniq2-sym}(1), which for
$\zeta$ and $\eta$ rests on Quoted result~\ref{q:gorodetsky} and the certificate of \S\ref{ssec:uniq2-sym}. With these it proves the formula
with $(-c_0)^n$, $c_0$ the constant of $v$; the proof rests on the quoted constant-term formulas and the certificate, as the uniqueness in
Theorem~\ref{thm:E} does. We record it as a remark: it is not included in Theorem~\ref{thm:E}, and nothing in this paper uses it. Numerically the formula holds at $2$ for $\zeta,\eta$ (and for
$C$, outside our hypotheses) to $2^{132}$ or better (Section~\ref{sec:numerics}).
\end{remark}

For $A,C,F,E$ at $2$ the singular points do not stay apart
(three discs for $A,C,F$ and two for $E$), and Theorem~\ref{thm:R} says nothing, although \frob{2} holds.

% ----------------------------------------------------------------------
\subsection{Cooper's rows at \texorpdfstring{$2$}{2}}\label{ssec:cooper2}
% ----------------------------------------------------------------------

For Cooper's rows Theorem~\ref{thm:Rprime} needs $p$ odd, and the method of \S\ref{ssec:R2} fails at $2$: for $s_7$ the
points $t_1=-1$, $t_2=1/27$ lie in one residue disc, at distance $1/4$, and the module there is not a sum of
Kummer modules on any annulus; for $s_{10},s_{18}$ the three points $t_1,t_2,\infty$ lie in the residue disc of
$\infty$, where the exponents of the solutions are $\frac34,1,\frac54$, two of which are not in $\Z_2$, and the local monodromy is the
dihedral group of order $8$. The remedy is the same for the three rows. The bad disc is treated on a cover on
which the module becomes trivial, with a map on that cover that is not a Frobenius structure, and it is glued
to the Frobenius structure outside by an explicit homotopy. The result is better than for $B,D,\zeta,\eta$: one
rule on a disc of radius larger than $1$, with a sign for $s_7$. Put $\mathbb D^+=\{|n|<2^{1/3}\}$, and recall
$x(J)=(S(J),(J-\nu)S(J-1))$ with $\nu=\frac13$ for $s_7$ and $\nu=\frac14$ for $s_{10},s_{18}$.

\begin{theorem}\label{thm:cooper2}
Let $p=2$ and let $S$ be a Cooper row. Put $\chi(n)=(-1)^n$ for $s_7$ and $\chi(n)=1$ for $s_{10},s_{18}$.
\begin{enumerate}
\item There are power series $p_0,q_0,p_{-1},q_{-1}$ over $\Q_2$, convergent on $\mathbb D^+$, such that for every
integer $n\ge0$
\[
  S(2n)=\chi(n)\bigl(p_0(n)S(n)+q_0(n)S(n-1)\bigr),\qquad S(2n-1)=\chi(n)\bigl(p_{-1}(n)S(n)+q_{-1}(n)S(n-1)\bigr).
\]
\item $p_0(0)=1$, $q_0(0)=p_{-1}(0)=0$ and $q_{-1}(0)=\kappa$, with $\kappa=2$ for $s_7$ and $s_{10}$ and $\kappa=-2$ for
$s_{18}$. For $s_7$, $q_0$ and $q_{-1}$ vanish at $n=\nu=\frac13$.
\item $p_0q_{-1}-q_0p_{-1}=D(n)\,(n-\nu)/(2n-\nu)$, where $D$ is analytic without zeros on $\mathbb D^+$ and, at every
integer $n\ge0$,
\begin{align*}
  D(n)&=2\,(-3)^n\prod_{k=1}^n\frac{(6k-1)(6k-5)}{(2k-1)^2} &&(s_7),\\
  D(n)&=\kappa\Bigl(\frac{-c_0}{64}\Bigr)^{\!n}\prod_{k=1}^n\frac{(8k-1)(8k-3)(8k-5)(8k-7)}{(2k-1)^2(4k-1)(4k-3)} &&(s_{10},s_{18}).
\end{align*}
\item Let $\mathbb B$ be a disc in $\C_2$ that contains a point of $\Z_2$, $d\in\{0,-1\}$, and let $P',Q'$ be
analytic on $\mathbb B$ with $S(2n+d)=P'(n)S(n)+Q'(n)S(n-1)$ at all integers $n\ge n_1$ in $\mathbb B$. For $s_{10},s_{18}$,
$P'=p_d$ and $Q'=q_d$ on $\mathbb B\cap\mathbb D^+$. For $s_7$, the integers of $\mathbb B$ all have the same parity
$i$, and $(P',Q')=(-1)^i(p_d,q_d)$ on $\mathbb B$; in particular no pair of functions analytic on the closed unit disc
satisfies the rule for $s_7$ at $2$, and the sign cannot be removed.
\end{enumerate}
\end{theorem}

So $P_d=\chi(n)p_d$, $Q_d=\chi(n)q_d$ in the form \eqref{eq:main-rule}; for $s_{10},s_{18}$ they are one power series
on $\Z_2$, for $s_7$ one series on the even integers and minus that series on the odd ones. The digit $d=1$ follows
from the recurrence, because $2n+1$ is a unit. In the language of Theorem~\ref{thm:Rprime} the multiplier is
$\mu=2\kappa$ (proved after the constant $\kappa$ below). Not proved: any size law for the four series, and that $2^{1/3}$ is their exact radius
(\S\ref{ssec:numerics-p2}).

\emph{Common setting.} Lemma~\ref{lem:states-cooper} is algebra over $\Q$, so at $p=2$ too $\Lambda_\nu(n)$ is free on
$\varepsilon_0,\varepsilon_1^\nu$, over every ring of functions of $n$, with $\ct_J(\varepsilon_0,\varepsilon_1^\nu)=x(J)$; and
multiplication by $t$ has the matrix $T_\nu(n)$ of \S\ref{sec:cooper} for $n\notin\{1,\nu,1-\nu\}$, so that
$x(J)T_\nu(J)=x(J-1)$. Put
\begin{equation}\label{eq:Rc2}
  R(n)=\frac{\det T_\nu(2n)\det T_\nu(2n-1)}{\det T_\nu(n)}=
  \begin{cases}-\dfrac{(2n-1)^2}{3(6n-1)(6n-5)}&(s_7),\\[3mm]
  -\dfrac{64(2n-1)^2(4n-1)(4n-3)}{c_0(8n-1)(8n-3)(8n-5)(8n-7)}&(s_{10},s_{18});\end{cases}
\end{equation}
its zeros and poles have absolute value at least $2$. We write $\cE_\nu$ for the lattice of \S\ref{sec:cooper} (spanned
by $e,\theta e,\theta^2e$ away from $\infty$), $\cE^\sharp\subset\cE_\nu$ for its modification at $t_1,t_2$
(\S\ref{ssec:charts}; the exponents there are $0,\frac12,1$ as for $m=3$), $C^\sharp_\nu(n)$ for the corresponding complex,
which computes $\Lambda_\nu(n)$ by Lemma~\ref{lem:sharp} (its proof does not involve $p$), and
$\Omega_0=e\wedge\theta e\wedge\theta^2e$. Since the coefficient of $\theta^2$ in $L$ is $\frac32\theta(\Delta)$,
\begin{equation}\label{eq:Omega0}
  \varsigma^3\,\Omega_0\ \text{is horizontal wherever $\varsigma$ is a square root of $\Delta$.}
\end{equation}
$P$ has the non-degenerate symmetric horizontal pairing $b$ of \S\ref{sec:cooper}, \emph{The constant}.

\emph{At $0$, for any lift $\sigma$ with $\sigma(t)=\pm t^2$ and any Frobenius structure $\varphi$ for it near the rim of
$D_0$.} By Lemma~\ref{lem:frame} there is a $3$-dimensional space $\cV_0$ of sections of $\cE_\nu$ over $D_0$, a basis of
$\cE_\nu$ there, on which $\theta$ acts by a nilpotent $N$ with one block. As in Step~4 of
Proposition~\ref{prop:descent}, $\varphi\sigma^*$ is a constant $C_0$ on $\cV_0$ with $NC_0=2C_0N$ (the map $Y\mapsto 2YN-NY$ is
nilpotent; $d\log\sigma(t)=2\,d\log t$ for both signs). So $\varphi$ extends over $D_0$, maps $\sigma^*\cE_\nu$ into $\cE_\nu$,
and $C_0$ acts on $\cV_0/N\cV_0$, $N\cV_0/N^2\cV_0$, $N^2\cV_0$ by $\fz,\fz/2,\fz/4$ for some $\fz\ne0$. As $y_0$ is constant on
$\cV_0$ and kills $N\cV_0$,
\begin{equation}\label{eq:c2-zero}
  y_0\circ\varphi=\fz\,\sigma^*y_0,\qquad \varphi(\sigma^*\mu_0)=\tfrac{\fz^3}8\,\mu_0
\end{equation}
for a horizontal generator $\mu_0$ of $\det P$ over $D_0\smallsetminus\{0\}$; and $\gamma=\fz^2/4$ in
$b(\varphi x,\varphi y)=\gamma\,\sigma^*b(x,y)$, because $b$ is constant on $\cV_0$, $N$ is skew, and $b$ pairs $N^2\cV_0$ with
$\cV_0/N\cV_0$. Every horizontal endomorphism of $P$ over $A^\dagger_\Q$ is $l_0+l_1N+l_2N^2$ on $\cV_0$ with constants
$l_i$; below we show that it is a scalar, so that $\gamma$ is well defined.

\subsubsection*{The row \texorpdfstring{$s_7$}{s7}}

Here $c_0=27$, $\Delta=(1+t)(1-27t)$, and $D_1=\{|t+1|<1\}$ contains $t_1,t_2$. For $0<\varrho\le1$ put
$D(\varrho)=\{|t+1|<\varrho\}$ and $W(\varrho)=\PP^1\smallsetminus\{|t+1|\le\varrho\}$.

\emph{The level $7$ line.} Let $u(w)=1+13w+49w^2$, $t=w/u(w)$ and $\varsigma=(1-49w^2)/u(w)$, so that $\varsigma^2=\Delta(t)$. The
map $w\mapsto t$ has degree $2$, deck map $\iota(w)=1/(49w)$ with $\iota^*\varsigma=-\varsigma$, and branch points $w=\mp\frac17$ over
$t_1,t_2$. Modulo $2$, $t=w/(w^2+w+1)$: the preimage of $D_0$ is the two discs of $w=0,\infty$, that of $D_\infty$ the
two discs of the roots $r,\bar r$ of $u$ (which reduce to the two elements of $\mathbb F_4\smallsetminus\mathbb F_2$), and that
of $D_1$ the single disc of $w=1$. On it put $y=1+7w$, $|y|<1$, and
\[
  \Xi=\frac{y^2}{y-1},\qquad \varpi=\frac{y(y-2)}{y-1}.
\]
Then $t=-1/(1-7\Xi)$, $\iota(y)=y/(y-1)$, $\Xi\circ\iota=\Xi$, $\varpi=y-\iota(y)$, $\varpi^2=\Xi(\Xi-4)$ and $\varsigma=-7t\varpi$; so
$\Xi$ is a coordinate on $D_1$ with $t_1,t_2$ at $\Xi=0,4$, and $|t+1|=|\Xi|=|y|^2$. The preimage of $D(\varrho)$ is
$\tilde D(\sqrt\varrho)=\{|y|<\sqrt\varrho\}$, and functions on $D(\varrho)$ are the $\iota$-invariant functions on $\tilde D(\sqrt\varrho)$.
Also
\begin{equation}\label{eq:Xi-diff}
  \Xi(y)-\Xi(y')=\frac{(y-y')(yy'-y-y')}{(y-1)(y'-1)} .
\end{equation}

\emph{The family.} After a quadratic twist and a scaling, the level $7$ family of Section~\ref{sec:elliptic} has the model
\[
  \mathcal C\colon\ Y^2+XY+a_3Y=X^3+a_6,\qquad a_3=-\frac{w(294w+29)}{3u},
\]
\[
  a_6=-\frac{w(96040w^3+22148w^2+1566w+27)}{27u^2},
\]
with $c_4=(1+245w+2401w^2)/u$ and discriminant $w/u^4$: an elliptic curve over $\Z_2[w,1/w,1/u]$, with good
reduction on the disc of $w=1$. With $\omega=dX/(2Y+X+a_3)$ in $H=H^1_\dR(\mathcal C)$, $L(\omega^2)=0$ and
$\omega^2\wedge\theta\omega^2\wedge\theta^2\omega^2=4\varsigma^{-3}\mu$ with $\mu$ horizontal in $\det\Sym^2H$, so $j\colon e\mapsto\omega^2$
identifies $P$ with $M=\Sym^2H$ wherever $\varsigma\ne0,\infty$.

\begin{proposition}\label{prop:F2-s7}
For $\sigma(t)=t^2$ and for $\sigma(t)=-t^2$, $P$ has a Frobenius structure $\varphi\colon\sigma^*P\to P$ over
$A^\dagger_\Q$.
\end{proposition}

\begin{proof}
This is the proof of Proposition~\ref{prop:descent} for $\Gamma=\{1,\iota\}$, with four changes forced by $p=2$.
(i) $B=A[w]/(49tw^2+(13t-1)w+t)$ is finite \'etale of degree $2$ over $A$, because the discriminant of the quadratic is
$\Delta$; and $1/w$, $1/u$, $1/(1-49w^2)$ lie in $B$. (ii) $B^\dagger=A^\dagger\otimes_AB$ is finite \'etale over $A^\dagger$ (\S\ref{ssec:quoted}), and the lift $\sigma$ extends uniquely to a lift
$\sigma_B$ on $B^\dagger$: with $a=49\sigma(t)$, $b=98\sigma(t)w^2+13\sigma(t)-1$ and $c=49\sigma(t)w^4+(13\sigma(t)-1)w^2+\sigma(t)$, the
element $\xi=\sigma_B(w)-w^2$ must satisfy $a\xi^2+b\xi+c=0$; here $c\in2B$, since modulo $2$ it is the square of
$49tw^2+(13t-1)w+t$, and $b\equiv\Delta$ modulo $2$ is a unit of $B^\dagger$, so $\xi=-(c/b)\sum_k\mathrm{Cat}_k(ac/b^2)^k$ lies in $2B^\dagger$,
and it is the only root there, the other being congruent to $-b/a$, a unit. By uniqueness $\sigma_B$ commutes with $\iota$ (for odd $p$ an explicit
square root is used instead). Quoted result~\ref{q:tsuzuki} is applied to $\mathcal C$, which is why the integral
model is needed. (iii) The identity $L(\omega^2)=0$ and the determinant replace Proposition~\ref{prop:cooper-families}.
(iv) $\varsigma=(1-13t)(1-4z^2)^{1/2}$ with $z=7t/(1-13t)$, and $(1-4z^2)^{1/2}=1-2\sum_k\mathrm{Cat}_kz^{2k+2}$; so $\varsigma\in1+t\Z_2[[t]]$
and the cover splits over $D_0$ into the discs of the cusps $w=0,\infty$, where $H$ has exponents $0,0$ and a non-trivial
nilpotent residue. So $e_0=0$ in Step~4, $(p-1)e_0\in\Z$ holds, and Lemma~\ref{lem:frame} applies with $q=2$ (also for
$-t^2\equiv t^2$ modulo $2$); the relation of Step~4 is unchanged because $d\log(-t^2)=2\,d\log t$.
\end{proof}

From now on $\sigma(t)=-t^2$. It fixes $0,\infty,t_1$, and $|\sigma(t)+1|=|t+1|^2$ for $|t+1|>\frac12$; in the coordinate $\Xi$ it is
$\Xi\mapsto2\Xi-7\Xi^2$.

\emph{At $\infty$.} The exponents $0,\frac13,\frac23$ of $\cE_\nu$ are in $\Z_2$ and no two differ by an integer, so
Lemma~\ref{lem:frame} gives a frame $v_0,v_{1/3},v_{2/3}$ of $\cE_\nu$ on $D_\infty$ with $s\frac d{ds}v_\rho=\rho v_\rho$, and as in
\eqref{eq:frob-infinity-cooper}, now with $\sigma^*s=-s^2$,
\begin{equation}\label{eq:c2-inf}
  \varphi(\sigma^*v_0)=\kappa_0v_0,\qquad\varphi(\sigma^*v_{1/3})=\kappa_1v_{2/3},\qquad\varphi(\sigma^*v_{2/3})=\kappa_2\,s\,v_{1/3},\qquad\kappa_0\kappa_1\kappa_2\ne0 .
\end{equation}

\begin{lemma}\label{lem:s7-disc}
\begin{enumerate}
\item $M$ is trivial on $\tilde D(1)$: $M=\cO\otimes V$ with $V$ the $3$-dimensional space of horizontal sections.
\item $\iota$ acts on $V$ through $j$, with $V=V^+\oplus V^-$, $\dim V^+=2$, $\dim V^-=1$; on $U\subset D(1)\smallsetminus\{t_1,t_2\}$ the
sections of $P$ are the $\iota$-invariant sections of $\cO\otimes V$ over the preimage.
\item With $V^+=\langle m_1,m_2\rangle$, $V^-=\langle m_3\rangle$: on $D(1)$, $\cE_\nu=\cO m_1\oplus\cO m_2\oplus\cO\varpi^{-3}m_3$ and
$\cE^\sharp=\cO m_1\oplus\cO m_2\oplus\cO\varpi m_3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The disc of $w=1$ lies in the good reduction locus of $\mathcal C$. Quoted result~\ref{q:tsuzuki} gives a Frobenius
structure on $H$ over the dagger algebra of that locus for the lift $y\mapsto y^2$ (that is $w\mapsto2w+7w^2$), which maps
$\tilde D(1)$ into itself; Lemma~\ref{lem:frame}, at a point without singularity, makes $H$, hence $M$, trivial on $\tilde D(1)$.
(2) The descent datum is horizontal, so $\iota$ acts on $V$. By the determinant above, $\det\iota_V=-1$, since the left side
is $\iota$-invariant and $\varsigma\circ\iota=-\varsigma$. If $\iota_V=-1$ every invariant section would vanish at the fixed points
$y=0,2$, but $j(e)=\omega^2$ does not. (3) Write $j(e)=g^++\varpi g_0m_3$ with $g^+$ in $\cO\otimes V^+$. As $\theta\varpi/\varpi$ has
simple poles at $t_1,t_2$, the sections $e,\theta e,\theta^2e$ lie in $\cO m_1\oplus\cO m_2\oplus\cO\varpi^{-3}m_3$, which has the same
determinant $\cO\varpi^{-3}\mu$ as $\cE_\nu$ (by $\varsigma=-7t\varpi$). The second claim is the invariance under $\varpi\mapsto-\varpi$,
which is the description of $\cE^\sharp$ by the exponents $0,\frac12,1$.
\end{proof}

\begin{lemma}\label{lem:s7-lift}
\begin{enumerate}
\item On $2^{-1/6}<|y|<1$ there is a unique analytic $\tau$ with $t\circ\tau=\sigma\circ t$ and $|\tau(y)-y^2|<|y|^4$. It
satisfies $|\tau(y)-y^2|=1/(2|y|^2)$, $|\tau(y)|=|y|^2$, and $\tau\circ\iota=\iota\circ\tau$.
\item If $|y'-\tau(y)|\le|y|^4$, then $|t(y')-t(\tau(y))|\le|y'-\tau(y)|\,|y|^4$.
\item Let $\lambda_1=t(y^2)/t(y)^2$. Then $|\lambda_1+1|=|y|^2/2$ on $\tilde D(1)$, so $\Lambda_n=\exp(-n\log(-\lambda_1))$ is analytic
and invertible in $(y,n)$ on $|n|\,|y|^2<1$, with $d\Lambda_n/\Lambda_n=-n\,d\log\lambda_1$ and $\Lambda_n\lambda_1=-\Lambda_{n-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \eqref{eq:Xi-diff} the equation is $f(y')=y'^2-Ty'+T=0$ with $T=2\Xi(y)-7\Xi(y)^2$, since $f(y')=(y'-1)(\Xi(y')-T)$. One
checks $\Xi(y^2)-T=2y^2\bigl[y^2(4y+3)/((y-1)^2(y+1))-1/(y-1)\bigr]$ with the bracket a unit, so $|f(y^2)|=|y|^2/2$, while
$|f'(y^2)|=|2y^2-T|=|y|^4$. Newton's method gives one root $h$ of $f(y^2+h)=0$ with $|h|<|y|^4$ as soon as
$|f(y^2)|<|f'(y^2)|^2$, that is $|y|>2^{-1/6}$; it has $|h|=1/(2|y|^2)$ and is analytic in $y$, and the other root is at
distance $|y|^4$ from $y^2$. The map $\iota\tau\iota$ is a second solution, and $\iota((\iota y)^2)=y^2/(2y-1)$ is within
$|y|^2/2<|y|^4$ of $y^2$; by uniqueness $\iota\tau\iota=\tau$. (2) By \eqref{eq:Xi-diff}, since $|y'|=|\tau(y)|=|y|^2$ and $t$ is a
unit on $\tilde D(1)$. (3) One checks $-\lambda_1=1-14y^2(1+2y^2+4y^3)/((y-1)(7y^4-y^2+1))$; and $|\log(1+z)|=|z|$ for
$|z|<\frac12$.
\end{proof}

By (2) of the lemma, for $y'=\tau(y)+s'(y^2-\tau(y))$ with $|s'|\le R\le2|y|^6$ one has $|t(y')/t(\tau y)-1|\le R|y|^2/2$, so
\[
  Z_n(y,s')=\exp\Bigl(-n\log\frac{t(y')}{t(\tau(y))}\Bigr)
\]
is analytic and bounded by $1$ where $R|y|^2<1$ and $|n|R|y|^2<1$; and $Z_n(y,0)=1$, $Z_n(y,1)=\Lambda_n(y)$, because
$t(\tau(y))=-t(y)^2$.

\begin{lemma}\label{lem:s7-collar}
There is a constant invertible $C\in\operatorname{End}(V)$ commuting with $\iota_V$ such that on $\{2^{-1/3}<|t+1|<1\}$
\[
  \varphi\Bigl(\sigma^*\sum_ig_im_i\Bigr)=\sum_i(g_i\circ\tau)\,Cm_i .
\]
In particular $\varphi$ extends to a horizontal isomorphism over $W(\varrho)\smallsetminus\{0,\infty\}$ for every $\varrho>2^{-1/3}$.
\end{lemma}

\begin{proof}
On a thin collar at the rim of $D_1$, $\varphi$ is given by Proposition~\ref{prop:F2-s7}. Since $t\circ\tau=\sigma\circ t$, the
pull-back of $\sigma^*P$ upstairs is $\tau^*M=\cO\otimes V$, and the pull-back of $\varphi$ is a horizontal map between trivial
modules on an annulus: a constant $C$. It commutes with $\iota$ because $\tau$ does. The formula is defined on all of
$2^{-1/6}<|y|<1$, the preimage of the collar, and $\sigma$ maps the collar into $\{2^{-2/3}<|t+1|<1\}$, which contains no singular
point, as $|t_2+1|=\frac14$.
\end{proof}

\emph{The gluing.} Fix $r\in2^\Q$ with $1\le r<2^{1/3}$, let $T_r$ be the algebra of power series in $n$ convergent on
$|n|\le r$, and choose $\varrho<\varrho'$ in $2^\Q$ and $R>1$ with $2^{-1/3}<\varrho<\varrho'<1/r$, $R\le2\varrho^3$ and $rR\varrho'<1$. The
target cover is $\{W(\varrho),D(\varrho')\}$, the source cover $\{W(\varrho^2),D(\varrho'^2)\}$; both contain $t_1,t_2$ in the disc
only, since $\varrho^2>\frac14$. As in \S\ref{ssec:gluing}, but with the computation of \S\ref{ssec:quoted} for a cover by two open discs
(in the coordinate $t+1$) in place of Tate's theorem, the \v Cech complex of $C^\sharp_\nu(n)$ on either cover computes
$\Lambda_\nu(n)\otimes T_r$: classes of $(\omega_W,\omega_D,h)$ with $\omega_W-\omega_D=(\theta-n)h\,\dlog$ on the collar; the global
forms $e\,\dlog$ and $(\theta-\nu)f\,\dlog$ restrict to the disc inside $\cE^{\sharp\prime}$, since $e\in\cE^\sharp$,
$(\theta-\nu)f\,\dlog=t\nabla e+(1-\nu)te\,\dlog$ and $\nabla\cE^\sharp\subset\cE^{\sharp\prime}$. Put $D_n=d-n\,d\log t$, so that
$(\theta-n)h\,\dlog=D_nh$. Define three maps:
\begin{enumerate}
\item[(a)] on $W$: $F_W=\varphi\circ\sigma^*$, on sections and forms; it satisfies $D_{2n}F_W=F_WD_n$;
\item[(b)] on the disc, upstairs: $\tilde F_n=\frac12(1+\iota)\circ(\Lambda_n\sigma_1^*\otimes C)$, with $\sigma_1(y)=y^2$; by
Lemma~\ref{lem:s7-lift}(3), $D_{2n}(\Lambda_n\sigma_1^*\omega)=\Lambda_n\sigma_1^*(D_n\omega)$, and $D_{2n}$ commutes with $\iota$;
\item[(c)] on the collar: for $\omega=g(y')\,dy'$,
\[
  k_n(\omega)(y)=(y^2-\tau(y))\int_0^1Z_n(y,s')\,g\bigl(\tau(y)+s'(y^2-\tau(y))\bigr)\,ds',\qquad
  \bar K_n=\tfrac12(1+\iota)\circ(k_n\otimes C).
\]
\end{enumerate}
The integrand is a power series in $s'$ convergent on $|s'|\le R$ with $R>1$, uniformly in $(y,n)$ on closed sub-annuli,
so the integral $\sum_ka_k/(k+1)$ converges. Since $d\log Z_n=-n\,(\text{path})^*d\log t+2n\,d\log t(y)$, the twisted
connection commutes with $Z_n\cdot(\text{path})^*$, and the homotopy formula gives
$D_{2n}\bar K_n(\omega)=\tilde F_n(\omega)-F_W(\omega)$ and $\bar K_n(D_ng)=\tilde F_n(g)-F_W(g)$ on the collar, using
Lemma~\ref{lem:s7-collar} for $F_W$ there. So, exactly as in \S\ref{ssec:gluing},
$(\omega_W,\omega_D,h)\mapsto(F_W\omega_W,\tilde F_n\omega_D,F_Wh-\bar K_n\omega_D)$ maps cocycles to cocycles and coboundaries
to coboundaries. It does not depend on the auxiliary radii, and all data are defined over $\Q_2$. We get:

\begin{proposition}\label{prop:F-c2}
There is a map $F(n)\colon\Lambda_\nu(n)\to\Lambda_\nu(2n)$ whose matrix $\Phi(n)$ in the bases $\varepsilon_0,\varepsilon_1^\nu$ has
entries that are power series over $\Q_2$ convergent on $\mathbb D^+$.
\end{proposition}

The map $\tilde F_n$ is not a Frobenius structure on the disc ($\sigma_1$ does not lie over $\sigma$); it is only homotopic to
$\varphi$ on the collar. So no Frobenius structure is needed on the bad disc.

\begin{proof}[Proof of Theorem~\ref{thm:cooper2}(1)--(3) for $s_7$, except $\kappa$]
\emph{Constant terms.} By \eqref{eq:c2-zero} the coefficient of $t^{2J}$ in $y_0(2\varphi\sigma^*h)=2\fz\,y_0(h)(-t^2)$ is
$2\fz(-1)^J$ times that of $t^J$ in $y_0(h)$, so $x(2J)\Phi(J)=2\fz(-1)^Jx(J)$. \emph{At $n=0$}, the $v_0$-coefficient at
$s=0$ is a functional $\ct_\infty$ on $\Lambda_\nu(0)$, read on $W$, with $\ct_\infty\circ F(0)=2\kappa_0\ct_\infty$ by
\eqref{eq:c2-inf}; it vanishes on $\varepsilon_0$ and not on $\varepsilon_1^\nu$, while $\ct_0=(1,0)$, so $\Phi(0)=\diag(2\fz,2\kappa_0)$.
\emph{Shift.} $F_W(t\omega)=-t^2F_W(\omega)$; on the disc $\sigma_1^*t=\lambda_1t^2$ and $\Lambda_n\lambda_1=-\Lambda_{n-1}$ give
$\tilde F_n(t\omega)=-t^2\tilde F_{n-1}(\omega)$; and $Z_n\,t(y')=-t(y)^2Z_{n-1}$ gives the same for $\bar K_n$. The same proofs work
with a pole of order at most $k$ at $\infty$, and $|n-k|\le r$ when $|n|\le r$, since $r\ge1$. Hence, as meromorphic functions
on $\mathbb D^+$,
\begin{equation}\label{eq:c2-shift}
  \Phi(n)\,T_\nu(n)=-T_\nu(2n)\,T_\nu(2n-1)\,\Phi(n-1),
\end{equation}
first away from $n=1,\frac13,\frac23$ (the other exceptional points $\frac12,\frac16,\frac56$ have absolute value $2$), then
identically. \emph{Determinant.} $g=\det\Phi$ satisfies $g(n)=R(n)g(n-1)$, $R$ has no zero or pole on $\mathbb D^+$, and
$g(0)=4\fz\kappa_0\ne0$; a zero $n^*$ would give zeros at all $n^*+k$, $k\in\Z$, in a closed subdisc. So
$\Psi=2\fz\Phi^{-1}$ is analytic on $\mathbb D^+$, $\Psi(0)=\diag(1,\kappa)$ with $\kappa=\fz/\kappa_0$, $\det\Psi(J)=\kappa\prod_{k\le J}R(k)^{-1}$,
and $x(2J)=(-1)^Jx(J)\Psi(J)$. Put $p_0=\Psi_{00}$, $q_0=(n-\nu)\Psi_{10}$, $p_{-1}=\Psi_{01}/(2n-\nu)$,
$q_{-1}=(n-\nu)\Psi_{11}/(2n-\nu)$; here $2n-\nu=(6n-1)/3$ is a unit on $\mathbb D^+$.
\end{proof}

\begin{proof}[The constant $\kappa=2$ for $s_7$]
Horizontal endomorphisms of $P$ are scalars (the argument of \S\ref{sec:cooper}, \emph{The constant}, with the frames at $0$
and $\infty$ above), so $b(\varphi x,\varphi y)=\gamma\sigma^*b(x,y)$ with $\gamma=\fz^2/4$. At $\infty$, $b(v_0,v_0)$ is a constant and
$b(v_{1/3},v_{2/3})$ a constant times $s$; with \eqref{eq:c2-inf} and $\sigma^*s=-s^2$ this gives $\kappa_0^2=\gamma$ and
$\kappa_1\kappa_2=-\gamma$. So $\kappa_0=\pm\fz/2$. The horizontal generator $h_\infty=s^{-1}v_0\wedge v_{1/3}\wedge v_{2/3}$ of $\det P$ on
$D_\infty\smallsetminus\{\infty\}$ satisfies $\varphi(\sigma^*h_\infty)=\delta_\infty h_\infty$ with $\delta_\infty=\kappa_0\kappa_1\kappa_2=-\kappa_0\gamma$, and by
\eqref{eq:c2-zero} $\delta_0=\fz^3/8$ at $0$. Define $g_\varphi\in A^\dagger_\Q$ by $\varphi(\sigma^*\Omega_0)=g_\varphi\Omega_0$. By \eqref{eq:Omega0},
$g_\varphi=\delta_0(\varsigma_0/\sigma^*\varsigma_0)^3$ on the rim of $D_0$, with the square root $\varsigma_0\in1+t\Z_2[[t]]$, and
$g_\varphi=\delta_\infty(\varsigma_\infty/\sigma^*\varsigma_\infty)^3$ on the rim of $D_\infty$, for a square root $\varsigma_\infty$ of $\Delta$ there. Let
$q=\varsigma/\sigma_B^*\varsigma\in B^\dagger_\Q$. Then $q^2=\Delta/\sigma^*\Delta$ and $q\circ\iota=q$, so $q\in A^\dagger_\Q$, and
$g_\varphi=\pm\delta_0q^3$ because $A^\dagger_\Q$ is a domain. On the sheet of $w=0$ over $D_0$, which $\sigma_B$ keeps,
$\varsigma=\varsigma_0(t)$ and $q=\varsigma_0/\sigma^*\varsigma_0$; so $g_\varphi=\delta_0q^3$. On the sheet of $r$ over $D_\infty$ put
$\varsigma=\varsigma_r(t)$; $\sigma_B$ maps its rim into the sheet of $\bar r$, where $\varsigma=-\varsigma_r(t)$ because $\iota$ exchanges the sheets;
so $q=-\varsigma_r/\sigma^*\varsigma_r$ there, and $\delta_\infty=-\delta_0$. Hence $-\kappa_0\fz^2/4=-\fz^3/8$, $\kappa_0=\fz/2$ and
$\kappa=2$.
\end{proof}

The two signs, $\kappa_1\kappa_2=-\gamma$ and $\delta_\infty=-\delta_0$, are the $2$-adic forms of the two symbols in
Theorem~\ref{thm:Rprime}(3): $-27$ is not a square in $\Q_2$, and $2\equiv-1$ modulo $3$. The lift $t^2$ gives only a rule on
each class of $n$ modulo $2$ with radius $1$: then $\lambda_1$ is $1+O(\frac12)$ and no better. The lift $-t^2$ fixes the
singular point $t_1$, and the sign $(-1)^n$ is the price.

\subsubsection*{The rows \texorpdfstring{$s_{10}$}{s10} and \texorpdfstring{$s_{18}$}{s18}}

Here $|t_1|=4$ and $|t_2|=16$, so $t_1,t_2,\infty$ lie in $D_\infty$; we use $\sigma(t)=t^2$ and the field
$K=\Q_2(\omega_3)$, $\omega_3^2+\omega_3+1=0$, unramified over $\Q_2$, which contains $\sqrt{-3}$ and $\sqrt5$; $x\mapsto\bar x$ is its
conjugation. For $R\ge1$ put $W(R)=\{|t|<R\}$ and $D(R)=\{|t|>R\}\cup\{\infty\}$.

\emph{The curve.} Let $\mathcal X$ be the projective line of level $10$ (coordinate $k$, Cooper's parameter) resp.\ $18$
(coordinate $z$), and on it the coordinate $w=1/(1+k)$ resp.\ $w=1/(z-1)$. Table~\ref{tab:c2-curves} lists the map $t$ of
degree $8$, two automorphisms $r,\varrho$, a function $U$, a square root $\varsigma$ of $\Delta(t)$ and a family. Exact identities
(checked by computer): $t\circ r=t\circ\varrho=t$, $r^4=\varrho^2=1$,
$\varrho r\varrho=r^{-1}$, so $\mathrm{Dih}_4=\langle r,\varrho\rangle$ is the group of $t$; the rotations $r,r^2,r^3$ fix the two points over
$\infty$ and no other point, the reflections $\varrho,\varrho r^2$ fix points over $t_2$ and $\varrho r^{\pm1}$ points over $t_1$, and no other
non-trivial element has a fixed point;
for $s_{10}$, $r$ is defined over $\Q_2$ and $\bar\varrho=\varrho r^2$; for $s_{18}$, $\varrho$ is defined over $\Q_2$ and $\bar r=r^{-1}$;
$U\circ\varrho=U$, $U\circ r^2=-1-U$ and $t=c_U(U^2+U)(U^2+U+d_U)$ with $|c_U|=|d_U|=1$; $\varsigma\circ r=\varsigma$, $\varsigma\circ\varrho=-\varsigma$,
and $\varsigma$ has coefficients in $\Q_2$. Put $\iota=r^2$, $\vartheta=\varrho r$ and $V'=\{1,\iota,\vartheta,\vartheta\iota\}$, a group of
exponent $2$ with $\bar\vartheta=\vartheta\iota$ in both rows.

\begin{table}[ht]
\centering\small
\begin{tabular}{lll}
& $s_{10}$ (coordinate $k$) & $s_{18}$ (coordinate $z$)\\\hline
$t$ & $k(1-k^2)(1+k-k^2)(1-4k-k^2)/(1+k^2)^4$ & $-U(U+1)(U^2+U+1)/3$\\
$r$, $\varrho$ & $\frac{1+k}{1-k}$, \ $\frac{k_0-k}{1+k_0k}$, \ $k_0=\sqrt5-2$ & $\frac{\sqrt{-3}z+3}{z+\sqrt{-3}}$, \ $\frac{z-3}{z-1}$\\
$U$; $c_U$, $d_U$ & $k(k_0-k)/(1+k^2)$; \ $1/k_0^2$, $k_0$ & $3(1-z)/(z^2-3)$; \ $-\frac13$, $1$\\
family & $Y^2+(1-b)XY-bY=X^3-bX^2$ & $Y^2+hXY+Y=X^3$\\
parameter & $b=(w-1)(1-2w)^2/w$ & $h=1/w+4w^2$\\
$\Gamma$ & $(1-2w+2w^2)^3/w^2$ & $(1+2w-2w^2)^3/w^2$
\end{tabular}
\caption{The curves for $s_{10}$ and $s_{18}$ at $2$; $\varsigma$ is $g_1g_2/(k^2+1)^4$ with $g_1=k^4-2k^3-6k^2+2k+1$,
$g_2=k^4+8k^3-6k^2-8k+1$, resp.\ $g_3(z^2-6z+3)(z^2-2z+3)/(z^2-3)^4$ with $g_3=z^4-6z^3+18z^2-18z+9$.}
\label{tab:c2-curves}
\end{table}

\emph{The picture at $2$.} On $\mathcal T^+=\{|w|\le1\}$, $t$ is a power series over $\Z_2$ that reduces to $w^4+w$; so it maps each
residue disc of $\mathcal T^+$ isomorphically onto one of $\{|t|\le1\}$, with four preimages, indexed by the reduction
$i\in\mathbb F_4$; those of $D_0$ are the discs of the four points over $t=0$, and $\mathcal T\subset\mathcal T^+$ is their complement.
The map $\varrho$ sends $\mathcal T^+$ onto $\{|w|\ge2\}$, so $t^{-1}(D_\infty)=D'''=\{1<|w|<2\}$. On $E_1=\{1<|w|<\sqrt2\}$ one has
$|U|=|w|$, and $|t|=|U|^4$ for $|U|>1$; so $D'''$ is the preimage of $D''=\{|U|>1\}\cup\{\infty\}$, and $U\colon E_1\to\{1<|U|<\sqrt2\}$ is an
isomorphism. $V'$ is the set of elements of $\mathrm{Dih}_4$ that map $E_1$ (or $\mathcal T^+$) to itself, and $|\gamma(w)-w|=1$ there for
$\gamma\ne1$; so $t\colon\mathcal T^+\to\{|t|\le1\}$ and $t\colon E_1\to\{1<|t|<4\}$ are \'etale of degree $4$, Galois over $K$ with group $V'$.
The ten points of $D'''$ over $\infty,t_1,t_2$ lie on $|w|=\sqrt2$. The family has good ordinary reduction over $\mathcal T$ and good
reduction on $D'''$, whose image lies in the supersingular disc $|b-1|<1$, resp.\ $|h|<1$. With $\omega_{\mathcal C}=dX/(2Y+a_1X+a_3)$,
$L(\Gamma\omega_{\mathcal C}^2)=0$ and $\det(\Gamma\omega_{\mathcal C}^2,\theta\Gamma\omega_{\mathcal C}^2,\theta^2\Gamma\omega_{\mathcal C}^2)=c_M\varsigma^{-3}\mu$ with
$c_M=500$, resp.\ $2916$, and $\mu$ horizontal (checked by computer); so $j\colon e\mapsto\Gamma\omega_{\mathcal C}^2$
identifies $P$ with $M=\Sym^2H$ wherever $\Gamma$ is analytic and $\varsigma\ne0,\infty$.

\begin{proposition}\label{prop:F2-s10}
For $\sigma(t)=t^2$, $P$ has a Frobenius structure over $A^\dagger_\Q$.
\end{proposition}

\begin{proof}
Let $B^\dagger_\Q$ be the ring of functions overconvergent on the part $\mathcal T_\delta=\{|w|\le\delta^{-1/4},|t(w)|\ge\delta\}$ of the preimage of
$\{\delta\le|t|\le1/\delta\}$, $\delta\to1$: it is finite \'etale of degree $4$ over $A^\dagger_\Q$, not Galois over $\Q_2$, because
$\mathcal T_\delta$ is the part of that preimage in $\mathcal T^+\cup E_1$, where $t$ is \'etale of degree $4$ (the picture at $2$). This ring is
not of the form $A^\dagger\otimes_AB$, and \S\ref{ssec:quoted} is not used. (i) $\sigma$ extends uniquely to a lift $\tau$ on $B^\dagger_\Q$, with
$|\tau(w)-w^2|<1$, namely $\tau_0$ of Lemma~\ref{lem:s10-lift} read in $w$: $U$ is an isomorphism of $\{|w|<\sqrt2\}$ onto $\{|U|<\sqrt2\}$ (it is
a unit times $w$ for $s_{18}$, and a unit times $w-1$ for $s_{10}$, as $|1+k_0|=\frac12$), so $\tau$ is analytic on $\{|w|<2^{1/6}\}$, which contains
$\mathcal T_\delta$ for $\delta$ near $1$; it is defined over $\Q_2$ by uniqueness, and $\tau(w)-w^2\in2\Z_2[[w]]$; for $\gamma\in V'$, $\tau\circ\gamma=\gamma^F\circ\tau$ with
$\iota^F=\iota$, $\vartheta^F=\vartheta\iota$. (ii) Quoted result~\ref{q:tsuzuki} for the family over $\mathcal T$ gives $F_H$, acting on the
horizontal $\omega_{\mathcal C}\wedge\eta_{\mathcal C}$ by a constant $\kappa_H\in\Q_2^\times$; transport $\Sym^2F_H$ by $j$ to a Frobenius
structure $F_B$ on $P\otimes B^\dagger_\Q$. (iii) Put $\varphi(\sigma^*x)=\frac14\operatorname{Tr}_{B/A}F_B(\tau^*(x\otimes1))$; it is $A^\dagger_\Q$-linear and
horizontal, since the trace of a finite \'etale extension commutes with derivations. (iv) It is an isomorphism. Over the rim
of $D_0$ it is $\frac14\sum_iF_i$, $F_i$ the sheet maps on the four annuli over the rim, $i\in\mathbb F_4$; the sheets $0,1$ are defined
over $\Q_2$ and kept by $\tau$, the other two are conjugate and exchanged. On the sheet $0$, $F_0$ is a Frobenius structure for
$t\mapsto t^2$ near the rim, so Lemma~\ref{lem:frame} gives the frame $\cV_0$, defined over $\Q_2$ as the kernel of $\theta^3$. As above,
$F_i\sigma^*=C_i$ on $\cV_0$ with $NC_i=2C_iN$, acting by $2\chi_i,\chi_i,\chi_i/2$ on the graded pieces, and following
$\mu_0=\varsigma_0^3\Omega_0$ through $j$ gives $\det C_i=\kappa_H^3\varsigma(x_{i^2})/\varsigma(x_i)=\kappa_H^3$, where $x_i$ is the point of the sheet
over $t=0$ and $\varsigma(x_i)=\pm1$, with $\varsigma(x_{\omega_3})=\varsigma(x_{\bar\omega_3})$ since $\varsigma$ is rational. So $\chi_i=\kappa_H$ for $i=0,1$
(no cube root of unity in $\Q_2$ but $1$), and $\chi_{\bar\omega_3}=\overline{\chi_{\omega_3}}=\bar u\kappa_H$ with $u^3=1$. The mean acts by
$2\chi,\chi,\chi/2$ with $\chi=\frac14\kappa_H(2+u+\bar u)\in\{\kappa_H,\kappa_H/4\}$, so it is invertible over the rim. Finally
$\varphi(\sigma^*\Omega_0)=g\Omega_0$ with $g^2=c_g(\Delta/\sigma^*\Delta)^3$ by \eqref{eq:Omega0}, $c_g$ a constant, non-zero by what was
just shown; so $g$ is a unit.
\end{proof}

\begin{lemma}\label{lem:s10-disc}
\begin{enumerate}
\item The pull-back of $P$ to $D'''$ minus the ten points extends to a trivial module $\cO\otimes V'''$ on $D'''$;
$V'''=V'''_0\otimes K$ with $V'''_0$ defined over $\Q_2$.
\item As a representation of $\mathrm{Dih}_4$, $V'''=Kz\oplus V_2$ with $z\in V'''_0$ invariant and $V_2$ the irreducible
representation of dimension $2$, with a basis $m_+,m_-$ such that $\varrho m_+=m_+$, $m_-=rm_+$, $\varrho m_-=-m_-$, $rm_-=-m_+$.
\item Over $\mathcal U\subset D_\infty\smallsetminus\{\infty,t_1,t_2\}$ the sections of $P$ are the $\ell z+G\xi:=\ell z+Gm_++(G\circ r^{-1})m_-$ with
$\ell\in\cO(\mathcal U)$ and $G$ analytic on the preimage of $\mathcal U$ in $D''$ with $G\circ\iota=-G$. Let $\cE^\flat$ be the sheaf of those with
$\ell$ analytic and $G$ analytic also at the points over $\infty,t_1,t_2$. Then $\cE^\flat=\cE_\nu$ near $\infty$, and $\cE^\flat=\cE^\sharp$ near
$t_1,t_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Quoted result~\ref{q:tsuzuki} on the parameter line, for $b\mapsto b^2$ resp.\ $h\mapsto h^2$, which maps the supersingular disc
into itself, and Lemma~\ref{lem:frame} there trivialise $H$ on that disc, over $\Q_2$; $D'''$ maps into it. (2) The character
of $V'''$: near a point over $\infty$, with $\pi^4=1/t$, the solutions are $\pi^3f_3(\pi^4)$, $\pi^4f_4(\pi^4)$, $\pi^5f_5(\pi^4)$, so
$r$ has the eigenvalues $1,\pm\sqrt{-1}$; at a fixed point of a reflection the even solutions have exponents in $\{0,1\}$ and the
odd ones exponent $\frac12$, so a reflection has the eigenvalues $1,1,-1$. This is the character of $1\oplus V_2$. (3) $D'''$ minus the
ten points is a $\mathrm{Dih}_4$-torsor over $D_\infty$ minus three points, and the sections of $P$ are the invariant sections of
$\cO\otimes V'''$; invariance under $\varrho$ and $r$ gives the stated form. Near $\infty$, $\cE^\flat$ is spanned over functions of
$\pi^4$ by $z,\pi m',\pi^3m''$ ($m',m''$ eigenvectors of $r$ in $V_2$), so $-\theta$ has residue eigenvalues $0,\frac14,\frac34$ on it, as
on $\cE_\nu$; two $\theta$-stable lattices with residue eigenvalues in a set without integer differences coincide. Near $t_i$ the
proof of Lemma~\ref{lem:s7-disc}(3) applies, with $\varpi$ a local coordinate upstairs, $\varpi^2$ one downstairs.
\end{proof}

Let $z^*\colon \ell z+G\xi\mapsto \ell$. Then $y_\infty=z^*(e)$ is a solution analytic on $D_\infty$ with an integer exponent at
$\infty$, so $y_\infty=t^{-1}g_\infty(1/t)$ with $g_\infty(0)\ne0$, and $z^*((\theta-\nu)f)$ takes the value $-g_\infty(0)/4\ne0$ at $\infty$.

\begin{lemma}\label{lem:s10-lift}
Let $\mathfrak E$ be the set of the four zeros of $t$ on the $U$-line, $\mathfrak D=\{|U|<2^{1/6}\}$ and $\mathfrak A=\{1<|U|<2^{1/6}\}$.
\begin{enumerate}
\item For $\alpha\in\mathfrak E$ there is a unique analytic $\tau_\alpha$ on $\mathfrak D$ with $t\circ\tau_\alpha=t^2$ and $|\tau_\alpha(U)-U^2-\alpha|<1$;
in fact $|\tau_\alpha(U)-U^2-\alpha|\le\max(1,|U|^6)/2$, and their restrictions are all the analytic solutions of $t\circ\tau'=t^2$ on
sub-annuli of $\mathfrak A$.
\item For $\gamma\in V'$ (acting on $\{1<|U|<\sqrt2\}$ through $E_1$), $\gamma\circ\tau_0=\tau_{\alpha_\gamma}$, where $\alpha_\gamma\in\mathfrak E$ is the zero with
$|\gamma(U)-U-\alpha_\gamma|<1$; and $\tau_0\iota=\iota\tau_0$, $\tau_0\vartheta=\vartheta\iota\tau_0$. Read in $w$, $\tau_0$ is defined over $\Q_2$ and is
the lift $\tau$ of Proposition~\ref{prop:F2-s10}.
\item For $\sigma_0(U)=U^2$ and $\sigma_1(U)=U^2+\alpha_1$, $\alpha_1=\alpha_\vartheta$, the factors $\lambda_i=t(\sigma_i(U))/t(U)^2$ satisfy
$|\lambda_i-1|\le\max(\frac14,|U|^{-2}/2)$ on $D''$, so $\Lambda_{n,i}=\exp(-n\log\lambda_i)$ is analytic and invertible on
$\{|n|<2,\ |n|\,|U|^{-2}<1\}$, with $\Lambda_{n,i}\lambda_i=\Lambda_{n-1,i}$.
\end{enumerate}
\end{lemma}

\begin{proof}
One checks $t(U^2+\alpha)-t(U)^2=\sum_{l=2}^8w_l(\alpha)U^l$ with $|w_l|\le\frac12$ for $l\le6$ and $|w_l|\le\frac14$ for $l=7,8$, and that
$|t'(Y)|=1$ and the higher Taylor coefficients of $t$ are integral for $|Y|<2^{1/3}$. On a closed disc $|U|\le r<2^{1/6}$ this gives
$|U^2+\alpha|<2^{1/3}$ and $|t(U^2+\alpha)-t(U)^2|\le\max(1,|U|^6)/2<1$, nothing here needing $|U|>1$, and Newton's method gives (1); the four roots
are distinct modulo the maximal ideal, and an analytic solution on a connected annulus is one of them. (2) $\gamma\tau_0$ is a
solution congruent to $U^2+\alpha_\gamma$, and $\tau_0\gamma$ one congruent to $U^2+\alpha_\gamma^2$, because $|2U|<1$; $\alpha_\iota=-1$, $\alpha_\iota^2\equiv-1$,
and $\alpha_\vartheta^2\equiv-1-\alpha_\vartheta=\alpha_{\vartheta\iota}$. In $w$, $\tau_0(w)\equiv w^2$, and every other solution is $\gamma\tau_0$ with $|\gamma(w')-w'|=1$; the
conjugate of $\tau_0$ has the same property. (3) From the identity in (1).
\end{proof}

Put $\tau_1=\vartheta\tau_0=\tau_{\alpha_1}$. As for $s_7$, the paths $Y=\tau_i(U)+s'(\sigma_i(U)-\tau_i(U))$ and the factors
\[
  Z_{n,i}(U,s')=\exp\bigl(-n\log(t(Y)/t(\tau_i(U)))\bigr)
\]
give functions analytic and bounded by $1$ where $|s'|\le R_v\le2/|U|^6$, $R_v<|U|^2$ and $|n|R_v<|U|^2$, with $Z_{n,i}(U,0)=1$ and
$Z_{n,i}(U,1)=\Lambda_{n,i}$.

\begin{lemma}\label{lem:s10-collar}
There are constants $\kappa_0\in\Q_2$ and $a_0,a_1\in K$ such that on $\{1<|t|<2^{2/3}\}$
\[
  \varphi\bigl(\sigma^*(\ell z+G\xi)\bigr)=\kappa_0\,\sigma^*\ell\,z+(a_0\,\tau_0^*G+a_1\,\tau_1^*G)\,\xi .
\]
In the basis $z,m_+,m_-$ the pull-back of $\varphi$ to $E_1$ is $\tau_0^*\otimes C$, where $C$ commutes with the conjugation of $V'''$ and
\[
  Cz=\kappa_0z,\quad Cm_+=a_0m_++a_1m_-,\quad Cm_-=-a_1m_+-a_0m_-,\quad\det C=\kappa_0(a_1^2-a_0^2)\ne0 .
\] So $\varphi$ extends to an isomorphism over $W(R)\smallsetminus\{0\}$ for $R<2^{2/3}$.
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:s7-collar} the pull-back of $\varphi$ to $E_1$ is $\tau_0^*\otimes C$ with $C$ constant. Descent under $V'$ and
Lemma~\ref{lem:s10-lift}(2) give $\gamma C=C\gamma^F$; for $\iota$ this says that $C$ preserves $Kz$ and $V_2$, and for $\vartheta$ that $C$
anticommutes with $\vartheta$ on $V_2$, where $\vartheta m_\pm=-m_\mp$; these are the matrices shown. $C$ is rational because everything else is
defined over $\Q_2$. On $E_1$, $G\xi=Gm_+-(G\circ\vartheta)m_-$, and applying $\tau_0^*\otimes C$ gives the formula. The collar
$\{1<|U|<2^{1/6}\}$ is the preimage of $\{1<|t|<2^{2/3}\}$, whose image under $\sigma$ has no singular point.
\end{proof}

\emph{The gluing for $s_{10},s_{18}$.} Fix $1\le R_0<2^{1/3}$ in $2^\Q$ and choose $R_0^2<R_2<R_1<2^{2/3}$ and $1<R_v\le2/R_1^{3/2}$ with
$R_0R_v\le R_2^{1/2}$. The target cover is $\{W(R_1),D(R_2)\}$, the source cover $\{W(R_1^2),D(R_2^2)\}$, now with $\infty$ in the disc. Define
$F_W=\varphi\sigma^*$ on $W$;
\[
  \tilde F_n(\ell z+G\xi)=\kappa_0\,\sigma^*\ell\,z+\mathrm{Pr}^-\bigl(a_0\Lambda_{n,0}\sigma_0^*G+a_1\Lambda_{n,1}\sigma_1^*G\bigr)\xi
\]
on the disc, $\mathrm{Pr}^-=\frac12(1-\iota^*)$ (the $\sigma_i$ do not commute with $\iota$); and the homotopy
$K_n(\ell z+\eta\xi)=\mathrm{Pr}^-\bigl(a_0k_{n,0}(\eta)+a_1k_{n,1}(\eta)\bigr)\xi$, with $k_{n,i}$ defined from $\tau_i,\sigma_i,Z_{n,i}$ as $k_n$ for $s_7$.
Forms on the disc are the $\ell z+\eta\xi$ with $\ell$ having at most a simple pole at $\infty$ and $\eta$ anti-invariant and analytic at
$U=\infty$ (there $\eta=G\,\dlog$ with $G$ analytic); so the complex on the disc is $\cE^\flat\to\cE^\flat\otimes\Omega(\log\infty)$ near
$\infty$, and $C^\sharp_\nu$ near $t_i$. The proof of Proposition~\ref{prop:F-c2} goes through word for word; the integrals converge
because $R_v>1$, and $F_W(G\xi)=(a_0\tau_0^*G+a_1\tau_1^*G)\xi$ is already anti-invariant. This gives $\Phi(n)$, now over $K$.

\begin{proof}[Proof of Theorem~\ref{thm:cooper2}(1)--(3) for $s_{10},s_{18}$]
As for $s_7$, with three changes. $x(2J)\Phi(J)=2\fz x(J)$ without a sign, since $\sigma(t)=t^2$. At $n=0$ the functional is
$\ct_\infty$ = the residue at $\infty$ of the $z$-component of $\omega_D$, which kills coboundaries (the $z$-component of $\nabla(\ell z+G\xi)$
is $d\ell$), satisfies $\ct_\infty\circ F(0)=2\kappa_0\ct_\infty$, and vanishes on $\varepsilon_0$ but not on $\varepsilon_1^\nu$ by the values of
$z^*$ above; so $\Phi(0)=\diag(2\fz,2\kappa_0)$. The shift relation is $\Phi(n)T_\nu(n)=T_\nu(2n)T_\nu(2n-1)\Phi(n-1)$, whose exceptional
points other than $1$ have absolute value at least $2$. These relations are linear in $\Phi$ with coefficients in $\Q_2$ ($\fz,\kappa_0\in\Q_2$),
so the mean of $\Phi$ and its conjugate satisfies them too; we use it. Then $\Psi=2\fz\Phi^{-1}$, $x(2J)=x(J)\Psi(J)$, and
$2n-\nu=(8n-1)/4$ is a unit on $\mathbb D^+$.
\end{proof}

\begin{proof}[The constant $\kappa$ for $s_{10},s_{18}$]
A horizontal endomorphism of $P$ is $l_0+l_1N+l_2N^2$ on $\cV_0$, and on the collar, pulled back to $E_1$, a constant matrix commuting
with $V'$, which acts on $V'''$ by three different characters (eigenvectors $z$, $m_+\pm m_-$); so it is diagonalisable and
unipotent up to $l_0$, hence $l_0$. So $b(\varphi x,\varphi y)=\gamma\sigma^*b$ with $\gamma=\fz^2/4$. On $V'''$, $b$ is constant and
$\mathrm{Dih}_4$-invariant: $z\perp V_2$, and on $V_2$ it is a multiple of the form with $m_+,m_-$ orthonormal. Lemma~\ref{lem:s10-collar} gives
\[
  \kappa_0^2=\fz^2/4,\qquad a_0^2+a_1^2=\fz^2/4,\qquad a_0a_1=0 ,
\]
so exactly one of $a_0,a_1$ vanishes and the other is $\pm\fz/2\in\Q_2$. Next let $q_\varsigma=\varsigma/\tau^*\varsigma\in B^\dagger_\Q$. For $\gamma\in V'$,
$q_\varsigma\circ\gamma=q_\varsigma$ by $\tau\gamma=\gamma^F\tau$, $\varsigma\circ\iota=\varsigma$ and $\varsigma\circ\vartheta=-\varsigma=\varsigma\circ\vartheta\iota$; so $q_\varsigma\in A^\dagger_\Q$. On the
sheet $0$, which $\tau$ keeps, $q_\varsigma=\varsigma_0/\sigma^*\varsigma_0$, so $\varphi(\sigma^*\Omega_0)=\frac{\fz^3}8q_\varsigma^3\Omega_0$ by \eqref{eq:c2-zero}. On the
collar, pulled back to $E_1$ where $\tau=\tau_0$, $\Omega_0$ is a constant times $\varsigma^{-3}z\wedge m_+\wedge m_-$, so the same map is
$\det C\cdot q_\varsigma^3$. Hence $\kappa_0(a_1^2-a_0^2)=\fz^3/8$: if $a_0=0$ then $\kappa_0=\fz/2$ and $\kappa=2$, if $a_1=0$ then
$\kappa_0=-\fz/2$ and $\kappa=-2$. Which case occurs is decided by rationality, since $C$ commutes with conjugation. For
$s_{18}$, $\bar\varrho=\varrho$, so $m_+$ may be taken rational, and $\bar r=r^{-1}$ gives $\overline{m_-}=r^{-1}m_+=-m_-$; conjugating
$Cm_+=a_0m_++a_1m_-$ gives $\bar a_1=-a_1$, so $a_1=0$ and $\kappa=-2$. For $s_{10}$, $\bar r=r$ and $\bar\varrho=\varrho r^2$ acts on $V_2$ as
$-\varrho$, so $\overline{m_+}=c_+m_-$, $\overline{m_-}=-c_+m_+$, and conjugating gives $\bar a_0=-a_0$; so $a_0=0$ and $\kappa=2$.
\end{proof}

On $V_2$ the Frobenius matrix $C$ is a multiple of a reflection for $s_{18}$ and of a quarter turn for $s_{10}$, according to which of
the symmetries is rational. \emph{The second solution.} Let $S^\sharp$ be the solution of the recurrence on $n\ge1$ with $S^\sharp(0)=0$, $S^\sharp(1)=1$. Then for
$n\ge1$ and $d\in\{0,-1\}$
\[
  \chi(n)\bigl(p_d(n)S^\sharp(n)+q_d(n)S^\sharp(n-1)\bigr)=2\kappa\,S^\sharp(2n+d)+\lambda\,S(2n+d)
\]
with a constant $\lambda$; so the factor is $\mu=2\kappa$, as $\mu=p\kappa$ for odd $p$ (Corollary~\ref{cor:second-cooper}). Indeed, the shift
relations give $\Psi(n)T_\nu(2n)T_\nu(2n-1)=\pm T_\nu(n)\Psi(n-1)$, with $-$ for $s_7$ only. Put $x^\sharp(J)=(S^\sharp(J),(J-\nu)S^\sharp(J-1))$
and $y(J)=\chi(J)x^\sharp(J)\Psi(J)$ for $J\ge1$. As $x^\sharp(J)T_\nu(J)=x^\sharp(J-1)$ for $J\ge2$, $y(J)T_\nu(2J)T_\nu(2J-1)=y(J-1)$ for
$J\ge2$, so $y(J)=(Y(2J),(2J-\nu)Y(2J-1))$ for a sequence $Y$ on $n\ge1$ that satisfies the recurrence at every $n\ge2$; hence
$Y=\mu S^\sharp+\lambda S$ with constants $\mu,\lambda$, which is the display with $\mu$ in place of $2\kappa$. With $x(2J)=\chi(J)x(J)\Psi(J)$ and the
Casoratian $W(n)=S(n)S^\sharp(n-1)-S(n-1)S^\sharp(n)$, the determinants of the matrices with rows $x(2J),y(J)$ and $x(J),x^\sharp(J)$ give
$\mu(2J-\nu)W(2J)=\det\Psi(J)\,(J-\nu)W(J)$. At $J=1$, $W(1)=-1$, $W(2)=c_0(1-\nu^2)/8$ and $\det\Psi(1)=D(1)=\kappa/R(1)=-\kappa c_0(1+\nu)(2-\nu)/4$
by \eqref{eq:Rc2}, so $\mu=2\kappa$. Only $\lambda$
is computed, not proved: $\lambda=0$ for $s_7$ and $s_{10}$, and $v_2(\lambda)=2$ for $s_{18}$ (two separately written programs agree).

\subsubsection*{Uniqueness at \texorpdfstring{$2$}{2}}

\begin{proof}[Proof of Theorem~\ref{thm:cooper2}(4) for $s_7$]
We run the proof of Theorem~\ref{thm:norel} with $p=2$, $w(n)=n-\nu$, $K_0=\diag(1,2)$ and the sign $\chi$, and with
$\mathcal W_r=\{|t|\le r,\ |t+1|\ge1\}$ ($r\ge1$ in $2^\Q$) in place of $\cV_r$. On $\mathcal W_r$, $|\Delta|=1$ for $|t|\le1$ and $|\Delta|=|t|^2$ for
$|t|>1$, and $c_0=27$ is a unit, so Lemma~\ref{lem:pair} holds as stated.

\emph{Proposition~\ref{prop:nosmaller}(b) holds for $s_7$ at $2$}, with $\mathcal W_r$, $r>1$, in place of $\cV_r$ and $\sigma(t)=-t^2$. Its
proof applies line by line: the kernel $K_2$ has dimension $2$ by the frame $\cV_0$ and the pairing; $\sigma$ maps $\mathcal W_{\sqrt r}$ into
$\mathcal W_r$ (for $|x|\le1$, $|x+1|=1$ one has $|1-x^2|=1$), and $\varphi$ is defined on $\{|t+1|\ge1\}\smallsetminus\{0\}$ and maps $\sigma^*\cE_\nu$
into $\cE_\nu$ near $0$, so $\varphi(\sigma^*e)$ has coordinates in $\cO(\mathcal W_r)$ (Lemma~\ref{lem:s7-collar} is not needed); so $\theta Y_0=\eta Y_0$ and $\fz Y_0(-t^2)=\mathfrak mY_0$ with $\eta,\mathfrak m\in\cM(\mathcal W_r)$ and $|\mathfrak m|_\varrho=|\fz|$ for
$\varrho<1$. On the collar of $\infty$ the frame of \eqref{eq:c2-inf} has exponents $0,\frac13,\frac23$ whose differences are not integers,
and $\varphi\sigma^*$ exchanges the lines of $v_{1/3},v_{2/3}$, so $K_2$ is spanned by $v_{1/3},v_{2/3}$ there. The $v_0$-coordinate $y_\infty$ of
$e$ gives $|\mathfrak m|_\varrho\to|\kappa_0|=2|\fz|$ as $\varrho\to1^+$. The two one-sided limits agree by the argument of the paragraph
\emph{Reduction on $\cV_1$}, with one removed disc. This is a contradiction.

\emph{Linearisation.} By \eqref{eq:c2-shift}, $\Psi(n)=-T_\nu(n)M(n)T_\nu(2n)^{-1}$ with $M(n)=\Psi(n-1)T_\nu(2n-1)^{-1}$ analytic
near $0$; the first row of $T_\nu(n)$ is $(0,O(n^3))$ and the second column of $T_\nu(2n)^{-1}$ is $(2n-\nu,0)^T$, so $\Psi_{01}=O(n^3)$, and $\Pi=\lim\Psi(J)\cdots\Psi(2^{k-1}J)K_0^{-k}$ exists on $\mathbb D^+$, with
$\Pi(0)=1$, $\Pi_{01}=O(n^3)$ and $\Psi(J)=\Pi(J)K_0\Pi(2J)^{-1}$. For $\xi=x\Pi$, $\xi(2J)=(-1)^J\xi(J)K_0$, so
$\xi(2^kj)=(-1)^j(\xi_1(j),2^k\xi_2(j))$ for $k\ge1$.

\emph{One dominant term.} Let $F(n,k)=\binom nk^2\binom{n+k}k\binom{2k}n$. With
$x(n,k)=(15n+22)k^2-(26n^2+91n+78)k+7n^3+39n^2+72n+44$ and
$G(n,k)=x(n,k)\,(n+k)!\,(2k)!/\bigl(k!\,(k-1)!^2\,(n+2-k)!^2\,(2k-n-2)!\bigr)$ (with $1/m!=0$ for $m<0$) one has
$(n+2)^3F(n+2,k)-\beta(n+1)F(n+1,k)-3(n+1)(9(n+1)^2-1)F(n,k)=G(n,k+1)-G(n,k)$, an identity of rational functions (checked by computer); summing over $k$ shows $S(n)=\sum_kF(n,k)$. By Kummer's theorem, for $n=2^m-1$ the terms with $k<2^{m-1}$ vanish and the others have valuation $2m-v_2(k)$; so $v_2(S(2^m-1))=m+1$. As
$(\Pi^{-1})_{01}=O(n^3)$, the second coordinate of $x(2^k)=-(\xi_1(1),2^k\xi_2(1))\Pi(2^k)^{-1}$ would have valuation at least $3k-O(1)$ if
$\xi_2(1)=0$; so $\xi_2(1)\ne0$.

\emph{Centre $0$.} As in Theorem~\ref{thm:norel}, a relation on $|n|<\varepsilon$ gives $j\xi_1(j)U_1(n)+\xi_2(j)nU_2(n)=0$ for all $j\ge1$. If
$(U_1,U_2)\ne0$, then $U_1\ne0$ by the case $j=1$, and with $\alpha=U_1(n^*)\ne0$, $\beta=n^*U_2(n^*)$ the reduced pair $\Pi(n)(\alpha n,\beta)^T$ kills every
$x(j)$, $j\ge0$; its coordinates $N$ vanish by Proposition~\ref{prop:nosmaller}(b) in the form above, while $N(0)=(0,\alpha,\ast)$ by
Lemma~\ref{lem:pair}(3). So $U_1=U_2=0$ and $u=v=0$ near $0$, and near any integer by the shift matrix $\mathcal S$. (The
paragraph \emph{One dominant term} can be avoided, as in the proof of Theorem~\ref{thm:norel}: if $(U_1,U_2)\ne0$, take $n^*$ with
$(\alpha,\beta)=(U_1(n^*),n^*U_2(n^*))\ne0$; the reduced pair has $N=0$, so $\alpha=0$ by Lemma~\ref{lem:pair}(3), and then
$-\nu\beta=v^\circ(0)=0$ by Lemma~\ref{lem:pair}(4), which holds at $2$. This removes the dependence on the certificate identity.) For the rule: on
$\mathbb B_i=\{|n-i|<1\}$ the rule holds with $(-1)^i(p_d,q_d)$; if $\mathbb B$ contains the closed unit disc, then $P'=p_d$ on $\mathbb B_0$ and
$P'=-p_d$ on $\mathbb B_1$, and as $P',p_d$ are analytic on the connected closed unit disc, $p_d=q_d=0$, against $p_0(0)=1$,
$q_{-1}(0)=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cooper2}(4) for $s_{10},s_{18}$]
\emph{The analogue of Proposition~\ref{prop:nosmaller}.} If $g_0Y_0+g_1\theta Y_0+g_2\theta^2Y_0=0$ on $D_0$ with $g_i$ meromorphic on
$|t|<r$, $r>1$, then $g_i=0$. Here $t_1,t_2,\infty$ lie off the closed unit disc. As before $\dim K_2=2$, $\theta Y_0=\eta Y_0$, $\fz Y_0(t^2)=\mathfrak mY_0$,
$|\mathfrak m|_\varrho=|\fz|$ for $\varrho<1$, and $\varphi\sigma^*$ maps $K_2$ into its span. Pulled back to the annulus of $E_1$ over the collar, a
$\theta$-stable plane of $\cM\otimes V'''$ is $\cM\otimes V_K$ for a plane $V_K\subset V'''$ (reduce against a basis of $V'''$); $V_K$ is stable
under $V'$, which acts on $V'''$ by three different characters with eigenvectors $z,m_+\pm m_-$, so $V_K$ is spanned by two of them;
and $V_K$ is stable under $C$, which exchanges the lines of $m_+\pm m_-$ (because $a_0\pm a_1\ne0$). So $V_K=V_2$. So $z^*$ kills $K_2$ on
the collar, $\theta y_\infty=\eta y_\infty$, $\kappa_0y_\infty(t^2)=\mathfrak my_\infty$, and $|\mathfrak m|_\varrho\to|\kappa_0|=2|\fz|$ as $\varrho\to1^+$; but $|\mathfrak m|_\varrho$ is
continuous at $1$ for a quotient of power series on $|t|<r$.

\emph{No relation on $|n|<\rho$, $\rho>1$.} Lemma~\ref{lem:pair}(1)--(3) holds on $|t|<\min(\sqrt\rho,4)$, since $|\Delta|_\varrho=1$ for $\varrho<4$;
add a fourth coordinate $\tilde c=\sum_j(u_j+tv'_j)w_{j,3}$ for solutions of $L(Y)=t$, with $\hat\Theta w_3=\theta w_3+tw_2/\Delta$. If $N\ne0$,
then $N\cdot(Y_0,\theta Y_0,\theta^2Y_0)$ is a polynomial $\pi$ of degree $<n_1$, and a product $\prod_{i\in I}(\theta-i)$, $I\subset\{0,\dots,n_1-1\}$
maximal with non-zero image, gives coordinates killed by $y_0$: a section killed by $\theta-i$ is $t^iy$ with $y\in N^2\cV_0$. This
contradicts the proposition. If $N=0$, let $S^\sharp$ be the second solution ($S^\sharp(0)=0$, $S^\sharp(1)=1$, $L(\sum S^\sharp(n)t^n)=t$);
then $d_n=u(n)S^\sharp(n)+v(n)S^\sharp(n-1)$ are the coefficients of $\tilde c$, so $|d_n|\le C_\varrho\varrho^{-n}$ for some $\varrho>1$. The Casoratian
$W(n)=S(n)S^\sharp(n-1)-S(n-1)S^\sharp(n)$ satisfies $(n+1)^3W(n+1)=-c_0n(n^2-\frac1{16})W(n)$, $W(1)=-1$, so
$v_2(W(n))=2s_2(n)-2-v_2(n)$ ($v_2(c_0)=6$), and $|W(n)|^{-1}\le(n+1)^2$. Writing $(u(n),v(n))=h_n(S(n-1),-S(n))$ (no two consecutive
$S$ vanish), $d_n=-h_nW(n)$ and $|u(n)|,|v(n)|\le C(n+1)^2\varrho^{-n}\to0$; by continuity $u(n_0)=\lim_ku(n_0+2^k)=0$ for every
integer $n_0\ge0$, so $u=0$, and $v=0$.

\emph{Any disc.} For a relation on $|n|<\varepsilon$, choose $k$ with $2^{-k+1/3}\le\varepsilon$ and put
$G_k(n)=\Psi(n)\Psi(2n)\cdots\Psi(2^{k-1}n)$. Then $(u_k,\tilde v_k)^T=G_k(n)\,(u,v/w)^T(2^kn)$ is analytic on $\mathbb D^+$, and
$(u_k,w\tilde v_k)$ is a relation at all integers $n\ge\max(n_1,1)$; so it vanishes, and $u=v=0$ near $0$; near other integers use $\mathcal S$. The rule follows as in Corollary~\ref{cor:unique-all}.
\end{proof}

At the rim of $D_0$ for $s_{10},s_{18}$ the frame comes
from Lemma~\ref{lem:frame} (the Robba condition from the sheet map, convexity and transfer), not from Kedlaya's Lemma~2.3.8, whose
hypothesis is a Frobenius structure on a larger set.
The exact identities used here were checked by computer (\S\ref{ssec:numerics-p2}). The rows $C$, $\gamma$, $\delta$ at $2$ are in \S\ref{ssec:cgd2}.

% ----------------------------------------------------------------------
\subsection{Zagier's \texorpdfstring{$C$}{C} and Ap\'ery's \texorpdfstring{$\gamma$}{gamma}, \texorpdfstring{$\delta$}{delta} at \texorpdfstring{$2$}{2}}\label{ssec:cgd2}
% ----------------------------------------------------------------------

For these three rows $c_0$ is odd and $\Delta\equiv(1+t)^2\pmod2$, so both singular points lie in the residue disc
$D_1=\{|t-1|<1\}$, which is also the residue disc of $-1$. For $C$ they are $1$ and $\frac19$, at distance $\frac18$; for $\gamma$
they are $17\pm12\sqrt2$, at distance $2^{-5/2}$ from $1$; for $\delta$ they are $(7\pm4\sqrt{-2})/81$, at distance $2^{-5/2}$ from $-1$.
So Theorems~\ref{thm:R} and~\ref{thm:R2}, which need four residue discs, do not apply. The result is nevertheless
better than for $B$, $D$, $\zeta$, $\eta$: one rule on a disc of radius larger than $1$, with a sign for $\delta$.

\begin{theorem}\label{thm:cgd2}
Let $S$ be $C$, $\gamma$ or $\delta$, and $p=2$. There are functions $P_0,Q_0,P_{-1},Q_{-1}$ such that, with $V$ as in
\eqref{eq:rule},
\[
  \bigl(S(2n),S(2n-1)\bigr)^T=V(n)\bigl(S(n),S(n-1)\bigr)^T\qquad\text{for every integer }n\ge0,
\]
and:
\begin{enumerate}
\item for $C$, the entries of $V$ are power series over $\Q_2$ convergent on $|n|<2$, $\det V(n)=\kappa\,9^n$, and
$V(0)=\diag(1,\kappa)$ with $\kappa=\pm1$;
\item for $\gamma$, the entries of $V$ are power series over $\Q_2$ convergent on $|n|<\sqrt2$, $\det V=1$, and $V(0)=1$;
\item for $\delta$, $V(n)=(-1)^n\,\Omega(n)$, where the entries of $\Omega$ are power series over $\Q_2$ convergent on $|n|<\sqrt2$,
$\det\Omega(n)=81^n$, and $\Omega(0)=1$.
\end{enumerate}
The digit $1$ follows from the recurrence, because $(2n+1)^m$ is a unit on these discs.
\end{theorem}

Here $9^n=\exp(n\log9)$ and $81^n$ are analytic on $|n|<4$ and $|n|<8$. Both discs of the theorem contain $\Z_2$, so for $C$
and $\gamma$ the four functions are one analytic function on $\Z_2$, and for $\delta$ they are one analytic function times
$(-1)^n$. The sign is $\kappa=-1$ for $C$ (Theorem~\ref{thm:uniq2-sym}(2)); the four functions are unique, and for $\delta$ the sign
$(-1)^n$ cannot be removed (Theorem~\ref{thm:uniq2-sym}(1), (3)).

\emph{The method.} The proof is in Appendix~\ref{app:cgd2}. It does not cut out the residue disc of each singular point,
as \S\ref{ssec:charts} does, but the whole disc $D_1$, and uses only the lift $t\mapsto t^2$. Three facts make this possible.
On a collar $\{\rho_1<|t-1|<1\}$ of $D_1$ the module $P$ is a sum of a trivial part and Kummer modules of exponents $\frac13$
and $\frac23$; for $C$ this comes from a cubic transformation to the hypergeometric equation with parameters
$(\frac13,\frac23;1)$, for $\gamma$ and $\delta$ from the symmetric square of the rows $F$ and $A$ on the $x$-line of
Proposition~\ref{prop:clausen}. So Frobenius extends from $V_0=\{|t|=1=|t-1|\}$ over the collar down to a radius $\rho_2$. And the
disc $D_1$ carries no cohomology of $C(0)$, while its horizontal sections and functionals extend over it (for $\gamma$
and $\delta$, because a solution of the form $\Delta_u y_1y_2$ is invariant under the deck map of the double cover).
Then $\Lambda(n)$ is computed by two charts, the complement $W(\rho)$ of a closed disc around $1$, which contains
$0$ and $\infty$, and a disc $D_1(\rho^+)$, on which the twist $t^n$ is a unit that is analytic in $n$. No homotopy
is needed. The radius of the disc in $n$ is fixed by how far Frobenius reaches into $D_1$: it is $1/(2\rho_2^2)$, with
$\rho_2=\frac12$ for $C$ and $2^{-3/4}$ for $\gamma$. For $\delta$ the singular points are near $-1$, and $t\mapsto t^2$ maps the
disc of $1$ onto itself with the preimages of $-1$ at distance $2^{-1/2}$ from $1$; applied to $(-1)^n\delta(n)$, whose singular
points are near $+1$, the method gives the radius of $\gamma$, and the sign.

The proof quotes, besides results of this paper,
Kiehl's theorem on quasi-Stein spaces and the open mapping
theorem (Appendix~\ref{app:quoted}); like \S\ref{ssec:R2}, it uses Lemma~\ref{lem:frame} at $p=2$ on the discs of $0$ and $\infty$, and so
Quoted results~\ref{q:transfer} and~\ref{q:robba} at $p=2$. In the data of \S\ref{ssec:numerics-p2} (computed) the radii $2$ and $\sqrt2$ are exact.

\subsection{Uniqueness at 2 for the symmetric rows}\label{ssec:uniq2-sym}

The seven symmetric rows with $c_0$ odd are $B$, $D$, $\zeta$, $\eta$ and $C$, $\gamma$, $\delta$. For the first four the rule at $2$ of
Theorems~\ref{thm:R2} and~\ref{thm:zeta-eta-2} is known only on each class, on discs of radius $1$; for the last three it is known on larger
discs (Theorem~\ref{thm:cgd2}). Lemma~\ref{lem:U} does not apply, since every $S(n)$ is odd, and the method of \S\ref{ssec:uniq2} needs a reduced
pair that is analytic on a disc of radius larger than $1$. The linearisation near $0$ still works, and what it
leaves is a statement about finitely many $2$-adic numbers, which a finite computation certifies. In this subsection
$x(n)=(S(n),S(n-1))$ and $\Psi=V^T$ on the class of $0$, so that $x(2n)=x(n)\Psi(n)$ for even $n\ge0$.

\begin{theorem}[uniqueness at $2$]\label{thm:uniq2-sym}
Let $S$ be $B$, $D$, $\zeta$, $\eta$, $C$, $\gamma$ or $\delta$, and $p=2$.
\begin{enumerate}
\item Let $\mathbb B$ be a disc in $\C_2$, of any radius, that contains a point of $\Z_2$, and let $u,v$ be meromorphic on $\mathbb B$
with $u(n)S(n)+v(n)S(n-1)=0$ at all integers $n\ge n_1$ of $\mathbb B$ that are not poles. Then $u=v=0$. In particular the
functions of Theorems~\ref{thm:R2}, \ref{thm:zeta-eta-2} and~\ref{thm:cgd2} are unique, also as germs at any point of $\Z_2$, and every relation
between them that the rule implies at the integers holds identically.
\item $\kappa=-1$ for $B$ and $C$, and $\kappa=1$ for $D$.
\item For $\delta$, no pair of functions meromorphic on a disc that contains integers of both parities satisfies the rule for one digit
$d\in\{0,-1\}$ at the integers $n\ge n_1$ of the disc; so the sign $(-1)^n$ of Theorem~\ref{thm:cgd2}\textup{(3)} cannot be removed.
\end{enumerate}
Part~\textup{(1)} uses, for $\zeta$ and $\eta$, the constant-term formulas of Gorodetsky \textup{(}Quoted result~\ref{q:gorodetsky}\textup{)}, and
for $\gamma$ and $\delta$ formulas quoted in the same paper \textup{(}below\textup{)}.
\end{theorem}

\begin{lemma}[criterion]\label{lem:crit2}
Let $S$ satisfy \eqref{eq:sym-rec}, and let $\Psi$ be a matrix of power series convergent on $|n|<r_0$, $r_0>0$, with
$x(2n)=x(n)\Psi(n)$ at the integers $n\ge0$ with $|n|<r_0$, $\Psi(0)=K_0=\diag(1,\kappa)$ with $\kappa=\pm1$, and $\det\Psi$ without
zeros on $|n|<r_0$.
\begin{enumerate}
\item For every integer $j\ge1$ the limit $\xi^*(j)=\lim_kx(2^kj)K_0^{-k}$ exists in $\Q_2^2$.
\item If $\xi^*(j_1)$ and $\xi^*(j_2)$ are linearly independent for some $j_1,j_2\ge1$, then the conclusion of
Theorem~\ref{thm:uniq2-sym}\textup{(1)} holds for $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
As in the proof of Theorem~\ref{thm:norel}, with $p=2$: $\Pi(J)=\lim_k\Psi(J)\Psi(2J)\cdots\Psi(2^{k-1}J)K_0^{-k}$ converges uniformly on
$|J|\le r<r_0$, since the $k$-th factor is $1+K_0^kE(2^kJ)K_0^{-k}$ with $E=\Psi K_0^{-1}-1$, $E(0)=0$, whose entries are $O(2^{-k})$
because $|\kappa|=1$. So $\Pi$ is analytic on $|J|<r_0$, $\Pi(0)=1$, $\det\Pi$ has no zero (a convergent product of non-zero factors), and
$\Psi(J)=\Pi(J)K_0\Pi(2J)^{-1}$. For the integers $J\ge0$ with $|J|<r_0$ put $\xi(J)=x(J)\Pi(J)$; then $\xi(2J)=\xi(J)K_0$.

(1) Choose $k_0$ with $|2^{k_0}j|<r_0$ and put $\xi^*(j)=\xi(2^{k_0}j)K_0^{-k_0}$. For $k\ge k_0$, $\xi(2^kj)=\xi^*(j)K_0^k$, so
$x(2^kj)K_0^{-k}=\xi^*(j)K_0^k\Pi(2^kj)^{-1}K_0^{-k}$, which tends to $\xi^*(j)$ because $\Pi(n)^{-1}\to1$ as $n\to0$ and $K_0$ is an isometry.

(2) \emph{Centre $0$.} Let $u,v$ be analytic on $|n|<\varepsilon\le r_0$ with $x(n)(u(n),v(n))^T=0$ at the integers $n\ge n_1$ of that disc,
and put $(U_1,U_2)^T=\Pi^{-1}(u,v)^T$, so that $\xi(n)(U_1(n),U_2(n))^T=0$ there. At $n=2^kj$ with $k$ even and large, $\xi(n)=\xi^*(j)$.
These points accumulate at $0$, so $\xi^*_1(j)U_1+\xi^*_2(j)U_2=0$ on $|n|<\varepsilon$, for every $j\ge1$. Taking $j=j_1,j_2$ gives
$U_1=U_2=0$, so $u=v=0$.

\emph{Any disc.} $\mathbb B$ contains an integer $n_0\ge0$ and a disc $|n-n_0|<\varepsilon_0$ with $\varepsilon_0\le\min(r_0,1/(n_0+1))$.
With $\mathcal T(J)=\bigl(\begin{smallmatrix}\beta(J-1)/J^m&1\\ c_0(J-1)^m/J^m&0\end{smallmatrix}\bigr)$ the recurrence reads $x(J)=x(J-1)\mathcal T(J)$, and
$\mathcal S(m')=\mathcal T(m'+1)\cdots\mathcal T(m'+n_0)$ is analytic on $|m'|<\varepsilon_0$ (as $|m'|<1/n_0\le|i|$ for $1\le i\le n_0$), with
$\det\mathcal S\not\equiv0$. The column $\mathcal S(m')(u,v)^T(m'+n_0)$ is a pair at centre $0$, hence $0$; so $u=v=0$ near $n_0$, and on
$\mathbb B$. For meromorphic $u,v$, write them as $a/b$, $a'/b$ on a closed subdisc around an integer, with $b$ having finitely many
zeros, and apply this to $(a,a')$.
\end{proof}

The limits are computed exactly from a constant-term formula. For a Laurent polynomial $Q$ in any number of variables
write $\ct[Q]$ for its constant term, and let $U$ be the operator $\sum_eq_e\mathbf x^e\mapsto\sum_eq_{2e}\mathbf x^e$.

\begin{lemma}[constant terms modulo $2^a$]\label{lem:ct2}
Let $\Lambda$ be a Laurent polynomial with coefficients in $\Z$ and non-zero constant term, $S(n)=\ct[\Lambda^n]$, $a\ge1$, and
$M=\Lambda^{2^{a-1}}$.
\begin{enumerate}
\item $M(\mathbf x)^2\equiv M(\mathbf x^2)\pmod{2^a}$.
\item For a Laurent polynomial $Q$ put $c_Q(n)=\ct[M^nQ]$. Then $c_Q(2n+d)\equiv c_{U(M^dQ)}(n)\pmod{2^a}$ for $d\in\{0,1\}$.
\item For $k\ge a-1$ and $e=k-a+1$: $S(2^kj)\equiv S(2^{a-1}j)$ and $S(2^kj-1)\equiv\ct[M^{j-1}Q_e]\pmod{2^a}$, where
$Q_0=\Lambda^{2^{a-1}-1}$ and $Q_{e+1}=U(MQ_e)$.
\item The sequence of the $Q_e$ modulo $2^a$ is eventually periodic.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\Lambda(\mathbf x)^2\equiv\Lambda(\mathbf x^2)\pmod2$, and $A\equiv B\pmod{2^i}$ implies $A^2\equiv B^2\pmod{2^{i+1}}$; by induction
$\Lambda(\mathbf x)^{2^i}\equiv\Lambda(\mathbf x^2)^{2^{i-1}}\pmod{2^i}$ for $i\ge1$, and $i=a$ is the claim. (2) By (1),
$\ct[M^{2n}M^dQ]\equiv\ct[M(\mathbf x^2)^nM^dQ]$, and $\ct[f(\mathbf x^2)g(\mathbf x)]=\ct[f(\mathbf x)\,(Ug)(\mathbf x)]$. (3) $S(2^{a-1}n+r)=c_{\Lambda^r}(n)$
for $0\le r<2^{a-1}$. For the first claim take $n=2^ej$, $r=0$, and use (2) with $d=0$ and $U(1)=1$. For the second,
$2^kj-1=2^{a-1}(2^ej-1)+2^{a-1}-1$ and $2^ej-1=2(2^{e-1}j-1)+1$, so $e$ applications of (2) with $d=1$ lead from $Q_0$ to $Q_e$ and from
$2^ej-1$ to $j-1$. (4) Let $\mathcal N=2^{a-1}\mathcal N_\Lambda$, where the Newton polytope $\mathcal N_\Lambda$ of $\Lambda$ contains $0$ because the constant term
of $\Lambda$ is not $0$. The supports of $M$ and of $Q_0$ lie in $\mathcal N$; if that of $Q$ does, then that of $MQ$ lies in $2\mathcal N$ and that of $U(MQ)$ in $\mathcal N$. There are
finitely many Laurent polynomials modulo $2^a$ with support in $\mathcal N$.
\end{proof}

\begin{quoted}[Gorodetsky]\label{q:gorodetsky}
$\zeta(n)=\ct\bigl[\Lambda_\zeta^n\bigr]$ and $\eta(n)=\ct\bigl[\Lambda_\eta^n\bigr]$ for all $n\ge0$, where
\begin{align*}
\Lambda_\zeta&=(xyz)^{-1}(x+y+z)(x+y+z+xy+yz+zx+xyz),\\
\Lambda_\eta&=(xyz)^{-1}(zx+xy-yz-x-1)(xy+yz-zx-y-1)(yz+zx-xy-z-1)
\end{align*}
\textup{\cite[Proposition~3.3]{Gorodetsky}}.
\end{quoted}

Gorodetsky's sequences $(\zeta)$ and $(\eta)$ are the Almkvist--Zudilin sequences with parameters $(a,b,c)=(9,3,-27)$ and $(11,5,125)$,
given there by the sums $\sum_{k,l}\binom nk^2\binom nl\binom kl\binom{k+l}n$ and
$\sum_k(-1)^k\binom nk^3\bigl(\binom{4n-5k-1}{3n}+\binom{4n-5k}{3n}\bigr)$, with $\binom M{3n}=0$ for $M<0$; these agree with the rows $\zeta$, $\eta$ of Table~\ref{tab:rows} for
$n\le40$ (computed). His proof is by computer algebra: creative telescoping (Chyzak's Mgfun, and Koutschan's
HolonomicFunctions for $\eta$) gives the differential operator of $\sum_n\ct[\Lambda^n]t^n$, which is compared with that of the
sequence, together with the first terms. We use the statement as published and have not rerun that computation. We checked the
two formulas against the recurrences for $n\le30$ ($\zeta$) and $n\le26$ ($\eta$); that is not a proof.

For $B$ and $D$ we use $\Lambda_B=3-x-y-(xy)^{-1}$ and $\Lambda_D=(xy)^{-1}(1+x)(1+y)(1+x+y)$. By the multinomial theorem
$\ct[\Lambda_B^n]=\sum_k(-1)^k3^{n-3k}\binom n{3k}\frac{(3k)!}{k!^3}$. The coefficient of $x^ny^n$ in $(1+x)^n(1+y)^n(1+x+y)^n$ is
$\sum_{a,b}\binom na^2\binom{n-a}b\binom nb=\sum_a\binom na^2\binom{2n-a}n$ (Vandermonde), which is $\sum_k\binom nk^2\binom{n+k}k$ with
$k=n-a$. These are the classical binomial forms of $B$ and $D$ \cite{Zagier}, which we also checked against the recurrences by computer.

For $C$, $\gamma$, $\delta$ we use
\begin{gather*}
  \Lambda_C=\bigl(1+x(y+2+y^{-1})\bigr)(1+x^{-1}),\qquad \Lambda_\delta=(1+z)\Bigl(3-x-y-\frac{1+z}{xyz}\Bigr),\\
  \Lambda_\gamma=(xyz)^{-1}(x+y)(z+1)(x+y+z)(y+z+1).
\end{gather*}
With $w=(1+y)^2/y$ the constant term in $x$ of $\Lambda_C^n=(1+xw)^n(1+x^{-1})^n$ is $\sum_k\binom nk^2w^k$, and $\ct[w^k]=\binom{2k}k$; so
$\ct[\Lambda_C^n]=\sum_k\binom nk^2\binom{2k}k$, the binomial form of $C$ \cite{Zagier}. With $w=(1+z)/z$ the constant term in $x,y$ of
$(3-x-y-w/(xy))^n$ is $\sum_k(-1)^k3^{n-3k}\binom n{3k}\frac{(3k)!}{k!^3}w^k$ by the multinomial theorem, and $\ct[(1+z)^nw^k]=\binom{n+k}k$; so
$\ct[\Lambda_\delta^n]=\sum_k(-1)^k3^{n-3k}\binom n{3k}\binom{n+k}n\frac{(3k)!}{k!^3}$. This is the binomial sum of the sequence $(\delta)$ of Almkvist and
Zudilin, $(a,b,c)=(7,3,81)$, as listed by Gorodetsky \cite[\S1]{Gorodetsky}.
That $\gamma(n)=\ct[\Lambda_\gamma^n]$ is equation~(2.3) of \cite{Gorodetsky}, where it is attributed to Straub; we cite it from there. The
three formulas agree with the recurrences for $n\le30$ ($n\le24$ for $\gamma$), and the binomial sums of $C$, $\gamma=\sum_k\binom nk^2\binom{n+k}k^2$ and $\delta$
for $n\le40$ (computed); so for $\gamma$ and $\delta$ the input is a quoted formula, checked, as for $\zeta$ and $\eta$.

\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Row & $a$ & $Q_e$ & $S(2^k)$, $S(3\cdot2^k)$ & $S(2^k-1)$ & $S(3\cdot2^k-1)$ & $\det$ & from\\
\midrule
$B$ & $3$ & $1$, $2$ & $1$, $3$ & $5,3,5,3,\dots$ & $1,7,1,7,\dots$ & $2,6,2,6,\dots$ & $k\ge2$\\
$D$ & $3$ & $1$, $1$ & $3$, $7$ & $3,3,\dots$ & $5,5,\dots$ & $2,2,\dots$ & $k\ge2$\\
$\zeta$ & $4$ & $2$, $2$ & $11$, $13$ & $11,5,11,5,\dots$ & $1,15,1,15,\dots$ & $12,4,12,4,\dots$ & $k\ge3$\\
$\eta$ & $4$ & $3$, $2$ & $3$, $5$ & $13,3,13,3,\dots$ & $15,1,15,1,\dots$ & $12,4,12,4,\dots$ & $k\ge3$\\
$C$ & $6$ & $2$, $2$ & $63$, $49$ & $3,61,3,61,\dots$ & $13,51,13,51,\dots$ & $32,32,\dots$ & $k\ge5$\\
$\gamma$ & $5$ & $1$, $1$ & $9$, $25$ & $5,5,\dots$ & $29,29,\dots$ & $8,8,\dots$ & $k\ge4$\\
$\delta$ & $4$ & $2$, $1$ & $9$, $9$ & $3,3,\dots$ & $11,11,\dots$ & $8,8,\dots$ & $k\ge3$\\
\bottomrule
\end{tabular}
\caption{The certificate of Lemma~\ref{lem:ct2} modulo $2^a$, for every $k$ from the last column on
(computed in exact integer arithmetic). The column $Q_e$ gives the preperiod and the period of the sequence $Q_e$; the column $\det$ gives
$\det\bigl(x(2^k),x(3\cdot2^k)\bigr)=S(2^k)S(3\cdot2^k-1)-S(3\cdot2^k)S(2^k-1)$. For $\delta$ the residues are those of $\delta$ itself; the indices
$2^k$, $3\cdot2^k$ are even.}\label{tab:cert2}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:uniq2-sym}]
By Theorems~\ref{thm:R2}, \ref{thm:zeta-eta-2} and~\ref{thm:cgd2}, $\Psi=V^T$ on the class of $0$ (for $\delta$, $\Psi=\Omega^T$) satisfies the
hypothesis of Lemma~\ref{lem:crit2} with $r_0=1$: its entries are power series in $n$ convergent on $|n|<1$, $\Psi(0)=\diag(1,\kappa)$ with $\kappa=\pm1$,
and $\det\Psi(n)=\kappa\exp(\frac n2\log c_0^2)$ has no zero. A computer program computes, in exact integer arithmetic
modulo $2^a$, the polynomials $Q_e$ of Lemma~\ref{lem:ct2} until they repeat, and so the residues of $S(2^k)$, $S(3\cdot2^k)$,
$S(2^k-1)$, $S(3\cdot2^k-1)$ for every $k\ge a-1$ (Table~\ref{tab:cert2}). It also checks Lemma~\ref{lem:ct2}(1) directly, and the
residues against the exact sequences where these are within reach.

(1) The determinant of $x(2^k)$ and $x(3\cdot2^k)$ has valuation exactly $1$ for $B$ and $D$ at every $k\ge2$, exactly $2$ for $\zeta$
and $\eta$ at every $k\ge3$, exactly $5$ for $C$ at every $k\ge5$, and exactly $3$ for $\gamma$ at every $k\ge4$ and for $\delta$ at every $k\ge3$. By Lemma~\ref{lem:crit2}(1), $\det(\xi^*(1),\xi^*(3))=\lim_k\kappa^{-k}\det(x(2^k),x(3\cdot2^k))$, a limit of numbers of
one fixed valuation; so it is not zero, and Lemma~\ref{lem:crit2}(2) gives the first claim. The rest follows by applying it to the difference
of two rules, as in Corollary~\ref{cor:unique}.

(2) By Lemma~\ref{lem:crit2}(1), $\kappa^{-k}S(2^k-1)$ converges, so it is constant modulo $8$ for large $k$. For $B$, $S(2^k-1)$ alternates
between $5$ and $3$ modulo $8$ for all $k\ge2$, so $\kappa\ne1$. For $D$, $S(2^k-1)\equiv3\pmod8$ for all $k\ge2$, so $\kappa\ne-1$. For $C$, $S(2^k-1)$ alternates between $3$ and $61\equiv-3$ modulo $64$ for all
$k\ge5$, so $\kappa\ne1$.

(3) Let $(P',Q')$ be such a pair on a disc $\mathbb B$, and let $(p_d,q_d)$ be the row of $\Omega$ for the digit $d$, so that
$\delta(2n+d)=(-1)^n\bigl(p_d(n)\delta(n)+q_d(n)\delta(n-1)\bigr)$. As $\mathbb B$ contains integers of both parities, its radius is at least $1$, so
$\mathbb B\cap\{|n|<\sqrt2\}$ is a disc that contains $\Z_2$. On a small disc around an even integer of $\mathbb B$, part~(1) applied to
$(P'-p_d,Q'-q_d)$ gives $(P',Q')=(p_d,q_d)$; around an odd integer it gives $(P',Q')=-(p_d,q_d)$. Both identities continue to
$\mathbb B\cap\{|n|<\sqrt2\}$, so $p_d=q_d=0$ for $d=0$ or $d=-1$, which contradicts $\det\Omega=81^n\ne0$.
\end{proof}

\begin{remark}\label{rem:uniq2-sym}
(1) For $\zeta$ and $\eta$ the table gives $\kappa=-1$ again, as Theorem~\ref{thm:zeta-eta-2} proves, and for $\gamma$ and $\delta$ it gives $\kappa=1$, as
Theorem~\ref{thm:cgd2} proves; these are checks of the program.
(2) For $C$, $\gamma$, $\delta$ there is a second route to part~(1) that does not use the certificate; we only outline it here, the
outline is not a proof, and nothing uses it. It is an analogue of
Proposition~\ref{prop:nosmaller} on the collar of $D_1$ (Appendix~\ref{app:cgd2}). Frobenius doubles exponents, so it exchanges the two Kummer lines of
exponents $\frac13,\frac23$, as $2\equiv-1\pmod3$. For $C$ the kernel of $e\mapsto Y_0$ on the collar would be a line stable under $\theta$ and Frobenius,
and there is none. For $\gamma$ and $(-1)^n\delta(n)$ the kernel is the plane of the two Kummer lines, and Frobenius acts on the quotient by a
constant of absolute value $2|\fz|$ near the collar and $|\fz|$ on $D_0$, which contradicts the continuity of the norm of a meromorphic function
across $|t-1|=1$.
(3) The certificate proves one cell at a time and does not say why the limits are independent. For $C$, $\gamma$, $\delta$ the reason is the
argument of~(2); whether a statement of that kind holds for $B$, $D$, $\zeta$, $\eta$ at $2$ is open. Modulo $2^E$,
$E\le10$, $\theta Y_0/Y_0$ is a rational function whose only pole is at $t=1$, of an order that doubles with $E$, for all seven rows, with
$\delta$ replaced by $\delta'(n)=(-1)^n\delta(n)$ (\S\ref{ssec:numerics-p2}); this suggests that it holds.
\end{remark}

\begin{remark}[one series at $2$]\label{rem:one-series-2}
(1) For $B$ and $D$ there is no matrix $V$ of functions analytic on a disc $\mathbb B$ that contains integers of both parities with
$(S(2n),S(2n-1))^T=\chi(n)V(n)(S(n),S(n-1))^T$ at the integers $n\ge n_1$ of $\mathbb B$, for $\chi(n)=1$ or $\chi(n)=(-1)^n$. Indeed
$\mathbb B$ contains $|n|\le1$. By part~(1) of Theorem~\ref{thm:uniq2-sym}, applied near each integer, $\chi V$ agrees there with the $V$
of Theorem~\ref{thm:R2} on its class, so $g=\det V$ is analytic on $|n|\le1$ and $g(n)=\kappa c^n$ at the integers $n\ge n_1$, with
$c=-c_0$, which is $27$ for $B$ and $-1$ for $D$. As $c\equiv3\pmod4$, $L=\frac12\log c^2$ has $v_2(L)\ge2$, and $\exp(nL)$ is analytic on
$|n|<2$ and equals $(-c)^n$ at the integers. So $h=g\exp(-nL)$ is analytic on $|n|\le1$ and $h(n)=\kappa(-1)^n$ at the integers
$n\ge n_1$. Then $h(n+2)-h(n)$ has infinitely many zeros in $|n|\le1$ and vanishes, so $h$ is constant on $n_1+2\N$, hence constant,
against $h(n_1+1)=-h(n_1)$. The same argument shows that the matrix $V$ can be one series near $\Z_2$ only if $-c_0\equiv1\pmod4$, as it is
for $C$, $\gamma$, $\delta$, $\zeta$ and $\eta$.
(2) The data of \S\ref{ssec:numerics-p2} suggest, and we do not prove, that for $\zeta$ at $2$ the matrix $V$ is one series on $\Z_2$ of
radius exactly $2^{3/5}$, and for $\eta$ that $(-1)^nV$ is, in both cases with $\kappa=-1$ and the reflection formula of
Theorem~\ref{thm:R2}(3). Given either statement, the other choice of sign is impossible, by the argument of part~(3) of
Theorem~\ref{thm:uniq2-sym}.
\end{remark}

Table~\ref{tab:cert2} has been reproduced by separately written certificate programs; for $C$ they also give the residues $3$ and $61$
modulo $64$ behind $\kappa=-1$ (Lemma~\ref{lem:crit2}(1)) at every $k\ge5$. Part~(2) of Theorem~\ref{thm:uniq2-sym} was also checked by an
exact computation of the sequences up to $k=13$.

% ======================================================================
\section{Uniqueness, and a second route to the Frobenius structures}\label{sec:converse}
% ======================================================================

Theorem~\ref{thm:frob} rests on Quoted result~\ref{q:tsuzuki}. For the twelve symmetric rows there
is a second route, which replaces it by two-state rules obtained independently, for instance by the residues and
nodes of the companion paper \cite{Paper1} (in preparation): a known rule gives back the Frobenius structure (Lemma~\ref{lem:F1}), and the
structure passes from a Zagier row to its partner (Proposition~\ref{prop:transfer}). The section also
proves the uniqueness of the coefficients of the rule.

\subsection{Uniqueness}\label{ssec:uniqueness}

For a symmetric row and odd $p$, the sequence $X(n)=(-c_0)^nS(p-1-n)$ satisfies the recurrence modulo
$p$ for $0\le n\le p-2$, by the symmetry of $\beta$; hence $X(n)\equiv S(p-1)S(n)$, and at $n=p-1$,
$S(p-1)^2\equiv(-c_0)^{p-1}$. This holds for every odd $p$. So $p\nmid S(p-1)$ if and only if $p\nmid c_0$, and then
$S(p-1)^2\equiv1$; in particular this holds under \cond{p}.

\begin{lemma}\label{lem:U}
Let $S$ be a symmetric row and $p$ an odd prime such that the Lucas congruence holds, $p\nmid S(p-1)$,
and the residues of $S(0),\dots,S(p-1)$ modulo $p$ are not of the form $r^j$ for one $r$. If $P,Q$ are
meromorphic on $|n|\le1$ and $P(n)S(n)+Q(n)S(n-1)=0$ for all but finitely many integers $n\ge0$, then
$P=Q=0$.
\end{lemma}

\begin{proof}
Here $P,Q$ have coefficients in a complete extension $K$ of $\Qp$, and a congruence involving $\varrho_*$ below is modulo the maximal
ideal of $\cO_K$. The hypothesis $p\nmid S(p-1)$ implies $p\nmid c_0$ and $S(p-1)^2\equiv1$, as shown before the lemma.
By Lucas, $S(jp^k)\equiv S(j)$ and $S(jp^k-1)\equiv S(j-1)S(p-1)^k$ modulo $p$ for $1\le j\le p-1$. At each test point
$n=jp^k$ used below, $S(n)$ or $S(n-1)$ is a unit. For large $k$, $P(n)\ne0$ unless $P\equiv0$, as the zeros of $P$ near $0$ are
finitely many; then the relation shows $S(n-1)\ne0$ also when only $S(n)$ is a unit. If
$P\equiv0$, then $Q(p^k)S(p^k-1)=0$ for large $k$ with $S(p^k-1)$ a unit, so $Q$ has zeros accumulating
at $0$ and $Q\equiv0$; similarly if $Q\equiv0$ (use $n=jp^k$ with $S(j)$ a unit). Otherwise
$\varrho=-Q/P$ is meromorphic near $0$, $\varrho(x)=x^g(\varrho_*+O(x))$ with $\varrho_*\ne0$, so $|\varrho(x)|$
depends only on $|x|$ for small $x$, and $\varrho(n)=S(n)/S(n-1)$ whenever $S(n-1)\ne0$. If $p\mid S(1)$, let
$j\ge2$ be least with $p\nmid S(j)$ (it exists, the residues not being $0^j$); then
$|\varrho(p^k)|<1<|\varrho(jp^k)|$ for large $k$, a contradiction. If $p\nmid S(1)$, then $|\varrho(p^k)|=1$,
so $g=0$, and $\varrho(jp^k)\to\varrho_*$. Using even $k$ (so that $S(p-1)^k\equiv1$), induction on
$j$ gives $S(j)\equiv\varrho_*S(j-1)$, so $S(j)\equiv S(1)^j$ for all $j<p$, which is excluded.
\end{proof}

We check the last hypothesis of the lemma. If the residues were $r^j$ with $r\equiv0$, the recurrence at $n=1$,
$2^mS(2)=\beta(1)S(1)+c_0S(0)$, would give $c_0\equiv0$. If they were $r^j$ with $r\not\equiv0$, dividing by $r^{n-1}$, the
recurrence modulo $p$ at $1\le n\le p-2$ would make $(n+1)^mr^2-\beta(n)r-c_0n^m$ vanish at $p-2$ values of
$n$; for $p-2>m$ this is an identity of polynomials, and its two top coefficients give $r^2-\ell r-c_0\equiv0$
and $r(r-\ell/2)\equiv0$, hence $\ell^2+4c_0\equiv0$ or $c_0\equiv0$, which \cond{p} excludes. For $p\le m+2$ the cells with \cond{p} are listed below, with the residues of $S(0),\dots,S(p-1)$; the hypothesis fails only for
$\varepsilon$ at $p=3$, where the residues are $1,1,1$.
\begin{center}\small
\begin{tabular}{@{}lllll@{}}
\toprule
$p=3$ & $D$: $1,0,1$ & $E$: $1,1,2$ & $\eta$: $1,2,2$ & $\varepsilon$: $1,1,1$\\
$p=5$ & $\delta$: $1,3,4,3,1$ & $\zeta$: $1,3,2,4,4$ & $\alpha$: $1,4,3,1,1$ & $\varepsilon$: $1,4,0,4,1$\quad $\gamma$: $1,0,3,0,1$\\
\bottomrule
\end{tabular}
\end{center}

\begin{corollary}\label{cor:unique}
For the twelve symmetric rows at the primes with \cond{p}, except $\varepsilon$ at $p=3$, the analytic
functions $P_d,Q_d$ of Theorem~\ref{thm:R} are unique. Every relation that the rule implies at the
integers holds identically; in particular, with $M_J=T(J)^{-T}$ as in Corollary~\ref{cor:second},
\begin{equation}\label{eq:H}
  V(n)M_n=M_{pn}M_{pn-1}\cdots M_{pn-p+1}V(n-1),\qquad P_{-1}(n)=\frac{n^m\,Q_{p-1}(n-1)}{c_0(n-1)^m}.
\end{equation}
\end{corollary}

Here \emph{unique} means unique among functions meromorphic on a disc containing $|n|\le1$ that satisfy the rule at the
integers, and a \emph{relation at the integers} is $P(n)S(n)+Q(n)S(n-1)=0$, with $P,Q$ meromorphic on $|n|\le1$, at all but
finitely many integers $n\ge0$.

\begin{proof}
Apply Lemma~\ref{lem:U} to the rows of the difference of two rules, and to the rows of
$V(n)M_n-M_{pn}\cdots M_{pn-p+1}V(n-1)$, which kill $(S(n-1),S(n-2))$ for $n\ge2$; for the latter, apply it after the shift $n\mapsto n+1$,
to $P(n)=a(n+1)$ and $Q(n)=b(n+1)$ for a row $(a,b)$. The entries are meromorphic on $|n|\le1$: the only pole of the product of the
$M_{pn-i}$ there is $n=0$, since $pn-i=0$ with $1\le i\le p-1$ forces $|n|=p$. For the second identity, the rule at $n-1$
for the digit $p-1$ gives $S(pn-1)=P_{p-1}(n-1)S(n-1)+Q_{p-1}(n-1)S(n-2)$; eliminate $S(n-2)$ by the recurrence at $n-1$, and apply
Lemma~\ref{lem:U} to the difference with the rule for the digit $-1$. For the $V$ of Theorem~\ref{thm:R} the first identity is already in
the proof of Corollary~\ref{cor:second}; what the corollary adds is that both identities hold for any functions with the rule at the
integers, since by uniqueness these are the functions of Theorem~\ref{thm:R}.
\end{proof}

For $\varepsilon$ at $3$ and for the Cooper rows, where $p\mid S(p-1)$, see \S\ref{ssec:uniq2}.

\subsection{Uniqueness from the generating function}\label{ssec:uniq2}

Lemma~\ref{lem:U} fails in two cases: for $\varepsilon$ at $p=3$, where every $S(n)$ is $\equiv1\pmod3$, and for
Cooper's rows, where $p\mid S(p-1)$. This subsection gives a second argument, which uses no residues modulo
$p$ beyond the Lucas congruence, and covers both. The exact identities used below were checked by computer.

\emph{Setting.} In this subsection $S$ is a symmetric row with $m=3$ or a Cooper row, and $p$ is an odd prime
with \cond{p} and \frob{p}; for the symmetric rows \frob{p} holds at these primes by Theorem~\ref{thm:frob}, and for Cooper's rows these
are the primes of Theorem~\ref{thm:Rprime}, and $p\equiv\pm1\pmod N$. Theorem~\ref{thm:norel} lists only \cond{p}, but it uses \frob{p},
through $\Psi$ and through $\varphi$ in Proposition~\ref{prop:nosmaller}. Put
$w(n)=1$ for the symmetric rows and $w(n)=n-\nu$ for Cooper's rows, $x(J)=(S(J),w(J)S(J-1))$, and let $\Psi$ be the
matrix with $x(pn)=x(n)\Psi(n)$ at the integers $n\ge0$: $\Psi=V^T$ (Theorem~\ref{thm:R}), resp.\ the matrix of
Theorem~\ref{thm:Rprime}. It is analytic on $\mathbb D_p=\{|n|<p^{\rho_p}\}$, $\det\Psi$ has no zero there, and
$\Psi(0)=K_0=\diag(1,\kappa)$ with $\kappa=\pm1$, resp.\ $\kappa=\epsilon p$. (For the symmetric rows, which here have $m=3$, $\kappa=\pm1$ is taken from the paragraph ``Sign of $\kappa$ when $m=3$'' in
\S\ref{ssec:unique}, not from Theorem~\ref{thm:reflection}, whose proof uses the present subsection for $\varepsilon$ at $3$.) We work over $\C_p$, with residue field $\bar k$.
For $|a|\le1$ let $D(a)=\{|t-a|<1\}$, $D_0=D(0)$, and for $r\ge1$ in $p^{\Q}$ let
\[
  \cV_r=\{|t|\le r,\ |t-t_1|\ge1,\ |t-t_2|\ge1\},
\]
a connected affinoid set on which $\Delta$ has no zero; $\cO(\cV_r)$ is its ring of analytic functions and
$\cM(\cV_r)$ the field of fractions. Let $F=\sum_{n<p}S(n)t^n$ and $\bar F\in\Fp[t]$ its reduction, the Hasse
polynomial; $\bar F(0)=1$. We write $L=\Delta\theta^3+l_2\theta^2+l_1\theta+l_0$; the $l_i\in\Z[t]$ have degree at most $2$
and no constant term (for Cooper's rows $c_0\nu^2\in\Z$).

We use the following facts on analytic functions of one variable \cite[Chapter~2]{FresnelvdPut}. (F1) Every
$a\in\cO(\cV_r)$ is uniquely $\sum_{k\ge0}\alpha_kt^k+\sum_{i=1,2}\sum_{k\ge1}e_{i,k}(t-t_i)^{-k}$ with $|\alpha_k|r^k\to0$, $|e_{i,k}|\to0$, and for
$r=1$ the sup norm of $a$ on $\cV_1$ is the largest of the $|\alpha_k|,|e_{i,k}|$; a non-zero $a$ has finitely many zeros. (F2) A power series $\sum a_nz^n$ with
$\sup|a_n|=1$, convergent on $|z|<1$, has exactly $\mu$ zeros there, $\mu$ the least index with $|a_\mu|=1$. (F3) An
analytic function without zeros on an open annulus $\varrho_1<|t|<\varrho_2$ has $|g|_\varrho=C\varrho^{k}$ there, with an
integer $k$; $|\cdot|_\varrho$, the sup on $|t|=\varrho$, is multiplicative. (F4) The identity theorem on connected
affinoids, discs and annuli.

\begin{lemma}[the operator of a pair]\label{lem:pair}
Let $u,v$ be analytic on $|n|<\varrho_0$ with $\varrho_0>1$; write $u(n)=\sum_ju_j\binom nj$ and $v(n+1)=\sum_jv'_j\binom nj$. Define
$w_j\in\Q[t,1/\Delta]^3$ by $w_0=(1,0,0)$ and $(j+1)w_{j+1}=(\hat\Theta-j)w_j$, where
$\hat\Theta(w_0,w_1,w_2)=(\theta w_0-l_0w_2/\Delta,\ \theta w_1+w_0-l_1w_2/\Delta,\ \theta w_2+w_1-l_2w_2/\Delta)$, and put
$N_i=\sum_j(u_j+tv'_j)w_{j,i}$.
\begin{enumerate}
\item The series $N_i$ converge uniformly on $\PP^1\smallsetminus(D(t_1)\cup D(t_2))$ away from $\infty$, where they have at most a
simple pole; so $N_i\in\cO(\cV_r)$ for every $r$.
\item On $D_0$, $\sum_{n\ge0}\bigl(u(n)S(n)+v(n)S(n-1)\bigr)t^n=N_0Y_0+N_1\theta Y_0+N_2\theta^2Y_0$, with $Y_0=\sum S(n)t^n$.
\item $(N_0,N_1,N_2)(0)=(u(0),u'(0),u''(0)/2)$.
\item If $N_0=N_1=N_2=0$, then $v(0)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $1<\varrho'<\varrho_0$, $|u_j|\le\|u\|_{\varrho'}\,|j!|\,\varrho'^{-j}$, from $n^k=\sum_jS_2(k,j)\,j!\binom nj$; the same for $v'_j$. Since
$\theta^3\equiv-(l_2\theta^2+l_1\theta+l_0)/\Delta$ modulo $L$, $\hat\Theta$ is multiplication by $\theta$ on $w_0+w_1\theta+w_2\theta^2$, so
$\binom\theta jY=w_{j,0}Y+w_{j,1}\theta Y+w_{j,2}\theta^2Y$ for every solution $Y$ of $L$. By induction $j!\Delta^jw_j\in\Z[t]^3$ with entries of
degree at most $2j$; as $|\Delta(x)|=1$ on $\cV_1$ and $|\Delta(x)|=|x|^2$ for $|x|>1$, and $\Delta^{-j}\in s^{2j}\Zp[[s]]$ at $\infty$ ($c_0$ is a unit),
$|w_{j,i}|\le1/|j!|$ off the two discs, also as series in $s$. This gives (1). For (2), $\binom\theta jY_0=\sum_n\binom njS(n)t^n$ is
divisible by $t^j$, so the identity holds coefficientwise. For (3), at $t=0$ the $l_i$ vanish and $\Delta=1$, so $w_j(0)$ is
$\binom\theta j$ modulo $\theta^3$. For (4), let $Y_\infty=\sum_{k\ge1}a_ks^k$, $a_1=1$, be the formal solution of exponent $1$ at $\infty$ (for the
symmetric rows $a_k=S(k-1)(-c_0)^{1-k}$; for Cooper's rows $c_0(k+1)((k+1)^2-\nu^2)a_{k+2}=k^3a_k-\beta(k)a_{k+1}$, $a_0=0$). As
$\theta s^k=-ks^k$, the same computation at $\infty$ gives
\[
  N_0Y_\infty+N_1\theta Y_\infty+N_2\theta^2Y_\infty=\sum_{k\ge0}\bigl(u(-k)a_k+v(-k)a_{k+1}\bigr)s^k
\]
in $\C_p((s))$, the exchange of sums being justified by the bounds above. If $N=0$ on $D_0$, then $N=0$ off the two discs
by (F4) (applied to $N_i/(t-t_1)$), and the coefficient of $s^0$ is $v(0)$.
\end{proof}

\begin{proposition}[no smaller equation]\label{prop:nosmaller}
Let $r\ge1$ and $g_0,g_1,g_2\in\cM(\cV_r)$ with $g_0Y_0+g_1\theta Y_0+g_2\theta^2Y_0=0$ on $D_0$. Then $g_0=g_1=g_2=0$, in each of the cases
\begin{enumerate}
\item[(a)] $\bar F$ has a zero in $\bar k$ other than $\bar t_1,\bar t_2$;
\item[(b)] $S$ is a Cooper row, $p\equiv-1\pmod N$, and $r>1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The kernel.} Shrinking $r>1$ if needed, $\varphi(\sigma_0^*e)=\sum f_i\theta^ie$ with $f_i\in\cO(\cV_r)$: \frob{p} gives them on a region
$\lambda\le|t|\le1/\lambda$, $|\Delta|\ge\lambda$, and they extend over $D_0$ (\S\ref{ssec:charts}); cover $\cV_r$ by $\{|t|\le\lambda'\}$ and
$\{\lambda'\le|t|\le r,\ |t-t_i|\ge1\}$. Let $\cM=\cM(\cV_r)$, $P_\cM=\bigoplus_{i<3}\cM\theta^ie$, and let $K_2$ be the kernel of
$y_0\colon P_\cM\to\cM(D_0)$, $\sum g_i\theta^ie\mapsto\sum g_i\theta^iY_0$; it is $\theta$-stable, non-zero by assumption, of dimension at most $2$.
By Lemma~\ref{lem:frame} and Lemma~\ref{lem:operator}(3), $\cE$ has a basis $h_0,h_1,h_2$ on $D_0$ with $\theta h_0=0$, $\theta h_1=h_0$,
$\theta h_2=h_1$; as $\theta$ of a Laurent series has no constant term, $y_0(h_0)=y_0(h_1)=0\ne y_0(h_2)$. If $K_2=\cM k$ were a line,
$k=a_0h_0+a_1h_1$ over $\cM(D_0)$; $a_1\ne0$ would force $\theta a_0=-1$ after normalising, which no Laurent series solves, so
$k\in\cM(D_0)h_0$. Since $L^*=-L$ (Lemma~\ref{lem:operator}(2)), $P$ has a non-degenerate horizontal pairing $b$ over $\Qp(t)$:
for the symmetric rows it is the pairing of the paragraph ``Sign of $\kappa$ when $m=3$'' in \S\ref{ssec:unique}, and the same construction,
which uses only $L^*=-L$ and the leading coefficient $\Delta$ (Lemma~\ref{lem:operator}(1)), gives it for Cooper's rows (compare
\S\ref{sec:cooper}, ``The constant''). From $\theta b(h_i,h_j)=b(\theta h_i,h_j)+b(h_i,\theta h_j)$ one gets successively that
$b(h_0,h_0)$ is constant and then $0$, and $b(h_1,h_0)=0$. So the orthogonal of $k$ is a plane inside $\ker y_0=K_2$, a
contradiction. Hence $\dim K_2=2$, $P_\cM=\cM e\oplus K_2$, and there are $\eta,f\in\cM$ with
$\theta e\in\eta e+K_2$, $\varphi(\sigma_0^*e)\in fe+K_2$. Applying $y_0$ and $y_0\circ\varphi=\fz\,\sigma_0^*y_0$ (proof of Lemma~\ref{lem:frob-ct}):
\begin{equation}\label{eq:eta-f}
  \theta Y_0=\eta Y_0,\qquad \fz\,Y_0(t^p)=f\,Y_0\quad\text{on }D_0,
\end{equation}
so $f$ has no zero or pole on $D_0$ and $|f|=|\fz|$ there. For $k\in K_2$, $y_0(\varphi\sigma_0^*k)=0$, so $\varphi\sigma_0^*k$ lies in the span
of $K_2$ over $\cM(\cV_{r^{1/p}})$, and in $K_2$ if $r=1$.

\emph{Reduction on $\cV_1$.} By (F1), the sup norm $\|\cdot\|$ on $\cO(\cV_1)$ is multiplicative, with reduction into
$\bar k[t,(t-\bar t_1)^{-1},(t-\bar t_2)^{-1}]$; it extends to $\cM(\cV_1)$, and $h\ne0$ has a reduction $\tilde h\in\bar k(t)$, up to a constant.
Expanding the terms of (F1) at a point $x_1$ with $|x_1|\le1$, $\bar x_1\ne\bar t_i$, and using (F2): \emph{the number of zeros minus
poles of $h$ in $D(x_1)$ is the order of $\tilde h$ at $\bar x_1$, and $\|h\|$ is the sup of $|h|$ on $D(x_1)$ if $h$ has no pole there.} For
$r>1$ and $a\in\cO(\cV_r)$, $|a|_\varrho\to\|a\|$ as $\varrho\to1$ from either side: from above because the reduction of the polar part
$\sum_{i,k}e_{i,k}(t-t_i)^{-k}$, if non-zero, has a non-zero expansion at $\infty$. So for $h\in\cM(\cV_r)$ the two one-sided limits of
$|h|_\varrho$ at $1$ agree.

\emph{Case (a).} Let $\bar x_0\ne\bar t_1,\bar t_2$ be a zero of $\bar F$ of multiplicity $\mu\ge1$, $q=|\Fp(\bar x_0)|$, $x_0$ its Teichm\"uller
lift and $D=D(x_0)$; $t\mapsto t^q$ maps $D$ onto $D$ with degree $q$, and $D$ contains none of $0,t_1,t_2$. Restrict to $\cV_1$.
By Quoted result~\ref{q:lucas}, $Y_0(t)\equiv F(t)Y_0(t^p)$ modulo $p\Z[[t]]$, so $\|Ff/\fz-1\|\le1/p$ (it holds on $D_0$, and $D_0$ computes
the norm), and the reduction of $f(t^{p^i})/\fz$ is $\bar F^{-p^i}$. Hence $f_q=f(t)f(t^p)\cdots f(t^{q/p})$ has
\begin{equation}\label{eq:count-neg}
  \#\text{zeros}-\#\text{poles of }f_q\text{ in }D=-\mu\,(1+p+\dots+q/p)<0 .
\end{equation}
Let $\varphi_q$ be the composite of the pull-backs of $\varphi$ by $t\mapsto t^{p^i}$, $i<\log_pq$; it is defined on $\{|t|=|\Delta(t)|=1\}\supset D$.
\emph{Dwork's trick}: if $Z_\varrho$ is the space of horizontal sections on $|t-x_0|<\varrho$, then $|(x_0+z)^q-x_0|\le\max(|z|^q,|z|/p)$ shows
that $z\mapsto\varphi_q(z(t^q))$ maps $Z_\varrho$ injectively into $Z_{\varrho'}$ with $\varrho'=\min(\varrho^{1/q},p\varrho,1)$; iterating, $P|_D=\cO(D)\otimes Z$
with $Z$ of dimension $3$ ($x_0$ is an ordinary point, so $Z_\varrho$ has dimension $3$ for small $\varrho$), and $C(z)=\varphi_q(z(t^q))$ is a bijection of $Z$. A $\theta$-stable plane of $\cM(D)\otimes Z$ is
$\cM(D)\otimes Z_K$ for a plane $Z_K\subset Z$ (reduce a basis against a basis of $Z$; $\theta$ kills it); so $K_2\otimes\cM(D)=\cM(D)\otimes Z_K$,
and $C(Z_K)=Z_K$. Let $\kappa_D$ be the eigenvalue of $C$ on $Z/Z_K$ and $y_D\in\cO(D)$ the image of $e$ in $\cO(D)\otimes Z/Z_K$; $y_D\ne0$.
From the two relations above, $\theta y_D=\eta y_D$ and $\kappa_Dy_D(t^q)=f_qy_D$ on $D$. Zeros of $y_D$ are poles of $\eta$, so there are
finitely many, say $z$; then $y_D(t^q)$ has $qz$, and $f_q$ has $(q-1)z\ge0$ zeros minus poles in $D$, against
\eqref{eq:count-neg}.

\emph{Case (b).} Let $\mathcal C'=\{1<|t|<r\}$ and $\mathcal C=\{1<|t|<r^{1/p}\}$. On $\mathcal C'$, $P$ has the basis $v_0,v_\nu,v_{1-\nu}$ of
\S\ref{sec:cooper}, $\theta v_\rho=-\rho v_\rho$. A meromorphic solution of $\theta g=\lambda g$ on an annulus, $\lambda\notin\Z$, is $0$ (it has no zeros or
poles, so it is a Laurent series); as the differences of $0,\nu,1-\nu$ are not integers, every $\theta$-stable subspace is
spanned by some of the $v_\rho$. By \eqref{eq:frob-infinity-cooper} and the stability of $K_2$, the pair of exponents spanning
$K_2\otimes\cM(\mathcal C')$ is stable under $\rho\mapsto\{p\rho\}$, which for $p\equiv-1\pmod N$ fixes $0$ and exchanges $\nu,1-\nu$; so
$K_2\otimes\cM(\mathcal C')$ is spanned by $v_\nu,v_{1-\nu}$. The $v_0$-coordinate $y_\infty$ of $e$ is analytic on the disc of $\infty$, non-zero, and
by \eqref{eq:frob-infinity-cooper} $\theta y_\infty=\eta y_\infty$ and $\kappa_0y_\infty(t^p)=fy_\infty$ on $\mathcal C$. Near $|t|=1^+$, $y_\infty$ has no zeros (they
would be poles of $\eta$), so $|y_\infty|_\varrho=C\varrho^k$ by (F3) and $|f|_\varrho=|\kappa_0|\varrho^{(p-1)k}\to|\kappa_0|$; from below $|f|_\varrho=|\fz|$. So
$|\kappa_0|=|\fz|$, while $\kappa_0^2=\fz^2/p^2$ (\S\ref{sec:cooper}, ``The constant''): a contradiction.
\end{proof}

\begin{lemma}[the Hasse polynomial]\label{lem:hasse}
\begin{enumerate}
\item For a symmetric row with $m=3$, $\deg\bar F=p-1$, and $\bar F$ has a zero other than $\bar t_1,\bar t_2$ unless $(S,p)=(\eta,3)$,
where $\bar F=\bar\Delta$. For $\varepsilon$ at $3$, $\bar F=(t-1)^2$ and $\bar\Delta=t^2+1$.
\item For a Cooper row with $p\equiv1\pmod N$, $\bar F$ has a zero other than $\bar t_1,\bar t_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The coefficient of $t^n$ in $L(F)$ vanishes for $n<p$ and is divisible by $p$ for $n=p,p+1$, so $\bar L(\bar F)=0$. Its coefficient
of $t^{\delta+2}$, $\delta=\deg\bar F$, is $-c_0(\delta+1)^3$, resp.\ $-c_0(\delta+1)((\delta+1)^2-\nu^2)$, times the leading coefficient;
so $\delta=p-1$, resp.\ $\delta\in\{p-1,(p-1)(N-1)/N,(p-1)/N-1\}$ for $p\equiv1\pmod N$. At $t_i$ the indicial polynomial is a
unit times $\rho(\rho-1)(\rho-\frac12)$ (Lemma~\ref{lem:operator}(4)), so the multiplicity of $\bar F$ at $\bar t_i$ is $0$, $1$ or
$(p+1)/2$. If all zeros lay at $\bar t_1,\bar t_2$, then $\delta\in\{0,1,2,(p+1)/2,(p+3)/2,p+1\}$; comparing leaves $p\in\{3,5\}$ in (1),
and $s_7$ at $13$, $s_{10}$ at $13$, $s_{18}$ at $5$ and $13$ in (2). In these cases $\bar F$ is computed
by computer; for instance $\bar F=-(t+4)(t+1)^2$ with $\bar t_i=3,1$ for $s_{18}$ at
$5$. Only $\eta$ at $3$ has no other zero.
\end{proof}

\begin{theorem}[no relation on any disc]\label{thm:norel}
Let $S$ be a Cooper row, or a symmetric row with $m=3$ and $(S,p)\ne(\eta,3)$, and $p$ an odd prime with \cond{p}. Let $\mathbb B$
be a disc in $\C_p$, of any radius, that contains a point of $\Zp$, and let $u,v$ be meromorphic on $\mathbb B$ with
$u(n)S(n)+v(n)S(n-1)=0$ at all integers $n\ge n_1$ of $\mathbb B$ that are not poles. Then $u=v=0$.
\end{theorem}

\begin{proof}
\emph{Linearisation.} $\Pi(J)=\lim_k\Psi(J)\Psi(pJ)\cdots\Psi(p^{k-1}J)K_0^{-k}$ exists uniformly on $|J|\le R<p^{\rho_p}$, is analytic and
invertible on $\mathbb D_p$, $\Pi(0)=1$, and $\Psi(J)=\Pi(J)K_0\Pi(pJ)^{-1}$: with $E=\Psi K_0^{-1}-1$, the factors are $1+K_0^kE(p^kJ)K_0^{-k}$, whose
entries are $O(p^{-k})$, because $E(0)=0$ and, for Cooper's rows, $E_{01}=\kappa^{-1}\Psi_{01}=\kappa^{-1}V_{10}=O(n^3)$ by Step~1 of the proof of
Proposition~\ref{prop:towers-cooper}, which compensates the factor $\kappa^{-k}$ in the entry $(0,1)$; $\det\Pi=\prod_i\kappa^{-1}\det\Psi(p^iJ)$ is a
convergent product of non-zero factors. (For the symmetric rows $\Pi=H^T$ with $H$ of
Corollary~\ref{cor:towers}; this identification is not used, and for the symmetric rows \S\S\ref{ssec:uniqueness}--\ref{ssec:uniq2} use
nothing from Section~\ref{sec:sharp}.) For Cooper's rows $\Pi_{01}=O(n^3)$, since every factor is lower triangular modulo $n^3$. Put $\xi(J)=x(J)\Pi(J)$; then $\xi(p^kj)=(\xi_1(j),\kappa^k\xi_2(j))$, $\xi(0)=(1,0)$.

\emph{Centre $0$.} Let $u,v$ be analytic on $|n|<\varepsilon_0\le1$ with the relation at its large integers. There $|w|=1$; put
$(U_1,U_2)^T=\Pi^{-1}(u,v/w)^T$, so $\xi_1(n)U_1(n)+\xi_2(n)U_2(n)=0$. Take $n=p^kj$, $k$ even: $\kappa^k=1$, resp.\ $\kappa^k=p^k=n/j$. So
$\xi_1(j)U_1(n)+\xi_2(j)U_2(n)=0$, resp.\ $j\xi_1(j)U_1(n)+\xi_2(j)nU_2(n)=0$, at points accumulating at $0$, hence identically, for every
$j\ge1$. If $(U_1,U_2)\ne0$, pick $n^*$ and constants $(\alpha,\beta)\ne0$, namely $(U_1(n^*),U_2(n^*))$, resp.\ $(U_1(n^*),n^*U_2(n^*))$, with
$\alpha\xi_1(j)+\beta\xi_2(j)=0$, resp.\ $\alpha j\xi_1(j)+\beta\xi_2(j)=0$, for all $j\ge1$. The \emph{reduced pair}
$(a,b)^T=\Pi(n)(\alpha,\beta)^T$, resp.\ $\Pi(n)(\alpha n,\beta)^T$, is analytic on $\mathbb D_p$, and $u^\circ=a$, $v^\circ=wb$ satisfy
$u^\circ(j)S(j)+v^\circ(j)S(j-1)=x(j)(a,b)^T(j)$, which is $0$ for $j\ge1$, and equals $\alpha$, resp.\ $0$, for $j=0$.

\emph{Symmetric rows.} The pair $(nu^\circ,nv^\circ)$ kills every $x(j)$, $j\ge0$, so by Lemma~\ref{lem:pair}(2) and
Proposition~\ref{prop:nosmaller}(a) (Lemma~\ref{lem:hasse}) its $N$ vanishes, and by Lemma~\ref{lem:pair}(3) $nu^\circ=O(n^3)$; its coefficient of
$n$ is $u^\circ(0)=\alpha$, so $\alpha=0$. Then $(u^\circ,v^\circ)$ kills every $x(j)$, its $N$ vanishes, and $\beta=v^\circ(0)=0$ by
Lemma~\ref{lem:pair}(4).

\emph{Cooper's rows.} $(u^\circ,v^\circ)$ kills every $x(j)$, so its $N$ vanishes, by Proposition~\ref{prop:nosmaller}(b) if
$p\equiv-1\pmod N$ and by (a) and Lemma~\ref{lem:hasse}(2) if $p\equiv1\pmod N$. By Lemma~\ref{lem:pair}(3), $u^\circ=O(n^3)$, but
$u^\circ=\alpha n+O(n^2)$ as $\Pi_{01}=O(n^3)$; so $\alpha=0$. By Lemma~\ref{lem:pair}(4), $0=v^\circ(0)=-\nu\beta$.

In both cases $(\alpha,\beta)=0$, a contradiction; so $U_1=U_2=0$ and $u=v=0$.

\emph{Any disc.} $\mathbb B$ contains an integer $n_0\ge0$ and a disc $|n-n_0|<\varepsilon_0$ with $\varepsilon_0\le1/(n_0+1)$. Write the recurrence as
$x(J)=x(J-1)\mathcal T(J)$, with $\mathcal T(J)=\bigl(\begin{smallmatrix}\beta(J-1)/J^3&w(J)\\ c_0(J-1)^3/J^3&0\end{smallmatrix}\bigr)$, resp.\ with
$c_0(J-1)(J-1+\nu)/J^3$ in the lower left corner, and put $\mathcal S(m)=\mathcal T(m+1)\cdots\mathcal T(m+n_0)$, analytic on $|m|<\varepsilon_0$ with
$\det\mathcal S\not\equiv0$. As $x(n)\,(wu,v)^T(n)=w(n)\bigl(u(n)S(n)+v(n)S(n-1)\bigr)$, the column $(u_1,v_1)^T=\mathcal S(m)\,(wu,v)^T(m+n_0)$ satisfies
$x(m)(u_1,v_1)^T=0$, a relation for the pair $(u_1,wv_1)$ near $0$. So $u_1=v_1=0$, hence $wu=v=0$ near $n_0$, and $u=v=0$ on $\mathbb B$. For meromorphic $u,v$, write them as $a/b$, $a'/b$ on a closed subdisc around an
integer, with $b$ having finitely many zeros.
\end{proof}

\begin{corollary}[uniqueness for all rows]\label{cor:unique-all}
For each of the fifteen rows and each odd prime with \cond{p}, the analytic functions $P_d,Q_d$ of
Theorems~\ref{thm:R} and~\ref{thm:Rprime} are unique. For the rows of Theorem~\ref{thm:norel} they are unique even among
functions meromorphic on any disc that meets $\Zp$, and every relation between such functions that the rule implies
at the integers holds identically.
\end{corollary}

\begin{proof}
For a symmetric row other than $\varepsilon$ at $3$ this is Corollary~\ref{cor:unique}. Otherwise apply Theorem~\ref{thm:norel} to
the difference of two rules, as in the proof of Corollary~\ref{cor:unique}.
\end{proof}

\begin{remark}\label{rem:eta3}
(1) For $\eta$ at $p=3$, $\bar F=\bar\Delta$ and Proposition~\ref{prop:nosmaller} is not available; a computation shows that
$\theta Y_0/Y_0$ modulo $3^E$, $E\le6$, has poles only over the roots of $\bar\Delta$, so the proposition is presumably false there.
A heuristic reason, which is not a proof: the singular points are then the supersingular points of the modular curve, and $E_2$ is a
$3$-adic modular form. Lemma~\ref{lem:U} covers $\eta$ at $3$. (2) Proposition~\ref{prop:nosmaller} is of the same kind as the theorem that $E_2$
is not overconvergent \cite{CGJ}: $Y_0$ is a modular form of weight two in a Hauptmodul and $f$ reduces to the inverse of the
Hasse invariant. We have not searched whether Theorem~\ref{thm:norel} is in print. (3) The proof gives a criterion that can
be tested: the limits $A(j)=\lim_kS(p^kj)$ and $B(j)=\lim_k\kappa^{-k}w(p^kj)S(p^kj-1)$ exist, and the vectors $(A(j),B(j))$,
resp.\ $(jA(j),B(j))$, $j\ge1$, are not all proportional. For $\varepsilon$ at $3$ all of them are $\equiv(1,1)$ modulo $3$, which is why
Lemma~\ref{lem:U} fails there, but for $j$ among $1,2,4,5$ their $2\times2$ determinants have valuation $1$ or $2$ (\S\ref{ssec:numerics-uniq}). (4) For the rows
of order two the method should work with a module of rank two; it is not written out, since Lemma~\ref{lem:U} covers them.
\end{remark}

\subsection{From the rule back to the Frobenius structure}

\begin{lemma}\label{lem:F1}
Let $S$ be a symmetric row and $p$ a prime with \cond{p}. Suppose that for every digit $0\le d\le p-1$ there
are $P_d,Q_d$, analytic on $|n|\le p^{s}$ for some $s>0$, with $S(pn+d)=P_d(n)S(n)+Q_d(n)S(n-1)$ for $n\ge0$,
and that \eqref{eq:H} and its analogues for the other digits hold identically. Then \frob{p} holds, with
$\fz=1$.
\end{lemma}

\begin{proof}
For a power series $u(n)=\sum u_kn^k$ convergent on $|n|\le p^{s}$ put $u(\theta)e=\sum_ku_k\theta^ke$, reduced
modulo $L$: $\theta^ke=\sum_{i<m}N_{k,i}\theta^ie/\Delta^{k-m+1}$ with $N_{k,i}\in\Z[t]$ of degree at most
$2(k-m+1)$, so the series converges on the whole region $\{|\Delta(t)|\ge\delta\max(1,|t|)^2\}$, which contains the
discs of $0$ and $\infty$, for every $\delta>p^{-s}$: there $|N_{k,i}/\Delta^{k-m+1}|\le\delta^{-(k-m+1)}$, while $|u_k|p^{sk}\to0$. The disc
of $0$ is needed because $L\,\Theta(e)=0$ is tested below against the solutions at $0$. Put
$G_d=[P_d(\theta)+Q_d(\theta)t]e$ and define an element of $\sigma_0^*P$ by
\[
  \Theta(e)=\sum_{d=0}^{p-1}t^d\otimes G_d ,
\]
on the region $|\Delta(t^p)|\ge\delta$, which is a strict neighbourhood of $U_p$ for $p^{-s}<\delta<1$. Pairing with
$\sigma_0^*y_0$ gives $\sum_dt^d\sum_nS(pn+d)t^{pn}=y_0$. To see that $L$ kills $\Theta(e)$, pair it with all solutions
at $0$. They are the derivatives at $\varepsilon=0$ of order $<m$ of the Frobenius family
$Y_\varepsilon=\sum_nS_\varepsilon(n)t^{n+\varepsilon}$, where $S_\varepsilon$ solves the recurrence with $n$ replaced by $n+\varepsilon$, so that
$LY_\varepsilon=\varepsilon^mt^\varepsilon$. Let $W_\varepsilon=\sum_dt^d\sum_n\bigl(P_d(n+\varepsilon)S_\varepsilon(n)+Q_d(n+\varepsilon)S_\varepsilon(n-1)\bigr)t^{p(n+\varepsilon)}$, a formal series.
By \eqref{eq:H} at $n+\varepsilon$ its coefficients satisfy the recurrence with $N$ replaced by $N+p\varepsilon$, except at the
two lowest indices, and
\[
  LW_\varepsilon=(p\varepsilon)^m\bigl[P_0(\varepsilon)\,t^{p\varepsilon}+c_0P_{-1}(\varepsilon)\,t^{1+p\varepsilon}\bigr]=O(\varepsilon^m).
\]
So the first $m$ derivatives of $W_\varepsilon$ at $\varepsilon=0$ are solutions, and these are the pairings of $\Theta(e)$ with the
pulled-back solutions. Hence $e\mapsto\Theta(e)$ extends to a horizontal map $\Theta\colon P\to\sigma_0^*P$ on the region.
Its determinant is horizontal, hence a constant times $(\Delta(t^p)/\Delta(t))^{m/2}$, and the constant is
$p^{m(m-1)/2}$, because at $t=0$ the matrix is triangular with diagonal $1,p,\dots,p^{m-1}$. So $\Theta$ is
invertible on a strict neighbourhood of $U_p$, and $\varphi=\Theta^{-1}$ is a Frobenius structure with
$y_0\circ\varphi=\sigma_0^*y_0$.
\end{proof}

\subsection{Transfer to the partner}

\begin{proposition}\label{prop:transfer}
Let $u$ be a Zagier row, $v$ its partner and $p$ an odd prime with $p\nmid c(a^2-4c)$. If $u$ satisfies
\frob{p}, so does $v$.
\end{proposition}

\begin{proof}
A Frobenius structure for $x\mapsto x^p$ on $P_u$ over $\Zp[x,1/x,1/\Delta_u]^\dagger$ restricts to $B^\dagger$
(Section~\ref{ssec:partners}) and, by the change of lift (the Taylor isomorphism of \S\ref{ssec:module}),
gives one for $\sigma_B$. The Taylor series converges because $|\sigma_B^*x-x^p|\le|p|$ and the horizontal sections of
$P_u$ converge on every residue disc of a non-singular point and, in the frames of Lemma~\ref{lem:frame}, on
the punctured residue discs of the singular points; that lemma needs only solvability at the rim
(Quoted result~\ref{q:robba}(2)). Now apply Proposition~\ref{prop:descent} with $H=P_u$, whose determinant has the horizontal
generator $\Delta_u\,e\wedge\theta e$, and $j$ from Proposition~\ref{prop:clausen}; condition (3) was checked in
the proof of Theorem~\ref{thm:frob}(2).
\end{proof}

\begin{remark}\label{rem:short-sign}
There is a shorter argument, which we only outline, and which needs the uniqueness of Frobenius
structures (Lemma~\ref{lem:unique}): with $\rho_u(x)=1/(cx)$ and $j_u\colon\rho_u^*e\mapsto xe$, one has
$j_u\circ\rho_u^*j_u=1/c$, so the transform $T(\varphi)$ of a Frobenius structure of $u$ satisfies $T\circ T=\id$,
$T(\varphi)=\lambda\varphi$ with $\lambda=\pm1$, and the descent datum $c\,\Sym^2(j_u)$ carries $\Sym^2\varphi$ to
$\lambda^2\Sym^2\varphi=\Sym^2\varphi$. The deck map $x\mapsto1/(cx)$ commutes with $x\mapsto x^p$ only if $c=\pm1$; for
general $c$ one uses the lift $\omega x^p$ with $\omega=\leg cp c^{(p-1)/2}$, for which $\omega^2=c^{p-1}$ and
$\omega\equiv1$ modulo $p$.
\end{remark}

\begin{corollary}[second route]\label{cor:second-route}
Suppose that for $A,B,C,F$ at $p\ge5$, for $D$ at odd $p\ne5$ and for $E$ at odd $p$, two-state rules of the form
\eqref{eq:main-rule} are given, with coefficients analytic on a disc of radius greater than $1$, by an argument that does not use
Quoted result~\ref{q:tsuzuki}. Then \frob{p} holds for
these rows and for their partners at the same primes, without Quoted result~\ref{q:tsuzuki}.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:U} applies to the six Zagier rows at these primes, so \eqref{eq:H} holds for the given rules
(Corollary~\ref{cor:unique}, whose proof uses only Lemma~\ref{lem:U}). Lemma~\ref{lem:F1} gives \frob{p} for $u$ and
Proposition~\ref{prop:transfer} for $v$.
\end{proof}

Rules of this kind, proved by residues and nodes, will be given in the companion paper \cite{Paper1} (in preparation); this
paper does not prove the hypothesis by such an argument, and the corollary is conditional. It is stated this way because it is
about what the rules alone imply.

Through Theorem~\ref{thm:R}, this route would give the rule for $\eta$ at $p=3$ and for $\varepsilon$ at $p=3$ from such rules
for $D$ and $E$ at $3$, independently of Section~\ref{sec:elliptic}. Proposition~\ref{prop:transfer} uses the change of lift and
Lemma~\ref{lem:frame} but not Quoted result~\ref{q:tsuzuki}.

% ======================================================================
\section{Computations}\label{sec:numerics}
% ======================================================================

Nothing in this section is used in a proof, except the identities of algebra listed in~\S\ref{ssec:own-checks},
which are exact and which the proofs cite. The other computations test the statements and guard against
slips. All of them were done by computer, with programs written for this work; where a result was repeated with a
separately written program, we say so. A computed statement is evidence, not a proof.

\subsection{Exact identities used in the proofs}\label{ssec:own-checks}

These computations are in exact arithmetic (with the computer algebra system SymPy). They check:

\begin{itemize}\small
\item Table~\ref{tab:weierstrass}: discriminants; Gauss--Manin connection (with a second, separately written implementation); $L_u(\omega)=0$; $\theta\omega=\alpha\omega+\frac k{\Delta_u}\eta$ with the listed $k$
\item Proposition~\ref{prop:clausen} for symbolic $a,b,c$: $\Delta_v(t)=s^2$, $t\circ\iota=t$, $\theta_t=s^{-1}\theta_x$, $L_v(\Delta_ue^2)=0$, the determinant
\item inverse formulas and deck maps of the covers for the Zagier rows and for $s_7,s_{10},s_{18}$ (Section~\ref{sec:elliptic})
\item $L(\epsilon)=0$ and the determinants for the families of $s_7,s_{10},s_{18}$
\item the series identity of Proposition~\ref{prop:clausen} for the six pairs; the binomial forms of Proposition~\ref{prop:kappa}(4); $S(p-1)$ modulo $p$ (below)
\item the hypothesis of Lemma~\ref{lem:U} for the twelve rows at the primes $p<200$ with \cond{p} (it fails only for $\varepsilon$ at $3$)
\item \S\ref{ssec:uniq2} for the six rows with $m=3$: Lemma~\ref{lem:pair} on test pairs, the pairing, Lemma~\ref{lem:hasse}(1) for $p<400$, the Lucas congruence for $p<60$
\item the same for Cooper's rows, Lemma~\ref{lem:hasse}(2) for $p<400$, the shift matrix
\item \S\ref{ssec:cooper2} for $s_7$: the model $\mathcal C$ ($c_4$, $c_6$, discriminant, integrality), $L(\omega^2)=0$ and the determinant, the ring $B$ of Proposition~\ref{prop:F2-s7}, the identities of the level $7$ line, $T_\nu$, $R(n)$ and $x(J)T_\nu(J)=x(J-1)$
\item the identities in Lemma~\ref{lem:s7-lift}, $\varpi^2=\Xi(\Xi-4)$, $\varsigma=-7t\varpi$
\item for $s_{10}$: the Gauss--Manin connection of the family of Table~\ref{tab:c2-curves}, $L(\Gamma\omega_{\mathcal C}^2)=0$, the determinant
\item the same for $s_{18}$
\item Table~\ref{tab:c2-curves} for $s_{10}$: the dihedral group, $U$, $\varsigma$, the reduction $w^4+w$, the expansion in Lemma~\ref{lem:s10-lift}, the values of $\varsigma$ over $t=0$
\item the same for $s_{18}$
\item \eqref{eq:Rc2}, the coefficients of $L$, the constants $c_U,d_U$
\item Lemma~\ref{lem:pair} at $2$ on a test pair, the identity behind $\Psi_{01}=O(n^3)$, the valuations $v_2(S(2^m-1))=m+1$ ($m\le12$) and of the terms of the binomial sum
\item the telescoping identity for the binomial sum of $s_7$ ($n<40$, all $k$)
\item the four-coordinate version of Lemma~\ref{lem:pair} for $s_{10},s_{18}$, and $v_2(W(n))=2s_2(n)-2-v_2(n)$ for $n<3000$
\item Table~\ref{tab:cert2}: Lemma~\ref{lem:ct2} for the seven rows, the period of $Q_e$, the residues for every $k\ge a-1$, Lemma~\ref{lem:ct2}(1) directly, the models for $n\le9$
\item the same certificate with FFT products, by a separately written program: the same residues
\item a test not used in any proof: the residues of Table~\ref{tab:cert2} from the exact sequences for $k\le13$, the signs of Theorem~\ref{thm:uniq2-sym}(2) on that range, the seven models for $n\le30$ ($\eta$: $26$, $\gamma$: $24$), and the binomial sums of $\zeta$, $\eta$, $C$, $\gamma$, $\delta$ for $n\le40$
\item Appendix~\ref{app:cgd2}: Lemma~\ref{lem:A-cubic} (the operator identity symbolically, the series to order $40$); $A$, $C$, $F$ as binomial transforms of one another to $n=80$
\item the two changes of variable of \textup{(S2)} for $\gamma$, $\delta$ as identities of differential operators
\item Proposition~\ref{prop:clausen} for $(F,\gamma)$ and $(A,\delta)$ to order $30$; the norms in Lemma~\ref{lem:A-G1}
\item the residue eigenvalues at $t_i$, the identity for $G$ in Lemma~\ref{lem:A-S3}, the global sections in Lemma~\ref{lem:A-C-disc}(ii), the node of the curve of $C$ at $t=\infty$
\item a numerical test of Lemma~\ref{lem:A-S3}(i), not a proof: a solution of $L_\gamma$ at $1$ and of $L_\delta$ at $-1$ with bounded denominators to order $200$
\item Remark~\ref{rem:reflection-2} ($t\circ\tilde\rho$, $\tilde\rho^2$), $s\circ\iota=-s$, and the twist on the discs at $2$ (numerically)
\item Theorem~\ref{thm:R4}, order two: the matrix of $\theta$ in the basis $(\omega,\eta)$ has entries in $\Z[t,1/\Delta]$, and $\theta\omega=\alpha\omega+\frac k\Delta\eta$
\item Proposition~\ref{prop:kappa}(4) for $F$: $F(n)=\ct(8-L)^n$ against the recurrence; $G_x-G_y$, the values on $x+y=8$ and $x=y$, the node at $(1,1)$, smoothness at infinity; $N=p-2-\leg{-3}p$ and $F(p-1)\equiv-N-2\equiv\leg{-3}p$ for $5\le p<400$
\item Theorem~\ref{thm:R4}, order three: the frame $(\epsilon,\allowbreak\theta_t\epsilon,\allowbreak\theta_t^2\epsilon)$ is triangular in $(\omega^2,\allowbreak\omega\eta,\allowbreak\eta^2)$ with diagonal $(\Delta_u,\allowbreak 2k\nu,\allowbreak 2k^2\nu^2/\Delta_u)$ and entries in $\Z[x,\allowbreak 1/\Delta_u,\allowbreak 1/(1-cx^2)]$
\end{itemize}

\subsection{The Frobenius structures}

\emph{Odd primes}. For the twelve symmetric rows a Frobenius matrix for $t\mapsto t^p$
was computed exactly over $\Q$ as a power series at $t=0$, and tested for overconvergence modulo $p^r$ by
fitting $N_r(t)/\Delta^{M(r)}$. All twelve rows pass at every prime $3\le p\le23$ with \cond{p}
($86$ row--prime pairs; $r\le3$ for $p\le13$, $r\le2$ for $p=17,19,23$), with $M(r)$ growing linearly; the
degree at $\infty$ is exactly the one predicted by the exponents; the matrix is $p$-integral with the
Hodge pattern of valuations. On the residue discs of $t_1,t_2$ the transported structure has, on the
lattice $\cE$, a pole of order exactly $p-1$ ($m=2$) and $\frac{3(p-1)}2$ ($m=3$), which is the pole that
$\cE^\sharp$ removes (\S\ref{ssec:charts}). Perturbed operators fail. For $s_7,s_{10},s_{18}$ the same test passes in
$17$ cases ($p\le19$ with \cond{p}, $r\le4$).

\emph{The prime $2$}. For $B$ and $D$ the matrix for $t\mapsto t^2$ is overconvergent
modulo $2^r$, $r\le8$, with pole order at most $2r-1$ along $\Delta$. For $A$, $C$ and on the $t$-line of $\zeta,\eta$ the
test either fails to pin the constants or shows the wrong shape at $\infty$, as expected where the singular
points meet.

\emph{Second checks of Section~\ref{sec:elliptic}}. Two separately written sets
of programs, with different methods: Gauss--Manin
connections, $\Sym^2$ descent for symbolic $a,b,c$, the Cooper families, periods as hypergeometric series to
order $60$, and at $p=2$ the unit root of Frobenius from point counts over $\mathbb F_8,\dots,\mathbb F_{32}$, which agrees with
Dwork's product at every ordinary good point ($48$ points each for $B$ and $D$).

\subsection{The rules}

\emph{Cooper rows}. The four entries of $\Psi$ are analytic with the
values $(1,0,0,\epsilon p)$ at $0$; the determinant formula of Theorem~\ref{thm:Rprime} holds modulo $p^6$ with $\Gamma_p$ and
exactly with $G(n)$; tested at $s_7$: $5,11,13$; $s_{10}$: $3,7,11,13$; $s_{18}$: $5,7,11,13,17,19,23$. A separately written
test (13 runs) predicts $S(pn)$, $(pn-\nu)S(pn-1)$ out of sample and confirms $Q_d(\nu)=0$; the opposite sign of
$\epsilon$ fails by $20$ to $57$ orders. On the Frobenius matrix at $\infty$, modulo $p^4$, there is no pole in the frame of
$\cE_\nu$ and $\kappa_0=\epsilon p$, in $17$ of $17$ cases. The Mahler coefficients of $G(n)$ satisfy $v_p(m_j)\ge j+\lfloor j/p\rfloor$
in the computed range.

\emph{The prime $2$}. The rule holds on both parity classes for $B$, $D$, $\zeta$, $\eta$ (and for
$C$), with values $1,0,0,\kappa$ at $0$ and determinant $\kappa(-c_0)^n$.

\emph{Lemma~\ref{lem:F1}}. From the rules for $D$ at $p=3,7,11,13$ and for $E$ at $3$, the
element $\Theta(e)$ is killed by $L$, $\det\Theta=p\,\Delta(t^p)/\Delta(t)$, and $\Theta^{-1}$ is the Frobenius matrix above, to the
input precision ($3^{25}$, $7^{12}$, $11^{10}$, $13^{10}$). Descended to $\eta$ (from $D$) and $\varepsilon$ (from $E$) at $3$, the sign of the
deck map is $+1$ and the descended matrix equals the row's matrix to $3^{24}$.

\emph{Brute force}. Polynomial two-state rules modulo $p^e$ exist for all fifteen rows, all digits,
at $5\le p\le43$ with $e\le\min(p-1,10)$, and at $47\le p\le113$ with $e=10$ ($19{,}680$ cases), except $s_7$ at $7$, a prime without \cond{7},
where it stops at $e=4$ or $5$. The relations $P_4=Q_2^2/(2c)$ and
$P_6=P_3^2/2-Q_3^2/(2c)$ found there, with $c=-c_0$, are the first terms of \eqref{eq:quadratic}.

\subsection{The size law}\label{ssec:numerics-sharp}

These computations were done separately from the proofs and were not repeated for this version of the paper.

\emph{The cocycle}. The matrix $\tilde\Phi$ assembled from the cocycle of the proof of
Theorem~\ref{thm:Rplus} reproduces the sequences to $p^8$ in all $86$ row--prime pairs ($3\le p\le23$), and to $3^{17}$
for $E$ and $\eta$. With the term $g_j^-$ of Step~3 left out, the rule for $E$ at $3$ held only modulo $3^2$.

\emph{Low Taylor coefficients}. From exact Mahler data, the coefficients of $n$ and
$n^2$ in $P_0-1$ and $Q_0$ vanish to $5^{46}$ for $\delta,\alpha,\zeta,\gamma$ at $p=5$; the coefficient of $n$ vanishes to $5^{48}$
for $A,B,D,E$; the same holds at $p=7$ for $\zeta,\eta,D$ to $7^{30}$. Every non-zero coefficient has valuation at
least $\wt$, often exactly. Also $P_0-1$ is divisible by $n^3$ for the four rows with $m=2$ tested, as Lemma~\ref{lem:P0}(3) now proves.

\emph{The lattice}. Type $\Lambda_p$ holds on the Mahler coefficients for $\eta$ at $3$, all digits,
to order $138$, and for $\zeta$ at $5$, all digits, to order $98$; the extra losses that $\Lambda_p$ allows occur, at
$j=24,49,74$ for $\zeta$.

\emph{Modulo $p$, for $m=3$} (computed, not proved). Let $S$ be one of the six rows with
$m=3$, $p$ a prime with \cond{p}, $0\le d\le p-1$, $a_j,b_j$ the coefficients of $n^j$ in $P_d,Q_d$, and $\alpha_j=a_j/p^j$,
$\beta_j=b_j/p^j$, which lie in $\Zp$ for $j\le p-1$ by the size law. Let $\mathbb F$ be the residue field of $\Qp(\rho_1)$, with
$\rho_i=1/t_i$, let $\bar\imath$ be the index with $\rho_{\bar\imath}=\sigma(\rho_i)$ for the Frobenius $\sigma$, and $g_i\in\mathbb F$ the
residue of $(\sigma(\rho_i)^p/\rho_i-1)/p$; here $\rho_i$ is the $p$-adic rate, $g_i$ depends only on $\rho_i$ modulo $p^2$, and for split
$p$ it is the Fermat quotient $(\rho_i^{p-1}-1)/p$. Elsewhere below, $\rho_i$ stands for its residue. For $\rho\in\mathbb F^\times$ the twisted recurrence
$\rho^2N^3\mathcal Q(N)=\rho\beta(N-1)\mathcal Q(N-1)+c_0(N-1)^3\mathcal Q(N-2)$, an identity in $\mathbb F[N]$, has in degree at most
$(3p-3)/2$ a one-dimensional space of solutions, whose elements have degree exactly $(3p-3)/2$; let $\mathcal Q_\rho$ be the one with
$\mathcal Q_\rho(0)=1$, so that $\mathcal Q_\rho(k)=S(k)\rho^{-k}$ for $0\le k\le p-1$. Then, for $i=1,2$ and every digit,
\[
  \sum_{j\le p-2}\bigl(\alpha_j+\rho_i^{-1}\beta_j\bigr)x^j\equiv\rho_{\bar\imath}^{\,d}\exp(g_ix)\,\mathcal Q_{\rho_{\bar\imath}}(x+d)
  \pmod{(p,x^{p-1})}.
\]
This was tested in full ($j\le p-2$, all digits, both rates) for the six rows at every prime $3\le p\le101$ with \cond{p} ($145$ cells,
$897{,}920$ coefficients), and for $j\le2$ at every such prime $5\le p\le500$ (a few small cells, tested in full, excepted), with no mismatch.
The controls fail: the interpolation polynomial of degree at most $p-1$ in place of $\mathcal Q_\rho$, the formula without $\exp(g_ix)$,
and $\rho_i$ in place of $\rho_{\bar\imath}$ at inert primes. The coefficient $j=p-1$ is not covered. The computation was done with
$(-1)^nS(n)$, whose rates are $-\rho_i$ and whose pair is $((-1)^dP_d,-(-1)^dQ_d)$; in that sign the formula reads the same, with the
same $\mathcal Q_\rho$, and mixing the pair of one sign with the rates of the other makes it fail. A second, separately written program,
in that sign, found no mismatch at $3\le p\le53$ and $p=103,107,109,113$.
For Cooper's rows the same statement holds in the data with the last coefficient of \eqref{eq:cooper-rec} in the twisted recurrence,
$\rho^2N^3\mathcal Q(N)=\rho\beta(N-1)\mathcal Q(N-1)+c_0(N-1)\bigl((N-1)^2-\nu^2\bigr)\mathcal Q(N-2)$, again with a unique solution of
degree $(3p-3)/2$; the rates are rational, so $\bar\imath=i$. It was tested in full at every prime $3\le p\le151$ with \cond{p}
($101$ cells, $1{,}419{,}800$ coefficients), with no mismatch, and the controls fail; here $\alpha_j,\beta_j\in\Zp$ for $j\le p-1$ in the
computed data (Remark~\ref{rem:sharp}(2)).

\emph{Frobenius on fibres}. The Frobenius structure of the equation agrees with the
Frobenius of the fibre, computed with PARI, at $460$ of $460$ Teichm\"uller points modulo $p^2$ (rows $A$ to $F$,
$3\le p\le23$), $152$ of $152$ modulo $p^3$ and $40$ of $40$ modulo $p^4$, and on both sheets in order three
($418$ of $418$). Perturbed controls fail.

\emph{A second set of tests} (exact arithmetic, separately written). From $V(n)$ at the
digits $0,-1$, computed at integers from the two solutions, in $86$ row--prime pairs ($12$ rows, \cond{p} primes
$3\le p\le23$): the Mahler coefficients meet $\vp(j!)+\wt(j)$, mostly with equality; $V(0)$, $n^m\mid Q_0,P_{-1}$,
$P_0\equiv1+l_3n^3+l_5n^5\pmod{n^6}$ for $m=3$ and $P_0\equiv1\pmod{n^3}$ for $m=2$, the reflection formula, the quadratic
relation and the determinant all hold; the wrong sign of $\kappa$ fails at once. The $f_j$ of \eqref{eq:f-j} are
$p$-integral to $t^{200}$ in $50$ row--prime pairs ($p\le13$). Seen in the data and not claimed: for $A$ and $D$,
$Q_0$ is divisible by $n^3$ and $P_0$ has no term in $n^4$, as for the rows with $m=3$; $Q_0$ is divisible by $n^4$
for $\zeta$, and $P_0-1$ by $n^5$ for $\eta$; for Cooper's rows the Mahler coefficients of $V$ meet $\vp(j!)+\wt(j)$ where
sampled; for the digit $0$ it would follow from the rule of the companion paper (Remark~\ref{rem:sharp}(2)), for the digit $-1$ it is not proved.

\subsection{Towers}\label{ssec:numerics-towers}

These tests are in exact integer
arithmetic, on the values $S(kp^r)$ for all fifteen sequences, $k\in\{1,2,3,4,6\}$, $3\le p\le23$ and $kp^r\le830{,}000$. No failure.
\begin{itemize}
\item \emph{The sign.} For a row with $m=3$ and $p\ge7$ put $e_r=(S(kp^r)-S(kp^{r+1}))/p^{3r}$ and $t=(e_1-e_2)-p(e_0-e_1)$. One
series with the bounds of Corollary~\ref{cor:towers} forces $\vp(t)\ge6$; a second series with the sign $(-1)^r$ allows
$\vp(t)=3$. Found: $\vp(t)=5$ for $\zeta$ at $11,17,23$ and $\vp(t)=3,3,4,3$ for $\eta$ at $7,13,17,23$, where $\kappa=-1$; $\vp(t)=6$ for
$\zeta$ at $7,13,19$, $\eta$ at $11,19$, and $\gamma,\delta$ at $7,11,13$, where $\kappa=1$ (and $6$ or $7$ for $\alpha,\varepsilon$ at $7,11$).
\item \emph{The character.} $S(p-1)\bmod p$ equals the character of Theorem~\ref{thm:B}(3) at every prime with \cond{p} below
$3000$, for all twelve rows.
\item \emph{Integrality.} On each tower the Newton divided differences $d_a$ have valuation at least
$\wt(\max(a,m))$ ($548$ towers; for $\kappa=-1$ on even and odd $r$ separately, and with all nodes together
they fail in $107$ of $126$ such towers).
\item \emph{Conjecture~8.2 of \cite{BGint}.} $\Delta_r/p^{3r}\equiv\Delta_s/p^{3s}\pmod{p^{\min(r,s)}}$ for $\gamma,\alpha,\delta,\varepsilon$, $5\le p\le23$,
$1{,}460$ pairs $(r,s)$.
\item \emph{Supercongruences.} $S(kp^r)\equiv S(kp^{r-1})\pmod{p^{mr}}$ on $422$ towers; $\eta$ and $\varepsilon$ at $3$ even modulo $3^{3r}$.
\item \emph{Cooper's rows.} $s_7$ and $s_{10}$ behave as one series at every prime tested; for $s_{18}$ one series fits at
$p=7,13,19$ and fails at $p=5,11$, where $\leg{-3}p=-1$.
\end{itemize}
A second, separately written program repeated these tests. It used $572$ towers with $k\le7$ and $kp^r\le850{,}000$, and checked
$2{,}632$ divided differences, Conjecture~8.2 of \cite{BGint} on $1{,}836$ pairs, the vanishing of the term in $z^2$ of
$\Phi_k$ for $m=2$ and $\kappa=-1$, the sign test for Cooper's rows, $V(0)$ and $n^3\mid V_{10}$ for Cooper's rows ($20$ pairs),
and Quoted result~\ref{q:straub} and Corollary~\ref{cor:super} for $n<40$ and $p^rn\le16{,}000$. No failure.

\subsection{Uniqueness}\label{ssec:numerics-uniq}

The programs behind \S\ref{ssec:uniq2} (exact arithmetic) also compute the criterion of Remark~\ref{rem:eta3}(3). For $\varepsilon$ at $3$ the $2\times2$ determinants of
$(S(3^kj_1),S(3^kj_1-1))$ and $(S(3^kj_2),S(3^kj_2-1))$, $j_i\in\{1,2,4,5\}$, $k=8$, have valuations $1,1,2,1,1,1$. For Cooper's rows
($s_7$ at $5,13$; $s_{10}$ at $3,7,13$; $s_{18}$ at $5,7,13$) the determinants $j_1A(j_1)B(j_2)-j_2A(j_2)B(j_1)$ have valuation $0$
or $1$. Separately written tests ($314$ and $175$ checks, all pass) include the criterion in $49$ and $23$ cells, and a probe of Proposition~\ref{prop:nosmaller}: the pole
orders of $\theta Y_0/Y_0$ modulo $p^E$ at a zero of $\bar F$ grow by steps $(p+1)p^{E-1}$, not linearly in $E$.

\subsection{The prime \texorpdfstring{$2$}{2}: Cooper's rows, \texorpdfstring{$C$, $\gamma$, $\delta$}{C, gamma, delta}, and uniqueness}\label{ssec:numerics-p2}

\emph{Cooper's rows} (\S\ref{ssec:cooper2}). Brute force, with the coefficient functions built from the second solution of the recurrence: the values
$1,0,0,\kappa$ at $0$ to $2^{150}$ or better; the determinant of Theorem~\ref{thm:cooper2}(3) exactly at $n\le29$; for $s_7$ the
signed functions are one series on $\Z_2$, and without the sign they are not; for $s_{10},s_{18}$ one series without a sign
(the constants fitted on the two classes agree to $2^{387}$); the Mahler coefficients satisfy $v_2(a_j)-v_2(j!)\ge0.337\,j$ for
$40\le j\le220$, against $j/3$ for radius $2^{1/3}$. A second, separately written brute force ($700$ to $800$ nodes, both free constants fitted) gives: multiplier $2\kappa=4,4,-4$ to $2^{940}$ or better,
the determinant exactly for $n\le120$, resp.\ $150$, and the controls (the opposite multiplier, the sign removed or inserted)
fail. The bound $v_2(a_j)-v_2(j!)\ge j/3$, a candidate for a size law, holds for $j\le679$ ($s_7$) and $j\le612$ ($s_{10},s_{18}$); the
bounds in Lemmas~\ref{lem:s7-lift}(1) and~\ref{lem:s10-lift}(1) are sharp for the construction (computed). For
uniqueness: for $s_7$, modulo $2^E$, $3\le E\le15$, $\theta Y_0/Y_0$ is a
polynomial of degree exactly $2^{E-2}-1$, so the version of Proposition~\ref{prop:nosmaller} used for $s_7$ fails for $r=1$; for
$s_{10},s_{18}$ the computed $\Psi$ satisfies, at $n=1,\dots,12$ to $2^{345}$, a reflection formula $\Psi(-n)=D(n)^{-1}\mathcal K(n)\Psi(n)\mathcal K(2n)^{-1}$
with $\mathcal K(n)=\left(\begin{smallmatrix}0&1\\c_0/n^2&0\end{smallmatrix}\right)$ and $D(n)D(-n)=4$, which we do not prove.

\emph{Zagier's $C$ and Ap\'ery's $\gamma$, $\delta$} (\S\ref{ssec:cgd2}). A separately written program built the four functions by brute force from the second solution of the recurrence, with exact rationals and
no law fitted: for $C$ one function to Mahler order $312$, whose block minima of $v_2(a_j)-v_2(j!)$ are $2^k-1$, so the radius is exactly $2$,
with $V(0)=\diag(1,-1)$; for $\gamma$ one function to order $311$, block minima $2^{k-1}$, radius exactly $\sqrt2$, $V(0)=1$; for $\delta$, after the
twist by $(-1)^n$, one function to order $291$ with the same block minima as $\gamma$, while without the twist the expansion over all $n$ has
slope $0.008$. In this data $C$ meets the bounds of the size law at $p=2$, and $\gamma$ and $\delta$ miss them only at Mahler orders $1$ and $3$, by one factor $2$.
It also checked $30$ exact identities behind the proof (Lemma~\ref{lem:A-cubic}, the binomial transforms, $L_v(\Delta_uyz)=0$,
the determinant of $j$, $G$, the numerators of Lemma~\ref{lem:A-G1}), and that the collar solutions converge up to the singular points.

\emph{Uniqueness for the symmetric rows} (\S\ref{ssec:uniq2-sym}). A second certificate program (dense arrays, FFT products) confirmed every
residue and determinant of Table~\ref{tab:cert2}, and the constant-term models for $n\le22$. It also computed, for $E\le10$, the
order $N_E$ of the pole at $t=1$ of $\theta Y_0/Y_0$ modulo $2^E$, which is the only pole: $N_E=3\cdot2^{E-1}-2$ for $B$, $D$,
$3\cdot2^{E-3}$ for $\zeta$, $\eta$ (from $E=4$, resp.\ $3$), $2^{E-1}$ for $C$ and $2^{E-2}$ for $\gamma$ and $(-1)^n\delta(n)$, against $N_E=E$ for the control $1/(t-3)$. A function meromorphic on an annulus
$\varrho_0\le|t-1|\le1$ would give at most linear growth, so this suggests that an analogue of Proposition~\ref{prop:nosmaller} holds for these
rows at $2$ (Remark~\ref{rem:uniq2-sym}(3)). Determinants for other pairs (data, exact terms to $n=3586$, $2\le k\le9$): the pairs
$(1,5)$, $(3,7)$ have valuation $2$ for $B$, $D$ and $3$ for $\zeta$, $\eta$; the pairs $(1,7)$, $(3,5)$, $(5,7)$ have $1$ and $2$.

\emph{A further check of \S\S\ref{ssec:cooper2}--\ref{ssec:uniq2-sym} and \S\ref{ssec:uniq2}} (separately written programs). Nothing computed failed. By a Mahler fit of $V$ over all of $\Z_2$ (order $300$ or more):
$\delta$ is $(-1)^n$ times one series with $\kappa=1$ to $2^{-451}$, radius $\sqrt2$ and $\det\Omega=81^n$, and the fit without the sign fails;
$C$ has $\kappa=-1$ to $2^{-600}$ and radius $2$; Cooper's rows have $\kappa=2,2,-2$ and slope $0.34$. A certificate program
written from Lemma~\ref{lem:ct2} alone reproduces Table~\ref{tab:cert2}. Seen in this data and not claimed here (fits of Mahler order $1200$ for $\zeta$, $\eta$ and $600$ for the
other rows, each compared with a second fit): $\zeta$ at $2$ is one series on $\Z_2$ without a sign, and $\eta$ is $(-1)^n$ times one
series, with $\kappa=-1$ to $2^{-1922}$, $\det V(n)=\kappa(-c_0)^n$ at the integers, and the reflection formula of Theorem~\ref{thm:R2}(3)
at $n=1,\dots,30$ to $2^{-931}$ (also for $C$, $\gamma$, $\delta$; with $c_0^n$ in place of $(-c_0)^n$ it fails). For all $j\le1176$,
$v_2(a_j)-v_2(j!)\ge3j/5$, with equality at $j=5$ and the value $3j/5+1$ at $j=5(2^k+1)$, so the radius looks like exactly $2^{3/5}$.
The other choice of sign fails for both rows, and both forms fail for $B$ and $D$ (Remark~\ref{rem:one-series-2}(1)). The Mahler
profiles of $\zeta$ and of $\eta$ with its sign agree coefficient by coefficient, as do those of $\gamma$ and of $\delta$ with its sign.
Theorem~\ref{thm:A-S} does not apply as stated: for $\zeta$, $|t_i-1|=\frac12$ and $|t_i+1|=2^{-3/2}$, for $\eta$ the reverse, and the
data glue the rule around the centre at distance $\frac12$, the opposite of $C$, $\gamma$, $\delta$; the radius $2^{3/5}$ is not of the
form given by Theorem~\ref{thm:A-S}.

\subsection{The constant and the reflection formula}

\emph{$S(p-1)$ modulo $p$} (two separately written programs).
For the twelve rows at the primes $p<400$ with \cond{p}: $S(p-1)\equiv\leg{-c_0}p$ for $m=3$, and $1$ ($A,D$),
$\leg{-3}p$ ($B,C,F$), $\leg{-1}p$ ($E$) for $m=2$. No failure. (For $F$ this is now also proved,
Proposition~\ref{prop:kappa}(4).)

\emph{$\kappa$ at $2$}. The ratio $S(2^{k+1}-1)/S(2^k-1)$, $k\le13$, tends to $-1$ for
$B$, $\zeta$, $\eta$ and to $+1$ for $D$ ($v_2$ of the distance grows like $k+2$, resp.\ $3k+1$). This agrees with
Proposition~\ref{prop:kappa-sym} for $\zeta,\eta$ and with the values of $\kappa$ for $B,D$ proved in Theorem~\ref{thm:uniq2-sym}(2). The
exact sequences to $3\cdot2^{13}$ allow only $\kappa=-1$ for $C$ and $\kappa=1$ for $\gamma$, $\delta$.

\emph{Reflection formula}. Exact tests of \eqref{eq:reflection} and
\eqref{eq:quadratic} at $n=1,\dots,8$, with the values at $-n$ from Mahler series: at $p=2$ for $D$ to $2^{137}$, $B$ to $2^{132}$,
$\zeta$ to $2^{147}$, $\eta$ to $2^{145}$, $C$ to $2^{193}$; at $p=3$ for $D$, $E$ to $3^{35}$, $\varepsilon$ to $3^{37}$, $\eta$ to $3^{54}$. With the
sign of $\kappa$ reversed the test fails at once. These tests assume the corollary on the second solution
($\mu=\kappa p^m$), so they test consistency.

\appendix
% ======================================================================
\section{Proof of Theorem~\ref{thm:cgd2}}\label{app:cgd2}
% ======================================================================

In this appendix $p=2$, $K=\Q_2$, and $S$ is a symmetric row \eqref{eq:sym-rec} with $c_0$ odd. We use the module $P$, the
bundles $\cE\cong\cO(1)^m$ and $\cE'=(\cE+\theta\cE)\frac{dt}t$, the complex $C(n)$, the module of states $\Lambda(n)$ with its basis
$\varepsilon_0,\varepsilon_1$, and the functionals $\ct_J$, $\ct^\infty_J$ of \S\ref{ssec:states}; none of them involves $p$. ``Analytic on a disc''
means given by one power series with coefficients in $\Q_2$ that converges on that disc.

\subsection{The discs}\label{ssec:A-discs}
Put $D_0=\{|t|<1\}$, $D_\infty=\{|t|>1\}$ and $D_1=\{|t-1|<1\}$; as $|2|<1$, $D_1$ is also the disc of $-1$. Their complement is
$V_0=\{|t|=1=|t-1|\}$. When $t_1,t_2\in D_1$, $V_0=\{|t|=1,\ |\Delta(t)|=1\}$, so $A^\dagger_\Q$ (\S\ref{sec:setting}) is the dagger algebra of $V_0$ and
\frob{2} is a Frobenius structure for $\sigma_0(t)=t^2$ over it. For $\frac12<\rho\le1$ let $D_1(\rho)=\{|t-1|<\rho\}$ and let
$W(\rho)$ be the complement of $\{|t-1|\le\rho\}$ in $\PP^1$; for $\rho<1$, the only case used for $W$, it is an open disc around $\infty$ that
contains $0$. With $u=t-1$ one has
$\sigma_0(t)-1=u(u+2)$, and $|u+2|=|u|$ when $|u|>\frac12$. Hence
\begin{equation}\label{eq:A-preimage}
  \sigma_0^{-1}\bigl(D_1(\rho^2)\bigr)=D_1(\rho),\qquad \sigma_0^{-1}\bigl(W(\rho^2)\bigr)=W(\rho)\qquad\bigl(\tfrac12<\rho\le1\bigr).
\end{equation}

\subsection{The local structure at \texorpdfstring{$t_1,t_2$}{t1, t2}}\label{ssec:A-local}
The description of $\cE$ near $t_i$ in \S\ref{ssec:charts} is local and does not involve $p$; it comes from Lemma~\ref{lem:operator}(4). Let $x$
be a local coordinate at $t_i$ and $\partial=d/dx$. For $m=2$, $P$ has a basis $f_1,f_2$ near $t_i$ with $x\partial f_1=0$, $x\partial f_2=f_1$, and
$\cE=\cO f_2+\cO x^{-1}f_1$, $\cE'=(\cO f_2+\cO x^{-2}f_1)\,dx$. For $m=3$ the exponents are $0,\frac12,1$ without logarithm, $P$ has a
basis $f_1,f_3,f_2$ with $\partial f_1=\partial f_3=0$, $x\partial f_2=\frac12f_2$, and $\cE=\cO f_1+\cO f_3+\cO x^{-2}f_2$,
$\cE'=(\cO f_1+\cO f_3+\cO x^{-3}f_2)\,dx$. Let $M$ be $\cO(*)f_1+\cO f_2$ for $m=2$ and $\cO f_1+\cO f_3+\cO(*)f_2$ for $m=3$, where
$\cO(*)$ allows poles at $t_i$; it is stable under $\nabla$.

\begin{lemma}\label{lem:A-factL}
Near $t_i$ the complex $\cE\to\cE'$ is quasi-isomorphic to $M\xrightarrow{\nabla}M\,dx$. The same holds for every logarithmic
lattice $E$ of $P$ at $t_i$ with residue eigenvalues $\{0,0\}$ or $\{0,-1\}$ \textup{(}$m=2$\textup{)}, or $\{0,0,\frac12\}$ or
$\{0,0,-\frac32\}$ \textup{(}$m=3$\textup{)}, with the complex $E\to E\otimes\Omega^1+\nabla E$. So the cohomology of $C(0)$ on a
disc around $t_1,t_2$ can be computed in any model of $P$ on that disc.
\end{lemma}

\begin{proof}
For $\cE$ the quotient complex is $\bigoplus_{k\ge2}Kx^{-k}f_1\to\bigoplus_{k\ge3}Kx^{-k}f_1\,dx$ for $m=2$ and
$\bigoplus_{k\ge3}Kx^{-k}f_2\to\bigoplus_{k\ge4}Kx^{-k}f_2\,dx$ for $m=3$, and $\nabla$ multiplies $x^{-k}f$ by $-k$, respectively
$\frac12-k$, which is never $0$. The other lattices are spanned by the same horizontal or Kummer sections times other powers of $x$
(for $m=2$ the eigenvalues force $\cO f_2+\cO f_1$ or $\cO f_2+\cO x^{-1}f_1$, because the monodromy is one unipotent block), and the
same computation applies.
\end{proof}

\subsection{The hypotheses and the theorem}\label{ssec:A-thmS}
For $a\in\Z_2$ and a coordinate $v$, the \emph{Kummer module} $\mathcal K_a$ is $\cO\kappa_a$ with $v\partial_v\kappa_a=-a\kappa_a$ (so $\kappa_a$
``is'' $v^{-a}$), and $\mathcal K_a\cong\mathcal K_{a+1}$. If $a$ is rational and not an integer, $\mathcal K_a$ has no horizontal sections and no de Rham
cohomology on any open annulus around $v=0$, nor on an open disc with the lattice $\cO\kappa_a$ and the forms $\cO\kappa_a\frac{dv}v$: one divides the
$k$-th Laurent coefficient by $k-a$, and $|k-a|^{-1}$ grows at most like a power of $|k|$.

Let $t_1,t_2\in D_1$ and assume:
\begin{enumerate}
\item[(S1)] \frob{2} holds: there is $\varphi\colon\sigma_0^*P\to P$ over the dagger algebra of $V_0$.
\item[(S2)] (The collar.) There is $\rho_1<1$ with $|t_i-1|\le\rho_1$ such that on $\mathrm{Col}=\{\rho_1<|t-1|<1\}$, in the coordinate
$v=t-1$, $P\cong\cO^k\oplus\mathcal K_{a_1}\oplus\cdots\oplus\mathcal K_{a_r}$ with $a_i\in\Z_2\cap\Q$ not integers.
\item[(S3)] (The disc.) For $\rho_1<\rho\le1$ and $D=D_1(\rho)$: \textup{(a)} $\mathbb H^1(D,C(0))=0$; \textup{(b)} every horizontal section of $P$
on an annulus $\{\rho'<|t-1|<\rho\}$ extends to a section of $\cE$ over $D$ killed by $\theta$; \textup{(c)} every horizontal functional
$P\to\cO$ on such an annulus extends to $\cE$ over $D$, that is, its values on $e,\theta e,\dots,\theta^{m-1}e$ are analytic on $D$.
\end{enumerate}
For $k=0$, (b) and (c) are empty. Put $\rho_2=\max(\frac12,\sqrt{\rho_1})$ and $R=1/(4\rho_2^2)$, and assume $\rho_2<2^{-1/2}$, that is $2R>1$.
By Lemma~\ref{lem:frame} at $p=2$ on $D_0$ and $D_\infty$, as in the proof of Theorem~\ref{thm:R2}, $\varphi$ extends over $D_0$ and $D_\infty$, preserves
$\cE\otimes\Q$ there and is invertible there, and the constants $\fz,\finf$ of Lemma~\ref{lem:frob-ct} are defined; put $\kappa=\fz/\finf$.

\begin{theorem}[Theorem S]\label{thm:A-S}
Under \textup{(S1)}--\textup{(S3)} with $\rho_2<2^{-1/2}$, there is a $2\times2$ matrix $\Psi(N)$ of power series convergent on $|N|<R$ such that
$\Phi(n)=\Psi(2n)$ satisfies:
\begin{enumerate}
\item $2\fz\,\bigl(S(J),S(J-1)\bigr)=\bigl(S(2J),S(2J-1)\bigr)\,\Phi(J)$ for every integer $J\ge0$ \textup{(}row vectors\textup{)};
\item $\det\Phi(n)=4\fz\finf\,(-c_0)^{-n}$;
\item $\Phi(0)=\diag(2\fz,2\finf)$.
\end{enumerate}
Hence $V=2\fz\,\Phi^{-T}$ is analytic on $|n|<2R$, gives the rule \eqref{eq:rule} at $p=2$ for every integer $n\ge0$, and has $\det V(n)=\kappa(-c_0)^n$
and $V(0)=\diag(1,\kappa)$. If $m=2$, then $\kappa=\pm1$.
\end{theorem}

Here $(-c_0)^n$ is analytic on $|n|<2$: as $\rho_1<\frac12$, $|t_1t_2-1|<\frac12$, and $t_1t_2=-1/c_0\in\Q_2$, so $-c_0\equiv1\pmod4$ and
$|\log(-c_0)|\le\frac14$. The disc $|n|<2R$ contains $\Z_2$.

\subsection{Frobenius on the collar}

\begin{lemma}\label{lem:A-collar}
Under \textup{(S1)}, \textup{(S2)}, $\varphi$ extends uniquely to a horizontal isomorphism $\sigma_0^*P\to P$ over $\{\rho_2<|t-1|<1\}$. So $\varphi$ is
defined on $W(\rho)\smallsetminus\{0,\infty\}$ for every $\rho>\rho_2$, and preserves $\cE\otimes\Q$ at $0$ and $\infty$.
\end{lemma}

\begin{proof}
With $v=t-1$, $\sigma_0^*(v)=v^2\epsilon$, $\epsilon=1+2/v$, and $|\epsilon-1|<1$ on $\{\rho_2<|v|<1\}$; there $|\sigma_0^*v|=|v|^2>\rho_1$, so
$\sigma_0$ maps this annulus into $\mathrm{Col}$. For $a\in\Z_2$ the series $\epsilon^a=\sum_j\binom aj(\epsilon-1)^j$ converges, so $\sigma_0^*\mathcal K_a\cong\mathcal K_{2a}$.
Hence on $\{\rho_2<|v|<1\}$ both $\sigma_0^*P$ and $P$, and so $\mathrm{Hom}(\sigma_0^*P,P)$, are sums of copies of $\cO$ and of Kummer modules with
exponents in $\Z_2$. On every subannulus the horizontal sections of such a sum are the constants in the summands with integer exponent. So
restriction of horizontal homomorphisms from $\{\rho_2<|v|<1\}$ to a thin annulus near $|v|=1$ is bijective. Apply this to $\varphi$ and
$\varphi^{-1}$, which \textup{(S1)} gives on a thin annulus.
\end{proof}

The bound $\rho_2\ge\frac12$ is sharp for the argument: $\sigma_0^*(v)$ has a zero on $|v|=\frac12$.

\subsection{The twist}

For $0\le s\le1$ put $\varrho(s)=2^{-1+s/2}$. If $\rho_2\le2^{-1/2}$ and $\rho_2=2^{-r}$, then $\varrho(s)>\rho_2$ exactly when $2^{-s}<2^{2r-2}=R$.

\begin{lemma}\label{lem:A-twist}
Let $0\le s\le1$. Then $\tau=\exp(N\log t)$ is an invertible analytic function on $D_1(\varrho(s))\times\{|N|\le2^{-s}\}$, and
$(\theta-N)(\tau h)=\tau\,\theta h$.
\end{lemma}

\begin{proof}
For $|u|<r$ one has $|\log(1+u)|<\max_{j\ge0}2^jr^{2^j}$, since the largest terms $u^k/k$ have $k=2^j$. For $r=\varrho(s)$ the exponents
$j-2^j(1-\frac s2)$ are $\frac s2-1,\ s-1,\ 2s-2,\ 4s-5,\dots$, all at most $s-1$. So $|N\log t|<\frac12$ on the product, uniformly on
each $\{|t-1|\le r'\}\times\{|N|\le2^{-s}\}$ with $r'<\varrho(s)$, and the exponential series converges there. The last identity is $\theta\tau=N\tau$.
\end{proof}

\subsection{Two charts in a family}

Fix a rational $s\in(0,1]$ with $2^{-s}<R$, and $\rho_2<\rho<\rho^+<\varrho(s)$. (We take $s$ rational so that the algebra $T$ below is
affinoid and the quoted theorems apply; this loses nothing.) Let $T$ be the algebra of power series in $N$ convergent on
$|N|\le2^{-s}$. For an open set $U$ write $\cE(U)_T$ for the series $\sum_jh_jN^j$ with $h_j\in\cE(U)$ and $2^{-sj}h_j\to0$ in the Fr\'echet
space $\cE(U)$, and $\cE'(U)_T$ in the same way. Let $\mathcal A=\{\rho<|t-1|<\rho^+\}$ and, for $U\in\{W(\rho),\mathcal A\}$,
$H(U)=\cE'(U)_T/(\theta-N)\cE(U)_T$.

\begin{lemma}\label{lem:A-MV}
The sequence $0\to\Lambda(N)\otimes T\to H(W(\rho))\to H(\mathcal A)$ is exact. The first module is free on $\varepsilon_0,\varepsilon_1$. The third is $T^k$,
and a class $\omega$ is zero in it exactly when the $k$ residues $\Res_{\mathcal A}\langle w_i^\vee,\tau^{-1}\omega\rangle$ vanish, where $w_1^\vee,\dots,w_k^\vee$
are the horizontal functionals of the summand $\cO^k$ in \textup{(S2)}.
\end{lemma}

\begin{proof}
Cover the projective line over $T$ by $U_1=W(\rho)$ and $U_2=D_1(\rho^+)$, with $U_1\cap U_2=\mathcal A$. All three are products of an open disc or
annulus with a closed disc, so coherent sheaves on them have no higher cohomology (Kiehl; for the cover by two discs the computation of \S\ref{ssec:quoted} also gives what follows directly), and the \v Cech complex of the cover computes
the cohomology of $C(N)$ on the projective line over $T$. That cohomology is the algebraic one tensored with $T$ (GAGA for the line
bundles $\cO(j)$ on the projective line over $T$, \S\ref{ssec:quoted}; $\cE$ and $\cE'$ are sums of line bundles), so its $\mathbb H^1$ is $\Lambda(N)\otimes T$ by
Lemma~\ref{lem:states} and the remark after it.

On $U_2$ and on $\mathcal A$ multiply by $\tau^{-1}$ (Lemma~\ref{lem:A-twist}): the complex becomes the constant family $C(0)$, series in $N$ with
coefficients in the complex for $N=0$. The map $\theta\colon\cE(U_2)\to\cE'(U_2)$ is a continuous surjection of Fr\'echet spaces by
\textup{(S3)(a)}, hence open, so null sequences lift and $\theta$ is surjective on $\cE(U_2)_T$; its kernel on series is the series with
coefficients in the kernel. The same holds on $\mathcal A$, where $\cE=P$ and, by \textup{(S2)}, the kernel is spanned by the $k$ horizontal sections
and the cokernel is $K^k$, detected by the residues.

A \v Cech $1$-cocycle is a triple $(\omega_1,\omega_2,h_{12})$ with $\omega_1-\omega_2=(\theta-N)h_{12}$ on $\mathcal A$. Since $\omega_2$ is exact on $U_2$,
$\omega_1$ is exact on $\mathcal A$; conversely, if $\omega_1=(\theta-N)h_{12}$ on $\mathcal A$, then $(\omega_1,0,h_{12})$ is a cocycle. If $\omega_1=(\theta-N)h_1$ on
$U_1$, subtracting coboundaries leads to $(0,0,g)$ with $(\theta-N)g=0$ on $\mathcal A$, so $g=\tau g_0$ with $\theta g_0=0$; by \textup{(S3)(b)} $g_0$
extends over $U_2$ as a section of $\cE$ killed by $\theta$, so the cocycle is a coboundary.
\end{proof}

\subsection{The Frobenius matrix}

The forms $\omega_0=2\varphi(\sigma_0^*e)\frac{dt}t$ and $\omega_1=2\varphi(\sigma_0^*(te))\frac{dt}t=t^2\omega_0$ are sections of $\cE'\otimes\Q$ over $W(\rho)$ for every
$\rho>\rho_2$, by Lemma~\ref{lem:A-collar} (at $\infty$, $\varphi(\sigma_0^*e)=t^{-2}\varphi(\sigma_0^*f)$ with $f=te$). They do not depend on $N$.

\begin{proposition}\label{prop:A-Psi}
In $H(W(\rho))$ the classes of $\omega_0,\omega_1$ lie in $\Lambda(N)\otimes T$. Define $\Psi(N)$ by $[\omega_j]=\sum_i\Psi_{ij}(N)\varepsilon_i$. Then $\Psi$ is
analytic on $|N|<R$, and $\Phi(n)=\Psi(2n)$ is the matrix of the map $F(n)\colon\Lambda(n)\to\Lambda(2n)$, $[h\frac{dt}t]\mapsto[2\varphi(\sigma_0^*h)\frac{dt}t]$.
\end{proposition}

\begin{proof}
As $\theta\circ\varphi=2\,\varphi\circ\sigma_0^*(\theta)$ and $\sigma_0^*\frac{dt}t=2\frac{dt}t$, $F$ is a map of complexes from $C(n)$ on $W(\rho^2)$ to $C(2n)$ on $W(\rho)$,
by \eqref{eq:A-preimage}; so it is defined on $\Lambda(n)$, and $F(n)\varepsilon_j=[\omega_j]$. By Lemma~\ref{lem:A-MV} it remains to see that the residues
vanish. With $N=2n$, on $\mathcal A$,
\[
  \langle w_i^\vee,\tau^{-1}\omega_j\rangle=\sum_lC_{il}\,\sigma_0^*\Bigl(t^{-n}\langle w_l^\vee,m_j\rangle\,\frac{dt}t\Bigr),\qquad m_0=e,\ m_1=te,
\]
with a constant matrix $C$: $w_i^\vee\circ\varphi$ is a horizontal functional on $\sigma_0^*P$ over the annulus, hence a constant combination of the
$\sigma_0^*w_l^\vee$ (proof of Lemma~\ref{lem:A-collar}). Here $\tau^{-1}=t^{-2n}=\sigma_0^*(t^{-n})$, and $t^{-n}=\exp(-n\log t)$ is analytic on
$\sigma_0(D_1(\rho^+))=D_1(\rho^{+2})$, because $|n\log t^2|=|N\log t|$ on $D_1(\rho^+)$. By \textup{(S3)(c)}, $\langle w_l^\vee,m_j\rangle$ is analytic on that
disc, since $\rho^{+2}>\rho_2^2\ge\rho_1$. So the form on the right is the pull-back of a holomorphic form on a disc, and its residue on $\mathcal A$
is $0$. Letting $s$ vary gives analyticity on the open disc $|N|<R$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A-S}}
(1) For an integer $J\ge0$, $\ct_{2J}\circ F(J)=2\fz\ct_J$ on $\Lambda(J)$: this is Lemma~\ref{lem:frob-ct}, with the same proof, because $\ct_J$ is read on
$W(\rho)$, which contains $D_0$, and there $F(J)=2\varphi\sigma_0^*$ with no twist. Evaluate on $\varepsilon_0,\varepsilon_1$ and use \eqref{eq:ct}.

(3) This is the second statement of Lemma~\ref{lem:frob-ct}, again with the same proof.

(2) Allow poles of order at most $2$ at $\infty$ in $\cE$ and $\cE'$. (Poles are needed only at $\infty$, of order $1$ for
multiplication by $t$ and of order $2$ after Frobenius.) For $N\notin\Z$ this changes neither $\Lambda(N)$ nor $H(W(\rho))$, because
$\theta-N$ acts on $t^j\cE/t^{j-1}\cE$ at $\infty$ as $j-N$ plus a nilpotent. For $n$ with $n,2n\notin\Z$, multiplication by $t$ maps
$\Lambda(n-1)$ to $\Lambda(n)$ with the matrix $T(n)$ of \eqref{eq:T}, by \eqref{eq:shift-relation}. On forms $F(t\omega)=t^2F(\omega)$, and
$\omega_0,\omega_1$ are the same forms for the parameters $n$ and $n-1$. Comparing the two expansions of $t^2\omega_j$ in the basis $\varepsilon_0,\varepsilon_1$ of
the cohomology of $W(\rho)$ at the parameter $2n$ gives $\Phi(n)T(n)=T(2n)T(2n-1)\Phi(n-1)$, first for these $n$ and then identically,
as both sides are meromorphic. Taking determinants, $\det T(2n)\det T(2n-1)=n^m/(c_0^2(n-1)^m)$ and so $g=\det\Phi$ satisfies
$g(n)=(-c_0)^{-1}g(n-1)$. The function $g(n)(-c_0)^n$ is analytic on $|n|<2R$, a disc of radius larger than $1$ that is stable under
$n\mapsto n-1$, and invariant under this shift; it takes one value at all integers $n\ge0$, which accumulate, so it is constant,
equal to $g(0)=4\fz\finf$.

The rest is as in the proof of Theorem~\ref{thm:R}: $V=2\fz\Phi^{-T}$, $\det V=4\fz^2/\det\Phi=\kappa(-c_0)^n$, $V(0)=\diag(1,\kappa)$. For $m=2$,
$\Delta\,e\wedge\theta e$ is a horizontal generator of $\det P$, so $\varphi$ multiplies it by a constant on the connected set
$W(\rho)\smallsetminus\{0,\infty\}$, which is $\fz^2/2$ near $0$ and $\finf^2/2$ near $\infty$, as in Proposition~\ref{prop:kappa}(2); so
$\fz^2=\finf^2$. \qed

\subsection{The row \texorpdfstring{$C$}{C}}\label{ssec:A-C}
Here $t_1=1$, $t_2=\frac19$; with $u=t-1$, $t_2$ is $u=-\frac89$, so $\rho_1=\frac18$ and $\mathrm{Col}=\{\frac18<|u|<1\}$. \textup{(S1)} is
Theorem~\ref{thm:frob}(1) at $p=2$.

\begin{lemma}[a cubic transformation]\label{lem:A-cubic}
If $F(s)$ solves the hypergeometric equation with parameters $(\frac13,\frac23;1)$, then $(1-3t)^{-1}F(s(t))$, with
$s(t)=27t^2(1-t)/(1-3t)^3$, solves $L_C$. In particular $\sum_nC(n)t^n=(1-3t)^{-1}{}_2F_1(\frac13,\frac23;1;s(t))$.
\end{lemma}

\begin{proof}
The first claim is an identity of differential operators; we checked it symbolically by computer. For the second, both sides are
solutions holomorphic at $0$ with value $1$, and $L_C$ has a single such solution (Lemma~\ref{lem:operator}(3)); the computer check also compares the
series to order $40$.
\end{proof}

The series ${}_2F_1(a,b;c;z)$ with $a,b,c\in\Z_2\cap\Q$, $c\notin-\N$, converges on $|z|<1$: for $a\in\Z_2\smallsetminus(-\N)$, the number of $j<k$ with
$2^r\mid a+j$ is $\lfloor k/2^r\rfloor$ or one more, and it is $0$ once $2^r>\max_{j<k}|a+j|_2^{-1}$, which is $O(k)$ for rational $a$; so
$v_2((a)_k)=v_2(k!)+O(\log k)$, and the coefficients $(a)_k(b)_k/((c)_kk!)$ have valuation $O(\log k)$.

Put $z=1/s=(2+3u)^3/(27u(1+u)^2)$. For $\frac12<|u|<1$, $|z|=|u|^2$; for $|u|=\frac12$, $|z|\le\frac14$; for $|u|<\frac12$, $|z|=1/(8|u|)$. So, inside $D_1$,
$|z|<1$ holds exactly on $\mathrm{Col}$. At $s=\infty$ the hypergeometric equation has the solutions $z^{1/3}f_1(z)$ and $z^{2/3}f_2(z)$ with
$f_1={}_2F_1(\frac13,\frac13;\frac23;z)$ and $f_2={}_2F_1(\frac23,\frac23;\frac43;z)$, both convergent on $|z|<1$. Hence on $\mathrm{Col}$, $L_C$ has the solutions
\[
  y_1=-\tfrac13\,u^{-1/3}(1+u)^{-2/3}f_1(z(u)),\qquad y_2=-\tfrac19\,(2+3u)\,u^{-2/3}(1+u)^{-4/3}f_2(z(u));
\]
the factor $2+3u$ cancels the pole of $(1-3t)^{-1}$ at $t=\frac13$, which lies in $\mathrm{Col}$. The map $h\mapsto(y_1(h),y_2(h))$ from $P$ to
$\mathcal K_{1/3}\oplus\mathcal K_{2/3}$ is horizontal, and its determinant in the bases $(e,\theta e)$ and $(\kappa_{1/3},\kappa_{2/3})$ is $u$ times the Wronskian, a
non-zero constant times $1/(8+9u)$, which has no zero on $\mathrm{Col}$. So \textup{(S2)} holds with $k=0$: $P\cong\mathcal K_{1/3}\oplus\mathcal K_{2/3}$ on $\mathrm{Col}$.

\begin{lemma}\label{lem:A-C-disc}
$\mathbb H^0(D_1(\rho),C(0))=\mathbb H^1(D_1(\rho),C(0))=0$ for $\frac18<\rho\le1$. So \textup{(S3)} holds for $C$.
\end{lemma}

\begin{proof}
(i) On $D_1(\frac12)$ put $U=3u/2$, so $|U|<1$. Then $s=\frac94\,U(1+\frac23U)^2(1+U)^{-3}$, a series with coefficients in $\Z_2$ and linear
coefficient $1$ after the factor $\frac94$. So $s$ maps $D_1(r)$ isomorphically onto $\{|s|<8r\}$ for $r\le\frac12$, with $t_1\mapsto0$ and $t_2\mapsto1$,
and $1-3t=-2(1+U)$ has no zero there. By Lemma~\ref{lem:A-cubic}, on $D_1(\frac12)$ the module $P$ is the pull-back of the hypergeometric module
$H=\cD/\cD\bigl((1-s)\theta_s^2-s\theta_s-\frac29s\bigr)$, up to the unit $(1-3t)^{-1}$; by Lemma~\ref{lem:A-factL} the cohomology of $C(0)$ on $D_1(r)$ is
that of the corresponding complex of $H$ on $\{|s|<8r\}$.

(ii) On the projective $s$-line let $E_H=\cO e+\cO\theta_se$, a trivial bundle and a logarithmic lattice with residue eigenvalues $\{0,0\}$ at $0$,
$\{0,-1\}$ at $1$ and $\{\frac13,\frac23\}$ at $\infty$, and $E_H'=E_H\otimes\Omega^1(\log\infty)+\nabla E_H$. A section of $E_H\otimes\Omega^1(\log\{0,1,\infty\})$
is $(\alpha e+\beta\theta_se)\frac{ds}s+(\gamma e+\delta\theta_se)\frac{ds}{s-1}$ with constants; it lies in $E_H'$ when its residue at $0$ is in $K\theta_se$ and its
residue at $1$ in $K(\frac29e+\theta_se)$. So $H^0(E_H')=\bigl\langle\theta_se\,\frac{ds}s,\ (\frac29e+\theta_se)\frac{ds}{1-s}\bigr\rangle$, and $H^1(E_H')=0$ by
Riemann--Roch ($\deg E_H'=0$). Since $\theta_s^2e=\frac s{1-s}(\theta_se+\frac29e)$,
\[
  \nabla e=\theta_se\,\frac{ds}s,\qquad \nabla\theta_se=\bigl(\tfrac29e+\theta_se\bigr)\frac{ds}{1-s}.
\]
So $\nabla$ is bijective on global sections, and the cohomology of $H$ on the whole $s$-line vanishes in every degree.

(iii) For $|s|>1$, $H\cong\mathcal K_{1/3}\oplus\mathcal K_{2/3}$ in $z$, by the two solutions above, with determinant a constant times $1/(1-z)$; this holds on the
disc $|z|<1$ with the lattice $E_H$, so $H$ has no cohomology on that disc and on annuli in $|s|>1$. Mayer--Vietoris for $\{|s|<r\}$ and
$\{|s|>r'\}$, $1<r'<r$, gives the vanishing on $\{|s|<r\}$ for every $r>1$. With (i), this proves the lemma for $\frac18<\rho\le\frac12$.

(iv) For $\frac12<\rho\le1$, $D_1(\rho)$ is the union of $D_1(\frac12)$ and $\{\frac14<|u|<\rho\}\subset\mathrm{Col}$, which meet in an annulus in $\mathrm{Col}$; Kummer
annuli carry no cohomology.
\end{proof}

So $\rho_2=\max(\frac12,8^{-1/2})=\frac12$ and $R=1$: Theorem~\ref{thm:A-S} gives part (1) of Theorem~\ref{thm:cgd2}, with $-c_0=9$.

\subsection{The rows \texorpdfstring{$\gamma$}{gamma} and \texorpdfstring{$\delta$}{delta}}\label{ssec:A-gd}
Let $u$ be the row $F$, $(a,b,c)=(17,6,72)$, for $v=\gamma$, and the row $A$, $(a,b,c)=(7,2,-8)$, for $v=\delta$. Then
$\Delta_u(x)=1-ax+cx^2=(1-8x)(1-x/r_1)$ with $r_1=\frac19$ for $F$ and $r_1=-1$ for $A$. Use the $x$-line of Proposition~\ref{prop:clausen}, $t=-x/\Delta_u(x)$,
and $\iota(x)=1/(cx)$. As $|c|=\frac18$, $\iota$ exchanges $|x|=r$ and $|x|=8/r$; its fixed points lie on $|x|=2^{3/2}$, and their images are
$t_1,t_2$. Let $t_0=1$ for $\gamma$ and $t_0=-1$ for $\delta$.

\begin{lemma}\label{lem:A-G1}
\textup{(a)} For $1<|x|<8$ and $|x|\ne2^{3/2}$, $|t-t_0|=\max(1/|x|,|x|/8)$; on the circle $|x|=2^{3/2}$ only $|t-t_0|\le2^{-3/2}$ holds, and both
preimages of $t_0$ lie on it.
\textup{(b)} $t$ restricts to an isomorphism from $\mathbb S=\{|x|<2^{3/2}\}$ onto $\mathbb T=\{|t-t_0|>2^{-3/2}\}$. It maps $\{|x|<1\}$ onto $D_0$,
$\{|x-r_1|<1\}$ onto $D_\infty$, $\{|x|=1=|x-r_1|\}$ onto $V_0$, and $\{1<|x|<2^{3/2}\}$ onto $\{2^{-3/2}<|t-t_0|<1\}$, where $t-t_0=\kappa_0x^{-1}\epsilon(x)$
with a constant $\kappa_0$ and $|\epsilon(x)-1|<1$.
\textup{(c)} For $2^{-3/2}<\rho\le1$ the preimage of $\{|t-t_0|<\rho\}$ is the annulus $\tilde{\mathcal A}(\rho)=\{1/\rho<|x|<8\rho\}$, and
$|t_i-t_0|=2^{-5/2}$.
\end{lemma}

\begin{proof}
$t-1=-(1-16x+72x^2)/((1-8x)(1-9x))$ for $\gamma$ and $t+1=(1-8x-8x^2)/((1-8x)(1+x))$ for $\delta$. For $1<|x|<8$ the denominator has absolute
value $|x|$, and the numerator has absolute value $\max(1,|x|^2/8)$ when $|x|\ne2^{3/2}$, and at most $1$ on that circle, where its two roots
lie. This gives (a) and the first part of (c); for $|x|\le1$ and $|x|\ge8$ the sizes are read off in the same way, and $|t-t_0|\ge1$ there.
$\iota$ maps $\mathbb S$ onto $\{|x|>2^{3/2}\}$, which is disjoint from $\mathbb S$, and $t\circ\iota=t$; so the preimage of $\mathbb T$ is the disjoint union of
$\mathbb S$ and $\iota\mathbb S$, and a map of degree $2$ whose source splits into two pieces exchanged by the deck map is an isomorphism on each piece.
For $t_i$: $16\pm12\sqrt2=4(4\pm3\sqrt2)$ and $4\pm3\sqrt2$ has norm $-2$; $88\pm4\sqrt{-2}=4(22\pm\sqrt{-2})$ and $22\pm\sqrt{-2}$ has norm $2\cdot243$
(checked by computer).
\end{proof}

\begin{lemma}[\textup{(S1)} for $\gamma$ and $\delta$]\label{lem:A-S1}
$\gamma$ and $\delta$ satisfy \frob{2}.
\end{lemma}

\begin{proof}
Theorem~\ref{thm:frob}(1) gives \frob{2} for the rows $F$ and $A$, over the dagger algebra of $\{|x|=1=|x-r_1|\}$. Its symmetric square is a
Frobenius structure on $\Sym^2P_u$ for the lift $x\mapsto x^2$. By Lemma~\ref{lem:A-G1}(b) and the isomorphism $j$ of Proposition~\ref{prop:clausen} it
becomes a Frobenius structure on $P_v$ over the dagger algebra of $V_0$, for the lift $t\circ(x^2)\circ t^{-1}$; change to the lift $t^2$ by the Taylor
isomorphism. Unlike the case of odd $p$, no descent is needed, because the cover is split over $\mathbb T$. Two points need care.
(a) The dagger algebras of $\{|x|=1=|x-r_1|\}$ and of $V_0$ correspond under $t$, because $t\colon\mathbb S\to\mathbb T$ is an isomorphism and
$t\equiv x/(1+x)\pmod2$ (as $8\mid c$ and $a$ is odd); the same congruence gives $t\circ(x^2)\circ t^{-1}\equiv t^2\pmod2$, which the Taylor
isomorphism needs. (b) $j$ is an isomorphism over that algebra: its determinant $-4\Delta_u^6/(cx^2-1)^3$ (Proposition~\ref{prop:clausen}) is a unit
there after tensoring with $\Q$.
\end{proof}

\emph{\textup{(S2)}: the collar.} We have
\[
  \sum_nA(n)x^n=\frac1{1+x}\sum_nC(n)\Bigl(\frac x{1+x}\Bigr)^n,\qquad \sum_nF(n)x^n=\frac1{1-8x}\sum_nA(n)\Bigl(\frac{-x}{1-8x}\Bigr)^n,
\]
because the right-hand sides solve $L_A$, respectively $L_F$, when the inner series solves $L_C$, respectively $L_A$ (identities of differential operators,
checked by computer), and have value $1$ at $0$. The first change of variable maps $\{1<|x|<8\}$ onto the collar of $C$, with $u=-1/(1+x)$; the second maps
$\{1<|x|<8\}$ to itself, with $x\mapsto-x\cdot(\text{unit})$. With \S\ref{ssec:A-C}, on $1<|x|<8$ the operator $L_u$ has solutions $y_1=x^{-1/3}h_1(x)$ and
$y_2=x^{-2/3}h_2(x)$ with $h_i$ analytic there, and $P_u\cong\mathcal K_{1/3}\oplus\mathcal K_{2/3}$. Hence on $\{1<|x|<2^{3/2}\}$
\[
  \Sym^2P_u\cong\mathcal K_{2/3}\oplus\mathcal K_1\oplus\mathcal K_{4/3}\cong\cO\tilde w\oplus\mathcal K_{1/3}\oplus\mathcal K_{2/3}.
\]
By Lemma~\ref{lem:A-G1}(b) this annulus is $\{2^{-3/2}<|t-t_0|<1\}$, and the exponents are the same, up to sign and integers, in $t-t_0$. So
\textup{(S2)} holds at $t_0$ with $\rho_1=2^{-3/2}$ and $k=1$, and the horizontal functional of the trivial summand is the solution
$y_w=\Delta_u(x)y_1(x)y_2(x)$ of $L_v$.

\begin{lemma}[\textup{(S3)} for $\gamma$ and $\delta$]\label{lem:A-S3}
Let $2^{-3/2}<\rho\le1$ and $D=\{|t-t_0|<\rho\}$. Then $y_w$ is an analytic function of $t$ on $D$, $\mathbb H^1(D,C(0))=0$, and $\mathbb H^0(D,C(0))=Kw$ with
$w$ a section of $\cE$ over $D$ killed by $\theta$ that restricts to $\tilde w$.
\end{lemma}

\begin{proof}
Let $\tilde{\mathcal A}=\tilde{\mathcal A}(\rho)$. The module $N=\Sym^2P_u$ has no singular point on $\tilde{\mathcal A}$, and $N\cong\cO\tilde w\oplus\mathcal K_{1/3}\oplus\mathcal K_{2/3}$ there.

(i) A direct computation gives $L_u(1/(cx),-\theta)=(cx^2)^{-1}\,x\,L_u(x,\theta)\,x^{-1}$. So $G\colon y(x)\mapsto x^{-1}y(1/(cx))$ preserves the
solutions of $L_u$, with $G^2=c$, and $\Delta_u(1/(cx))=\Delta_u(x)/(cx^2)$; hence $(\Delta_uyy')\circ\iota=\Delta_u\,(Gy)(Gy')/c$. To apply $G$ to functions
with a fractional power of $x$, one cube root of $c$ must be fixed and used in both applications (without it one gets only
$(Gy_1)(Gy_2)=\pm c\,y_1y_2$). There is $g_0\in\Q_2$ with $g_0^3=c$: $72=2^3\cdot9$ and cubing is bijective on $\Z_2^\times$, and $-8=(-2)^3$. On the Kummer
cover $\xi^3=x$ put $\tilde\iota(\xi)=1/(g_0\xi)$ and $\tilde G\colon y(\xi)\mapsto\xi^{-3}y(\tilde\iota\xi)$. Then $\tilde\iota^2=1$, $\tilde G^2=c$, $\tilde G$ extends $G$,
and $\tilde G$ maps the solutions of the form $\xi^{-1}f(\xi^3)$ to solutions of the form $\xi^{-2}f(\xi^3)$ and back. Each of these spaces is a line,
because $P_u\cong\mathcal K_{1/3}\oplus\mathcal K_{2/3}$. So $\tilde Gy_1=\alpha y_2$, $\tilde Gy_2=\beta y_1$ with $\alpha\beta=c$, and $y_w\circ\iota=y_w$. Being analytic on $\tilde{\mathcal A}$
and $\iota$-invariant, $y_w$ is an analytic function of $t$ on $D$, also at $t_1,t_2$. This is \textup{(S3)(c)}.

(ii) Near a fixed point choose a coordinate $q$ with $\iota^*q=-q$. Since $L_v$ has exponents $0,\frac12,1$ at $t_i$, $\iota$ acts on the local
horizontal sections of $N$ with eigenvalues $+1,+1,-1$, and the $\iota$-invariant sections of $N$ form the logarithmic lattice
$E^\flat=\cO n_++\cO n_+'+\cO q\,n_-$ of $P_v$ at $t_i$, with residue eigenvalues $0,0,\frac12$; it lies in $\cE$, and the $\iota$-invariant part of the
de Rham complex of $N$ is $E^\flat\to E^\flat\otimes\Omega^1+\nabla E^\flat$. By Lemma~\ref{lem:A-factL},
$\mathbb H^*(D,C(0))=H^*_{\dR}(\tilde{\mathcal A},N)^\iota$. Now $H^0_{\dR}(\tilde{\mathcal A},N)=K\tilde w$ and $H^1_{\dR}(\tilde{\mathcal A},N)=K\tilde w\frac{dx}x$. By (i) the
functional dual to $\tilde w$ is $\iota$-invariant, so $\tilde w$ is, while $\iota^*\frac{dx}x=-\frac{dx}x$. Hence $\mathbb H^0(D,C(0))=Kw$ with $w$ a section of
$E^\flat\subset\cE$ killed by $\theta$, and $\mathbb H^1(D,C(0))=0$. This is \textup{(S3)(a)}, \textup{(b)}.
\end{proof}

\emph{The row $\gamma$.} Here $t_0=1$, $\rho_2=\max(\frac12,2^{-3/4})=2^{-3/4}$ and $R=2^{-1/2}$, so Theorem~\ref{thm:A-S} gives $V$ on $|n|<\sqrt2$ with
$\det V=\kappa$, since $-c_0=1$.

\emph{The row $\delta$.} Let $\delta'(n)=(-1)^n\delta(n)$. It satisfies \eqref{eq:sym-rec} with $\beta$ replaced by $-\beta$ and the same $c_0=-81$; its
module is the pull-back of $P_\delta$ under $\nu(t)=-t$, and its singular points $-t_1,-t_2$ lie at distance $2^{-5/2}$ from $+1$. Theorem~\ref{thm:A-S}
applies to $\delta'$. For \textup{(S1)}: a Frobenius structure for $\delta'$ and the lift $t^2$ is $\nu^*$ of one for $\delta$ and the lift $-t^2$, since
$\nu\circ\sigma_0=(-t^2)\circ\nu$, and one for $-t^2$ follows from Lemma~\ref{lem:A-S1} by the Taylor isomorphism, as $-t^2\equiv t^2\pmod2$. \textup{(S2)}
and \textup{(S3)} for $\delta'$ at $1$ are \textup{(S2)} and \textup{(S3)} for $\delta$ at $-1$, pulled back by $\nu$. Now $\rho_2=2^{-3/4}$ and $R=2^{-1/2}$, as for
$\gamma$, so $V'$ is analytic on $|n|<\sqrt2$, with $\det V'=\kappa'81^n$ and $V'(0)=\diag(1,\kappa')$. The rule for $\delta'$ reads
$\delta(2n)=(-1)^n\bigl(P_0'\delta(n)-Q_0'\delta(n-1)\bigr)$ and $\delta(2n-1)=(-1)^n\bigl(-P_{-1}'\delta(n)+Q_{-1}'\delta(n-1)\bigr)$, so
$\Omega=\diag(1,-1)\,V'\diag(1,-1)$. (With the lift $t^2$ for $\delta$ itself one gets $\rho_2=2^{-1/2}$, $R=\frac12$ and
one series of radius $1$ on each class, because the preimages of $-1$ under $t^2$ are near $\pm\sqrt{-1}$, at distance $2^{-1/2}$ from $1$.)

\emph{The sign.} $\kappa=1$ for $\gamma$ and $\kappa'=1$ for $\delta'$. By $j$, the solution $y_0$ of $L_v$ at $t=0$ is $\Delta_u$ times the square of the
solution of $L_u$ at $x=0$, and the solution at $t=\infty$ is in the same way the square of the analytic solution of $L_u$ at $x=r_1$. So
$\fz=c_u(0)^2$ and $\finf=c_u(r_1)^2$, where $c_u(\cdot)$ is the Frobenius eigenvalue of row $u$ on its analytic solution at that point; these constants
do not depend on the lift fixing the point, so they are the same for $\delta$ and $\delta'$. The determinant argument at the end of the proof of
Theorem~\ref{thm:A-S}, for the row $u$ on the closed disc $\{|x|\le1\}$, over which its Frobenius structure extends by Lemma~\ref{lem:frame}
(the discs of $0$ and of $r_1$ each contain one singular point), gives $c_u(0)^2=c_u(r_1)^2$. Hence $\kappa=\kappa'=1$, and
the determinants are $1$ for $\gamma$ and $81^n$ for $\delta$. This proves parts (2) and (3) of Theorem~\ref{thm:cgd2}. \qed

\subsection{What is quoted, and what was checked by computer}\label{app:quoted}
Quoted, besides results of this paper: Kiehl's theorem that coherent sheaves on products of open discs or annuli with a closed disc have no
higher cohomology; the open mapping theorem for Fr\'echet spaces over $\Q_2$. GAGA for line bundles on the projective line over a
Tate algebra is the computation in \S\ref{ssec:quoted}. From this paper: Theorem~\ref{thm:frob}(1) at $p=2$; Lemma~\ref{lem:frame} at $p=2$ on $D_0$, $D_\infty$ and, for the rows $F$ and $A$, on
the disc of $r_1$ (hence Quoted results~\ref{q:transfer} and~\ref{q:robba} at $p=2$, as in \S\ref{ssec:R2}); Lemma~\ref{lem:frob-ct}; the Taylor
isomorphism of \S\ref{ssec:module}; Proposition~\ref{prop:clausen}. Checked by computer, in exact arithmetic (\S\ref{ssec:numerics-p2}):
the operator identity of Lemma~\ref{lem:A-cubic} and the two changes of variable of \textup{(S2)}; the
generating-function identity of Proposition~\ref{prop:clausen} for both pairs and the norms in Lemma~\ref{lem:A-G1}; the
residue eigenvalues at $t_i$, the identity for $G$, the global sections in Lemma~\ref{lem:A-C-disc}(ii). A numerical test of
Lemma~\ref{lem:A-S3}(i), not a proof: one combination of the three power series solutions of $L_\gamma$ at $1$ and of $L_\delta$ at $-1$ has coefficients of
valuation at least $-6$ up to order $200$, while a generic one has valuation about $-3.46k$ (computed).

% ======================================================================
\section{The crystalline Frobenius of a Weierstrass family}\label{app:crys}
% ======================================================================

This appendix proves Proposition~\ref{q:crys}. The method is that of Monsky and Washnitzer \cite{MW}: a lift of Frobenius to
the weak completion of the ring of the affine curve, and the reduction of forms to $\omega$ and $x\omega$. The only input from
crystalline cohomology is Quoted result~\ref{q:cris-lift}.

\subsection{Setting}\label{ssec:B-setting}
Throughout, $p$ is odd and $R$ is a smooth $\Zp$-algebra of finite type, generated by $u_1,\dots,u_l$, with $\Omega^1_{R/\Zp}=R\,du$
free of rank one for some $u\in R$ ($u=t$ for $A$ and $u=x$ for $B$ in Proposition~\ref{q:crys}). Let $R_{\le d}$ be the image of the polynomials of degree at most $d$ in the $u_i$ with coefficients in $\Zp$, $\hat R$
the $p$-adic completion, and
\[
  R^\dagger=\Bigl\{\sum_{k\ge0}p^kq_k:\ q_k\in R_{\le c(k+1)}\ \text{for some }c\Bigr\}\subset\hat R
\]
the weak completion. Let $\sigma$ be an endomorphism of $R^\dagger$ that lifts the Frobenius of $R/p$; it extends to $\hat R$. On $\hat R_\Q$
we use the norm $|a|=p^{-v(a)}$, $v(a)=\sup\{v:a\in p^v\hat R\}$; it is submultiplicative, $\hat R$ being $p$-adically separated and torsion-free.

Let $W\subset\PP^2_R$ be the curve $f=y^2+a_1xy+a_3y-x^3-a_2x^2-a_4x-a_6=0$, $a_i\in R_{\le d_0}$, with unit discriminant;
$\omega=dx/f_y$, $\eta=x\omega$, $H=H^1_\dR(W/R)=R\omega\oplus R\eta$ (Lemma~\ref{lem:free}), $H_{\hat R}=H\otimes\hat R$. Let $U=W\smallsetminus\infty$,
with ring $C=R[x,y]/(f)$. It is free over $R$ on $b_{2i}=x^i$ and $b_{2i+3}=x^iy$ ($i\ge0$), so the indices are $n\in\{0,2,3,4,\dots\}$.
As $U$ is smooth over $R$ there are $\lambda_0,\mu_0\in C$ with $\lambda_0f_x+\mu_0f_y=1$; then $\Omega^1_{C/R}=C\omega$ with
$\omega=\mu_0\,dx-\lambda_0\,dy$, and $dg=\delta(g)\,\omega$ with $\delta(g)=g_xf_y-g_yf_x$, which is well defined on $C$ because
$\delta(fh)\in fC$. Let $C^\dagger\subset\hat C$ be the weak completion of $C$ for the generators $u_1,\dots,u_l,x,y$, and $C_{\le d}$ as for $R$. Then
$R^\dagger\subset C^\dagger$, as $R_{\le d}\subset C_{\le d}$, and $\sigma(R)\subset R^\dagger$. Since $f_x,f_y\in C_{\le d_0+2}$, $\delta$ raises the degree by at most
$d_0+2$; so $d\bigl(\sum_kp^kq_k\bigr)=\sum_kp^k\delta(q_k)\,\omega$ converges and $d$ maps $C^\dagger$ into $C^\dagger\omega$. The
class $a\omega+b\eta$ of $H$ restricts on $U$ to the class of $(a+bx)\omega$ in $\Omega^1_{C/R}/dC$: the two complexes in the proof of
Lemma~\ref{lem:free} agree on $U$.

\begin{quoted}[crystalline cohomology of a lift]\label{q:cris-lift}
Let $W_0=W\otimes\Fp$ over $R/p$.
\begin{enumerate}
\item $H^1_{\mathrm{cris}}(W_0/\hat R)=H_{\hat R}$, and modulo $p$ this identification is $H/pH=H^1_\dR(W_0/(R/p))$.
\item The absolute Frobenius of $W_0$, over $\sigma$, induces a $\sigma$-semilinear endomorphism $\varphi_{\mathrm{cris}}$ of $H_{\hat R}$, which
modulo $p$ is the pull-back by the absolute Frobenius of $W_0$ on $H^1_\dR(W_0/(R/p))$. Its linearisation $F\colon\sigma^*H_{\hat R}\to H_{\hat R}$
is the \emph{crystalline Frobenius} of the reduction of $W$ for $\sigma$.
\item If $F_U$ is a $\sigma$-semilinear ring endomorphism of $\hat C$ that reduces modulo $p$ to $c\mapsto c^p$, then for every $c\in H_{\hat R}$
the restriction of $\varphi_{\mathrm{cris}}(c)$ to $U$ is the class of $F_U^*(c|_U)$ in $\hat\Omega^1_{\hat C/\hat R}/d\hat C$.
\end{enumerate}
\end{quoted}

Quoted result~\ref{q:cris-lift} is assembled from the statements cited below, not quoted from one source. Part (1) is the comparison of
crystalline with de Rham cohomology for a proper smooth lift over the $p$-adically complete, $p$-torsion-free Noetherian base $\hat R$
with the divided powers of $(p)$ \cite[Tag~07MZ]{Stacks}. Its reduction modulo $p$ uses the comparison over
$R/p$, where $W_0$ is a lift of itself \cite[Tag~07MW]{Stacks}, and the base change map \cite[Tags~07MS, 07MU]{Stacks}. Tag~07MU asks
that $p$ be nilpotent on the base, so it is applied over each $R/p^e$ and passed to $\hat R$ by the limit of \cite[Tag~07MV]{Stacks}.
The reduction is $H/pH$ because $H^1_\dR(W/R)$ and $H^2_\dR(W/R)$ are free. Part (2) is the functoriality of crystalline cohomology for
the divided-power morphism given by $\sigma$ and the absolute Frobenius \cite[Situation~60.26.1, Tag~07N2]{Stacks}. Its description
modulo $p$ uses in addition that the comparison over $R/p$ is functorial for the absolute Frobenius of $W_0$, an endomorphism of the
lift $W_0$ of itself. On affine opens this follows from (a)--(c) below, with $R/p$ in place of $\hat R$ and the zero ideal in place of
$p\hat R$; we quote the global statement. Part (3) is the functoriality of the comparison isomorphism for a morphism of smooth formal
lifts, applied to $\operatorname{Spf}\hat C$ and $F_U$, together with its compatibility with restriction from $W$ to $U$. The affine
comparison is \cite[Tag~07LH]{Stacks}, but we have not found (3) stated there in this form; the argument below reduces it to
compatibilities that we have not found stated there either. In \cite{Stacks}, Tags~07MU, 07MW and~07MZ are remarks whose proofs are
sketched. The general reference for (1) is \cite[\S7]{BerthelotOgus}; we have not checked its statement numbers.

\emph{On part (3).} Most of (3) can be derived from the constructions in \cite{Stacks}, as follows. Write $C_0=C/p$, so that
$U_0=\operatorname{Spec}C_0$, and give $p\hat R$ the divided powers $\gamma$ of~$p$; since $p$ is nilpotent in $C_0$, this is
\cite[Situation~60.5.1, Tag~07MD]{Stacks}. Choose a polynomial ring $\mathcal P=\hat R[T_1,\dots,T_N]$ with a surjection $\mathcal P\to C_0$,
and let $D$ and $D(\ell)$ be the $p$-adic completions of the divided-power envelopes, relative to $(\hat R,p\hat R,\gamma)$, of the kernels of
$\mathcal P\to C_0$ and of $\mathcal P^{\otimes(\ell+1)}\to C_0$ (tensor products over $\hat R$) \cite[\S60.17, Tag~07J7]{Stacks}. Each has a
divided-power ideal with quotient $C_0$. Let $\Psi\colon\mathcal P\to\mathcal P$ act as $\sigma$ on coefficients, with $\Psi(T_i)=T_i^p$. Then
$\Psi^{\otimes(\ell+1)}(q)\equiv q^p$ modulo $p$, and $p$ lies in each kernel, so $\Psi^{\otimes(\ell+1)}$ maps each kernel into itself. Since
$\sigma(p^nc^n/n!)=p^n\sigma(c)^n/n!$, $\sigma$ is a divided-power endomorphism of $(\hat R,p\hat R,\gamma)$. Regard $D(\ell)$ as a divided-power
algebra over $\hat R$ through $\sigma$. The universal property of the envelope and the completeness of $D(\ell)$ then give a unique
$\sigma$-semilinear divided-power endomorphism of $D(\ell)$ extending $\Psi^{\otimes(\ell+1)}$. By uniqueness these endomorphisms commute with
the maps $D(\ell)\to D(\ell')$, and they act on $\hat\Omega^i_{D(\ell)}$ compatibly with $d$. Give $\hat C$ the divided powers of $p\hat C$,
and let $\hat\Omega^\bullet_{\hat C/\hat R}=\hat C\otimes_C\Omega^\bullet_{C/R}$, the $p$-adic completion of the de Rham complex of
$C\otimes_R\hat R$ over $\hat R$. The relations $d(\gamma_n(pc))=\gamma_{n-1}(pc)\,d(pc)$ already hold there, so this is the divided-power de Rham
complex of $\hat C$. Finally, $\hat C$ and the completed divided-power polynomial algebras over it have no $p$-torsion. So a ring
homomorphism into one of them from a divided-power ring, mapping the divided-power ideal into the divided-power ideal, is a
divided-power homomorphism.

(a) By \cite[Tag~07LG]{Stacks}, $\hat\Omega^\bullet_D$ computes $R\Gamma(\mathrm{Cris}(U_0/\hat R),\cO)$. The identification is made through the
double complex $\hat\Omega^i_{D(\ell)}$ and the maps $D\to D(\ell)$, with \cite[Tag~07JN]{Stacks} for the column $i=0$. The maps induced
by $\Psi$ commute with all of these. On the crystalline side, the pair formed by $\sigma$ and the absolute Frobenius of $U_0$ induces, by
definition, the Frobenius of $H^1_{\mathrm{cris}}(U_0/\hat R)$. Hence the identification carries it to $\Psi^*$ on $H^1(\hat\Omega^\bullet_D)$,
provided the identification of Tag~07JN commutes with pull-back along this pair.

(b) Choose $\tilde T_i\in\hat C$ lifting the images of the $T_i$ in $C_0$. Then $T_i\mapsto\tilde T_i$ extends to a map $\chi\colon D\to\hat C$ of
divided-power $\hat R$-algebras compatible with the maps to $C_0$. Apply \cite[Tag~07LH]{Stacks} with $P'=C\otimes_R\hat R$, which is smooth
over $\hat R$ with $P'/pP'=C_0$. The divided powers $\gamma$ extend to $pP'$, so the envelope of $pP'$ relative to $\gamma$ is $P'$ itself,
with completion $\hat C$. The proof of Tag~07LH compares $D$ and $\hat C$ through divided-power $\hat R$-algebra maps $D\to\hat C$ and
$\hat C\to D$ over $C_0$, from \cite[Lemma~60.17.5]{Stacks}, and shows that they induce inverse isomorphisms on cohomology. So the
identification of $H^*(\hat\Omega^\bullet_D)$ with $H^*(\hat\Omega^\bullet_{\hat C/\hat R})$ is induced by one such map. By (c), with $\tau=\mathrm{id}$,
every such map induces it, and $\chi$ in particular.

(c) Let $\tau$ be $\mathrm{id}$ or $\sigma$, and let $\chi_1,\chi_2\colon D\to\hat C$ be $\tau$-semilinear divided-power maps that induce the same
map $D\to C_0$. Then $\chi_1$ and $\chi_2$ induce the same map from $H^*(\hat\Omega^\bullet_D)$ to $H^*(\hat\Omega^\bullet_{\hat C/\hat R})$. Indeed,
let $\hat C\langle\Xi\rangle$ be the $p$-adically completed divided-power polynomial algebra over $\hat C$ in $\Xi_1,\dots,\Xi_N$. Let
$\tilde\chi\colon D\to\hat C\langle\Xi\rangle$ act as $\tau$ on coefficients, with $\tilde\chi(T_i)=\chi_1(T_i)+\Xi_i$. It exists by the same universal
property, with $\tau$ in place of $\sigma$, since $\mathcal P\to\hat C\langle\Xi\rangle\to C_0$ is the map induced by $\chi_1$. Put
$\varsigma_i=\chi_2(T_i)-\chi_1(T_i)\in p\hat C$. Let $\mathrm{ev}_0$ and $\mathrm{ev}_\varsigma$ be the $\hat C$-algebra maps $\hat C\langle\Xi\rangle\to\hat C$ that send
$\Xi_i^{[n]}$ to $0$ and to $\varsigma_i^{[n]}\in p\hat C$; they are $p$-adically continuous, so they are defined on the completion. Then
$\chi_1=\mathrm{ev}_0\circ\tilde\chi$ and $\chi_2=\mathrm{ev}_\varsigma\circ\tilde\chi$: in each case both sides agree on the $T_i$ and on $\hat R$, hence,
being divided-power maps, on the envelope, and by $p$-adic continuity on $D$. Both $\mathrm{ev}_0$ and $\mathrm{ev}_\varsigma$ are left inverses of
the inclusion $\hat C\to\hat C\langle\Xi\rangle$. That inclusion induces a quasi-isomorphism of completed de Rham complexes over $\hat R$
\cite[Tag~07LD]{Stacks}, so $\mathrm{ev}_0$ and $\mathrm{ev}_\varsigma$ induce the same map on cohomology.

Apply (c), with $\tau=\sigma$, to $\chi_1=F_U\circ\chi$ and $\chi_2=\chi\circ\Psi$. Both induce the map $D\to C_0\xrightarrow{\ c\mapsto c^p\ }C_0$, so
$\chi$ carries $\Psi^*$ to $F_U^*$ on cohomology. With (a), this proves (3) for the cohomology of $U_0$, with the identification of
Tag~07LH. The argument uses three compatibilities that we have not found stated in \cite{Stacks} and do not prove; each is a naturality
of a construction there.
\begin{enumerate}
\item[(i)] The identification of Tag~07JN commutes with pull-back along the pair formed by $\sigma$ and the absolute Frobenius of $U_0$, as
used in (a).
\item[(ii)] Under (1) and the identification of Tag~07LH for $U_0$ over $\hat R$, restriction from $W_0$ to $U_0$ corresponds to
$r_1\omega+r_2\eta\mapsto(r_1+r_2x)\,\omega$ ($r_1,r_2\in\hat R$). In \cite{Stacks} the comparison is sketched Zariski-locally over $R/p^e$
(Tag~07MW) and passed to $\hat R$ by a limit (Tags~07MV and~07MZ); so (ii) includes that the identification of Tag~07LH over $\hat R$ is
the limit of those over the $R/p^e$.
\item[(iii)] Restriction $H^1_{\mathrm{cris}}(W_0/\hat R)\to H^1_{\mathrm{cris}}(U_0/\hat R)$ commutes with the Frobenius pull-backs. This is a case of the
functoriality of the crystalline topos \cite[Tags~07IC, 07IK]{Stacks}, for the commutative square formed by $U_0\subset W_0$ and the
absolute Frobenius maps over $\sigma$.
\end{enumerate}
So (3) remains a quoted result, resting on (i)--(iii).

\begin{theorem}\label{thm:app-crys}
Let $\Phi$ be the matrix of $F$ in the basis $(\omega,\eta)$, with the coordinates of $F(\sigma^*\omega)$ and $F(\sigma^*\eta)$ as columns.
\begin{enumerate}
\item $\Phi$ has entries in $R^\dagger$.
\item $F$ is horizontal for the Gauss--Manin connection.
\item $\det\Phi=p$.
\item $F(\sigma^*\omega)\in pH_{\hat R}$.
\end{enumerate}
So $F$ restricts to a Frobenius structure on $H\otimes R^\dagger_\Q$ for $\sigma$ that maps $\sigma^*(H\otimes R^\dagger)$ into $H\otimes R^\dagger$ and
$\sigma^*\omega$ into $p\,H\otimes R^\dagger$.
\end{theorem}

The last sentence follows from (1)--(4), as $pR^\dagger=p\hat R\cap R^\dagger$. The proof occupies the rest of the appendix.

\subsection{Expansions at infinity}\label{ssec:B-infinity}

\begin{lemma}\label{lem:app-K}
Let $\Lambda=\Z[a_1,\dots,a_6]$, graded by giving $a_i$ the weight $i$, and $C_\Lambda=\Lambda[x,y]/(f)$, with $\omega=dx/f_y$.
\begin{enumerate}
\item Put $z=-x/y$. In $\Lambda((z))$, $x=z^{-2}-a_1z^{-1}-a_2+\cdots$, $y=-z^{-3}+\cdots$ and $\omega=(1+a_1z+\cdots)\,dz$, and the
coefficient of $z^k$ in $x$, $y$, resp.\ of $z^k\,dz$ in $\omega$, is homogeneous of weight $k+2$, $k+3$, resp.\ $k$. Hence
$b_n=\pm z^{-n}(1+O(z))$, and the coefficient of $z^{-j}$ in $b_n$ has weight $n-j$. An element $\sum_{j\le n}h_jb_j$ of
$C_\Lambda$ with $h_n\ne0$ has a pole of order exactly $n$; in particular $C_\Lambda\to\Lambda((z))$ is injective. Moreover
$x\omega=(z^{-2}+0\cdot z^{-1}+\cdots)\,dz$.
\item Let $n\ge2$ and $m_n=\operatorname{lcm}(1,\dots,n-1)$. Then
\[
  m_n\,b_n\,\omega=\alpha_n\,\omega+\beta_n\,x\omega+dg_n,\qquad g_n=\sum_{2\le j\le n-1}\gamma_{n,j}\,b_j,
\]
with $\alpha_n,\beta_n,\gamma_{n,j}\in\Lambda$ homogeneous of weights $n$, $n-2$, $n-1-j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \cite[\S IV.1]{Silverman}, $w=-1/y$ is the unique solution in $z^3\Lambda[[z]]$ of
$w=z^3+a_1zw+a_2z^2w+a_3w^2+a_4zw^2+a_6w^3$, $x=z/w$, $y=-1/w$, and $\omega$ has an expansion in $\Lambda[[z]]\,dz$ with
constant term $1$. Give $z$ the weight $-1$ and $w$ the weight $-3$: every term of the equation has weight $-3$, so the
successive approximations, and $w$, are homogeneous of weight $-3$. Hence $x$, $y$ and $\omega$ are homogeneous of weights $2$, $3$
and $-1$, which is the statement on coefficients, and $b_n$ is homogeneous of weight $n$. The leading terms of the $b_n$ are
$\pm z^{-n}$ with distinct $n$, which gives the statement on pole orders. The two leading coefficients of $x\omega$ are $1$ and
$-a_1+a_1=0$.

(2) Write $b_n\omega=\sum_{k\ge-n}c_kz^k\,dz$; then $c_k\in\Lambda$ has weight $n+k$. Choose $\gamma_j$ for $j=n-1,n-2,\dots,2$ by
\[
  \gamma_j=\pm\Bigl(\frac{c_{-j-1}}{-j}-[z^{-j}]\sum_{j<i\le n-1}\gamma_ib_i\Bigr),
\]
the sign being that of the leading term of $b_j$, so that $g=\sum_j\gamma_jb_j$ has the coefficient $c_{-k-1}/(-k)$ at $z^{-k}$ for
$2\le k\le n-1$. Each step divides by one $j\le n-1$ only, so by induction $\gamma_j\in\operatorname{lcm}(j,\dots,n-1)^{-1}\Lambda\subset m_n^{-1}\Lambda$, and
$\gamma_j$ has weight $n-1-j$. The element $h=b_n-\delta(g)$ of $C_\Lambda\otimes\Q$ satisfies $h\omega=b_n\omega-dg$, which has no term
$z^k\,dz$ with $k\le-3$. As $\omega$ is a unit times $dz$, $h$ has a pole of order at most $2$, so $h=\alpha+\beta x$ with $\alpha,\beta\in m_n^{-1}\Lambda$
by (1) (there is no $b_1$). Multiply by $m_n$. Over $\Lambda$ the curve is not smooth, so here $dg$ is read in $\Q\otimes\Lambda((z))\,dz$,
where $dx=f_y\omega$ and $dy=-f_x\omega$ hold; there $m_nb_n-\alpha_n-\beta_nx-\delta(g_n)$ has expansion $0$, so it is $0$ in $C_\Lambda$ by the
injectivity in (1), and the identity specialises to $C$.
\end{proof}

No residue theorem is used. Under $\Lambda\to R$ the images of $\alpha_n,\beta_n,\gamma_{n,j}$ lie in $R_{\le d_0n}$, since a polynomial of weight
$w$ in the $a_i$ has degree at most $w$ in them. By (2), $b_n\omega$ has no residue at $\infty$ for any $n$, since $\omega$, $x\omega$ and
exact forms have none.

\subsection{Weak completions}\label{ssec:B-dagger}

\begin{lemma}\label{lem:app-dagger}
\begin{enumerate}
\item An element $\sum_nh_nb_n$ of $\hat C$ \textup{(}$h_n\in\hat R$, $h_n\to0$\textup{)} lies in $C^\dagger$ if and only if there is $c\ge1$ such that
\[
  h_n=\sum_{k\ge n/c-1}p^kq_{k,n}\qquad\text{with }q_{k,n}\in R_{\le c(k+1)},\ \text{for all }n. \tag{D$^\dagger$}
\]
\item If $e_1,\dots,e_r\in C^\dagger$ and $Q_k\in\Zp[X_1,\dots,X_r]$ have degree at most $c'(k+1)$, then $\sum_kp^kQ_k(e_1,\dots,e_r)$
converges in $\hat C$ to an element of $C^\dagger$; the same holds with $R$ in place of $C$. In particular $1+pC^\dagger\subset(C^\dagger)^\times$, and a
homomorphism of $\Zp$-algebras $C\to C^\dagger$ extends uniquely to a $p$-adically continuous endomorphism of $\hat C$, which maps
$C^\dagger$ into $C^\dagger$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If (D$^\dagger$) holds, the element is $\sum_kp^k\sum_{n\le c(k+1)}q_{k,n}b_n$, and $b_n$ has degree at most $n$ in $x,y$; so the inner sum has
degree at most $2c(k+1)$. Conversely, reducing with the equation of $W$, which is homogeneous of weight $6$, writes $x^iy^j$ as a
combination of the $b_n$ with $n\le2i+3j$ and coefficients of weight $2i+3j-n$ in the $a_i$, so in $R_{\le d_0(2i+3j)}$. Hence a polynomial
of degree at most $D$ in the $u_i,x,y$ is $\sum_{n\le3D}q_nb_n$ with $q_n\in R_{\le(1+3d_0)D}$, and an element $\sum_kp^kP_k$ of $C^\dagger$ with
$\deg P_k\le c(k+1)$ satisfies (D$^\dagger$) with the constant $3(1+3d_0)c$.

(2) Write $e_i=\sum_jp^je_{i,j}$ with $\deg e_{i,j}\le c(j+1)$. A monomial of degree $D\le c'(k+1)$ in the $e_i$ expands into terms
$p^{k+j_1+\dots+j_D}e_{i_1,j_1}\cdots e_{i_D,j_D}$ of degree at most $c(j_1+\dots+j_D+D)$. With $K=k+j_1+\dots+j_D$ this is at most
$c(1+c')(K+1)$, and for each $K$ there are finitely many terms. So the sum is $\sum_Kp^K(\text{a polynomial of degree}\le c(1+c')(K+1))$.
For the inverse take $Q_k=(-X)^k$. A homomorphism $\vartheta$ as stated is continuous for the $p$-adic topology, so it extends to $\hat C$;
it maps $\sum_kp^kq_k(u,x,y)$ to $\sum_kp^kq_k(\vartheta u,\vartheta x,\vartheta y)$, which lies in $C^\dagger$ by what was just shown.
\end{proof}

\begin{lemma}\label{lem:app-reduce}
For every $\xi\in C^\dagger\omega$ there are $\alpha,\beta\in R^\dagger_\Q$ and $g\in C^\dagger_\Q$ with $\xi=\alpha\,\omega+\beta\,x\omega+dg$.
\end{lemma}

\begin{proof}
Let $\xi=\sum_nh_nb_n\omega$ with (D$^\dagger$). Put, with $m_0=m_2=1$ and $g_0=g_2=0$,
\[
  \alpha=\sum_n\frac{h_n\alpha_n}{m_n},\qquad\beta=\sum_n\frac{h_n\beta_n}{m_n},\qquad g=\sum_j\Bigl(\sum_{n>j}\frac{h_n\gamma_{n,j}}{m_n}\Bigr)b_j .
\]
A term $p^kq_{k,n}$ of $h_n$ contributes $p^{k-\vp(m_n)}r$ with $r\in R_{\le c(k+1)+d_0n}\subset R_{\le c(1+d_0)(k+1)}$, as $n\le c(k+1)$. Since
$\vp(m_n)\le\log_p n\le\log_p(c(k+1))$, there is $N$ with $k-\vp(m_n)+N\ge k/2$ for all such terms. So $p^N$ times a term is $p^{k''}r$ with $k\le2k''$
and $r\in R_{\le c(1+d_0)(2k''+1)}$, and there are finitely many terms for each $k''$; hence $p^N\alpha,p^N\beta\in R^\dagger$. In the coefficient of $b_j$
in $p^Ng$ one has $j<n\le c(k+1)\le c(2k''+1)$, so $k''\ge j/(2c)-\frac12$, which is (D$^\dagger$) for a larger constant; so $p^Ng\in C^\dagger$ by
Lemma~\ref{lem:app-dagger}(1). The identity holds term by term by Lemma~\ref{lem:app-K}(2), and all the series converge $p$-adically.
\end{proof}

\begin{lemma}\label{lem:app-inj}
If $a,b\in\hat R_\Q$, $g\in\hat C_\Q$ and $(a+bx)\,\omega=dg$, then $a=b=0$.
\end{lemma}

\begin{proof}
Scale so that $a,b\in\hat R$ and $g=\sum_jh_jb_j\in\hat C$. Expand at $\infty$ in the ring of series $\sum_{k\in\Z}c_kz^k$ with $c_k\in\hat R$ and
$c_k\to0$ as $k\to-\infty$. The left side has no term $z^k\,dz$ with $k\le-3$, so $k\,c_{-k}(g)=0$, hence $c_{-k}(g)=0$, for $k\ge2$, since $\hat R$ is
torsion-free. Suppose that $h_j\ne0$ for some $j\ge2$. Let $\nu$ be the largest integer with $h_j\in p^\nu\hat R$ for all $j\ge2$, and $J$ the
largest index with $h_J\notin p^{\nu+1}\hat R$; it exists because $h_j\to0$. By Lemma~\ref{lem:app-K}(1), $c_{-J}(g)\equiv\pm h_J\not\equiv0$ modulo $p^{\nu+1}$, a
contradiction. So $g\in\hat R$, $dg=0$, and $a+bx=0$ in $\hat C$, whence $a=b=0$.
\end{proof}

Modulo $p^k$ the lemma fails, because $d(h^p)\in p\,\hat\Omega^1$; this is why Quoted result~\ref{q:cris-lift}(3) is used over $\hat R$.

\subsection{A lift of Frobenius}\label{ssec:B-lift}

\begin{lemma}\label{lem:app-lift}
There is a $\sigma$-semilinear ring endomorphism $F_C$ of $C^\dagger$, equal to $\sigma$ on $R^\dagger$, with $X=F_C(x)\equiv x^p$ and
$Y=F_C(y)\equiv y^p$ modulo $pC^\dagger$. It extends to $\hat C$ and reduces modulo $p$ to $c\mapsto c^p$.
\end{lemma}

\begin{proof}
Let $f^\sigma$ be $f$ with $\sigma$ applied to the $a_i$, $P=(x^p,y^p)$, and $\lambda'=\lambda_0^\sigma(P)$, $\mu'=\mu_0^\sigma(P)$ in $C^\dagger$. Since
$C^\dagger/p=C/p$, $f^\sigma(P)\equiv f^p=0$, so $f^\sigma(P)=pe_0$ with $e_0\in C^\dagger$, and $u=\lambda'f^\sigma_x(P)+\mu'f^\sigma_y(P)\equiv(\lambda_0f_x+\mu_0f_y)^p=1$ is a
unit of $C^\dagger$ (Lemma~\ref{lem:app-dagger}(2)). For $(X,Y)=P+ps'(\lambda',\mu')$, $f^\sigma(X,Y)=p\bigl(e_0+us'+pc_2s'^2+p^2c_3s'^3\bigr)$ with
$c_2,c_3\in C^\dagger$, the coefficients of $f^\sigma(P+T(\lambda',\mu'))$ as a cubic in $T$. So it suffices to solve
$s'=-E_1-pE_2s'^2-p^2E_3s'^3$ with $E_1=u^{-1}e_0$, $E_2=u^{-1}c_2$, $E_3=u^{-1}c_3$. In a variable $\pi$ the formal solution is
$s'=\sum_k\pi^kq_k(E)$ with $q_0=-E_1$ and $q_k=-E_2\sum_{i+j=k-1}q_iq_j-E_3\sum_{i+j+l=k-2}q_iq_jq_l$, so $\deg q_k\le2k+1$ by induction. By
Lemma~\ref{lem:app-dagger}(2), $s'=\sum_kp^kq_k(E)$ lies in $C^\dagger$, and it solves the equation. Define $F_C$ on $C$ by $\sigma$ on $R$, $x\mapsto X$,
$y\mapsto Y$, and extend it by Lemma~\ref{lem:app-dagger}(2). It reduces to Frobenius on $R$, $x$ and $y$, hence on $C^\dagger/p=C/p$.
\end{proof}

On relative forms put $F_C^*(h\,dg)=F_C(h)\,d(F_Cg)$; so $F_C^*\omega=F_C(\mu_0)\,dX-F_C(\lambda_0)\,dY=\bigl(F_C(\mu_0)\delta(X)-F_C(\lambda_0)\delta(Y)\bigr)\omega$
lies in $C^\dagger\omega$, and $F_C^*\circ d=d\circ F_C$. Its extension to $\hat C$ is the pull-back $F_U^*$ of Quoted result~\ref{q:cris-lift}(3) for
$F_U=\hat F_C$.

\subsection{Proof of Theorem~\ref{thm:app-crys}}\label{ssec:B-proof}

\emph{(1)} Let $\xi\in\{\omega,x\omega\}$ be the restriction of $c\in\{\omega,\eta\}$. By Lemma~\ref{lem:app-reduce}, $F_C^*\xi=\alpha\omega+\beta x\omega+dg$ with
$\alpha,\beta\in R^\dagger_\Q$ and $g\in C^\dagger_\Q$. Write $\varphi_{\mathrm{cris}}(c)=\alpha'\omega+\beta'\eta$ with $\alpha',\beta'\in\hat R$. By Quoted
result~\ref{q:cris-lift}(3), $(\alpha'+\beta'x)\omega-F_C^*\xi\in d\hat C$, so $((\alpha'-\alpha)+(\beta'-\beta)x)\,\omega\in d\hat C_\Q$, and $\alpha'=\alpha$,
$\beta'=\beta$ by Lemma~\ref{lem:app-inj}. So the entries of $\Phi$ lie in $R^\dagger_\Q\cap\hat R$, which is $R^\dagger$: if $p^kh\in R^\dagger$ with $h\in\hat R$ and
$k\ge1$, then $p^kh\in p\hat R\cap R^\dagger=pR^\dagger$, since $R^\dagger/p=R/p=\hat R/p$, and $p^{k-1}h\in R^\dagger$ as $R^\dagger$ is torsion-free; induct on $k$.

\emph{(2)} The Gauss--Manin connection is given by the construction of Katz and Oda \cite{KatzOda}, for $X\to S$ smooth with $S$ smooth over a
base $T$ (here $T=\operatorname{Spec}\Zp$ and $S=\operatorname{Spec}R$), on $W$ and on $U$ compatibly; the construction is functorial for the open
immersion $U\subset W$, so the restriction $H\to\Omega^1_{C/R}/dC$ is horizontal. On $U$
it reads as follows. As $\Omega^2_{R/\Zp}=0$ and $\Omega^2_{C/R}=0$, the absolute forms satisfy $\Omega^2_{C/\Zp}=du\wedge\Omega^1_{C/\Zp}$, and
$du\wedge\Omega^1_{C/\Zp}\cong\Omega^1_{C/R}$ by $du\wedge\tilde\beta\mapsto\beta$, the image of $\tilde\beta$. For $\alpha\in\Omega^1_{C/R}$ choose a lift
$\tilde\alpha\in\Omega^1_{C/\Zp}$ and write $d\tilde\alpha=du\wedge\tilde\beta$; then $\nabla_{d/du}[\alpha]=[\beta]$. The same holds over $C^\dagger$, with
$\Omega^\bullet_{C^\dagger/\Zp}=C^\dagger\otimes_C\Omega^\bullet_{C/\Zp}$, the module of continuous differentials, free of finite rank over $C^\dagger$
($\Omega^1_{C/\Zp}$ is an extension of $C\omega$ by $C\,du$), and $d$ extended by continuity; $d$ maps $C^\dagger$ into it because differentiation
raises the degree by a bounded amount, as above. So every $p$-adically continuous ring endomorphism of $C^\dagger$ acts on it and commutes
with $d$, and on $H\otimes R^\dagger_\Q$, which embeds in
$\Omega^1_{C^\dagger_\Q/R^\dagger_\Q}/dC^\dagger_\Q$ by Lemma~\ref{lem:app-inj}. Now $F_C$ acts on $\Omega^\bullet_{C^\dagger/\Zp}$ by
$h\,dg\mapsto F_C(h)\,d(F_Cg)$, commutes with $d$, and maps $du$ to $d\sigma(u)=\sigma(u)'\,du$ with $\sigma(u)'\in R^\dagger$. If $\tilde\alpha$ lifts $\alpha$,
then $F_C^*\tilde\alpha$ lifts $F_C^*\alpha$, and $d(F_C^*\tilde\alpha)=F_C^*(du\wedge\tilde\beta)=du\wedge\sigma(u)'F_C^*\tilde\beta$. Hence
$\nabla_{d/du}(F_C^*[\alpha])=\sigma(u)'\,F_C^*(\nabla_{d/du}[\alpha])$, which is horizontality; by (1) it holds for $F$ on $H\otimes R^\dagger_\Q$, hence on
$H_{\hat R}$.

\emph{(3)} Let $\mathcal E_\rho$, for $\rho<1$, be the ring of series $\sum_{k\in\Z}c_kz^k$ with $c_k\in\hat R_\Q$ and $|c_k|r^k\to0$ as $|k|\to\infty$ for every
$r\in(\rho,1)$, with the norms $|h|_r=\sup_k|c_k|r^k$, which are submultiplicative, and let $\Res$ be the coefficient of $z^{-1}dz$. A form
in $\mathcal E_\rho\,dz$ with residue $0$ has a primitive in $\mathcal E_\rho$, and exact forms have residue $0$. An element $\sum_kp^kq_k$ of $C^\dagger$ with
$q_k\in C_{\le c(k+1)}$ has an expansion $\iota(h)$ in $\mathcal E_\rho$ for $\rho=p^{-1/(3c)}$, because $q_k$ has a pole of order at most $3c(k+1)$ and
integral coefficients, so that $|\iota(p^kq_k)|_r\le p^{-k}r^{-3c(k+1)}$. This gives a ring homomorphism $\iota$ from $C^\dagger$ to the union
$\mathcal E^\dagger$ of the $\mathcal E_\rho$. It is well defined: $\mathcal E_\rho$ is complete for the family of norms $|\cdot|_r$, and $\iota$ is the
restriction of the coefficientwise expansion $\hat C\to\prod_k\hat Rz^k$ (Lemma~\ref{lem:app-K}(1) over $R$), whose coefficient maps are
$p$-adically continuous of norm at most $1$, so $\iota$ does not depend on the representation $\sum_kp^kq_k$. It satisfies with $\iota(dh)=d\,\iota(h)$, and $\Res\iota(\xi)=0$ for every $\xi\in C^\dagger_\Q\omega$, by the remark after
Lemma~\ref{lem:app-K} and continuity. For $\xi,\xi'\in C^\dagger_\Q\omega$ put
\[
  \langle\xi,\xi'\rangle=\Res\bigl(G\,\iota(\xi')\bigr),\qquad dG=\iota(\xi).
\]
This does not depend on the constant in $G$, and it vanishes when $\xi=dh$ with $h\in C^\dagger_\Q$ (take $G=\iota(h)$; then $G\iota(\xi')=\iota(h\xi')$) or
when $\xi'=dk$ (as $\Res(G\,d\iota(k))=-\Res(\iota(k)\,dG)=-\Res\iota(k\xi)$). So it is an alternating form on $\Omega^1_{C^\dagger_\Q/R^\dagger_\Q}/dC^\dagger_\Q$,
alternating because $\Res(G\,dG)=0$. By Lemma~\ref{lem:app-K}(1), $G=z+O(z^2)$ for $\xi=\omega$, and $\langle\omega,x\omega\rangle=1$.

Let $\iota(X)=\iota(x)^p(1+\varepsilon_X)$ and $\iota(Y)=\iota(y)^p(1+\varepsilon_Y)$, so $\varepsilon_X=p\,\iota(s'\lambda')\iota(x)^{-p}$ and
$\varepsilon_Y=p\,\iota(s'\mu')\iota(y)^{-p}$. Since $|\iota(y)^{-1}|_r\le r^3$, $|\iota(x)^{-1}|_r\le r^2$, and $|\iota(h)|_r\le\sup_kp^{-k}r^{-3c(k+1)}$ for
$h\in C^\dagger$ as above, there is $r_0<1$ with $|\varepsilon_X|_r,|\varepsilon_Y|_r\le p^{-1/2}$ for $r_0<r<1$. Then $\zeta=-\iota(X)/\iota(Y)=z^pv$ with
$v=(1+\varepsilon_X)/(1+\varepsilon_Y)$ and $|v-1|_r\le p^{-1/2}$ (as $p$ is odd, $(-x/y)^p=-x^p/y^p$). Since $|\zeta^k|_r=r^{pk}$ for all $k\in\Z$ and
$|\sigma(c)|\le|c|$, the formula $\psi\bigl(\sum_kc_kz^k\bigr)=\sum_k\sigma(c_k)\zeta^k$ defines a continuous $\sigma$-semilinear ring homomorphism
$\psi\colon\mathcal E_{\rho}\to\mathcal E_{\max(r_0,\rho^{1/p})}$. On forms put $\psi^*(h\,dz)=\psi(h)\,d\zeta$, so that $\psi^*\circ d=d\circ\psi$.

\emph{Claim: $\iota\circ F_C=\psi\circ\iota$ on $C^\dagger$.} Both sides are $\sigma$-semilinear ring homomorphisms, and both commute with the sums
$\sum_kp^kq_k$ defining elements of $C^\dagger$ (for $F_C$ by its construction in Lemma~\ref{lem:app-dagger}(2), for $\iota$ and $\psi$ by continuity;
coefficientwise, the $z^l$-coefficient of $\iota F_C(\sum_kp^kq_k)$ is $\sum_kp^k$ times that of $\iota F_C(q_k)$, and likewise for $\psi\circ\iota$), so
it suffices to compare them on $R^\dagger$, where both are $\sigma$, and on $x$ and $y$. Let $w'=-1/\iota(Y)$. As $f^\sigma(X,Y)=0$ and $X=\zeta/w'$,
$w'$ is a fixed point of $T(V)=\zeta^3+\sigma(a_1)\zeta V+\sigma(a_2)\zeta^2V+\sigma(a_3)V^2+\sigma(a_4)\zeta V^2+\sigma(a_6)V^3$, and so is $w^\sigma(\zeta)$,
the series of the proof of Lemma~\ref{lem:app-K}(1) with $\sigma$ applied to its coefficients and $\zeta$ substituted. Both have $|\cdot|_r\le r^{3p}$, and
on that set $|T(V)-T(V')|_r\le r^p|V-V'|_r$; so $w'=w^\sigma(\zeta)$. Hence $\iota(Y)=-1/w^\sigma(\zeta)=\psi(\iota(y))$ and
$\iota(X)=-\zeta\,\iota(Y)=\psi(-z\,\iota(y))=\psi(\iota(x))$. By the claim and $\iota\circ d=d\circ\iota$, $\iota(F_C^*\xi)=\psi^*(\iota(\xi))$ for $\xi\in C^\dagger\omega$.

\emph{Residues.} For a form $\nu$ in $\mathcal E_\rho\,dz$, $\Res\psi^*(\nu)=p\,\sigma(\Res\nu)$: write $\nu=c\,dz/z+dg$; then $\psi^*(dg)=d\psi(g)$ has
no residue, and $\psi^*(dz/z)=d\zeta/\zeta=p\,dz/z+d\log v$, where $\log v$ converges in $\mathcal E^\dagger$ because $|v-1|_r\le p^{-1/2}$.

\emph{Conclusion.} Let $\xi,\xi'\in\{\omega,x\omega\}$, let $G_\xi\in\mathcal E^\dagger$ with $dG_\xi=\iota(\xi)$, and let $c,c'$ be the classes of $H$ that restrict
to $\xi,\xi'$. By (1) and Lemma~\ref{lem:app-reduce}, $F(\sigma^*c)$ and $F(\sigma^*c')$ restrict to the classes of $F_C^*\xi$ and $F_C^*\xi'$. Since
$d\psi(G_\xi)=\psi^*\iota(\xi)=\iota(F_C^*\xi)$,
\[
  \langle F_C^*\xi,F_C^*\xi'\rangle=\Res\bigl(\psi(G_\xi)\,\psi^*\iota(\xi')\bigr)=\Res\psi^*\bigl(G_\xi\,\iota(\xi')\bigr)=p\,\sigma\langle\xi,\xi'\rangle .
\]
The form is $R^\dagger_\Q$-bilinear, with values in $\hat R_\Q$, and alternating, and $\langle\omega,x\omega\rangle=1$; so $\langle F_C^*\omega,F_C^*(x\omega)\rangle=\det\Phi$, and $\det\Phi=p$.

\emph{(4)} By Quoted result~\ref{q:cris-lift}(1) and~(2), $F(\sigma^*\omega)$ modulo $p$ is the pull-back of the class of the global form $\omega$
by the absolute Frobenius of $W_0$. That is the class of the pulled-back form, which vanishes: the pull-back sends $a\,dg$ to $a^p\,d(g^p)=0$.

Finally, $F$ is a Frobenius structure on $H\otimes R^\dagger_\Q$: by (1) and (2) it is a horizontal $\sigma$-semilinear map there, and by (3) its
linearisation is an isomorphism.

\bibliographystyle{amsplain}
\bibliography{refs}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{AlinquantOsburn}
Brendan Alinquant and Robert Osburn, \emph{On sporadic sequences}, Monatsh.
  Math. \textbf{205} (2024), no.~2, 217--234, arXiv:2312.07134.

\bibitem{AvSZ}
Gert Almkvist, Duco van Straten, and Wadim Zudilin, \emph{Generalizations of
  {C}lausen's formula and algebraic transformations of {C}alabi--{Y}au
  differential equations}, Proc. Edinb. Math. Soc. (2) \textbf{54} (2011),
  no.~2, 273--295.

\bibitem{AlmkvistZudilin}
Gert Almkvist and Wadim Zudilin, \emph{Differential equations, mirror maps and
  zeta values}, Mirror Symmetry. {V}, AMS/IP Stud. Adv. Math., vol.~38, Amer.
  Math. Soc., 2006, pp.~481--515.

\bibitem{BaldassarriCailotto}
Francesco Baldassarri and Maurizio Cailotto, \emph{$p$-adic formulas and unit
  root {$F$}-subcrystals of the hypergeometric system}, 2004,
  arXiv:math/0409207.

\bibitem{Berthelot}
Pierre Berthelot, \emph{G\'eom\'etrie rigide et cohomologie des vari\'et\'es
  alg\'ebriques de caract\'eristique $p$}, M\'em. Soc. Math. France (N.S.)
  (1986), no.~23, 7--32.

\bibitem{BerthelotOgus}
Pierre Berthelot and Arthur Ogus, \emph{Notes on crystalline cohomology},
  Mathematical Notes, vol.~21, Princeton University Press, Princeton, NJ, 1978.

\bibitem{Beukers26}
Frits Beukers, \emph{Supercongruences using modular forms}, Algebra Number
  Theory \textbf{20} (2026), no.~9, 1727--1768, arXiv:2403.03301.

\bibitem{BV1}
Frits Beukers and Masha Vlasenko, \emph{Dwork crystals {I}}, Int. Math. Res.
  Not. IMRN (2021), no.~12, 8807--8844, arXiv:1903.11155.

\bibitem{BV2}
\bysame, \emph{Dwork crystals {II}}, Int. Math. Res. Not. IMRN \textbf{2021}
  (2021), no.~6, 4427--4444, arXiv:1907.10390.

\bibitem{BV4}
\bysame, \emph{Frobenius structure and $p$-adic zeta values}, Adv. Math.
  \textbf{480} (2025), Paper No. 110512, arXiv:2302.09603.

\bibitem{BG10}
Roberto Blanco~G\'omez, \emph{{A}p\'ery numbers at $mp^r$: a proof of two
  conjectures of {Z.-H.}~{S}un}, 2026, Preprint, Zenodo, 19 October 2026,
  doi:10.5281/zenodo.23463827.

\bibitem{BG9}
\bysame, \emph{Balanced digits and the $p$-adic analyticity of {Z}agier's
  sporadic sequence {E} along the towers $mp^r$}, 2026, Preprint, Zenodo, 2026,
  doi:10.5281/zenodo.23973558.

\bibitem{BGN7}
\bysame, \emph{Frobenius structures, $p$-adic zeta values and $p$-integral
  instanton numbers for four {C}alabi--{Y}au operators of the cellular
  integrals with {$N=7$}}, 2026, Preprint, 2026.

\bibitem{BGint}
\bysame, \emph{Integral {F}robenius structures and supercongruences for seven
  sporadic {A}p\'ery-like sequences}, 2026, Zenodo, November 2026,
  doi:10.5281/zenodo.24071392 (version~1: doi:10.5281/zenodo.24071393).

\bibitem{BG8}
\bysame, \emph{$p$-adic analyticity of sporadic {A}p\'ery-like sequences along
  the towers $mp^r$}, 2026, Preprint, Zenodo, November 2026,
  doi:10.5281/zenodo.23935071; theorem numbers as in version~2.

\bibitem{BG7}
\bysame, \emph{$p$-adic analyticity of the {A}p\'ery, {F}ranel and {D}omb
  numbers along the towers $mp^r$}, 2026, Preprint, Zenodo, 2026,
  doi:10.5281/zenodo.23904240 (all versions; version~3 used); also cited as
  doi:10.5281/zenodo.23928953.

\bibitem{Boyarsky}
Maurizio Boyarsky, \emph{$p$-adic gamma functions and {D}work cohomology},
  Trans. Amer. Math. Soc. \textbf{257} (1980), no.~2, 359--369.

\bibitem{ChoMatsumoto}
Koji Cho and Keiji Matsumoto, \emph{Intersection theory for twisted
  cohomologies and twisted {R}iemann's period relations {I}}, Nagoya Math. J.
  \textbf{139} (1995), 67--86.

\bibitem{Christol84}
Gilles Christol, \emph{Un th\'eor\`eme de transfert pour les disques singuliers
  r\'eguliers}, Cohomologie $p$-adique, Ast\'erisque, no. 119--120, Soc. Math.
  France, 1984, pp.~151--168.

\bibitem{ChristolMebkhout2}
Gilles Christol and Zoghman Mebkhout, \emph{Sur le th\'eor\`eme de l'indice des
  \'equations diff\'erentielles $p$-adiques {II}}, Ann. of Math. (2)
  \textbf{146} (1997), 345--410.

\bibitem{Clark}
Donald~N. Clark, \emph{A note on the $p$-adic convergence of solutions of
  linear differential equations}, Proc. Amer. Math. Soc. \textbf{17} (1966),
  262--269.

\bibitem{CGJ}
Robert~F. Coleman, Fernando~Q. Gouv\^ea, and Naomi Jochnowitz, \emph{{$E_2$},
  {$\Theta$}, and overconvergence}, Internat. Math. Res. Notices (1995), no.~1,
  23--41.

\bibitem{Cooper}
Shaun Cooper, \emph{Sporadic sequences, modular forms and new series for
  $1/\pi$}, Ramanujan J. \textbf{29} (2012), 163--183.

\bibitem{CooperSurvey}
\bysame, \emph{Ap\'ery-like sequences defined by four-term recurrence
  relations}, 2023, arXiv:2302.00757.

\bibitem{CooperCriterion}
Joshua Crisafi, \emph{The exact criterion for the size law on {C}ooper's rows
  $s_7$, $s_{10}$, $s_{18}$}, 2026, In preparation.

\bibitem{General}
\bysame, \emph{{L}ucas rules modulo every power of $p$ with one state for each
  singular point, and sums of powers of binomial coefficients}, 2026, In
  preparation.

\bibitem{SharpNote}
\bysame, \emph{Sharp size law for $\zeta$ and $\eta$ by transfer on the
  $x$-line}, 2026, In preparation.

\bibitem{Paper1}
\bysame, \emph{Two-state {L}ucas rules modulo every power of $p$ for
  {A}p\'ery-like sequences: residues and nodes}, 2026, In preparation.

\bibitem{Dwork83}
Bernard Dwork, \emph{On the {B}oyarsky principle}, Amer. J. Math. \textbf{105}
  (1983), 115--156.

\bibitem{Dwork89}
\bysame, \emph{On the uniqueness of {F}robenius operator on differential
  equations}, Algebraic Number Theory, in honor of {K}. {I}wasawa, Adv. Stud.
  Pure Math., vol.~17, Academic Press, Boston, 1989, pp.~89--96.

\bibitem{ErtlVezzani}
Veronika Ertl and Alberto Vezzani, \emph{Berthelot's conjecture via homotopy
  theory}, Duke Math. J. \textbf{174} (2025), no.~18, 3561--3614,
  arXiv:2406.02182.

\bibitem{FresnelvdPut}
Jean Fresnel and Marius van~der Put, \emph{Rigid analytic geometry and its
  applications}, Progr. Math., vol. 218, Birkh\"auser, Boston, 2004.

\bibitem{Gessel}
Ira Gessel, \emph{Some congruences for {A}p\'ery numbers}, J. Number Theory
  \textbf{14} (1982), 362--368.

\bibitem{GolyshevZagier}
Vasily Golyshev and Don Zagier, \emph{Interpolated {A}p\'ery numbers,
  quasiperiods of modular forms, and motivic gamma functions}, Integrability,
  Quantization, and Geometry {II}, Proc. Sympos. Pure Math., vol. 103.2, Amer.
  Math. Soc., 2021, pp.~281--301.

\bibitem{Gorodetsky}
Ofir Gorodetsky, \emph{New representations for all sporadic {A}p\'ery-like
  sequences, with applications to congruences}, Exp. Math. \textbf{32} (2023),
  no.~4, 641--656, arXiv:2102.11839.

\bibitem{KatzOda}
Nicholas~M. Katz and Tadao Oda, \emph{On the differentiation of de {R}ham
  cohomology classes with respect to parameters}, J. Math. Kyoto Univ.
  \textbf{8} (1968), 199--213.

\bibitem{KedlayaBook}
Kiran~S. Kedlaya, \emph{$p$-adic differential equations}, Cambridge Stud. Adv.
  Math., vol. 125, Cambridge University Press, Cambridge, 2010.

\bibitem{Kedlaya15}
\bysame, \emph{Local and global structure of connections on nonarchimedean
  curves}, Compos. Math. \textbf{151} (2015), no.~6, 1096--1156, Corrigendum,
  with A. Shiho: Compos. Math. 153 (2017), no.~12, 2658--2665,
  doi:10.1112/S0010437X17007461.

\bibitem{Kedlaya19}
\bysame, \emph{Frobenius structures on hypergeometric equations}, Arithmetic,
  Geometry, Cryptography, and Coding Theory 2021, Contemp. Math., vol. 779,
  Amer. Math. Soc., 2022, arXiv:1912.13073, pp.~133--158.

\bibitem{KedlayaTuitman}
Kiran~S. Kedlaya and Jan Tuitman, \emph{Effective convergence bounds for
  {F}robenius structures on connections}, Rend. Semin. Mat. Univ. Padova
  \textbf{128} (2012), 7--16.

\bibitem{Loeser96}
Fran\c{c}ois Loeser, \emph{Principe de {B}oyarsky et {$D$}-modules}, Math. Ann.
  \textbf{306} (1996), no.~1, 125--157.

\bibitem{LoeserSabbah}
Fran\c{c}ois Loeser and Claude Sabbah, \emph{\'{E}quations aux diff\'erences
  finies et d\'eterminants d'int\'egrales de fonctions multiformes}, Comment.
  Math. Helv. \textbf{66} (1991), 458--504.

\bibitem{MalikStraub}
Amita Malik and Armin Straub, \emph{Divisibility properties of sporadic
  {A}p\'ery-like numbers}, Res. Number Theory \textbf{2} (2016), Art. 5,
  arXiv:1508.00297.

\bibitem{MW}
Paul Monsky and Gerard Washnitzer, \emph{Formal cohomology. {I}}, Ann. of Math.
  (2) \textbf{88} (1968), no.~2, 181--217.

\bibitem{OsburnSahuStraub}
Robert Osburn, Brundaban Sahu, and Armin Straub, \emph{Supercongruences for
  sporadic sequences}, Proc. Edinb. Math. Soc. (2) \textbf{59} (2016), no.~2,
  503--518.

\bibitem{PinedaMontoya}
Santiago Pineda~Montoya, \emph{Higher {G}essel--{L}ucas congruences and
  logarithmic columns for the fifteen sporadic {A}p\'ery-like sequences}, 2026,
  arXiv:2612.16252, preprint, 2026.

\bibitem{Robert}
Alain~M. Robert, \emph{A course in $p$-adic analysis}, Graduate Texts in
  Mathematics, vol. 198, Springer, 2000.

\bibitem{Setoyanagi}
Minoru Setoyanagi, \emph{Note on {C}lark's theorem for $p$-adic convergence},
  Proc. Amer. Math. Soc. \textbf{125} (1997), no.~3, 717--721.

\bibitem{Silverman}
Joseph~H. Silverman, \emph{The arithmetic of elliptic curves}, Graduate Texts
  in Mathematics, vol. 106, Springer, New York, 1986.

\bibitem{StienstraBeukers}
Jan Stienstra and Frits Beukers, \emph{On the {P}icard--{F}uchs equation and
  the formal {B}rauer group of certain elliptic {$K3$}-surfaces}, Math. Ann.
  \textbf{271} (1985), no.~2, 269--304.

\bibitem{Straub}
Armin Straub, \emph{Gessel--{L}ucas congruences for sporadic sequences},
  Monatsh. Math. \textbf{203} (2024), no.~4, 883--898, arXiv:2301.12248.

\bibitem{SunZH}
Zhi-Hong Sun, \emph{Congruences involving binomial coefficients and
  {A}p\'ery-like numbers}, Publ. Math. Debrecen \textbf{96} (2020), no.~3--4,
  315--346, doi:10.5486/PMD.2020.8577.

\bibitem{Stacks}
{The Stacks project authors}, \emph{The {S}tacks project},
  \url{https://stacks.math.columbia.edu}, 2026, Chapter 60, Crystalline
  Cohomology.

\bibitem{Tsuzuki}
Nobuo Tsuzuki, \emph{On base change theorem and coherence in rigid cohomology},
  Doc. Math. (2003), 891--918, Extra Volume: Kazuya Kato's Fiftieth Birthday.

\bibitem{vdPutSinger}
Marius van~der Put and Michael~F. Singer, \emph{Galois theory of linear
  differential equations}, Grundlehren der mathematischen Wissenschaften, vol.
  328, Springer-Verlag, Berlin, 2003.

\bibitem{Zagier}
Don Zagier, \emph{Integral solutions of {A}p\'ery-like recurrence equations},
  Groups and Symmetries, CRM Proc. Lecture Notes, vol.~47, Amer. Math. Soc.,
  2009, pp.~349--366.

\end{thebibliography}

\end{document}